\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Ai}{Ai}
\DeclareMathOperator{\Bi}{Bi}
\newcommand{\HH}{\mathcal H}
\newcommand{\TT}{\mathbb T}
\newcommand{\RR}{\mathbb R}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\sR}{\operatorname{Re}}
\newcommand{\sI}{\operatorname{Im}}

\makeatletter
\renewcommand{\@pnumwidth}{2.6em}
\renewcommand{\l@section}{\@tocline{1}{0pt}{0pt}{}{}}
\renewcommand{\l@subsection}{\@tocline{2}{0pt}{0pt}{5pc}{}}
\AtBeginDocument{\begingroup\sbox\@tempboxa{\ensuremath{}\footnotesize\ensuremath{}}\endgroup}
\makeatother
\begin{document}
\title[MHD Couette flow in a channel]{Sharp resolvent norms for magnetohydrodynamic Couette~flow~in~a~channel}

\author[Q. Jiu]{Quansen Jiu}
\address{School of Mathematical Sciences, Capital Normal University, Beijing 100048, P.~R.~China}
\email{jiuqs@cnu.edu.cn}

\author[H. K. Tai]{Haokun Tai}
\address{School of Mathematical Sciences, Beihang University, Beijing 100191, P.~R.~China}
\email{haokuntai@buaa.edu.cn}

\author[H. Yu]{Huan Yu}
\address{School of Applied Science, Beijing Information Science and Technology University, Beijing 100192, P.~R.~China}
\email{huanyu@bistu.edu.cn}

\author[X. X. Zheng]{Xiaoxin Zheng}
\address{School of Mathematical Sciences, Beihang University, Beijing 100191, P.~R.~China}
\email{xiaoxinzheng@buaa.edu.cn}

\hypersetup{
  pdftitle={Sharp resolvent norms for magnetohydrodynamic Couette flow in a channel},
  pdfauthor={Quansen Jiu, Haokun Tai, Huan Yu, Xiaoxin Zheng}
}

\begin{abstract}
In a periodic channel with no-slip, perfectly conducting walls and fixed magnetic flux, we study the
viscous, resistive MHD equations linearized about plane Couette flow with a unit spanwise magnetic field.
Writing $d=\min(\nu,\mu)>0$ and $M=\max(\nu,\mu)$, we prove that for all sufficiently small $M$ and
every $0\le c<\pi^2/4$ the supremum of the physical-energy resolvent norm over
$\sR\lambda\ge -cd$ equals $[(\pi^2/4-c)d]^{-1}$. A horizontal heat mode attains this value and determines
the exact late-time semigroup norm. On the orthogonal complement of the streamwise mean, the right
half-plane supremum is asymptotic to $C_R d^{-1/2}$ for $\nu\ge\mu$ and to
$\max\{C_R d^{-1/2},C_h M^{7/6}d^{-2/3}\}$ for $\mu>\nu$, uniformly in $0<d\le M$ as $M\downarrow0$.
The planar modes give $C_R=\sqrt{\pi\tanh(1)/2}$, whereas the oblique coefficient $C_h$ is the positive
finite maximum of a limiting variational problem. For $\mu=M$ and $d=O(M^7)$, we recover the oblique term
asymptotically along suitable sequences with bounded spanwise wavenumbers $|\ell|$ and streamwise
wavenumbers $|k|\asymp M^{-1/2}$. We also prove lower bounds for transient amplification, compute the
limiting planar magnetic peak and construct coupled eigenmodes with two wall scales at equal diffusivities.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction and main results}\label{sec:intro}

We investigate the linearized three-dimensional viscous, resistive magnetohydrodynamic (MHD) equations around
plane Couette flow in a periodic channel, subject to a uniform spanwise background magnetic field, no-slip
boundary conditions for the velocity, and perfectly conducting walls for the magnetic field.
A purely horizontal perturbation depending only on the wall-normal coordinate evolves according to an
uncoupled one-dimensional heat equation, whose slowest decaying mode has eigenvalue $-(\pi^2/4)d$, where
$d=\min(\nu,\mu)$ is the smaller diffusivity. We ask whether the supremum of the resolvent norm on a right
half-plane can exceed the corresponding heat-mode supremum, and which modes determine it after removal of the
streamwise mean.

Advection by the Couette profile contributes zero to the real part of the energy identity.
The linearized shear drives algebraic growth in both velocity and magnetic perturbations, while the two fields
obey incompatible boundary conditions at the walls. Even when viscosity and resistivity coincide, the
Els\"asser combinations $u\pm b$ that diagonalize interior Alfv\'en propagation remain coupled at the
boundary. Determining the exact resolvent norm uniformly across all diffusivity ratios $\nu/\mu\in(0,\infty)$
therefore requires tracking both diffusion domains simultaneously and separating the boundary-layer mechanisms
that distinguish viscosity-dominated and resistivity-dominated regimes.

\subsection{The channel and the energy space}
Let $\TT=\RR/(2\pi\mathbb Z)$ and $\Omega=\TT_x\times(-1,1)_y\times\TT_z$, with channel walls at $y=\pm 1$
moving at velocities $\pm e_x$. Writing the total velocity and magnetic fields as $ye_x+u$ and $e_z+b$, the
linearized perturbation equations read
\begin{equation}\label{eq:pde}
\begin{aligned}
 (\partial_t+y\partial_x-\nu\Delta)u+u_y e_x+\nabla p&=\partial_z b,\\
 (\partial_t+y\partial_x-\mu\Delta)b-b_y e_x&=\partial_z u,\\
 \nabla\cdot u=\nabla\cdot b&=0,
\end{aligned}
\end{equation}
where subscripts on vector fields denote Cartesian components.
We impose the no-slip velocity condition and perfectly conducting magnetic wall conditions
\begin{equation}\label{eq:bc}
 u=0,\qquad b_y=0,\qquad \partial_y b_x=\partial_y b_z=0 \qquad \text{on } y=\pm 1,
\end{equation}
together with the zero magnetic flux constraint $\int_\Omega b=0$, while allowing the horizontal averages of
$u$ and $b$ to depend on $y$. Throughout the paper we set
\[
 d=\min(\nu,\mu),\qquad M=\max(\nu,\mu),\qquad 0<d\le M,\qquad p_0=\frac{\pi^2}{4}.
\]
Every smallness threshold imposed on $M$ below is independent of the diffusivity ratio $\nu/\mu$.

For this shear, a constant field $\bar B$ leaves the stationary induction residual $-\bar B_y e_x$, so both the
induction equation and the conducting normal boundary condition require $\bar B_y=0$. While any constant
tangential field is compatible with the steady unforced equations (including a streamwise field, even in two
dimensions), we choose $\bar B=e_z$ so that the coupling frequency is the spanwise wavenumber. By contrast,
the two-dimensional background pair $(ye_x,e_y)$ satisfies
\[
 (ye_x\cdot\nabla)e_y-\mu\Delta e_y-(e_y\cdot\nabla)(ye_x)=-e_x,
\]
together with $e_y\cdot n=\pm1$ on the walls, and imposing the magnetic boundary condition only on the
perturbation leaves the volume residual unchanged.

Let $\HH$ denote the complex physical energy space of solenoidal pairs $(u,b)\in L^2(\Omega;\mathbb C^3)^2$
with vanishing normal traces $u_y=b_y=0$ on $\partial\Omega$ and $\int_\Omega b=0$, equipped with the squared
norm $\|u\|_2^2+\|b\|_2^2$. We denote by $G$ the linearized generator of \eqref{eq:pde}--\eqref{eq:bc} on
$\HH$, by $S(t)=\exp(tG)$ the generated semigroup, and by $R(\lambda)=(\lambda-G)^{-1}$ its resolvent.
For any reducing subspace $E\subset\HH$, we write $R_E(\lambda)$ for the resolvent of the restriction $G|_E$
and equip it with the induced energy operator norm. Let $P_x$ be the orthogonal projection onto
streamwise-independent fields, and decompose $\HH=\mathcal M\oplus\mathcal P\oplus\mathcal O$ into the
pairwise orthogonal reducing subspaces
\[
\begin{aligned}
 \mathcal M&=\operatorname{ran} P_x,\\
 \mathcal P&=\{(u,b)\in\HH:\partial_z(u,b)=0,\ P_x(u,b)=0\},\\
 \mathcal O&=(\mathcal M\oplus\mathcal P)^\perp.
\end{aligned}
\]
In terms of horizontal Fourier modes $e^{\ii(kx+\ell z)}$ with $(k,\ell)\in\mathbb Z^2$, the streamwise-mean
sector $\mathcal M$ corresponds to $k=0$, the planar sector $\mathcal P$ to $k\ne 0$ and $\ell=0$, and the
oblique sector $\mathcal O$ to $k\ell\ne 0$.
Within $\mathcal M$ we write $\HH_0$ for the horizontal mean $(k,\ell)=(0,0)$.
Its orthogonal complement in $\mathcal M$ consists of the modes $k=0$, $\ell\ne0$.

\subsection{The exact resolvent norm and late-time semigroup decay}
For every admissible shift $c$, the slowest horizontal heat mode attains the half-plane supremum at
$\lambda=-cd$. The same mode determines the semigroup norm after a finite time.

\begin{theorem}\label{thm:main}
There exist absolute constants $M_0>0$ and $C_*>0$ such that whenever $0<d\le M\le M_0$, the following
statements hold uniformly in the diffusivity ratio $\nu/\mu$.
For every $0\le c<p_0$, the closed half-plane $\sR\lambda\ge -cd$ lies in the resolvent set of $G$, and
\begin{equation}\label{eq:exact}
 \sup_{\sR\lambda\ge -cd}\|R(\lambda)\|=\frac{1}{(p_0-c)d},\qquad \sup\sR\sigma(G)=-p_0 d.
\end{equation}
A horizontal mean mode attains the supremum at $\lambda=-cd$. The same mode gives the late-time equality
\[
 \|S(t)\|=e^{-p_0 d t}\qquad \text{for all } t\ge C_* d^{-1}\log(2/d).
\]
\end{theorem}

When $\nu=d$ one can take $(\cos(\pi y/2)e_x,0)$. When $\mu=d$ one can take $(0,\sin(\pi y/2)e_x)$.
Either example permits $e_z$ in place of $e_x$. Both types of heat mode attain the supremum if $\nu=\mu$.
Removing the zero-flux constraint would adjoin a two-dimensional kernel of constant tangential magnetic
fields, producing a pole $\lambda^{-1}$ at the origin. The proof of \eqref{eq:exact} relies on an abstract
comparison criterion (Proposition~\ref{thm:criterion}): the horizontal mean dominates uniformly across all
$0\le c<p_0$ once the remaining streamwise-mean modes obey a strict $0.38/d$ bound (smaller than
$p_0^{-1}d^{-1}\approx 0.4053\,d^{-1}$) and the non-streamwise-mean complement $\mathcal P\oplus\mathcal O$
satisfies an $o(d^{-1})$ bound on $\sR\lambda\ge 0$. Quantitative upper bounds for earlier times are recorded
in Corollary~\ref{cor:time}.

\subsection{Sharp asymptotics off the streamwise mean}
To resolve the behavior on $\mathcal P\oplus\mathcal O$, denote the right half-plane resolvent supremum on a
reducing subspace $E$ by $\mathcal R_E=\sup_{\sR\lambda\ge 0}\|R_E(\lambda)\|$.
The first coefficient is the planar constant
\[
 C_R=\sqrt{\frac{\pi\tanh(1)}{2}}
\]
and the second is the oblique coefficient $C_h$ defined by a singular boundary-value problem.
In the unitary Fourier convention let
\[
 \widehat P_A(\xi)=\sqrt{2\pi}\,\mathbf 1_{\xi<0}e^{\xi^3/3},
 \qquad c_A=\|P_A\|_{L^2(\RR)}.
\]
Fix an integer $j\ge1$, $\gamma>0$ and $0<r\le\infty$. Set $n_0=j^2/\gamma$, $I_r=(-r,\infty)$ with
$I_\infty=\RR$, and
\[
 \mathfrak P=\pi\delta_0-\ii\,\operatorname{pv}(1/s),\qquad
 \mathfrak B=1-\partial_s^2+\frac{\ii s}{n_0}
         +\frac{2\ii}{n_0}L_{\mathrm D}^{-1}\partial_s+\gamma\mathfrak P .
\]
The distribution $\mathfrak P$ acts by multiplication. We use the form domains $H^1(I_r)\cap L^2(|s|\,\dd s)$
for $X$ and $H_0^1(I_r)\cap L^2(|s|\,\dd s)$ for $Y_{j,\gamma,r}$.
Let $(X,Y_{j,\gamma,r})$ be the unique weak solution of
\[
 (L_{\mathrm N}+\ii s/n_0+\gamma\mathfrak P)X=\delta_0,\qquad \mathfrak B Y_{j,\gamma,r}=\delta_0-\gamma\mathfrak P X,
\]
where $L_{\mathrm N}$ and $L_{\mathrm D}$ denote the Neumann and Dirichlet realizations of $1-\partial_s^2$ on
$I_r$. In Section~\ref{sec:mag_asymp} we prove that this system is uniquely solvable and that the variational
supremum
\[
 C_h=\sqrt{\pi}\,c_A \sup_{\substack{j\ge 1,\ \gamma>0\\ 0<r\le\infty}} j^{-4/3}\gamma^{7/6}|Y_{j,\gamma,r}(0)|
\]
satisfies $0<C_h<\infty$ and is attained (see \eqref{new:variational} and Corollary~\ref{ch:attain}).
No numerical approximation of the maximizer is needed for our asymptotic theorem.

\begin{theorem}[Sharp dichotomy off the streamwise mean]\label{new:main}
As $M\downarrow 0$, uniformly for $0<d\le M$,
\begin{align}
 \sqrt{d}\,\mathcal R_{\mathcal P}&=C_R+o(1),\label{new:plane}\\
 \mathcal R_{\mathcal P\oplus\mathcal O}&=(1+o(1))
 \begin{cases}
  C_R d^{-1/2}, & \nu=M,\ \mu=d,\\
  \max\{C_R d^{-1/2},\, C_h M^{7/6}d^{-2/3}\}, & \mu=M,\ \nu=d.
 \end{cases}\label{new:law}
\end{align}
When $\nu=M$, one has $\sqrt{d}\,\mathcal R_{\mathcal O}=o(1)$.
Moreover, there exists an absolute constant $M_1>0$ such that the first line of \eqref{new:law} continues to
hold as $d\downarrow 0$, uniformly for $d\le M\le M_1$. Finally, on $\mathcal P\oplus\mathcal O$, the smallest
exponents $\alpha$ admitting a bound $\mathcal R_{\mathcal P\oplus\mathcal O}\le C d^{-\alpha}$ uniformly for
$0<d\le M\le M_1$ are $\alpha=1/2$ for $\nu=M$ and $\alpha=2/3$ for $\mu=M$.
\end{theorem}

At equal diffusivities the oblique candidate in the second line of \eqref{new:law} is $(C_h/C_R)M$ times
the planar term, so the two lines agree for small $M$. More generally, for $\nu=M$ the oblique norm
is of lower order than the planar contribution from $|k|=1$. As $M\downarrow0$ with $\mu=M$,
Proposition~\ref{new:trunc} and \eqref{new:uniformtail} together yield
\[
 \begin{aligned}
  d=O(M^7)&\quad\Longrightarrow\quad
     d^{2/3}M^{-7/6}\mathcal R_{\mathcal O}\longrightarrow C_h,\\
  d/M^7\to\infty&\quad\Longrightarrow\quad
     \sqrt d\,\mathcal R_{\mathcal O}\longrightarrow0 .
 \end{aligned}
\]
For $\mu=M$ and $d=O(M^7)$, asymptotically maximizing sequences of oblique blocks have bounded
$|\ell|$ and satisfy $|k|\asymp M^{-1/2}$, as shown after Corollary~\ref{ch:attain}. If in addition
$d/M^7\to\lambda_0\in(0,\infty)$, combining the first limit with the planar asymptotic and
orthogonality gives
\[
 \begin{aligned}
  \sqrt d\,\mathcal R_{\mathcal O}&\longrightarrow\lambda_0^{-1/6}C_h,\\
  \sqrt d\,\mathcal R_{\mathcal P\oplus\mathcal O}
      &\longrightarrow\max\{C_R,\lambda_0^{-1/6}C_h\}.
 \end{aligned}
\]
The two terms in this maximum balance at $\lambda_*=(C_h/C_R)^6$.

\subsection{Transient amplification}
Before the time in Theorem~\ref{thm:main}, planar shear and unequal diffusivities on oblique modes can each
produce transient amplification. The oblique wave packets also rule out a uniform resolvent estimate at the
scalar enhanced-dissipation rate $r_{k\ell}^{-1}$, as shown in Proposition~\ref{prop:quasi}.

\begin{theorem}[Transient growth]\label{thm:growth}
For either ordering of the diffusivities,
\begin{equation}\label{eq:peaklower}
 \liminf_{M\to 0} d^{1/3}\sup_{t\ge 0}\|S(t)\|\ge \frac{e^{-1/3}}{\sqrt{1+p_0}}.
\end{equation}
On the planar magnetic subspace $\mathcal P\cap\{u=0\}$, one has the exact peak limit
\[
 \lim_{\mu\downarrow 0}\mu^{1/3}\sup_{t\ge 0}\bigl\|S(t)\big|_{\mathcal P\cap\{u=0\}}\bigr\|=\frac{e^{-1/3}}{\sqrt{1+p_0}}.
\]
Furthermore, there exist absolute constants $c_1,C_1>0$ such that for all $0<d\le M\le 1$,
\begin{equation}\label{eq:oblique-peak}
 \sup_{0\le t\le C_1(M/d)^{1/3}}\bigl\|S(t)\big|_{\mathcal O}\bigr\|\ge c_1(M/d)^{1/3}.
\end{equation}
All lower bounds in this theorem hold independently of the half-line spectral exclusions established in
Section~\ref{sec:halfline}.
\end{theorem}

\subsection{Relation to earlier work}
The contrast between spectral stability and large non-normal amplification is a foundational theme in
hydrodynamic stability. Kelvin~\cite{Kelvin} observed that background shear tilts plane waves and stretches
their wavenumbers while transporting vorticity. For viscous plane Couette flow, Romanov~\cite{Romanov} proved
linear spectral stability at all Reynolds numbers, yet Reddy and Henningson~\cite{RH} demonstrated substantial
transient energy growth on much shorter time scales. This discrepancy motivated the systematic study of
Orr--Sommerfeld pseudospectra and resolvent norms in~\cite{RSH,TTRD}, with sharp analytical and numerical
investigations of the plane Couette resolvent in~\cite{KL,Braz} illustrating why spectral abscissa alone
cannot predict energy amplification.

At nonzero streamwise frequency, shear-induced phase mixing transfers energy to high wall-normal frequencies
and accelerates dissipation. In the inviscid setting, the mechanisms of phase mixing and repeated resonant
echoes were uncovered in the landmark analyses of Landau damping by Mouhot and Villani~\cite{MV} and of 2D
Euler flow near Couette by Bedrossian and Masmoudi~\cite{BM} and Deng and Masmoudi~\cite{DM}.
In a finite channel, recovering the velocity from vorticity introduces boundary obstructions that lie at the
heart of inviscid damping near Couette and general monotonic shear flows in Ionescu and Jia~\cite{IJ,IJ23} and
Masmoudi and Zhao~\cite{MZ}. When dissipation is present, mixing couples with diffusion to produce enhanced
decay rates. Abstract mixing--dissipation criteria were developed in~\cite{CKRZ,CDE}, while quantitative
estimates for shear flows have been obtained via hypocoercive weighted energies~\cite{BCZ}, commutator
methods~\cite{ABN}, and resolvent-to-semigroup techniques based on the Gearhart--Pr\"uss theorem~\cite{Wei}.
Related pseudospectral and enhanced-dissipation analyses for Kolmogorov flow, Poiseuille flow, and Oseen
vortices appear in~\cite{IMM,CEW,LWZ}, where different degeneracies obstruct coercivity.

For viscous Couette flow, nonlinear stability thresholds in two dimensions were established in~\cite{BMV,BVW},
while in three dimensions the lift-up interaction between the streamwise mean and oscillating modes governs
the Sobolev transition thresholds in Bedrossian, Germain, and Masmoudi~\cite{BGM} and Wei and Zhang~\cite{WZ}.
In a bounded channel with no-slip walls, the vorticity obeys nonlocal exponential moment constraints that
alter the operator domain and generate viscous boundary layers; linearized channel operators and
boundary-layer damping were analyzed by Almog and Helffer~\cite{AH} and Bedrossian and He~\cite{BH}, and
nonlinear channel transition thresholds were proved in Chen, Li, Wei, and Zhang~\cite{CLWZ} and Chen, Wei, and
Zhang~\cite{CWZ}. In Section~\ref{sec:mean_planar} we make direct use of the forced two-dimensional channel
estimate of~\cite[Proposition~6.1]{CLWZ} to control the planar velocity sector.

Introducing a background magnetic field couples shear mixing with Alfv\'en wave propagation.
The stabilizing role of Alfv\'en dispersion in MHD was established in~\cite{BSS,HXY}, whereas shear--magnetic
interaction in a flowing plasma can also deform the magnetic topology~\cite{ZZZ}.
Two-dimensional MHD stability near Couette flow has been studied in finite channels with streamwise background
fields~\cite{LLM} and with unequal viscosity and resistivity in~\cite{Dolce,WangZ}; phenomena such as
non-resistive limits, magnetic echoes, and current norm inflation in~\cite{Kno,KZ,DKZ} underscore the
necessity of tracking $\nu$ and $\mu$ separately. In three dimensions, the orientation of the background field
selects which Fourier sectors experience magnetic coupling~\cite{Liss,WXZ,Kn3}; in particular, the
spanwise-field problem in an unbounded wall-normal domain studied in~\cite{Kn3} shares the structural split
between $\ell=0$ and $\ell\ne 0$. In the channel, although the combinations $u\pm b$ diagonalize the interior
Alfv\'en coupling, the no-slip and conducting conditions still couple their boundary traces even at $\nu=\mu$,
so both diffusive domains enter the estimates below.

\subsection{Outline of the proof}
\emph{Reduction and comparison.}
Section~\ref{sec:reduction} derives the Orr--Sommerfeld and Squire equations, the wall moments and
the scalar comparison estimates. Proposition~\ref{thm:criterion} then reduces the exact global supremum
to a strict bound off the horizontal mean. In Section~\ref{sec:mean_planar} we prove the $37/100$ limiting
bound for $k=0,\ell\ne0$ and establish the planar assertions of Theorem~\ref{thm:growth}. For the planar
resolvent, the estimate of~\cite{CLWZ} controls the velocity tail in $|k|$, and the scalar point
evaluation and wall test give the constant $C_R$.

\emph{Oblique spectral exclusion.}
For $k\ell\ne0$ we introduce the scaled parameters
\[
 \begin{gathered}
 a=\sqrt{k^2+\ell^2},\quad V_*=a/|k|,\quad B=|\ell|V_*,\\
 m=da^2V_*,\quad n=Ma^2V_*,\quad \Gamma=B^2/n .
 \end{gathered}
\]
To exclude spectrum in the closed right half-plane, the proof of Proposition~\ref{prop:blockright}
fixes $C_0$, then a small cutoff for $n$, and finally $m_*$. The four cases are as follows.
\begin{enumerate}
 \item For $m\ge m_*$, the compactness argument in Proposition~\ref{prop:positive} reduces the question
to Problems~\ref{hyp:first} and~\ref{hyp:second}, both resolved in Section~\ref{sec:halfline}.
 \item For $m<m_*$ and $\Gamma m\ge C_0$, separation of the resonances gives the uniform $O(m^{-1/3})$
normal bound of Proposition~\ref{prop:sep}.
 \item For $m<m_*$ and $\Gamma m<C_0$ with $n$ below the cutoff, Lemma~\ref{sb:path} rules out
kernels by a common complex deformation.
 \item For $m<m_*$ and $\Gamma m<C_0$ with $n$ at or above the cutoff, Proposition~\ref{hyp:mixed}
treats the moving singularities and corrects the two wall conditions separately.
\end{enumerate}
Appendix~\ref{app:algebra} supplies an independent quadratic form used in the half-line and critical wall
arguments, while Appendix~\ref{app:cert} documents the exact rational arithmetic checks.

\emph{Asymptotics and time evolution.}
For fixed sufficiently small positive diffusivities, Proposition~\ref{prop:blockright} also bounds the
oblique resolvent in the closed right half-plane, so the maximum principle reduces the supremum to the
imaginary axis. When $\nu=M$, Subsection~\ref{new:base} and Propositions~\ref{new:velocity}
and~\ref{new:trunc} yield $\sqrt d\,\mathcal R_{\mathcal O}=o(1)$. When $\mu=M$,
Section~\ref{sec:mag_asymp} controls the tail at large $\Gamma$ and identifies the limit at bounded
$\Gamma$. Orthogonality now gives Theorem~\ref{new:main}, and comparison with the horizontal mean
gives the resolvent assertions of Theorem~\ref{thm:main}. For the time bounds in Corollary~\ref{cor:time}
we combine Lemma~\ref{lem:time} with a weighted Duhamel estimate. Finally, Section~\ref{sec:packets}
completes the proof of Theorem~\ref{thm:growth} and constructs the two-scale eigenmodes.

\subsection{Conventions}
Our Hilbert inner products $(f,g)$ are linear in $f$. We write $\langle F,\phi\rangle$ for the anti-duality
pairing, conjugate-linear in the test function $\phi$. Bilinear transposition uses $\int f g\,\dd x$ without
conjugation. A prime denotes differentiation in the indicated spatial variable.
We use $F\lesssim G_1$ for $F\le C G_1$ with $C$ independent of the mode and the physical diffusivities.
Subscripts indicate additional dependence. Terminating decimals in quantitative inequalities denote exact
rational numbers.
\section{Operator framework, modal reduction, and scalar tools}\label{sec:reduction}

We derive the modal equations and their domains before estimating the individual Fourier sectors.
The scalar estimates and the two ray arguments in this section will also be used in the oblique analysis.

\subsection{The generator, zero-flux projection, and energy bound}
We take the positive spatial operators to be the Dirichlet Stokes operator for velocity and the restriction of
$-\Delta$ to solenoidal magnetic fields with $b_y=\partial_y b_x=\partial_y b_z=0$ and $\int_\Omega b=0$.
Both are self-adjoint with compact resolvent. For the magnetic field the vertical orthonormal bases on
$(-1,1)$ are
\[
  \{1/\sqrt2\}\cup\{\cos(n\pi(y+1)/2):n\ge1\},\qquad
  \{\sin(n\pi(y+1)/2):n\ge1\}
\]
for the tangential and normal components, respectively. At each horizontal frequency the divergence constraint
separates by vertical index $n$. The spatial eigenvalues $k^2+\ell^2+n^2\pi^2/4$ have finite multiplicity and
tend to infinity with the frequency. The two constant tangential magnetic fields at $(k,\ell,n)=(0,0,0)$ are
removed by the flux constraint.

The Leray projection in the velocity equation is orthogonal in $L^2(\Omega)$.
In the induction equation, the advection--stretching vector $W_b=-y\partial_x b+b_y e_x$ satisfies
\[
 \nabla\cdot W_b = -y\partial_x(\nabla\cdot b) - \partial_x b_y + \partial_x b_y = 0,
\]
vanishes in its normal component on $y=\pm 1$ since $b_y(\pm 1)=0$, and has zero channel integral because the
horizontal average $\bar b_y(y)$ obeys $\partial_y \bar b_y=0$ and $\bar b_y(\pm 1)=0$, forcing
$\bar b_y\equiv 0$. Since the first-order transport and coupling terms have relative bound zero with respect
to the diffusion operator by Sobolev interpolation, the perturbation theorem for analytic
semigroups~\cite[Chapter~3]{Pazy} implies that $G$, with domain given by the $H^2(\Omega)$ subspace of $\HH$
satisfying \eqref{eq:bc}, generates an analytic semigroup $S(t)=\exp(tG)$ with compact resolvent.
In particular, $\lambda-G$ is Fredholm of index zero for every $\lambda\in\mathbb C$.

In the energy identity, periodicity gives zero real part for the transport terms and the sum of the two
coupling terms. The pressure pairs to zero by solenoidality and the normal trace.
The diffusivities contribute nonpositive terms. By Young's inequality,
\[
 \frac{1}{2}\frac{\dd}{\dd t}\bigl(\|u\|_2^2+\|b\|_2^2\bigr)
 \le -\sR\int_\Omega u_y\overline{u_x}+\sR\int_\Omega b_y\overline{b_x}
 \le \frac{1}{2}\bigl(\|u\|_2^2+\|b\|_2^2\bigr),
\]
which integrates to the short-time energy bound
\begin{equation}\label{eq:short}
 \|S(t)\|\le e^{t/2}\qquad (t\ge 0).
\end{equation}

Finally, the vanishing of $\bar b_y$ together with the conducting conditions $\partial_y b_x=\partial_y b_z=0$
on $y=\pm 1$ shows that $\frac{\dd}{\dd t}\int_\Omega b_x=\frac{\dd}{\dd t}\int_\Omega b_z=0$.
Consequently, the two-dimensional span of constant tangential magnetic fields and its orthogonal complement
$\HH$ are both invariant. Denoting by $P_{\mathrm{flux}}$ the orthogonal projection onto this constant-flux
span, the unrestricted evolution and resolvent take the block-diagonal form
\[
\begin{aligned}
 S_{\mathrm{all}}(t)&=P_{\mathrm{flux}}+S(t)(I-P_{\mathrm{flux}}),\\
 R_{\mathrm{all}}(\lambda)&=\lambda^{-1}P_{\mathrm{flux}}+R(\lambda)(I-P_{\mathrm{flux}}),
\end{aligned}
\]
for every nonzero $\lambda$ in the resolvent set of $G$ on $\HH$.
The zero-flux constraint removes this two-dimensional block. The exclusion of zero on the remaining space for
small $M$ will follow from the modal estimates.

\subsection[Modal equations and wall moments]{Orr--Sommerfeld and Squire reduction and wall-moment asymmetry}
On a single horizontal Fourier mode $e^{\ii(kx+\ell z)}$ with $(k,\ell)\ne(0,0)$, set
\[
 a=(k^2+\ell^2)^{1/2},\qquad L_a=a^2-\partial_y^2,\qquad \mathcal D_k=\partial_t+\ii ky,\qquad v=u_y,\qquad
h=b_y,
\]
and introduce the horizontal orthonormal basis $e_\parallel=(k,0,\ell)/a$ and $e_\perp=(\ell,0,-k)/a$.
Put $q=u\cdot e_\perp$ and $r_b=b\cdot e_\perp$. Solenoidality $\ii a u_\parallel + v'=0$ and
$\ii a b_\parallel + h'=0$ reconstructs the parallel components as $u_\parallel=\ii v'/a$ and
$b_\parallel=\ii h'/a$, so the squared modal energy norm is
\begin{equation}\label{eq:norm}
 Y_a(v)^2+Y_a(h)^2+\|q\|_2^2+\|r_b\|_2^2,\qquad Y_a(f)^2=\|f\|_2^2+a^{-2}\|f'\|_2^2.
\end{equation}
Taking the divergence of the momentum equation in \eqref{eq:pde} gives $L_a p=2\ii k v$, and applying $L_a$ to
the normal velocity equation cancels $\partial_y L_a p$ against the shear--Laplacian commutator
$[L_a,\ii ky]v=-2\ii kv'$. Projecting the horizontal equations onto $e_\perp$ yields the coupled
Orr--Sommerfeld and Squire system
\begin{equation}\label{eq:OS}
\begin{aligned}
 (\mathcal D_k+\nu L_a)L_a v&=\ii\ell L_a h, & (\mathcal D_k+\mu L_a)h&=\ii\ell v,\\
 (\mathcal D_k+\nu L_a)q&=\ii\ell r_b-(\ell/a)v, & (\mathcal D_k+\mu L_a)r_b&=\ii\ell q+(\ell/a)h,
\end{aligned}
\end{equation}
subject to the five independent wall traces
\begin{equation}\label{eq:traces}
 v=v'=h=q=r_b'=0\qquad \text{at } y=\pm 1.
\end{equation}
In the resolvent problem (replacing $\partial_t$ by $\lambda$), a solenoidal forcing $(F,G_{\mathrm{in}})$
with normal components $(f,g)$ enters the first row of \eqref{eq:OS} as $(L_a f,g)$, understood weakly for
$f,g\in H_0^1(-1,1)$. For strong solutions, evaluating the normal induction equation at $y=\pm 1$ yields
$L_a h=0$ on $\partial(-1,1)$, which recovers the conducting parallel trace $b_\parallel'=\ii h''/a=0$.

Conversely, \eqref{eq:OS}--\eqref{eq:traces} is equivalent to the solenoidal weak formulation of the resolvent
system. Let $\mathfrak R_{\mathrm{vel}}=(\lambda+\ii ky+\nu L_a)u+v e_x-\ii\ell b-F$ denote the velocity
residual prior to adding $\nabla p$. Using $u_\parallel=\ii v'/a$, $F_\parallel=\ii f'/a$, and
$e_x\cdot e_\parallel=k/a$, differentiating the $y$-component and commuting $\partial_y$ with $\ii ky$
produces two identical contributions $(k/a)v$ (from $(\ii k y)'v$ and $v e_x\cdot e_\parallel$), giving
\[
 \mathfrak R_{\mathrm{vel},\parallel}=\frac{\ii}{a}\mathfrak R_{\mathrm{vel},y}'+\frac{2k}{a}v.
\]
For any clamped test function $\phi\in H_0^2(-1,1)$, a single integration by parts therefore yields
\[
 a^2\bigl(\mathfrak R_{\mathrm{vel}},(\ii\phi'/a)e_\parallel+\phi e_y\bigr)
 =\langle L_a \mathfrak R_{\mathrm{vel},y}+2\ii k v',\phi\rangle,
\]
which vanishes precisely by the first equation of \eqref{eq:OS}.
Together with the perpendicular tests, these vectors span the solenoidal velocity form domain, while the
parallel magnetic equation follows directly by differentiating the normal induction equation and invoking
solenoidality.

The first row of \eqref{eq:OS} isolates the fundamental boundary asymmetry of the problem.
Writing $w=L_a v$ and $j=L_a h$, the clamped velocity condition $v(\pm 1)=v'(\pm 1)=0$ imposes two exponential
moment constraints on $w$:
\begin{equation}\label{eq:moments}
 \int_{-1}^1 e^{\pm ay}w(y)\,\dd y=0.
\end{equation}
Indeed, integrating $e^{\pm ay}(a^2 v-v'')$ twice by parts gives $-[e^{\pm ay}v']_{-1}^1$, and the $2\times 2$
endpoint matrix $(e^{\pm a},e^{\mp a})$ is invertible. By contrast, the conducting wall condition gives only
$j(\pm 1)=0$ and $\int_{-1}^1 b_\parallel\,\dd y=0$; for instance, a positive Dirichlet ground state $h$
produces strictly positive exponential moments for $j$. Moreover, applying $L_a$ to the induction equation
yields
\[
 (\mathcal D_k+\mu L_a)j=\ii\ell w+2\ii k h',
\]
leaving an active commutator $2\ii k h'$ even when $\nu=\mu$.

In the second row of \eqref{eq:OS}, the algebraic lift-up forcing $(\ell/a)h$ in the $r_b$-equation can be
eliminated by introducing the shifted perpendicular velocity
\begin{equation}\label{eq:Q}
 Q_\perp = q + \frac{h}{\ii a},
\end{equation}
which preserves the Dirichlet trace $Q_\perp(\pm 1)=0$. Using the normal induction equation
$(\mathcal D_k+\mu L_a)h=\ii\ell v$, the perpendicular pair transforms into
\[
 (\mathcal D_k+\nu L_a)Q_\perp - \ii\ell r_b = \frac{\nu-\mu}{\ii a}L_a h,\qquad
 (\mathcal D_k+\mu L_a)r_b - \ii\ell Q_\perp = 0,
\]
with an additional source $g/(\ii a)$ in the $Q_\perp$-equation when normal magnetic forcing $g$ is present.
Thus, at equal diffusivities the shifted perpendicular block decouples completely from the normal evolution,
whereas for $\nu\ne\mu$ the diffusive difference $(\nu-\mu)L_a h/(\ii a)$ drives perpendicular amplification.

\smallskip
\noindent\emph{Matching the wall conditions.}
For $k\ne0$ and spectral parameter $\lambda$, write $\mathcal A_\kappa=\lambda+\ii ky+\kappa L_a$ for
$\kappa\in\{\nu,\mu\}$. Substituting $L_a h=\mu^{-1}(\ii\ell v-(\lambda+\ii ky)h)$ into the first equation of
\eqref{eq:OS}, we rewrite the homogeneous normal system as
\[
 L_a v=w,\qquad
 \mathcal A_\mu h=\ii\ell v,\qquad
 \mathcal A_\nu w=\frac{\ii\ell}{\mu}\bigl(\ii\ell v-(\lambda+\ii ky)h\bigr).
\]
For each $\kappa$, choose $\rho_\kappa^3=\ii k/\kappa$ and set
\[
 Z_\kappa(y)=\rho_\kappa\left(y+\frac{\lambda+\kappa a^2}{\ii k}\right),
 \qquad A_\kappa=\Ai(Z_\kappa),\quad D_\kappa=\Bi(Z_\kappa).
\]
These two solutions of $\mathcal A_\kappa f=0$ have $y$-Wronskian
$W_\kappa=A_\kappa D_\kappa'-A_\kappa'D_\kappa=\rho_\kappa/\pi$ by \cite[Eq.~9.2.7]{DLMF}, so the kernel
\[
 K_\kappa(y,s)=
 \frac{D_\kappa(s)A_\kappa(y)-A_\kappa(s)D_\kappa(y)}
      {\kappa W_\kappa} \qquad (s\le y)
\]
satisfies $K_\kappa(s,s)=0$ and $\partial_y K_\kappa(s,s)=-1/\kappa$, whence
$\int_{-1}^y K_\kappa(y,s)F(s)\,\dd s$ solves $\mathcal A_\kappa f=F$ with vanishing initial data at $-1$.
Using the analogous kernel $-\sinh(a(y-s))/a$ for $L_a$ and adding the homogeneous solutions for the initial
data yields a Volterra integral system first for $(v,w,h)$ and then for $(q,r_b)$, whose iterates converge
locally uniformly in $\lambda$ on $[-1,1]$ without any two-point determinant in the denominator.

Imposing the five homogeneous conditions of \eqref{eq:traces} at $y=-1$ leaves the five complementary traces
$(w,w',h',q',r_b)(-1)$ free. Evaluating the right boundary traces $(v,v',h,q,r_b')(1)$ on the five coordinate
vectors for $(w,w',h',q',r_b)(-1)$ produces an entire $5\times5$ matrix whose upper right block vanishes because
the normal system is closed. Its determinant therefore factors into the product of the $3\times3$ normal and
$2\times2$ perpendicular block determinants, and by the Volterra equivalence and uniqueness for the
initial-value problem, its zeros coincide with the modal eigenvalues.

\subsection[Semigroup bounds, scalar inverses and wall tests]{Resolvent-to-semigroup conversion, translated scalar inverses, and the wall test}
We collect the semigroup and scalar estimates needed for the modal analysis.
Note first that on any invariant subspace, a resolvent bound $\|R(\lambda)\|\le K$ throughout
$\sR\lambda\ge 0$ extends automatically via the resolvent identity to $\|R(\lambda)\|\le 2K$ throughout
$\sR\lambda\ge -1/(2K)$.

\begin{lemma}\label{lem:time}
Let $G_0$ generate a $C_0$-semigroup $S_0(t)$ on a Hilbert space with $\|(\lambda-G_0)^{-1}\|\le K$ for all
$\sR\lambda\ge 0$, where $K>0$.
\begin{enumerate}
 \item If $S_0$ is contractive, then $\|S_0(t)\|\le e^{\pi/2 - t/K}$ for all $t\ge 0$.
 \item If $K\ge1$, $S_0$ is analytic and compact for $t>0$, and $\|S_0(t)\|\le e^{t/2}$ on $[0,2]$, then
$\|S_0(t)\|\le C K e^{-t/(2K)}$ for all $t\ge0$, with an absolute $C$.
This part does not require contractivity.
\end{enumerate}
\end{lemma}
\begin{proof}
In the contractive case, the negative generator $H_0=-G_0$ is maximal accretive and satisfies
$\inf_{\omega\in\RR,\ \|u\|=1,\ u\in D(H_0)}\|(H_0-\ii\omega)u\|\ge 1/K$, so the bound follows directly
from~\cite[Theorem~1.3]{Wei}.

In the second case, the resolvent identity implies that $\sigma(G_0)\subset\{\sR\lambda\le -1/K\}$.
Because $S_0$ is analytic and compact for $t>0$, spectral mapping and the spectral radius formula at $t=1$
show that the rescaled semigroup $U(t)=e^{t/(2K)}S_0(t)$ decays exponentially as $t\to\infty$ for each fixed
generator. Since $K\ge 1$ and $\|S_0(t)\|\le e^{t/2}$ on $[0,2]$, we have
$\|U(t)\|\le e^{t/(2K)+t/2}\le e^{2}$ uniformly on $[0,2]$. Let $\chi\in C^\infty(\RR)$ vanish on
$(-\infty,0]$ and equal $1$ on $[1,\infty)$. Extending $\chi U f$ by zero to $t<0$, for $f\in D(G_0)$ the
function $u(t)=\chi(t)U(t)f$ satisfies
\[
 (\partial_t - G_0 - 1/(2K))u = \chi'(t)U(t)f
\]
and belongs to $L^2(\RR)$ by exponential decay. Taking the Fourier transform in $t$, applying the shifted
resolvent bound $2K$ on the line $\sR\lambda=-1/(2K)$, and invoking Plancherel's theorem yields
\[
 \|\chi U f\|_{L^2_t(\RR)}\le 2K\|\chi' U f\|_{L^2_t(\RR)}\le C K\|f\|,
\]
which extends to all $f$ by density. For $t\ge 2$, averaging the identity $U(t)f=U(t-s)U(s)f$ over
$s\in[t-1,t]$ and applying Cauchy--Schwarz together with $\|U(\tau)\|\le e^2$ on $[0,1]$ gives
\[
 \|U(t)f\|\le \int_{t-1}^t \|U(t-s)\|\,\|U(s)f\|\,\dd s \le e^2 \|\chi U f\|_{L^2_t(\RR)}\le C K\|f\|.
\]
The uniform bound $\|U(t)\|\le e^2\le e^2 K$ covers $0\le t\le 2$, completing the proof.
\end{proof}

We now turn to scalar advection--diffusion on a bounded translated interval $I$ whose length $|I|$ is bounded
below by a positive constant. Write $L=1-\partial_s^2$, let $L_{\mathrm D}$ and $L_{\mathrm N}$ denote its
Dirichlet and Neumann realizations on $L^2(I)$, and let $\mathcal V_{\mathrm D}=H_0^1(I)$ and
$\mathcal V_{\mathrm N}=H^1(I)$ be their form spaces endowed with the standard $H^1$ norm $\|\cdot\|_1$ (with
$\|\cdot\|$ denoting the $L^2(I)$ norm). For the limiting linear potential on $\RR$, define the Airy mixing
profile $P_A$ via the unitary Fourier transform:
\[
 \widehat P_A(\xi)=\sqrt{2\pi}\,\mathbf 1_{\xi<0}\,e^{\xi^3/3},\qquad c_A=\|P_A\|_{L^2(\RR)}.
\]
Direct Fourier inversion verifies $-P_A''+\ii s P_A=1$ and
$\|P_A'\|_{L^2(\RR)}^2=\int_{-\infty}^0 2\pi\xi^2 e^{2\xi^3/3}\,\dd\xi=\pi$.

\begin{lemma}\label{new:scalar}
Let $q$ be a real Lipschitz function on $I$ satisfying $0<c\le q(s)/s\le C$ for $s\ne 0$ and
$\|q'\|_\infty\le C$. Set $\delta=m^{1/3}\in(0,1]$, $g=\sigma+\ii q$, and $\mathcal R_j=(g+mL_j)^{-1}$ for
$j\in\{\mathrm D,\mathrm N\}$. For real shifts $\sigma\ge -\eps_0\delta$ with $\eps_0>0$ sufficiently small
(depending only on $c,C$ and the lower bound on $|I|$),
\begin{equation}\label{new:weight}
\begin{aligned}
 \|(\delta+|s|)\mathcal R_j f\|+m\|L_j\mathcal R_j f\|&\lesssim \|f\|,\\
 \|\mathcal R_j f\|&\lesssim \|f/(\delta+|s|)\|.
\end{aligned}
\end{equation}
Moreover,
\begin{equation}\label{mx:sc}
\begin{aligned}
 \delta^2\|\mathcal R_j\|_{2\to\mathcal V_j}+\delta^2\|\mathcal R_j\|_{\mathcal V_j^*\to 2}+m\|\mathcal R_j\|_{\mathcal V_j^*\to\mathcal V_j}&\lesssim 1,\\
 \sqrt{\delta}\,\|\mathcal R_j f\|+\delta^{3/2}\|\mathcal R_j f\|_1&\lesssim \|f\|_1,\\
 |(\mathcal R_j f,\varphi)|&\lesssim \|f\|_1\|\varphi\|_1.
\end{aligned}
\end{equation}
In \eqref{mx:sc}, the second line allows arbitrary traces of $f$.
The final line assumes $q(s)=s$ and that the product $f\bar\varphi$ vanishes on $\partial I$.
Finally, for $q(s)=s$, $\sigma=0$, and $u\in H_0^1(I)$ extended by zero outside $I$ (in particular $u(0)=0$ if
$0\notin I$),
\begin{equation}\label{new:value}
 \bigl|\sqrt{\delta}\,\|\mathcal R_{\mathrm D} u\|-c_A|u(0)|\bigr|
 +\bigl|\delta^{3/2}\|\mathcal R_{\mathrm D} u\|_1-\sqrt{\pi}\,|u(0)|\bigr|
 \lesssim \sqrt{\delta}\,\|u\|_1.
\end{equation}
All estimates in \eqref{new:weight}--\eqref{new:value} hold equally for the adjoints $\mathcal R_j^*$.
\end{lemma}
\begin{proof}
We first establish \eqref{new:weight} and the first line of \eqref{mx:sc} for $\sigma\ge 0$, where coercivity
guarantees invertibility. Suppose for contradiction that $\|y\|=1$ and $\|f\|=\|(g+mL_j)y\|=o(\delta)$ along a
sequence. The real part of $(f,y)$ yields $\sigma+m\|y\|_1^2\le\|f\|=o(\delta)$, forcing $\delta\to 0$ and
$\|y'\|=o(\delta^{-1})$. Taking imaginary parts of the equation tested against $s y/(\delta^2+s^2)$ (which
vanishes on $\partial I$ in the Dirichlet case and lies in $H^1$ in the Neumann case) and using
$q(s)/s\ge c>0$ gives
\[
 \int_I \frac{s^2|y|^2}{\delta^2+s^2}\,\dd s
 \lesssim \delta^{-1}\|f\| + m\delta^{-2}\|y'\|\,\|y\| = o(1),
\]
where the derivative of $s/(\delta^2+s^2)$ is $O(\delta^{-2})$.
Since $|I|$ is bounded below, the one-dimensional Gagliardo--Nirenberg inequality
$\|y\|_\infty^2\lesssim \|y\|(\|y\|+\|y'\|)$ bounds the complementary mass by
$\pi\delta\|y\|_\infty^2\lesssim \delta(1+\|y'\|)=o(1)$, contradicting $\|y\|=1$.
Consequently, $\delta\|y\|+\delta^2\|y'\|\lesssim \|f\|$ uniformly.
Expanding $\|f\|^2=\|(\sigma+mL_j)y\|^2+\|qy\|^2+2\sR((\sigma+mL_j)y,\ii qy)$ and integrating the cross term
by parts gives
\[
 2\sR\bigl((\sigma+mL_j)y,\ii qy\bigr)
 = 2m\sI(L_j y, qy)
 = 2m\sI(y', q'y),
\]
because the boundary term vanishes under either Dirichlet or Neumann conditions and $\sI(y',qy')=0$.
Since $\|q'\|_\infty\le C$, this cross term is bounded by $2Cm\|y'\|\|y\|\lesssim \|f\|^2$, yielding
$\|sy\|+m\|L_j y\|\lesssim \|f\|$. Duality then yields the second line of \eqref{new:weight} as well as
$\delta^2\|\mathcal R_j\|_{\mathcal V_j^*\to 2}\lesssim 1$. For negative shifts $-\eps_0\delta\le\sigma<0$,
the resolvent identity $\mathcal R_j(\sigma)=\mathcal R_j(0)-\sigma\mathcal R_j(0)\mathcal R_j(\sigma)$
absorbs $|\sigma|\|\mathcal R_j(\sigma)\|$ for sufficiently small $\eps_0>0$, transferring \eqref{new:weight}
and the first two terms of \eqref{mx:sc} directly; testing $(g+mL_j)y=f\in\mathcal V_j^*$ against $y$ and
noting
$|\sigma|\|y\|^2\lesssim \eps_0\delta^{-3}\|f\|_{\mathcal V_j^*}^2=\eps_0 m^{-1}\|f\|_{\mathcal V_j^*}^2$
closes $m\|\mathcal R_j\|_{\mathcal V_j^*\to\mathcal V_j}\lesssim 1$.

For the second and third lines of \eqref{mx:sc}, normalize $\|f\|_1\le 1$, fix a smooth even cutoff
$0\le\chi\le1$ vanishing on $[-1,1]$ and equal to $1$ outside $[-2,2]$, and define the approximate inverse
\[
 w(s)=\chi(s/\delta)\,\chi\bigl(\operatorname{dist}(s,\partial I)/\delta\bigr)\,\frac{f(s)}{g(s)},
\]
omitting the wall factor $\chi(\operatorname{dist}(s,\partial I)/\delta)$ in the Neumann case.
Direct integration gives $\|w\|\lesssim \delta^{-1/2}$, $\|w\|_1\lesssim\delta^{-3/2}$, and
$\|f-gw\|\lesssim\sqrt{\delta}$. Applying the first line of \eqref{mx:sc} to the weak identity
$\mathcal R_j f - w = \mathcal R_j(f-gw-mL_j w)$ yields
$\sqrt{\delta}\,\|\mathcal R_j f\|+\delta^{3/2}\|\mathcal R_j f\|_1\lesssim 1$, and the same bound for the
adjoint. In fact
\[
 |(\mathcal R_j f-w,\varphi)|\le
 \|f-gw\|\|\mathcal R_j^*\varphi\|+m\|w\|_1\|\mathcal R_j^*\varphi\|_1 .
\]
Thus for arbitrary $\varphi\in H^1(I)$ we have $|(\mathcal R_j f - w,\varphi)|\lesssim \|\varphi\|_1$.
For the last bound let $q(s)=s$ and $H=f\bar\varphi$ with $H|_{\partial I}=0$.
Removing the wall factor in $(w,\varphi)$ costs $O(\|\varphi\|_1)$ by
$|H(s)|\lesssim\sqrt{\operatorname{dist}(s,\partial I)}\|\varphi\|_1$ on the two strips.
Extend $H$ by zero and subtract $H(0)$ on $[-1,1]$. The resulting difference is bounded by
$C\sqrt{|s|}\|\varphi\|_1$ there. By evenness of $\chi$,
\[
 \left|\int_{-1}^1 \frac{\chi(s/\delta)}{\sigma+\ii s}\,\dd s\right|
 \le\pi .
\]
Indeed the imaginary part of the kernel is odd, and its real part has absolute integral at most $\pi$ (zero
for $\sigma=0$). The contribution of the constant is at most $\pi|H(0)|$.
Cauchy--Schwarz on $|s|>1$ completes the proof of \eqref{mx:sc}.

Finally, consider \eqref{new:value} for $q(s)=s$, $\sigma=0$, and $u\in H_0^1(I)$.
If $u(0)=0$, Hardy's inequality gives $\|u/s\|\le 2\|u'\|$, so \eqref{new:weight} yields
$\|\mathcal R_{\mathrm D} u\|\lesssim \|u\|_1$. Writing $y=\mathcal R_{\mathrm D} u$, evaluating
$\ii s y+m(y-y'')=u$ at $\partial I$ gives $y''|_{\partial I}=0$; differentiating the equation therefore
yields $y'=\mathcal R_{\mathrm N}(u'-\ii y)$, and \eqref{new:weight} gives $\|y'\|\lesssim\delta^{-1}\|u\|_1$,
establishing \eqref{new:value} when $u(0)=0$. If $0\in I$ lies within distance $3\delta$ of $\partial I$, then
$|u(0)|\lesssim\sqrt{\delta}\,\|u\|_1$; splitting $u=(u-u(0))+u(0)$ in \eqref{new:weight} handles $u-u(0)$ by
Hardy's inequality on each side of $0$ and the constant by $\|(\delta+|s|)^{-1}\|\lesssim \delta^{-1/2}$,
giving $\|y\|\lesssim\|u\|_1$, while $y'=\mathcal R_{\mathrm N}(u'-\ii y)$ again gives
$\|y'\|\lesssim\delta^{-1}\|u\|_1$.

In the remaining case where $0\in I$ satisfies $\operatorname{dist}(0,\partial I)>3\delta$, set
$r=\min(1,\operatorname{dist}(0,\partial I)/3)\ge\delta$ and take a smooth cutoff $\chi_r$ supported in
$(-2r,2r)$, equal to $1$ on $[-r,r]$, with $|\chi_r^{(j)}|\lesssim r^{-j}$.
Since $|u(0)|\lesssim\sqrt{r}\,\|u\|_1$, the difference $u_1=u-u(0)\chi_r\in H_0^1(I)$ vanishes at $0$ and
satisfies $\|u_1\|_1\lesssim \|u\|_1$, so the $u(0)=0$ case applies to $u_1$.
For the remaining piece $u(0)\chi_r$, define the comparison profile
$y_0(s)=u(0)\delta^{-1}\chi_r(s)P_A(s/\delta)\in H_0^1(I)$. Using $-P_A''+\ii t P_A=1$, its residual is
\begin{align*}
 (\ii s+mL)y_0 - u(0)\chi_r
 &= u(0)\delta^{-1}\bigl[m\chi_r P_A(s/\delta) - 2m\delta^{-1}\chi_r' P_A'(s/\delta)\\
 &\qquad\qquad\qquad - m\chi_r'' P_A(s/\delta)\bigr].
\end{align*}
One integration by parts in the Fourier representation of $P_A$ shows
$|P_A(t)|+|P_A'(t)|\lesssim (1+|t|)^{-1}$. Measuring the three residual terms in $L^2(I)$ using
$|u(0)|\lesssim\sqrt{r}\,\|u\|_1$ and $m=\delta^3$ yields
\[
 \|(\ii s+mL)y_0 - u(0)\chi_r\| \lesssim \sqrt{r\delta}\bigl(\delta^2 + \delta/r + \delta^2/r^2\bigr)\|u\|_1 \lesssim \delta\|u\|_1,
\]
since $\delta\le r\le 1$. By \eqref{new:weight} and the first line of \eqref{mx:sc},
$\|\mathcal R_{\mathrm D}(u(0)\chi_r)-y_0\|\lesssim \|u\|_1$ and
$\|\mathcal R_{\mathrm D}(u(0)\chi_r)-y_0\|_1\lesssim \delta^{-1}\|u\|_1$.
Meanwhile, the tail $|t|\ge r/\delta$ of $P_A$ and the cutoff derivative $\chi_r'$ alter
$\sqrt{\delta}\,\|y_0\|$ and $\delta^{3/2}\|y_0\|_1$ by at most $O(\sqrt{\delta}\,\|u\|_1)$, yielding
\eqref{new:value}.
\end{proof}

\begin{lemma}\label{lem:scalar}
For $a\ge |k|\ge 1$ and $\kappa>0$, the Dirichlet and Neumann semigroups $T_{\mathrm D}^\kappa(t)$ and
$T_{\mathrm N}^\kappa(t)$ generated by $-\ii ky-\kappa L_a$ on $L^2(-1,1)$ satisfy
\[
 \|T_j^\kappa(t)\|\le C e^{-c R_\kappa t}\qquad (t\ge 0,\ j\in\{\mathrm D,\mathrm N\}),
\]
where $R_\kappa=\kappa a^2+(\kappa k^2)^{1/3}$ and $c,C>0$ are absolute constants.
\end{lemma}
\begin{proof}
By complex conjugation we may take $k>0$. Setting $V_*=a/k\ge 1$, $s=ay+V_*\sI\lambda$, $m=\kappa a^2 V_*$,
and $\sigma=V_*\sR\lambda\ge 0$, the interval $I$ has length $2a\ge 2$ and the scalar resolvent equals
$V_*\mathcal R_j$ for $q(s)=s$. Its operator norm is $O(V_*/(m+m^{1/3}))=O(R_\kappa^{-1})$ by
\eqref{new:weight} when $m\le 1$ and by coercivity when $m>1$.
Since $T_j^\kappa$ is contractive, Lemma~\ref{lem:time} yields the asserted decay.
\end{proof}

The next two lemmas supply the nonvanishing moment used in the scalar wall test and the clamped exclusion
needed for the critical wall equations.

\begin{lemma}\label{lem:clampedray}
Let $\beta>0$, $\rho\ge 0$, and $c\in\mathbb C$ with $\sR c\ge 0$, and let $W\in\mathbb C$ satisfy
$-\pi/12<\arg W\le 0$ (including $W=1$). Suppose $U$ is analytic on the closed sector $-\pi/5\le\arg x\le 0$,
satisfies
\begin{equation}\label{eq:clampedray}
 \beta U''''-(c+\ii x)U''+\rho U=0,\qquad U(0)=U'(0)=0,
\end{equation}
and has rapid decay of all positive derivatives along every ray in this sector, with $U\in L^2(W\RR_+)$ when
$\rho>0$ and a finite constant limit $U(\infty)$ when $\rho=0$. Then $U\equiv 0$.
\end{lemma}
\begin{proof}
For $\rho>0$ the equation expresses $\rho U$ in terms of rapidly decaying positive derivatives times
polynomials. Hence $U$ also decays rapidly on each of the rays used below.
When $\rho=0$, integrability of $U'$ gives a finite limit on each ray.
Write $c=s_c-\ii\alpha_c$ with $s_c\ge 0$ and $\alpha_c\in\RR$.
Testing \eqref{eq:clampedray} against $\bar U$ along the real ray $x\in\RR_+$ and taking imaginary parts
(integrating by parts twice using $U(0)=U'(0)=0$ and the decay of $U'$) gives
\[
 \alpha_c\|U'\|_{L^2(\RR_+)}^2 = \int_0^\infty x|U'(x)|^2\,\dd x + \frac{1}{2}|U(\infty)|^2.
\]
Hence a nonzero solution requires $\alpha_c>0$. Set
\[
 h_c=s_c+\alpha_c>0,\qquad \eta_c=\frac{6}{5},\qquad z_0=e^{-\ii\pi/8},\qquad w(\xi)=\xi+\ii\eta_c h_c,
\]
and factor $U(z_0\xi)=w(\xi)V(\xi)$ for $\xi\ge 0$. Then $V(0)=V'(0)=0$, and even if $U(\infty)\ne 0$ we have
$V(\xi)=O(\xi^{-1})$ and $V'(\xi)=O(\xi^{-2})$ as $\xi\to\infty$. Define
\[
 \alpha_0=\ii z_0^3=p_1+\ii d_1,\qquad d_0=z_0^2 c=k_0(s_c-\alpha_c)-\ii k_0 h_c,\qquad k_0=\frac{1}{\sqrt{2}},
\]
and $L_{\mathrm{ray}}(\xi)=\alpha_0\xi+d_0$. In the variable $\xi$, equation \eqref{eq:clampedray} becomes
$\beta(wV)^{(4)}-L_{\mathrm{ray}}(wV)''-\ii\rho wV=0$ (multiplying by $z_0^4=-\ii$).
Testing against $\bar V$ and taking real parts yields
\begin{align*}
 0 &= \beta\int_0^\infty \xi|V''|^2\,\dd\xi + \rho\eta_c h_c\int_0^\infty |V|^2\,\dd\xi\\
 &\quad + \int_0^\infty \Bigl\{\bigl(P_0(\xi)+2k_0 s_c\xi\bigr)|V'|^2 - h_c Q_0\sI(V'\bar V)\Bigr\}\,\dd\xi,
\end{align*}
where $P_0(\xi)=p_1\xi^2-(\eta_c d_1+k_0)h_c\xi+\eta_c k_0 h_c^2$ and $Q_0=\eta_c p_1+k_0$.
Indeed, for the fourth-order term, integrating by parts twice using $V(0)=V'(0)=0$ and
$2\sR\int_0^\infty V'\overline{V''}\,\dd\xi=0$ leaves $\beta\int\xi|V''|^2$; for the second-order term,
integrating $-(L_{\mathrm{ray}} w V'')\bar V$ by parts once produces
$L_{\mathrm{ray}} w|V'|^2 + ((L_{\mathrm{ray}} w)'-2L_{\mathrm{ray}})V'\bar V$, and the exact identity
\[
 (L_{\mathrm{ray}} w)' - 2L_{\mathrm{ray}} = \alpha_0 w - L_{\mathrm{ray}} = \ii\eta_c h_c\alpha_0 - d_0
\]
shows that this coefficient is constant with imaginary part $h_c Q_0$, while its real part vanishes upon
integrating $2\sR(V'\bar V)=(|V|^2)'$.

Let $H_c^2=p_1\eta_c k_0 - (\eta_c d_1+k_0)^2/4$ and change variables to
$y=\int_0^\xi h_c P_0(r)^{-1}\,\dd r$, which maps $(0,\infty)$ onto $(0,\ell_c)$ with
\[
 \ell_c=\frac{1}{H_c}\left(\frac{\pi}{2}+\arctan\frac{\eta_c d_1+k_0}{2H_c}\right).
\]
Setting $v(y)=V(\xi)$ and applying the Dirichlet Poincar\'e inequality on $(0,\ell_c)$ to $e^{-\ii Q_0 y/2}v$
gives
\[
 0\ge h_c\int_0^{\ell_c}\Bigl(\bigl|v_y-\ii Q_0 v/2\bigr|^2 - \frac{Q_0^2}{4}|v|^2\Bigr)\,\dd y
 \ge h_c\left(\frac{\pi^2}{\ell_c^2}-\frac{Q_0^2}{4}\right)\|v\|_{L^2(0,\ell_c)}^2.
\]
Since $p_1=\cos(\pi/8)\in(0.9238,0.924)$, $d_1=\sin(\pi/8)\in(0,0.3827)$, and $k_0\in(0.7071,0.7072)$, direct
substitution gives $H_c>0.666$, $Q_0<1.816$, and $(\eta_c d_1+k_0)/(2H_c)<0.876$.
Because $\tan(\pi/4-0.065)>0.876$, we obtain $\arctan(0.876)<\pi/4-0.065$, and therefore
\[
 Q_0\ell_c < \frac{1.816(3\pi/4-0.065)}{0.666} < 2\pi.
\]
Thus $v\equiv 0$, forcing $U\equiv 0$.
\end{proof}

\begin{lemma}\label{sb:airy}
Let $C_0\in\mathbb C$ with $\sR C_0\ge 0$, $b_1>0$, and $-\pi/12<\arg W\le 0$ (including $W=1$).
Every nonzero square-integrable solution $Y\in L^2(\RR_+)$ of
\[
 -b_1 W^{-2}Y''(t)+(C_0+\ii Wt)Y(t)=0\qquad (t>0)
\]
has nonzero integral $\int_0^\infty Y(t)\,\dd t\ne 0$.
\end{lemma}
\begin{proof}
Let $\mathcal C_{\mathrm{Ai}}$ be the contour entering from $\infty$ along $\arg p=3\pi/4$, traversing the
unit circle counterclockwise to $\arg p=17\pi/12$, and leaving to $\infty$ along $\arg p=17\pi/12$, and define
\[
 Y_*(x)=\int_{\mathcal C_{\mathrm{Ai}}} \exp\bigl(px-\ii C_0 p + \ii b_1 p^3/3\bigr)\,\dd p.
\]
Because $\sR(\ii b_1 p^3/3)=-b_1|p|^3/(3\sqrt{2})$ along both rays and $\sR(px)\le -c_0|p||x|$ for
$-\pi/5\le\arg x\le 0$, integrating by parts in $p$ gives $-b_1 Y_*''+(C_0+\ii x)Y_*=0$ with rapid decay of
all derivatives throughout this sector. At $x=\ii C_0$, deforming the two rays to angles $5\pi/6$ and $3\pi/2$
and shrinking the arc shows that the two radial integrals carry distinct phases and do not cancel, so
$Y_*\not\equiv 0$. For any other square-integrable solution $Y$ on the parametrized ray $x=Wt$, its equation
bounds the $L^2$ norm of $Y''$ on $(t-1,t+1)$ by $C(1+t)$ times the local $L^2$ norm of $Y$.
The one-dimensional $H^2$ estimate on this interval gives the same pointwise bound for $|Y(t)|+|Y'(t)|$ when
$t\ge2$. Its Wronskian with $Y_*(Wt)$ therefore tends to zero, and constancy of the Wronskian gives linear
dependence.

If $\int_0^\infty Y_*(Wt)\,\dd t=0$, Cauchy's theorem rotates this vanishing integral to every ray in
$-\pi/5\le\arg x\le 0$. Then $U(x)=\int_0^x (x-r)Y_*(r)\,\dd r$ satisfies $b_1 U''''-(C_0+\ii x)U''=0$ with
$U(0)=U'(0)=0$, has rapidly decaying positive derivatives on the sector, and tends to the finite limit
$-\int_0^\infty r Y_*(r)\,\dd r$ at infinity. Applying Lemma~\ref{lem:clampedray} with $\rho=0$ forces
$U\equiv 0$, contradicting $Y_*\not\equiv 0$.
\end{proof}

We can now construct the homogeneous scalar wall-test solution $\psi_{\mathrm w}$ that converts clamped wall
traces $u'(e)=0$ into quantitative boundary bounds for harmonic pressure corrections throughout
Sections~\ref{sec:mean_planar} and~\ref{sec:contour_mixed}--\ref{sec:mag_asymp}.

\begin{lemma}[Scalar wall test]\label{mx:walltest}
Let $I$ be a bounded interval of length $|I|\ge 2$, fix an endpoint $e\in\partial I$, and write
$r=\operatorname{dist}(s,e)\in[0,|I|]$ for the inward distance from $e$.
Set $\mathcal L_m = g+mL$ with $g=\sigma+\ii s$, $\delta=m^{1/3}$, $\gamma_e=\sigma+\ii e$,
$\Lambda_e=|\gamma_e|$, and $\rho_e=\sqrt{m/(\Lambda_e+\delta)}\le\delta$.
There exist absolute constants $\eps_1,m_0>0$ such that whenever $0<m\le m_0$ and $\sigma\ge -\eps_1\delta$,
the unique solution $\psi_{\mathrm w}$ of $\mathcal L_m\psi_{\mathrm w}=0$ on $I$ with boundary traces
$\psi_{\mathrm w}(e)=1$ and $\psi_{\mathrm w}(e')=0$ at the opposite endpoint $e'$ satisfies
\begin{equation}\label{mx:moment}
 \left|\int_I \psi_{\mathrm w}(s)\,\dd s\right|\gtrsim \rho_e,\qquad
 \int_I r^j |\psi_{\mathrm w}(s)|\,\dd s\lesssim \rho_e^{j+1}\qquad (j=0,\tfrac{1}{2},1).
\end{equation}
In addition $\|\psi_{\mathrm w}\|\lesssim\sqrt{\rho_e}$.
\end{lemma}
\begin{proof}
We may reflect and conjugate if necessary so that $e$ is the left endpoint and $g=\gamma_e+\ii r$ on
$r\in[0,|I|]$. Conjugating $\mathcal L_m$ by $e^{\kappa r/\delta}$ adds the perturbation
$2m\kappa\delta^{-1}\partial_r - m\kappa^2\delta^{-2}$. By \eqref{new:weight} and the first line of
\eqref{mx:sc}, composing this perturbation with $\mathcal R_{\mathrm D}$ has operator norm
$O(\kappa+\kappa^2)$ on $L^2(I)$. Fixing $\kappa>0$ sufficiently small and inverting by Neumann series yields
the exponentially weighted resolvent estimate
\[
 \|e^{\kappa r/\delta}\mathcal R_{\mathrm D} F\| \lesssim \delta^{-1}\|e^{\kappa r/\delta}F\|
\]
uniformly for $0<m\le m_0$ and $\sigma\ge -\eps_1\delta$.

Fix a smooth cutoff $\eta(r)$ equal to $1$ on $[0,1/4]$ and supported in $[0,1/2)$ (which fits inside $I$
since $|I|\ge 2$), and decompose $\psi_{\mathrm w}=p_1-\mathcal R_{\mathrm D}\mathcal L_m p_1$ for a smooth
ansatz $p_1$ with $p_1(0)=1$ and $p_1(|I|)=0$. It suffices to verify \eqref{mx:moment} along arbitrary
sequences with $m\downarrow 0$ and $\sigma\ge -\eps_j\delta$ ($\eps_j\downarrow 0$).

If $\Lambda_e/\delta$ stays bounded along a subsequence, put $q_0=\ii(\gamma_e+m)/\delta$ and set
$p_1(r)=\eta(r)Y_0(r/\delta)/Y_0(0)$, where $Y_0(t)=\Ai(e^{\ii\pi/6}(t-q_0))$ is a continuously normalized
decaying solution of $-Y_0''+\ii(t-q_0)Y_0=0$ on $\RR_+$. For $\sI q_0\ge 0$ (corresponding to
$\sR(\gamma_e+m)\ge 0$), testing against $\bar Y_0$ shows $Y_0(0)\ne 0$, while Lemma~\ref{sb:airy} on the real
ray ($W=1$) guarantees $\int_0^\infty Y_0(t)\,\dd t\ne 0$. By compactness and continuity in $q_0$, both
nonvanishing bounds persist uniformly for bounded $|q_0|$ with $\sI q_0\ge -\eps_j$.
Since $|Y_0(t)|+|Y_0'(t)|\lesssim e^{-ct^{3/2}}$ along the positive real ray, the cutoff residual
$\mathcal L_m p_1$ is exponentially small in the $e^{\kappa r/\delta}$-weighted $L^2$ norm, so the weighted
resolvent estimate transfers \eqref{mx:moment} from $p_1$ to $\psi_{\mathrm w}$.

If $\Lambda_e/\delta\to\infty$, choose the square root $\alpha=\sqrt{(\gamma_e+m)/m}$ with
$\sR\alpha\gtrsim \rho_e^{-1}$ and take the WKB ansatz
\[
 p_1(r)=\eta(r)e^{-\alpha r}\bigl(1+P(r)\bigr),\qquad
 P(r)=-\ii\left(\frac{r^2}{4m\alpha}+\frac{r}{4m\alpha^2}\right).
\]
Direct differentiation confirms the exact cancellation $m(2\alpha P'-P'')=-\ii r$, so on $[0,1/4]$ the
interior residual reduces to $\mathcal L_m p_1=\ii r P e^{-\alpha r}$.
Rescaling by $r=\rho_e t$ gives $|P(\rho_e t)|\lesssim (\rho_e/\delta)^3(t+t^2)$, whence
\[
 \|e^{\kappa r/\delta}\mathcal L_m p_1\|\lesssim \rho_e^{3/2}(\rho_e/\delta)^3
\]
(the cutoff error on $[1/4,1/2]$ being exponentially smaller).
Applying the weighted resolvent bound and Cauchy--Schwarz with $e^{-\kappa r/\delta}$ yields
\begin{align*}
 \int_0^{|I|} r^j |\psi_{\mathrm w}-p_1|\,\dd r
 &\lesssim \delta^{j+1/2}\|e^{\kappa r/\delta}(\psi_{\mathrm w}-p_1)\|\\
 &\lesssim \delta^{j-1/2}\rho_e^{3/2}(\rho_e/\delta)^3
 = \rho_e^{j+1}(\rho_e/\delta)^{7/2-j}
\end{align*}
for $j=0,1/2,1$. Since $\rho_e/\delta\to 0$ and $\int_0^{|I|} p_1\,\dd r = \alpha^{-1}+o(\rho_e)$ with
$|\alpha|^{-1}\asymp\rho_e$, \eqref{mx:moment} follows in this case as well.
For the $L^2$ estimate, the first construction costs $O(\sqrt\delta)=O(\sqrt{\rho_e})$ when
$\Lambda_e/\delta$ is bounded. In the second, $\|p_1\|\lesssim\sqrt{\rho_e}$ and
$\|\psi_{\mathrm w}-p_1\|\lesssim\delta^{-1}\rho_e^{3/2}(\rho_e/\delta)^3
=\sqrt{\rho_e}(\rho_e/\delta)^4$.
\end{proof}

\subsection{Abstract horizontal-mean dominance criterion}\label{sec:glue}
We now state in abstract form the comparison mechanism that converts a right half-plane bound strictly better
than $p_0^{-1}d^{-1}$ off the horizontal mean into the exact shifted-half-plane resolvent norm
\eqref{eq:exact}. Formulating this criterion abstractly for a general reducing subspace keeps
Section~\ref{sec:reduction} completely independent of the sector estimates proved in
Sections~\ref{sec:mean_planar}--\ref{sec:mag_asymp}.

\begin{proposition}\label{thm:criterion}
Let $\HH_0\subset\HH$ denote the horizontal-mean subspace $(k,\ell)=(0,0)$, and let $E\subset\HH$ be any
closed reducing subspace of $G$ containing $\HH_0$, with orthogonal decomposition $E=\HH_0\oplus E_\perp$.
Suppose there exist constants $0<\theta<1/p_0$ and $M_*>0$ such that for all $0<d\le M\le M_*$, the closed
right half-plane $\sR\lambda\ge 0$ lies in the resolvent set of $G|_{E_\perp}$ and
\begin{equation}\label{eq:minimal}
 \sup_{\sR\lambda\ge 0}\|R_{E_\perp}(\lambda)\|\le \frac{\theta}{d}.
\end{equation}
Then for all $0<d\le M\le M_*$ and every $0\le c<p_0$, the half-plane $\sR\lambda\ge -cd$ lies in the
resolvent set of $G|_E$, and
\[
 \sup_{\sR\lambda\ge -cd}\|R_E(\lambda)\|=\frac{1}{(p_0-c)d},\qquad \sup\sR\sigma(G|_E)=-p_0 d,
\]
attained by a horizontal mean mode at $\lambda=-cd$.
\end{proposition}
\begin{proof}
On $\HH_0$, divergence and \eqref{eq:bc} force $u_y=b_y=0$, so the tangential components satisfy uncoupled
one-dimensional Dirichlet heat equations for $u_x,u_z$ and mean-zero Neumann heat equations for $b_x,b_z$.
Both positive Laplacians have lowest eigenvalue $p_0=\pi^2/4$.
Because $G|_{\HH_0}$ is self-adjoint with upper spectral edge $-p_0 d$, the resolvent norm on $\HH_0$
satisfies
\[
 \sup_{\sR\lambda\ge -cd}\|R_{\HH_0}(\lambda)\|=\|R_{\HH_0}(-cd)\|=\frac{1}{(p_0-c)d}
\]
for every $0\le c<p_0$.

On the orthogonal complement $E_\perp$, \eqref{eq:minimal} permits expanding the resolvent horizontally to the
left of the imaginary axis: for any $\lambda=\sigma+\ii\omega$ with $-cd\le\sigma<0$, the resolvent identity
gives
\[
 \|R_{E_\perp}(\lambda)\|
 \le \frac{\|R_{E_\perp}(\ii\omega)\|}{1-|\sigma|\,\|R_{E_\perp}(\ii\omega)\|}
 \le \frac{\theta/d}{1-c\theta}
 = \frac{1}{(\theta^{-1}-c)d}.
\]
Because $\theta p_0<1$, we have $\theta^{-1}>p_0$, and hence
\[
 \sup_{\sR\lambda\ge -cd}\|R_{E_\perp}(\lambda)\|
 \le \frac{1}{(\theta^{-1}-c)d}
 < \frac{1}{(p_0-c)d}
\]
uniformly for all $0\le c<p_0$ with the same threshold $M_*$.
Orthogonality of $E=\HH_0\oplus E_\perp$ yields the asserted resolvent norm formula, and taking the union over
all $0\le c<p_0$ together with the eigenvalue $-p_0 d$ on $\HH_0$ establishes $\sup\sR\sigma(G|_E)=-p_0 d$.
\end{proof}

In particular, Propositions~\ref{prop:mean} and~\ref{prop:plane} give the hypothesis with $\theta=0.38$ for
$\mathcal M$ and $\mathcal M\oplus\mathcal P$ after decreasing $M_*$.
The same conclusion holds on $\mathcal M\oplus\mathcal P\oplus\mathcal O'$ for any reducing sum of oblique
modes $\mathcal O'$ whose resolvent exists on the closed right half-plane and satisfies
$d\mathcal R_{\mathcal O'}\to0$ uniformly as $M\to0$. Indeed the inverse on an orthogonal sum has norm the
supremum of the block norms. Uniformly bounded inverses give a solution in the direct-sum domain since
$G_{k\ell}X_{k\ell}=\lambda X_{k\ell}-F_{k\ell}$ is square summable.
In Section~\ref{sec:mag_asymp} we apply this criterion with $\mathcal O'=\mathcal O$.

\subsection[Scaled normal and perpendicular systems]{Oblique scaling, the normalized normal system, and the perpendicular resolvent}\label{sec:tang}
For oblique modes $k\ell\ne 0$, the inverse of the physical vertical Laplacian $L_a=a^2-\partial_y^2$ has
characteristic length scale $a^{-1}$, across which the shear frequency $ky$ varies by $|k|/a$.
Dividing \eqref{eq:OS} by this characteristic frequency $|k|/a$ isolates the natural time scale $V_*=a/|k|$
and dimensionless parameters
\begin{equation}\label{eq:scale}
\begin{aligned}
 V_*&=\frac{a}{|k|},\qquad B=|\ell|V_*,\qquad m=da^2 V_*,\qquad n=Ma^2 V_*,\qquad \Gamma=\frac{B^2}{n},\\
 r_{k\ell}&=da^2+(dk^2)^{1/3}=\frac{m+m^{1/3}}{V_*}.
\end{aligned}
\end{equation}
The scaled time variable is $t/V_*$. By complex conjugation (which reverses the sign of $k$) and the symmetry
sending $\ell\mapsto -\ell$ and $(v,h,q,r_b)\mapsto (v,-h,-q,r_b)$ in \eqref{eq:OS}, we may assume $k,\ell>0$
on oblique modes whenever convenient. Introducing the scaled spatial coordinate and real shift
\[
 s=ay+V_*\sI\lambda,\qquad \omega=V_*\sI\lambda,\qquad \sigma=V_*\sR\lambda,\qquad I=(\omega-a,\omega+a),
\]
the interval $I$ has length $2a\ge 2$ and $L_a$ becomes $a^2 L$, where $L=1-\partial_s^2$.

Let $H_I=H_0^1(I)$ be endowed with the standard inner product
$(f,g)_{H_I}=\int_I (f'\overline{g'}+f\bar g)\,\dd s$ and energy density $e(f)=|f|^2+|f'|^2$, and write
$\mathcal G_{\mathrm D}=L_{\mathrm D}^{-1}$ for the Dirichlet inverse of $L$ on $L^2(I)$.
Define the self-adjoint positive operators $A_v,A_h$ on $H_I$ associated with the quadratic form
$(Lf,Lg)_{L^2(I)}$ on the respective form domains
\[
 \mathcal V_v=H_0^2(I),\qquad \mathcal V_h=H^2(I)\cap H_0^1(I).
\]
For every $f$ in either form domain, integrating by parts twice using $f|_{\partial I}=0$ gives
$\|Lf\|_2^2=\|f\|_2^2+2\|f'\|_2^2+\|f''\|_2^2$. Define the scaled transport operators on $H_I$ by
\[
 T_h f = sf,\qquad T_v f = sf + 2\mathcal G_{\mathrm D}f'.
\]
Integrating by parts on any bounded interval $I$ verifies that $T_v=T_h^*$ in $H_I$: for $f,g\in H_0^1(I)$,
\begin{align*}
 (T_v f,g)_{H_I} - (f,T_h g)_{H_I}
 &= \int_I f\bar g'\,\dd s - \int_I f'\bar g\,\dd s + 2(\mathcal G_{\mathrm D}f',g)_{H_I}\\
 &= 2\int_I f'\bar g\,\dd s - 2\int_I f'\bar g\,\dd s = 0,
\end{align*}
where we used $(\mathcal G_{\mathrm D}u,g)_{H_I}=(u,g)_{L^2(I)}$ and $\int_I f\bar g'=-\int_I f'\bar g$.
Moreover, $\|T_v-T_h\|_{H_I\to H_I}\le 2$ independently of $I$.
Writing $\kappa_v=\nu a^2 V_*$ and $\kappa_h=\mu a^2 V_*$, the scaled normal equations from the first row of
\eqref{eq:OS} take the form
\begin{equation}\label{eq:posnormal}
 (\sigma+\ii T_j+\kappa_j A_j)X_j - \ii B X_{j'}=F_j,\qquad X_v=v,\quad X_h=h,\quad \{j,j'\}=\{v,h\},
\end{equation}
where $F=(F_v,F_h)$ equals $V_*$ times the normal forcing expressed in the $s$ coordinate.
By \eqref{eq:norm}, multiplying the $H_I$ norm of a scaled normal component by $a^{-1/2}$ recovers the exact
physical energy norm of its normal and parallel parts. We equip $H_I\oplus H_I$ with the norm
$(\|X_v\|_{H_I}^2+\|X_h\|_{H_I}^2)^{1/2}$.

To conclude this section, we establish a uniform bound for the diagonal perpendicular block, valid for either
diffusivity ordering. In the estimate below, the rate $K_t=\min\{m^{-1/3},\max(1,n^{-1/3},d_c^{-1})\}$
reflects the competition among weak-field scalar mixing ($m^{-1/3}$), strong-field mixing ($n^{-1/3}$), and
diffusive coupling damping ($d_c=B\sqrt{m/n}=\sqrt{\Gamma m}$).

\begin{lemma}\label{lem:tang}
On any interval $I$ of length $2a\ge 2$, consider the coupled scalar system
\[
 (\sigma+nL+\ii s)P-\ii B Z=F_P,\qquad (\sigma+mL+\ii s)Z-\ii B P=F_Z
\]
with one Dirichlet and one Neumann component in either order.
Whenever $0<m\le n$, $\sigma\ge 0$, and $B,a\ge 1$, the inverse on $L^2(I)\oplus L^2(I)$ has norm
$O((m+m^{1/3})^{-1})$. When $m\le 1$, it satisfies the sharper bound $C K_t$, where
\[
 K_t=\min\bigl\{m^{-1/3},\,\max(1,n^{-1/3},d_c^{-1})\bigr\},\qquad d_c=B\sqrt{m/n}=\sqrt{\Gamma m}.
\]
For $m\le1$, a forcing term $F_P$ measured in the dual of the form domain of $P$ contributes at most
$C\sqrt{K_t/n}\,\|F_P\|_{\mathcal V_P^*}$ to the $L^2\oplus L^2$ output norm.
For $m\ge1$ the same dual estimate follows with $K_t$ replaced by $m^{-1}$.
\end{lemma}
\begin{proof}
Coercivity gives invertibility and the bound $m^{-1}$ for $m\ge 1$.
Assume $m\le 1$ and suppose for contradiction that along a sequence we have $\|P\|^2+\|Z\|^2=1$ and
\[
 J=\|(F_P,F_Z)\| = o\bigl(\max\{\delta,\min(1,n^{1/3},d_c)\}\bigr),\qquad \delta=m^{1/3}.
\]
Testing against $(P,Z)$ and taking real parts yields $\sigma+n\|P\|_1^2+m\|Z\|_1^2\le J$.
In particular, $m\le J\to 0$ and $J=o(\min(1,n^{1/3}))$. Moving $\sigma(P,Z)$ to the right-hand side adds at
most $2J$ to the forcing norm, so we may assume $\sigma=0$ below.

\emph{Step 1: Vanishing of the more diffusive component ($\|P\|=o(1)$).}
If $n$ stays bounded below, then $n\|P\|_1^2\le J=o(1)$ already gives $\|P\|=o(1)$.
Assume therefore $n\to 0$, and set $h_n=n^{1/3}$. Partition $I$ into disjoint subintervals of lengths in
$[h_n,2h_n]$, and discard those intersecting the two resonant zones $|s\pm B|\le 3h_n$.
Since $\|P\|_\infty^2\lesssim \|P\|(\|P\|+\|P'\|)\lesssim 1+\sqrt{J/n}$, the discarded $L^2$ mass of $P$ is
$O(h_n(1+\sqrt{J/n}))=o(1)$. On each retained subinterval $I_\alpha$, pick a nonnegative smooth bump
$\chi\in C_c^\infty(I_\alpha)$ normalized by $\|\chi\|_2=1$, $\int\chi\asymp\sqrt{h_n}$, and
$\|\chi'\|_2\lesssim h_n^{-1}$. Because $|s^2-B^2|\gtrsim B h_n$ on $I_\alpha$ and $B\ge 1$, testing the
system against the admissible compactly supported pair $\Phi=(sI-B\mathcal J)^{-1}(\chi,0)^{\mathsf T}$ (where
$\mathcal J$ swaps components) satisfies $\|\Phi\|_2\lesssim h_n^{-1}$ and $\|\Phi\|_1\lesssim h_n^{-2}$
(since $|\partial_s((s^2-B^2)^{-1}s)|\lesssim (s^2-B^2)^{-2}(s^2+B^2)\lesssim h_n^{-2}$).
Use the local quantities
\[
 J_\alpha=\|(F_P,F_Z)\|_{L^2(I_\alpha)},\qquad
 E_\alpha^2=n\|P\|_{H^1(I_\alpha)}^2+m\|Z\|_{H^1(I_\alpha)}^2
\]
with the shifted source from the start of the proof. Disjointness gives $\sum_\alpha J_\alpha^2\lesssim J^2$
and $\sum_\alpha E_\alpha^2\le J$. Testing on $I_\alpha$ eliminates $Z$ from the transport and coupling terms,
leaving
\[
 |(P,\chi)|\lesssim h_n^{-1}J_\alpha+h_n^{-2}\sqrt{n}\,E_\alpha.
\]
Subtracting the $\chi$-weighted mean of $P$ on $I_\alpha$ gives
$\|P\|_{L^2(I_\alpha)}\lesssim |(P,\chi)|+h_n\|P'\|_{L^2(I_\alpha)}$.
Squaring and summing over all disjoint retained subintervals yields
\[
 \|P\|_{\mathrm{retained}}\lesssim \frac{J}{h_n}+\frac{\sqrt{nJ}}{h_n^2}+h_n\sqrt{\frac{J}{n}} = o(1),
\]
using $J=o(h_n)$. Thus $\|P\|=o(1)$ and $\|Z\|\to 1$.

\emph{Step 2: The regime $\Gamma^{-1}=O(\delta)$.}
In this regime $d_c=\sqrt{\Gamma m}\gtrsim\delta$, so $J=o(d_c)$.
First, test the $Z$-equation against $\theta_{\mathrm{ext}}(s)Z/s$, where $\theta_{\mathrm{ext}}$ vanishes on
$|s|\le 2B$ and equals $1$ for $|s|\ge 3B$ with $|\theta_{\mathrm{ext}}'|\lesssim B^{-1}$.
Taking imaginary parts controls the exterior mass by
\[
 \int_{|s|\ge 3B}|Z|^2\,\dd s\lesssim \frac{J}{B}+\|P\|+\frac{\sqrt{mJ}}{B^2}=o(1).
\]
Fix $\eta\in(0,1/4)$ and put $w_0=\eta\sqrt{m/J}\le\eta$. Take $\theta_{\mathrm{cut}}$ to be the product of a
cutoff from $1$ on $|s|\le3B$ to $0$ on $|s|\ge4B$ and a cutoff which vanishes near $\partial I$ and equals
$1$ at distance at least $w_0$ from the walls. Their derivatives are bounded by $C/B$ and $C/w_0$,
respectively. We differentiate the factors separately where the transition regions overlap.
Since $\|Z\|_\infty^2\lesssim 1+\sqrt{J/m}$, the strips carry $L^2$ mass $O(\eta)$, and
$\|\theta_{\mathrm{cut}}'Z\|_2\lesssim B^{-1}+\eta^{-1/2}\sqrt{J/m}$ (because on the strips
$\|Z\|_{L^2(\mathrm{strip})}\lesssim\sqrt{\eta}$). Testing the $P$-equation against the zero-trace function
$\theta_{\mathrm{cut}}Z$ and dividing by $B$ yields
\begin{align*}
 |(Z,\theta_{\mathrm{cut}}Z)|
 &\le \frac{J}{B} + C\|P\| + \frac{n\|P\|_1\,\|\theta_{\mathrm{cut}}Z\|_1}{B}\\
 &\le o(1) + C_\eta\frac{\sqrt{nJ}\,\sqrt{J/m}}{B}
 = o(1) + C_\eta\frac{J}{d_c} = o(1),
\end{align*}
since
$\|(\theta_{\mathrm{cut}}Z)'\|_2\lesssim \|Z'\|_2+\|\theta_{\mathrm{cut}}'Z\|_2\lesssim \eta^{-1/2}\sqrt{J/m}$.
Letting the sequence tend to its limit before sending $\eta\downarrow 0$ contradicts $\|Z\|\to 1$.

\emph{Step 3: The regime $\Gamma\delta\to 0$.}
Here $\Gamma^{-1}/\delta\to\infty$, so $d_c=o(\delta)$ and $J=o(\delta)$.
Let $s_*\in\bar I$ minimize $|s|$ on $\bar I$, and put
\[
 r_*=\max(\delta,|s_*|),\qquad u_0=\max(\Gamma^{-1},r_*),\qquad \varphi_\delta(s)=\frac{s}{s^2+\delta^2}.
\]
We claim that $B\|\varphi_\delta P\|=o(1)$. Note first that
$\|P\|_\infty^2\lesssim \|P\|(\|P\|+\|P'\|)\lesssim J/n$ when $J\ge n$, and
$\|P\|_\infty^2\lesssim \|P\|_1^2\le J/n$ always since $|I|\ge 2$.
If $u_0\ge 1/4$, then $\|\varphi_\delta\|^2\lesssim r_*^{-1}$ gives
\[
 B^2\|\varphi_\delta P\|^2 \lesssim B^2\cdot\frac{J}{n}\cdot\frac{1}{r_*} = \frac{\Gamma J}{r_*};
\]
when $r_*=u_0\ge 1/4$ this is $O(\Gamma J)=o(\Gamma\delta)=o(1)$, whereas when $\Gamma^{-1}=u_0\ge 1/4$ it is
$O(J/\delta)=o(1)$.

Suppose now that $u_0<1/4$. Since $|I|=2a\ge 2$, the longer side of $s_*$ in $I$ has length at least $1$, so
we can place a smooth bump $\chi$ on scale $u_0$ (with $\|\chi\|_2=1$, $\int\chi\asymp\sqrt{u_0}$,
$\|\chi'\|_2\lesssim u_0^{-1}$) at distance in $[u_0/8,u_0/4]$ from $s_*$ on that side.
On $\operatorname{supp}\chi$ we have $|s|\asymp u_0$ and $|s|\le u_0+|s_*|\le 2u_0<1/2\le B/2$, so $s-B^2/s$
has fixed sign and modulus $\gtrsim B^2/u_0$. Testing the system against the compactly supported pair
$(\chi,B\chi/s)$ cancels $Z$ and leaves $\ii\int(s-B^2/s)P\chi\,\dd s$ on the left.
Subtracting $P(s_*)$ at cost $O(\sqrt{u_0}\|P'\|)=O(\sqrt{Ju_0/n})$ yields
\[
 |P(s_*)|
 \lesssim \sqrt{\frac{Ju_0}{n}} + \frac{\sqrt{u_0}}{B^2}\left(\left(1+\frac{B}{u_0}\right)J + \frac{\sqrt{nJ}}{u_0} + \frac{B\sqrt{mJ}}{u_0^2}\right)
 \lesssim \sqrt{\frac{Ju_0}{n}},
\]
because relative to $\sqrt{Ju_0/n}$ the data term is $O(\sqrt{\Gamma J})\ll 1$, the $P$-diffusion term is
$O((\Gamma u_0)^{-1})\le 1$, and the $Z$-diffusion term is
$O(\sqrt{m/\Gamma}/u_0^2)\le (\Gamma\delta)^{3/2}=o(1)$. Since $|\varphi_\delta(s)|\le |s-s_*|^{-1}$ on $I$
and $\|\varphi_\delta\|^2\lesssim r_*^{-1}$, splitting $P=(P-P(s_*))+P(s_*)$ and applying Hardy's inequality
to $P-P(s_*)$ on each side of $s_*$ gives
\begin{align*}
 B\|\varphi_\delta P\|
 &\lesssim B\|P'\| + B|P(s_*)|\,r_*^{-1/2}\\
 &\lesssim \sqrt{\Gamma J}\left(1+\sqrt{\frac{u_0}{r_*}}\right)
 \lesssim \sqrt{\Gamma J}+\sqrt{\frac{J}{\delta}} = o(1),
\end{align*}
establishing the claim in both cases. Finally, testing the $Z$-equation against $\varphi_\delta Z$ and taking
imaginary parts yields
\[
 \int_I s\varphi_\delta(s)|Z|^2\,\dd s
 \lesssim \frac{J}{\delta} + \frac{\sqrt{mJ}}{\delta^2} + B\|\varphi_\delta P\| = o(1),
\]
whereas the normalization and Step~1 imply
\[
 \begin{aligned}
  1-\int_I s\varphi_\delta|Z|^2\,\dd s
   &=\|P\|^2+\int_I\frac{\delta^2}{s^2+\delta^2}|Z|^2\,\dd s\\
   &\le o(1)+\pi\delta\|Z\|_\infty^2
    \le o(1)+C\delta(1+\sqrt{J/m})=o(1).
 \end{aligned}
\]
This contradiction proves the asserted inverse bound.

For $m\le1$ and a forcing term $F_P\in \mathcal V_P^*$, applying the bound to the adjoint system with unit
$L^2\oplus L^2$ data $(g_P,g_Z)$ yields an adjoint solution $(P^*,Z^*)$ with
$n\|P^*\|_1^2\le \|(P^*,Z^*)\|\le C K_t$, so
$|\langle F_P,P^*\rangle|\le \|F_P\|_{\mathcal V_P^*}\sqrt{CK_t/n}$, completing the proof.
If $m\ge1$ the calculation uses the coercive bound $m^{-1}$ instead.
\end{proof}

We next treat the two sectors with $k\ell=0$. The oblique analysis starts in Section~\ref{sec:positive}.
\section{Streamwise mean and planar sectors}\label{sec:mean_planar}

We treat $k=0,\ell\ne0$ first. In the Alfv\'en limit the velocity and magnetic components share the Dirichlet
trace, giving a limiting normalized resolvent bound of $37/100<1/p_0$ on $\mathcal M\cap\HH_0^\perp$.
On the planar sector $k\ne0,\ell=0$ the fields decouple and share the leading resolvent constant $C_R$.
We compute the exact limiting peak on the planar magnetic subspace and construct a velocity orbit giving the
same lower bound.

\subsection{Coupled diffusion and shear elimination on the streamwise mean}\label{sec:mean-shear}
For $k=0$ and $\ell\ne 0$, set $a=|\ell|\ge 1$ and define the spectral comparison rate
\[
 r_{0\ell} = d a^2 + \min\bigl\{M a^2,\, a\sqrt{d/M}\bigr\}.
\]
The main result for the non-horizontal streamwise mean is the following strict resolvent comparison with the
horizontal heat eigenvalue $-p_0 d$.

\begin{proposition}\label{prop:mean}
For every $k=0$ and $\ell\ne 0$, the closed right half-plane $\sR\lambda\ge 0$ lies in the resolvent set of
$G_{0\ell}$, and
\begin{equation}\label{eq:mean-coarse}
 \|(\lambda-G_{0\ell})^{-1}\|\le \frac{C}{r_{0\ell}}\bigl(1+\sqrt{M/r_{0\ell}}\bigr)
\end{equation}
for an absolute constant $C>0$. Moreover,
\begin{equation}\label{eq:mean-limit}
 \limsup_{\eps\downarrow 0}
 \ \sup_{\substack{0<d\le\eps,\ M\le 1\\ \ell\ne 0,\ \sR\lambda\ge 0}}
 d\,\|(\lambda-G_{0\ell})^{-1}\|
 \le \frac{37}{100}.
\end{equation}
In particular, $\|(\lambda-G_{0\ell})^{-1}\|\le 0.38/d$ uniformly for all $\ell\ne 0$, $\sR\lambda\ge 0$,
$M\le 1$, and all sufficiently small $d$.
\end{proposition}

Throughout Subsections~\ref{sec:mean-shear}--\ref{sec:mean-limit} all norms and inner products are taken on $I=(-1,1)$, with
$L_a=a^2-\partial_y^2$ and the weighted Dirichlet form
\[
 \mathfrak a(W,V)=(W',V')+a^2(W,V),\qquad \|W\|_a^2=\mathfrak a(W,W).
\]
Let $E$ denote either the scalar space $L^2(I)$ or the cross-sectional solenoidal space
\[
 E_\ell=\bigl\{(v,w)\in L^2(I)^2 : v\in H_0^1(I),\ v'+\ii\ell w=0\bigr\}.
\]
Let $\mathcal A_{\mathrm D}$ and $\mathcal A_{\mathrm N}$ denote the positive self-adjoint operators
associated with $\mathfrak a$ on the respective form domains $\mathcal V_{\mathrm D}=E\cap H_0^1$ and
$\mathcal V_{\mathrm N}=E\cap H^1$ (with the corresponding number of components).
On $E_\ell$, $\mathcal A_{\mathrm D}$ is the Dirichlet Stokes operator and $\mathcal A_{\mathrm N}$ is the
perfectly conducting magnetic diffusion operator, with the divergence constraint removing the pressure from
the weak formulation. Both form domains are dense in $E$: on $E_\ell$, any $(v,w)\in E_\ell$ may be
approximated by $(v_n,\ii v_n'/\ell)$ with $v_n\in C_c^\infty(I)$ converging to $v$ in $H_0^1(I)$.

\begin{lemma}\label{lem:mean-pair}
On $E\oplus E$ (for either $E=L^2(I)$ or $E=E_\ell$) and every $\sR\lambda\ge 0$, the coupled system
\begin{equation}\label{eq:mean-pair}
 (\lambda+\nu\mathcal A_{\mathrm D})X-\ii\ell Y=F_1,\qquad
 (\lambda+\mu\mathcal A_{\mathrm N})Y-\ii\ell X=F_2
\end{equation}
is invertible with inverse norm at most $C/r_{0\ell}$. The same bound holds for its Hilbert-space adjoint.
For unit data in either problem, the solution satisfies $\nu\|X\|_a^2+\mu\|Y\|_a^2\le C/r_{0\ell}$.
\end{lemma}
\begin{proof}
Coercivity of the real part of the quadratic form gives existence and uniqueness.
Taking the adjoint replaces $\lambda$ by $\bar\lambda$ and flips the sign of both coupling terms; the argument
below applies to either sign.

Suppose for contradiction that the inverse bound fails along a sequence of normalized solutions $\|(X,Y)\|=1$
with data norm $J=\|(F_1,F_2)\|=o(r_{0\ell})$. Denote by $P$ and $Z$ the components carrying diffusivities $M$
and $d$, respectively (choosing either assignment when $\nu=\mu$).
Pairing \eqref{eq:mean-pair} with $(X,Y)$ and taking real and imaginary parts gives
\[
 d a^2\le J,\qquad
 \sR\lambda+M\|P\|_a^2+d\|Z\|_a^2\le J,\qquad
 |\sI\lambda|\le a+J.
\]
Since $d a^2\le J=o(r_{0\ell})$, the minimum term dominates $r_{0\ell}$, so $J=o(Ma^2)$ and
$J=o(a\sqrt{d/M})$. Because $d\le M$, we also have $J=o(a)$, whence
$|\lambda|\le \sR\lambda+|\sI\lambda|\le a+2J=O(a)$. From $Ma^2\|P\|^2\le M\|P\|_a^2\le J=o(Ma^2)$, it follows
that $\|P\|=o(1)$ and $\|Z\|\to 1$.

To transfer the coupling onto $Z$ using an admissible Dirichlet test, set $S=\sqrt{J/d}\ge a\ge 1$, fix a
small $\eta\in(0,1/4)$, and set the wall-strip width $b_0=\eta/S\le\eta$.
Choose a smooth cutoff $\theta$ vanishing near $\pm 1$, equal to $1$ outside the two disjoint strips of width
$b_0$ adjacent to $\partial I$, and satisfying $|\theta^{(j)}|\le C_j b_0^{-j}$ for $j=1,2$.
Define $Z_\eta=\theta Z$ in the scalar case, and
\[
 Z_\eta=\bigl(\theta v,\ \ii(\theta v)'/\ell\bigr)
\]
when $Z=(v,w)\in E_\ell$. Because $v\in H^2(I)\cap H_0^1(I)$ and $\theta$ vanishes near $\pm 1$, we have
$\theta v\in H_0^2(I)$ and thus $Z_\eta\in\mathcal V_{\mathrm D}\subset\mathcal V_{\mathrm N}$ in both cases.
We verify that
\[
 \|Z_\eta-Z\|\le C\sqrt{\eta},\qquad \|Z_\eta\|_a\le C\eta^{-1/2}S.
\]
Indeed, $\|Z\|_\infty^2\lesssim \|Z\|(\|Z\|+\|Z'\|)\lesssim S$ (using $S\ge 1$), so the $L^2$ norm of $Z$ over
the two strips of total length $2\eta/S$ is at most $C\sqrt{\eta}$.
In the vector case $Z=(v,w)$, vanishing of $v$ at $\pm 1$ gives the strip Poincar\'e bound
$\|v\|_{L^2(\mathrm{strip})}\le b_0\|v'\|_{L^2(\mathrm{strip})}=b_0 a\|w\|_{L^2(\mathrm{strip})}\le C b_0 a\sqrt{\eta}$.
Writing the second component of $Z_\eta$ as $w_\eta=\theta w+\ii\theta' v/\ell$, the correction
$\ii\theta' v/\ell$ therefore has $L^2$ norm $O(\sqrt{\eta})$, while the four terms of
$w_\eta'=\theta w'+\theta' w+\ii\theta'' v/\ell+\ii\theta' v'/\ell$ satisfy
\[
 \|\theta w'\|\le S,\qquad \|\theta' w\|+\|\theta' v'/\ell\|+\|\theta'' v/\ell\|
 \lesssim b_0^{-1}\|w\|_{L^2(\mathrm{strip})}\lesssim \eta^{-1/2}S.
\]
The first component similarly satisfies $\|(\theta v)'\|+a\|\theta v\|\lesssim S$.

Pairing the $P$-equation in \eqref{eq:mean-pair} against $Z_\eta\in\mathcal V_{\mathrm D}$ yields
\begin{align*}
 a|(Z,Z_\eta)|
 &\le \bigl(J+|\lambda|\,\|P\|\bigr)\|Z_\eta\| + M\|P\|_a\|Z_\eta\|_a\\
 &\le o(a) + C\eta^{-1/2}J\sqrt{M/d} = o(a),
\end{align*}
using $M\|P\|_a\le\sqrt{MJ}$ and $J=o(a\sqrt{d/M})$. On the other hand,
$|(Z,Z_\eta)|\ge \|Z\|^2-\|Z\|\|Z-Z_\eta\|\ge 1-o(1)-C\sqrt{\eta}\ge 1/2$ for sufficiently small $\eta$, a
contradiction. The inverse bound $C/r_{0\ell}$ follows, and the real part of \eqref{eq:mean-pair} for unit
data immediately yields $\nu\|X\|_a^2+\mu\|Y\|_a^2\le C/r_{0\ell}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:mean}, first estimate]
We now reduce the full $k=0,\ell\ne 0$ resolvent system to two successive inversions of \eqref{eq:mean-pair}.
Write $U=(v,u_z)$ and $B_\perp=(h,b_z)$ for the cross-sectional fields, and $(f_x,f_U,g_x,g_B)$ for the data,
with $g_h$ the normal component of $g_B\in E_\ell$. The cross-sectional pair $(U,B_\perp)$ solves
\eqref{eq:mean-pair} on $E_\ell\oplus E_\ell$ with data $(f_U,g_B)$.
For any $B_\perp=(h,\ii h'/\ell)$ and $K=(q,\ii q'/\ell)$ in $\mathcal V_{\mathrm N}$, both $h,q$ belong to
$H^2(I)\cap H_0^1(I)$, and integrating by parts using $h(\pm 1)=q(\pm 1)=0$ yields
\[
 \mathfrak a(B_\perp,K)=a^{-2}(L_a h,L_a q),\qquad (B_\perp,K)=a^{-2}(h,L_a q),
\]
with the same identity $(g_B,K)=a^{-2}(g_h,L_a q)$ since $g_h\in H_0^1(I)$.
Because $L_a$ maps $H^2(I)\cap H_0^1(I)$ onto $L^2(I)$, the weak equation for $B_\perp$ reduces to the scalar
normal induction equation $(\lambda+\mu L_a)h-\ii\ell v=g_h$ in $L^2(I)$.

To eliminate the shear forcing from the streamwise equations $(\lambda+\nu L_a)u_x+v-\ii\ell b_x=f_x$ and
$(\lambda+\mu L_a)b_x-h-\ii\ell u_x=g_x$, introduce the shifted streamwise velocity $U_x=u_x+h/(\ii\ell)$,
which retains the Dirichlet trace $U_x(\pm 1)=0$. Substituting $u_x=U_x-h/(\ii\ell)$ cancels $-h$ identically
in the $b_x$-equation, while using $(\lambda+\mu L_a)h/(\ii\ell)-v=g_h/(\ii\ell)$ in the $u_x$-equation gives
\begin{equation}\label{eq:mean-shift}
\begin{aligned}
 (\lambda+\nu L_{\mathrm D})U_x-\ii\ell b_x
 &= f_x + \frac{g_h}{\ii\ell} + \frac{\nu-\mu}{\ii\ell}L_a h,\\
 (\lambda+\mu L_{\mathrm N})b_x-\ii\ell U_x &= g_x,
\end{aligned}
\end{equation}
where $L_{\mathrm D}$ and $L_{\mathrm N}$ denote the scalar Dirichlet and Neumann realizations of $L_a$ on
$L^2(I)$. These two sequential inversions construct $(\lambda-G_{0\ell})^{-1}$ on $\sR\lambda\ge 0$.

For unit data, Lemma~\ref{lem:mean-pair} gives $\|(U,B_\perp)\|\le C/r_{0\ell}$ and
$\nu\|U\|_a^2+\mu\|B_\perp\|_a^2\le C/r_{0\ell}$. To estimate the diffusive-difference source
$(\nu-\mu)L_a h/(\ii\ell)$ in \eqref{eq:mean-shift}, note that $\|L_a h\|=a\|B_\perp\|_a$ and
$\|h\|_a=a\|B_\perp\|$. If $\mu=M$, the $L^2$ norm of this source is at most
$M\|B_\perp\|_a\le C\sqrt{M/r_{0\ell}}$, so Lemma~\ref{lem:mean-pair} yields
$\|(U_x,b_x)\|\le (C/r_{0\ell})(1+\sqrt{M/r_{0\ell}})$. If instead $\nu=M$, let $(\psi,\tilde\psi)$ solve the
scalar adjoint of \eqref{eq:mean-shift} for arbitrary unit data; then $\psi\in H_0^1(I)$ satisfies
$M\|\psi\|_a^2\le C/r_{0\ell}$ by Lemma~\ref{lem:mean-pair}, so integrating by parts gives
\[
 \frac{|\nu-\mu|}{a}|(L_a h,\psi)|
 \le \frac{M}{a}\|h\|_a\|\psi\|_a
 = M\|B_\perp\|\,\|\psi\|_a
 \le \frac{C}{r_{0\ell}}\sqrt{\frac{M}{r_{0\ell}}}.
\]
Applying Lemma~\ref{lem:mean-pair} to the remaining sources and undoing $u_x=U_x-h/(\ii\ell)$ (at cost
$\|h\|/a\le C/r_{0\ell}$) establishes \eqref{eq:mean-coarse}.
\end{proof}

\subsection[Resonant Alfv\'en limits and the strict comparison]{Resonant Alfv\'en limits and the strict \texorpdfstring{$37/100$}{37/100} comparison}\label{sec:mean-limit}
\begin{proof}[Proof of Proposition~\ref{prop:mean}, limiting estimate]
We now prove \eqref{eq:mean-limit} along arbitrary sequences with $d\downarrow 0$, $M\le 1$, $\ell\ne 0$,
$\sR\lambda\ge 0$, and unit data. If $M/d\to\infty$, multiplying \eqref{eq:mean-coarse} by $d$ yields $o(1)$:
when $Ma^2$ attains the minimum in $r_{0\ell}$, we have $d/r_{0\ell}\le d/(Ma^2)\to 0$ and
$\sqrt{M/r_{0\ell}}\le 1/a\le 1$; when $a\sqrt{d/M}$ attains the minimum, \eqref{eq:mean-coarse} multiplied by
$d$ is bounded by
\[
 C\left(\frac{\sqrt{dM}}{a}+\frac{d^{1/4}M^{5/4}}{a^{3/2}}\right)\longrightarrow 0.
\]
If $M/d$ stays bounded while $a\to\infty$, then $r_{0\ell}\ge d a^2$ gives
$d r_{0\ell}^{-1}(1+\sqrt{M/r_{0\ell}})\le a^{-2}(1+\sqrt{M/d}/a)\to 0$.
Extracting a subsequence, it remains to treat fixed $\ell\ne 0$ and finite limiting diffusivity ratios
\[
 \frac{\nu}{d}\longrightarrow r_\nu,\qquad
 \frac{\mu}{d}\longrightarrow r_\mu,\qquad
 \min(r_\nu,r_\mu)=1,\qquad
 \bar r=\frac{r_\nu+r_\mu}{2}\in[1,\infty).
\]

Rescale the solution by $d$, keeping the same letters for $(U,B_\perp,U_x,b_x)$; the data in
\eqref{eq:mean-pair} and \eqref{eq:mean-shift} are multiplied by $d$, while the diffusive-difference term
retains the factor $(\nu-\mu)/(\ii\ell)$. Since Lemma~\ref{lem:mean-pair} bounds the original solution by
$d(\|U\|_a^2+\|B_\perp\|_a^2)\le C/(da^2)$, the $d$-rescaled pair $(U,B_\perp)$ is uniformly bounded in $H^1$.
Consequently $\|(\nu-\mu)L_a h/(\ii\ell)\|=O(d)\|B_\perp\|_a=O(d)$, so Lemma~\ref{lem:mean-pair} bounds the
$d$-rescaled streamwise pair $(U_x,b_x)$ uniformly in $H^1$ as well.
Extracting a further subsequence, the original unit data converge weakly in $\HH$ while the rescaled fields
converge strongly in $L^2$ and weakly in $H^1$.

For each sign $\varsigma\in\{\pm 1\}$, test both equations in each pair against the same function in
$\mathcal V_{\mathrm D}$ and add $\varsigma$ times the second equation to the first.
The combined unknown is multiplied by $\lambda-\ii\varsigma\ell$, whereas all diffusion and forcing terms are
$O(d)$ in $\mathcal V_{\mathrm D}^*$. By density of $\mathcal V_{\mathrm D}$, the $L^2$ limit vanishes unless
$|\lambda-\ii\varsigma\ell|/d$ stays bounded for one sign $\varsigma\in\{\pm 1\}$.
Passing to a subsequence with
\[
 \lambda=\ii\varsigma\ell+d z_d,\qquad z_d\longrightarrow z,\qquad \sR z\ge 0,
\]
the opposite combination vanishes in the limit, forcing the limits of $(U,B_\perp)$ and $(U_x,b_x)$ to take
the form $(Y,\varsigma Y)/\sqrt{2}$ and $(Q,\varsigma Q)/\sqrt{2}$, with $Y\in\mathcal V_{\mathrm D}$ and
$Q\in H_0^1(I)$ inherited from the velocity boundary conditions (no Neumann derivative trace is passed through
weak $H^1$ convergence). Dividing the resonant weak equations by $\sqrt{2}\,d$ and writing $Y_y$ for the
normal component of $Y$ yields
\begin{equation}\label{eq:mean-resonance}
\begin{aligned}
 (z+\bar r\mathcal A_{\mathrm D})Y &= \frac{f_U+\varsigma g_B}{\sqrt{2}},\\
 (z+\bar r L_{\mathrm D})Q &= \frac{f_x+\varsigma g_x}{\sqrt{2}}
   + \frac{g_h}{\sqrt{2}\,\ii\ell}
   + \frac{\varsigma(r_\nu-r_\mu)}{2\ii\ell}L_a Y_y,
\end{aligned}
\end{equation}
where the last term is understood in $H^{-1}(I)$ by testing against $H_0^1(I)$.
Undoing the velocity shift gives the physical streamwise limit
\begin{equation}\label{eq:mean-undo}
 (u_x,b_x)_{\mathrm{lim}}=\frac{1}{\sqrt{2}}\Bigl(Q-\frac{\varsigma Y_y}{\ii\ell},\ \varsigma Q\Bigr),
\end{equation}
while the cross-sectional limit has norm $\|(Y,\varsigma Y)/\sqrt{2}\|=\|Y\|$.

Set $A_0=a^2+p_0$. Every $W=(W_y,W_z)\in E_\ell$ satisfies
$\|W_y\|_a^2=a^2\|W_y\|^2+\|W_y'\|^2=a^2(\|W_y\|^2+\|W_z\|^2)=a^2\|W\|^2$.
Since $W_y\in H_0^1(I)$ obeys $\|W_y'\|^2\ge p_0\|W_y\|^2$, it follows that $a^2\|W\|^2\ge A_0\|W_y\|^2$, and
therefore
\[
 \|W_y\|_a=a\|W\|,\qquad \|W_y\|\le a A_0^{-1/2}\|W\|,\qquad \|W_z\|^2\ge \frac{p_0}{A_0}\|W\|^2.
\]
Moreover, if $W\in\mathcal V_{\mathrm D}$, then $W_z=\ii W_y'/\ell\in H_0^1(I)$ satisfies
$\int_{-1}^1 W_z\,\dd y=0$ and $W_z(-1)=W_z(1)=0$. Its $2$-periodic extension thus belongs to
$H^1(\RR/2\mathbb Z)$ with zero mean, giving $\|W_z'\|^2\ge \pi^2\|W_z\|^2=4p_0\|W_z\|^2$.
Combining this with $\|W_y'\|^2\ge p_0\|W_y\|^2$ yields the enhanced Dirichlet Stokes coercivity bound
\[
 \mathfrak a(W,W)\ge (a^2+p_0)\|W\|^2+3p_0\|W_z\|^2\ge \left(A_0+\frac{3p_0^2}{A_0}\right)\|W\|^2.
\]
Hence $\mathcal A_{\mathrm D}\ge B_0$ on $E_\ell$, where $B_0=2A_0$ for $a=1$ (since
$3p_0^2\approx 18.264>(1+p_0)^2\approx 12.023$) and $B_0=A_0$ for $a\ge 2$.

Let $F_X=\|(f_x,g_x)\|$ and $F_Y=\|(f_U,g_B)\|$ denote the norms of the weak data limits, so
$F_X^2+F_Y^2\le 1$. Using $\|g_h\|\le a A_0^{-1/2}\|g_B\|\le a A_0^{-1/2}F_Y$, $|r_\nu-r_\mu|/2=\bar r-1$,
$\|L_{\mathrm D}^{1/2}(z+\bar r L_{\mathrm D})^{-1}\|\le (\bar r\sqrt{A_0})^{-1}$, and
$\|L_{\mathrm D}^{1/2}Y_y\|=\|Y_y\|_a=a\|Y\|$, \eqref{eq:mean-resonance} implies
\[
 \|Y\|\le \frac{F_Y}{\bar r B_0},\qquad
 \|Q\|\le \frac{F_X+F_Y/\sqrt{2A_0}}{\bar r A_0} + \frac{\bar r-1}{\bar r\sqrt{A_0}}\|Y\|.
\]
By \eqref{eq:mean-undo},
$\|(u_x,b_x)_{\mathrm{lim}}\|\le \|Q\|+\|Y_y\|/(\sqrt{2}\,a)\le \|Q\|+\|Y\|/\sqrt{2A_0}$.
Setting $\beta=A_0/B_0\in\{1/2,1\}$ and $t=1/\bar r\in(0,1]$, we obtain the componentwise inequality
\[
 A_0\binom{\|(u_x,b_x)_{\mathrm{lim}}\|}{\|Y\|}
 \le
 \begin{pmatrix}
  t & t(1+\beta)/\sqrt{2A_0}+t(1-t)\beta/\sqrt{A_0}\\
  0 & t\beta
 \end{pmatrix}
 \binom{F_X}{F_Y}.
\]
The $(1,2)$ entry has $t$-derivative
$A_0^{-1/2}\bigl((1+\beta)/\sqrt{2}+\beta(1-2t)\bigr)\ge A_0^{-1/2}((1+\beta)/\sqrt{2}-\beta)>0$ for all
$t\in[0,1]$ and $\beta\le 1$, so every entry is nondecreasing on $[0,1]$.
Evaluating the Frobenius norm of this $2\times 2$ matrix at $t=1$ bounds the limiting physical energy norm by
\[
 \frac{\sqrt{1+\beta^2+(1+\beta)^2/(2A_0)}}{A_0} < \frac{37}{100},
\]
since the two upper bounds are respectively less than $0.3619$ for $(a,\beta,A_0)=(1,1/2,1+p_0)$ and $0.2350$
for $a\ge 2$ ($\beta=1, A_0\ge 4+p_0$). This proves \eqref{eq:mean-limit}.
\end{proof}

\subsection{Sharp planar resolvent norm}
On the planar sector $\mathcal P$ ($\ell=0$, $k\ne 0$), velocity and magnetic perturbations decouple
completely in \eqref{eq:OS}. We now prove the sharp planar resolvent asymptotics \eqref{new:plane}, relying
solely on the scalar inverse (Lemma~\ref{new:scalar}), the scalar wall test (Lemma~\ref{mx:walltest}), the
identity $T_v^*=T_h$ established in Subsection~\ref{sec:tang}, and the forced two-dimensional channel bound
of~\cite{CLWZ}.

\begin{proposition}\label{prop:plane}
For the planar velocity block ($\kappa=\nu$) and the planar magnetic block ($\kappa=\mu$) separately, as
$\kappa\downarrow 0$ the closed right half-plane $\sR\lambda\ge 0$ lies in the resolvent set and the supremum
of the physical-energy resolvent norm over $\sR\lambda\ge 0$ satisfies
\[
 \sup_{\sR\lambda\ge 0}\|R_{\mathcal P}^{\mathrm{field}}(\lambda)\| = \bigl(C_R+o(1)\bigr)\kappa^{-1/2}.
\]
In particular, \eqref{new:plane} holds.
\end{proposition}
\begin{proof}
We first establish uniform $O(\kappa^{-1/2})$ bounds and large-$|k|$ tail decay for both fields.
By complex conjugation we take $a=k>0$, and use the scaling $s=ky+\sI\lambda$, $I=(\sI\lambda-a,\sI\lambda+a)$
(of length $2a\ge 2$), $\sigma=\sR\lambda\ge 0$, and $m=\kappa k^2$ (so $V_*=1$ and $\delta=m^{1/3}$).
Under this scaling, $Y_a(f)=a^{-1/2}\|f\|_{H_I}$ for both solutions and forcings, so the operator norm on
$H_I$ equals the physical normal--parallel norm.

For the perpendicular scalar components ($u_z$ or $b_z$), Lemma~\ref{new:scalar} (when $m\le 1$) and
coercivity (when $m>1$) give resolvent norm $O((m+m^{1/3})^{-1})=O(\kappa^{-1/3}k^{-2/3})=o(\kappa^{-1/2})$
uniformly in $k\ge 1$. For the magnetic normal inverse $\mathcal R_{\mathrm D}$ on $H_I$, when $m\le 1$ the
second line of \eqref{mx:sc} yields
$\|\mathcal R_{\mathrm D} F\|_1\lesssim \delta^{-3/2}\|F\|_1=m^{-1/2}\|F\|_1=(\sqrt{\kappa}\,k)^{-1}\|F\|_1$.
When $m\ge 1$, testing $(\sigma+\ii s+mL_{\mathrm D})y=F$ against $y$ gives
$m\|y\|_1^2\le\|F\|\|y\|\implies \|y\|\le m^{-1}\|F\|$; because $F\in H_0^1(I)$, we have
$y''|_{\partial I}=0$, so differentiating gives $y'=\mathcal R_{\mathrm N}(F'-\ii y)$ and coercivity yields
$\|y'\|\le m^{-1}(\|F'\|+\|y\|)\lesssim m^{-1}\|F\|_1$. Thus
$\|\mathcal R_{\mathrm D}\|_{H_I\to H_I}\lesssim m^{-1}\le (\sqrt{\kappa}\,k)^{-1}$ for $m\ge 1$ as well,
providing uniform $O(k^{-1})$ tail decay in $\sqrt{\kappa}\,R_{k0}^b$.

\enlargethispage{3pt}
For the planar velocity, a solenoidal body force $F=(F_x,F_y)$ induces the source
$\partial_y F_x-\ii k F_y$ in the equation for $\omega=u_x'-\ii k u_y$.
We therefore apply~\cite[Equation~(6.1) and Proposition~6.1]{CLWZ} with $(f_1,f_2)=(F_y,-F_x)$
and zero initial vorticity.\footnote{We use
$L_k=\nu(k^2-\partial_y^2)+\ii ky$ as in the proof of~\cite[Proposition~6.4, p.~22]{CLWZ}.
The display just after (6.1) in the cited preprint reverses the sign of the viscous term.}
This choice satisfies the initial moment conditions \eqref{eq:moments} automatically, and the estimate
requires only $L_t^2 L_y^2$ regularity of the forcing components. With $\nu_{\mathrm{CLWZ}}$ denoting
the absolute threshold in the cited Proposition~6.1, we obtain for $0<\nu\le\nu_{\mathrm{CLWZ}}$
\[
 k^2\|u\|_{L^2_t L^2_y}^2
 \lesssim \nu^{-1/2}|k|\,\|F_y\|_{L^2_t L^2_y}^2 + \nu^{-1}\|F_x\|_{L^2_t L^2_y}^2.
\]
If $u\ne 0$ were an eigenfunction of $G_{k0}^u$ with $\sR\lambda\ge 0$, then
$\tilde u(t)=\eta(t)e^{\lambda t}u$ (with $\eta\in C^\infty$ vanishing near $0$ and equal to $1$ for $t\ge 1$)
would solve the forced problem with compactly supported square-integrable force $\eta'(t)e^{\lambda t}u$ yet
infinite $L^2_t L^2_y$ norm, a contradiction. By Fredholm index zero, the closed right half-plane lies in the
resolvent set of $G_{k0}^u$. For a solution $u_0$ of $(\ii\omega-G_{k0}^u)u_0=F_0$ on the imaginary axis,
applying the forced bound to $\chi(t/T)e^{\ii\omega t}u_0$ (for a nonzero $\chi\in C_c^\infty(0,1)$), whose
force is $\chi(t/T)e^{\ii\omega t}F_0 + T^{-1}\chi'(t/T)e^{\ii\omega t}u_0$, dividing by
$\sqrt{T}\,\|\chi\|_{L^2}$, and sending $T\to\infty$ gives
\[
 \sqrt{\nu}\,\|u_0\|\lesssim \nu^{1/4}|k|^{-1/2}\|F_{0,y}\| + |k|^{-1}\|F_{0,x}\|.
\]
Each fixed planar mode (velocity or magnetic) is exponentially stable by analyticity, compact resolvent, and
absence of spectrum in $\sR\lambda\ge 0$. Its Laplace integral
$R_{k0}(\lambda)=\int_0^\infty e^{-\lambda t}S_{k0}(t)\,\dd t$ is therefore holomorphic and bounded on
$\sR\lambda\ge 0$, so applying the maximum principle to $(1+\eps\lambda)^{-1}(R_{k0}(\lambda)\phi,\psi)$ and
sending $\eps\downarrow 0$ extends the imaginary-axis bound to $\sR\lambda\ge 0$.
This gives both the uniform $O(\nu^{-1/2})$ planar velocity bound and $O(|k|^{-1/2})$ tail decay in
$\sqrt{\nu}\,R_{k0}^u$.

It remains to compute the exact limiting constant at fixed $k>0$ on the imaginary axis $\sigma=0$ as
$m=\kappa k^2\downarrow 0$. For the velocity normal operator $\ii T_v+mA_v$ on $H_I$, taking the Hilbert
adjoint in $H_I$ and conjugating yields $\ii T_v^*+mA_v=\ii T_h+mA_v$, using the identity $T_v^*=T_h$ proved
in Subsection~\ref{sec:tang}. For any solution $y\in\mathcal V_v=H_0^2(I)$ of $(\ii T_h+mA_v)y=F$ and any test
$\phi\in H_0^2(I)$, integration by parts gives $(F,\phi)_{H_I}=(F,L\phi)_{L^2}$,
$(\ii sy,\phi)_{H_I}=(\ii sy,L\phi)_{L^2}$, and $(A_v y,\phi)_{H_I}=(Ly,L\phi)_{L^2}$, so
$(\ii sy+mLy-F,L\phi)_{L^2}=0$. Since $(L H_0^2(I))^\perp=\ker L$, we obtain
$\ii sy+mLy=F+\Phi_{\mathrm{har}}$ with $L\Phi_{\mathrm{har}}=0$ (explicitly
$\Phi_{\mathrm{har}}=m(Ly-A_v y)$). Thus both normal problems take the common form
\[
 y=\mathcal R_{\mathrm D}(F+\Phi_{\mathrm{har}}),\qquad F\in H_I,
\]
with $\Phi_{\mathrm{har}}=0$ for the magnetic field and $L\Phi_{\mathrm{har}}=0$ for velocity.

In the velocity case, $y$ satisfies $y=y'=0$ at both endpoints of $I$.
Pairing $(\ii s+mL)y=F+\Phi_{\mathrm{har}}$ bilinearly (without conjugation) against the scalar wall test
$\psi_{\mathrm w}$ of Lemma~\ref{mx:walltest} at each endpoint $e\in\partial I$ (applicable since
$|I|=2a\ge 2$) integrates by parts with zero boundary terms to give
\[
 \int_I \psi_{\mathrm w}(s)\bigl(F(s)+\Phi_{\mathrm{har}}(s)\bigr)\,\dd s = 0.
\]
Put $K_{\mathrm{har}}=\max_{e\in\partial I}|\Phi_{\mathrm{har}}(e)|$.
Since $L\Phi_{\mathrm{har}}=0$ on an interval of length $2a\ge 2$, harmonic interpolation yields
$|\Phi_{\mathrm{har}}'(s)|\lesssim K_{\mathrm{har}}$ and hence
$|\Phi_{\mathrm{har}}(r)-\Phi_{\mathrm{har}}(e)|\lesssim r K_{\mathrm{har}}$ at inward distance $r$ from $e$,
while $F\in H_0^1(I)$ gives $|F(r)|\le\sqrt{r}\,\|F\|_1$. By \eqref{mx:moment} with $\rho_e\le\delta$,
\[
 \rho_e|\Phi_{\mathrm{har}}(e)|
 \lesssim \left|\Phi_{\mathrm{har}}(e)\int_I\psi_{\mathrm w}\,\dd s\right|
 \lesssim \rho_e^{3/2}\|F\|_1 + \rho_e^2 K_{\mathrm{har}},
\]
whence $|\Phi_{\mathrm{har}}(e)|\lesssim \sqrt{\delta}\,\|F\|_1+\delta K_{\mathrm{har}}$.
Taking the maximum over both endpoints and absorbing $\delta K_{\mathrm{har}}$ for small $\delta$ yields
$\|\Phi_{\mathrm{har}}\|_1\lesssim K_{\mathrm{har}}\lesssim\sqrt{\delta}\,\|F\|_1$.

Applying \eqref{new:value} to $\mathcal R_{\mathrm D} F$ and the second line of \eqref{mx:sc} to
$\mathcal R_{\mathrm D}\Phi_{\mathrm{har}}$ therefore gives, in both fields,
\[
 \sqrt{m}\,\|y\|_1 = \sqrt{\pi}\,|F(0)| + O(\sqrt{\delta}\,\|F\|_1),
\]
where $F(0)$ denotes evaluation after zero extension. When $|\omega|<a$, evaluation at zero on $H_0^1(I)$ is
represented by the Dirichlet Green column for $1-\partial_s^2$. For all $\omega$,
\[
 \sup_{\|F\|_1=1}|F(0)|^2
 =\begin{cases}
 \displaystyle\frac{\cosh(2a)-\cosh(2\omega)}{2\sinh(2a)},&|\omega|<a,\\[4pt]
 0,&|\omega|\ge a .
 \end{cases}
\]
Indeed the interior value is $\sinh(a+\omega)\sinh(a-\omega)/\sinh(2a)$.
Its maximum is $\tanh(a)/2$ at $\omega=0$, where a normalized Green column realizes the norm.
Since $\sqrt m=a\sqrt\kappa$, the limit at fixed $a=|k|$ in the $\sqrt\kappa$ normalization is
$\sqrt{\pi\tanh(a)/2}/a$. The derivative
\[
 \frac{\dd}{\dd a}\left(\frac{\tanh a}{a^2}\right)
 =\frac{a-\sinh(2a)}{a^3\cosh^2 a}<0\qquad(a>0)
\]
places its maximum at $|k|=1$. Orthogonality and the uniform large-frequency bounds give the result.
\end{proof}

\subsection[Planar transient growth]{Sharp planar magnetic peak and velocity transient lower bound}
\begin{proof}[Proof of the planar assertions of Theorem~\ref{thm:growth}]

For the planar magnetic evolution at $k\ne 0$, $\ell=0$ with initial normal component
$b_y(0)=f\in H_0^1(-1,1)$ (so $b_x(0)=\ii f'/k$ by solenoidality), the solution is given explicitly in terms
of the scalar semigroups $T_{\mathrm D}^\mu$ and $T_{\mathrm N}^\mu$ of Lemma~\ref{lem:scalar} by
\begin{equation}\label{eq:ind}
 b_y(t)=T_{\mathrm D}^\mu(t)f,\qquad
 b_x(t)=T_{\mathrm N}^\mu(t)\frac{\ii f'}{k} + \int_0^t T_{\mathrm N}^\mu(t-s)T_{\mathrm D}^\mu(s)f\,\dd s.
\end{equation}
Indeed, for $f\in C_c^\infty(-1,1)$, $b_y(t)$ is smooth up to $y=\pm 1$ for $t>0$ and satisfies
$\partial_y^2 b_y(\pm 1)=0$ from the Dirichlet equation $(\partial_t+\ii ky+\mu L_k)b_y=0$; differentiating in
$y$ shows that $\ii b_y'/k$ obeys the same equation and Neumann boundary condition as $b_x$, and density in
$H_0^1(-1,1)$ extends \eqref{eq:ind} to all energy data.

Fix $k\ne 0$, set $\delta=(\mu k^2)^{1/3}$ and $\tau=\delta t$, and for $f\in C_c^\infty(-1,1)$ introduce the
Kelvin-wave profile
\[
 B_f(t,y)=e^{-\ii kty-\mu k^2(t+t^3/3)}f(y).
\]
This profile vanishes near $y=\pm 1$ (hence satisfies both Dirichlet and Neumann boundary conditions) and has
advection--diffusion residual
\[
 r(t)=(\partial_t+\ii ky+\mu L_k)B_f(t)=e^{-\ii kty-\mu k^2(t+t^3/3)}(-\mu f''+2\ii\mu k t f'),
\]
of norm $\|r(t)\|\le \mu(\|f''\|+2|k|t\|f'\|)$. Applying Duhamel's formula and contractivity of
$T_{\mathrm D}^\mu$ on $[0,s]$ and of $T_{\mathrm N}^\mu$ on $[s,t]$ yields
\begin{align*}
 &\bigl\|T_{\mathrm N}^\mu(t-s)T_{\mathrm D}^\mu(s)f - B_f(t)\bigr\|\\
 &\qquad \le \|T_{\mathrm D}^\mu(s)f - B_f(s)\| + \|T_{\mathrm N}^\mu(t-s)B_f(s) - B_f(t)\|\\
 &\qquad \le \int_0^t \|r(\theta)\|\,\dd\theta
 \le \mu\bigl(t\|f''\|+|k|t^2\|f'\|\bigr),
\end{align*}
which vanishes uniformly for bounded $\tau$ and $0\le s\le t$ as $\mu\downarrow 0$.
Because the difference operator $f\mapsto T_{\mathrm N}^\mu(t-s)T_{\mathrm D}^\mu(s)f-B_f(t)$ has $L^2$ norm
at most $2$, density and compact embedding of $Y_a$ into $L^2$ upgrade this convergence to be uniform on the
fixed-$k$ unit ball $\{Y_a(f)\le 1\}$. Substituting into \eqref{eq:ind} and integrating $B_f(t)$ over
$s\in[0,t]$ gives
\[
 \delta\,b_x(t) = \tau e^{-\tau^3/3-\delta^2\tau}e^{-\ii kty}f + o_{L^2}(1)
\]
uniformly for bounded $\tau$, while $b_y(t)$ and $b_z(t)$ stay bounded and the large-time tail $\tau>A$ is
uniformly $o_A(1)$ by Lemma~\ref{lem:scalar}. The function $\tau e^{-\tau^3/3}$ attains its maximum $e^{-1/3}$
at $\tau=1$, and by Dirichlet Poincar\'e the largest $L^2$ norm on $\{Y_a(f)\le 1\}$ is $(1+p_0/k^2)^{-1/2}$,
attained by a multiple of $\cos(\pi y/2)$. Hence
$\delta\sup_{t\ge 0}\|S_{k0}^b(t)\|\to e^{-1/3}/\sqrt{1+p_0/k^2}$.
For the full planar magnetic sum over $k\ne 0$, Lemma~\ref{lem:scalar} gives
$\mu^{1/3}\sup_{t\ge 0}\|S_{k0}^b(t)\|\le C(\mu^{1/3}+|k|^{-2/3})$.
For $K=|k|$, the limiting peak in this normalization is $e^{-1/3}K^{1/3}/\sqrt{K^2+p_0}$.
The derivative of $K^{2/3}/(K^2+p_0)$ has the sign of $p_0-2K^2$, which is negative for $K\ge2$.
The comparison of $K=2$ with $K=1$ follows from
\[
 2^{2/3}(1+p_0)<\tfrac85(1+p_0)<4+p_0
\]
since $p_0<4$. Thus
\[
 \lim_{\mu\downarrow 0}\mu^{1/3}\sup_{t\ge 0}\bigl\|S(t)\big|_{\mathcal P\cap\{u=0\}}\bigr\|
 = \frac{e^{-1/3}}{\sqrt{1+p_0}},
\]
proving the planar magnetic identity and \eqref{eq:peaklower} when $d=\mu$.

To cover $d=\nu$ in \eqref{eq:peaklower}, fix $k=1$, $\ell=0$ (so the normal energy space is $H=H_0^1(-1,1)$
with its standard norm) and consider the conjugated velocity adjoint semigroup, whose generator is
$-\ii y-\nu A_v$. On $C_c^\infty(-1,1)$, $A_v$ coincides with $L_1=1-\partial_y^2$.
For any fixed $f\in C_c^\infty(-1,1)$, define the approximate orbit
\[
 Z(t,y)=e^{-\ii ty-\nu(t+t^3/3)}\bigl(f(y)-\ii\nu t^2 f'(y)\bigr),\qquad 0\le t\le T=\nu^{-1/3}.
\]
Here the correction $-\ii\nu t^2 f'$ is chosen specifically to cancel the secular $2\ii\nu t f'$
advection--diffusion commutator: factoring out the exponential phase, direct computation yields
\begin{align*}
 (\partial_t+\ii y+\nu L_1)Z
 &= e^{-\ii ty-\nu(t+t^3/3)}(\partial_t+2\ii\nu t\partial_y-\nu\partial_y^2)(f-\ii\nu t^2 f')\\
 &= e^{-\ii ty-\nu(t+t^3/3)}\bigl(-\nu f'' + 2\nu^2 t^3 f'' + \ii\nu^2 t^2 f'''\bigr).
\end{align*}
Differentiating the phase $e^{-\ii ty}$ multiplies the $H$-norm by $O(1+t)$, so the residual has $H$-norm at
most $C_f(1+t)(\nu+\nu^2 t^3+\nu^2 t^2)$, whose time integral over $[0,T]$ is
$O_f(\nu T^2+\nu^2 T^5)=O_f(\nu^{1/3})$. Meanwhile, the coarse $O(\nu^{-1/2})$ planar velocity resolvent bound
from the first part of Proposition~\ref{prop:plane} together with Lemma~\ref{lem:time} bounds the conjugated
adjoint semigroup by $C\nu^{-1/2}$ for all $t\ge 0$. By Duhamel's formula, the approximation error at $t=T$ is
$O_f(\nu^{-1/2}\cdot\nu^{1/3})=O_f(\nu^{-1/6})=o(T)$. Since $\|Z(T)\|_H/T\to e^{-1/3}\|f\|_2$ and
$\|Z(0)\|_H=\|f\|_H$, approximating the Dirichlet ground state $\cos(\pi y/2)$ in $H_0^1(-1,1)$ yields
\eqref{eq:peaklower} for $d=\nu$ as well (independently of any half-line spectral exclusion).
\end{proof}
\section{Oblique compactness and separated resonances}\label{sec:positive}

We now turn to the oblique spectral exclusion on the closed right half-plane for all modes $k\ell\ne 0$. This
section treats two complementary regimes of the scaled normal system \eqref{eq:posnormal}: first, when the
smaller scaled diffusivity stays bounded below ($m\ge m_*>0$), compactness reduces spectral exclusion to two
half-line injectivity problems (settled unconditionally in Section~\ref{sec:halfline}); second, when the
Alfv\'en separation $\Gamma m=B^2 m/n$ is sufficiently large, a direct four-stage rotated multiplier argument
establishes a uniform $O(m^{-1/3})$ bound on $0<m\le 1$ without invoking any half-line test.

\subsection[Half-line tests and the frequency sign]{The two half-line spectral tests and the frequency sign lemma}\label{sec:hl-tests}
Recall from Subsection~\ref{sec:tang} the scaled normal space $H_I=H_0^1(I)$, the diffusion operators
$A_v,A_h$, and the transport operators $T_h f=sf$, $T_v f=sf+2\mathcal G_{\mathrm D}f'$ ($T_v=T_h^*$).
When a normalized failing sequence at $m\ge m_*$ concentrates near a channel wall, the rescaled limit lives on
the half-line $(0,\infty)$. To express the limiting fourth-order diffusion forms as standard second-order
operators on $L^2(0,\infty)$, we introduce the unitary map
\[
 Jf = f+f'\qquad \text{for } f\in H_0^1(0,\infty),
\]
whose inverse is the bounded convolution operator $(Kg)(s)=\int_0^s e^{t-s}g(t)\,\dd t$ on $L^2(0,\infty)$.
Indeed, for $f\in H_0^1(0,\infty)$ the cross term $2\sR\int_0^\infty f'\bar f\,\dd s=[|f|^2]_0^\infty$
vanishes, so $\|Jf\|_2=\|f\|_{H^1}$, while $(Kg)(0)=0$, $(Kg)'=g-Kg$, and
$\|K\|_{L^2\to L^2}\le \|e^{-s}\mathbf 1_{s>0}\|_{L^1}=1$. Since $J(sf)=s(f+f')+f=(s+K)Jf$, we obtain
$J T_h J^{-1}=S_h$ and by unitarity $J T_v J^{-1}=S_h^*=S_v$, where
\[
 S_v=s+K^*,\qquad S_h=s+K.
\]
For $f$ in either form domain $\mathcal V_v=H_0^2(0,\infty)$ or
$\mathcal V_h=H^2(0,\infty)\cap H_0^1(0,\infty)$, setting $Y=Jf$ gives $Lf=(1-\partial_s^2)f=Y-Y'$, so
\[
 \|Lf\|_2^2=\|Y-Y'\|_2^2=\|Y\|_2^2+\|Y'\|_2^2+|Y(0)|^2.
\]
On $\mathcal V_v$, the clamped condition $f(0)=f'(0)=0$ translates to $Y(0)=0$ (form domain
$H_0^1(0,\infty)$), whereas on $\mathcal V_h$, the free trace $Y(0)=f'(0)$ leaves form domain $H^1(0,\infty)$
and yields the natural Robin condition $Y'(0)=Y(0)$ upon integration by parts.
Thus $JA_jJ^{-1}=D_j$, where $D_v$ and $D_h$ denote the realizations of $1-\partial_s^2$ on $L^2(0,\infty)$
with $H^2(0,\infty)$ domains subject to $U(0)=0$ and $W'(0)=W(0)$, respectively.

This transformation identifies the two half-line injectivity problems governing wall limits at $m\ge m_*$.
In both problems, the domain of $S_j$ requires $sY\in L^2(0,\infty)$, every term belongs to $L^2(0,\infty)$,
and the spectral parameter satisfies $\sR\lambda_0\ge 0$.

\begin{problem}[Two finite diffusivities]\label{hyp:first}
For real $b\ge 1$ and $\alpha_v,\alpha_h>0$, determine whether the coupled half-line system
\begin{equation}\label{eq:finitewall}
\begin{aligned}
 (\lambda_0+\ii S_v+\alpha_v D_v)U-\ii b W &= 0,\\
 (\lambda_0+\ii S_h+\alpha_h D_h)W-\ii b U &= 0
\end{aligned}
\end{equation}
admits a nonzero solution. (In the channel compactness limit, the relevant couplings $b$ are positive
integers.)
\end{problem}

\begin{problem}[One fast component]\label{hyp:second}
For $\{w,q\}=\{v,h\}$, $\alpha>0$, and $\gamma\ge 0$, determine whether
\begin{equation}\label{eq:fastwall}
 (\lambda_0+\ii S_w+\alpha D_w+\gamma D_q^{-1})Y=0
\end{equation}
admits a nonzero solution, where $w$ denotes the surviving component.
\end{problem}

Both problems are resolved in Section~\ref{sec:halfline}, where Propositions~\ref{pos:weakv}
and~\ref{prop:magnetic} prove injectivity across all parameters.
First, we verify that weak half-line limits obtained against compactly supported form tests automatically lie
in the strong domains above. If $\phi\in C_c^\infty([0,\infty))$ (with $\phi(0)=0$ for $j=v$), then $f=K\phi$
has a pure exponential tail $f(s)=c_\phi e^{-s}$ outside $\operatorname{supp}\phi$.
Multiplying $f$ by a smooth cutoff $\chi_R(s)=\chi(s/R)$ ($\chi=1$ on $[0,1]$, $0$ on $[2,\infty)$) yields a
compactly supported form test with $J(\chi_R f)=\chi_R\phi+\chi_R' f$, whose error $\chi_R' f$ is $O(e^{-R})$
even after multiplication by $s$. Sending $R\to\infty$ shows that each transformed component satisfies
$(\alpha L+\ii s)Y=F_{\mathrm{rhs}}$ weakly against all compactly supported test functions in $H_0^1$ (for
$v$) or $H^1$ (for $h$), with $F_{\mathrm{rhs}}\in L^2(0,\infty)$ and $\alpha>0$.
For $g_N(s)=s/(1+s/N)$ (so $0\le g_N'\le 1$ and $g_N^2\le s g_N$) and a nonnegative cutoff
$\chi_{R_{\mathrm{cut}}}$ equal to $1$ on $[0,R_{\mathrm{cut}}]$ and $0$ past $2R_{\mathrm{cut}}$, testing
against $\ii\chi_{R_{\mathrm{cut}}}g_N Y$ and taking real parts annihilates the boundary and leading
derivative terms and leaves
\[
 \int_0^\infty \chi_{R_{\mathrm{cut}}} g_N^2 |Y|^2\,\dd s
 \le \|F_{\mathrm{rhs}}\|_2\|g_N Y\|_2 + \alpha\|Y'\|_2\|Y\|_2 + C\alpha\frac{N}{R_{\mathrm{cut}}}\|Y'\|_2\|Y\|_2.
\]
Sending $R_{\mathrm{cut}}\to\infty$ at fixed $N$ and then $N\to\infty$ yields $sY\in L^2(0,\infty)$.
The equation then gives $Y\in H^2(0,\infty)$, and integration by parts recovers the boundary condition
$U(0)=0$ or $W'(0)=W(0)$.

As a first general restriction on both half-line problems, any nontrivial kernel must have strictly negative
imaginary spectral part.

\begin{lemma}\label{pos:sign}
Every nonzero solution of Problem~\ref{hyp:first} or Problem~\ref{hyp:second} satisfies $t>0$, where
$\lambda_0=\sigma-\ii t$ with $\sigma\ge 0$.
\end{lemma}
\begin{proof}
For \eqref{eq:fastwall}, note that for any $Y\in L^2(0,\infty)$ setting $u=KY$ gives $u(0)=0$ and $Y=u+u'$,
whence $\sR(KY,Y)=\|u\|^2+\sR(u,u')=\|KY\|^2$ and likewise $\sR(K^*Y,Y)=\|KY\|^2$.
Taking the imaginary part of the inner product of \eqref{eq:fastwall} with $Y$ and using self-adjointness of
$D_q^{-1}$ yields
\[
 t\|Y\|^2 = \int_0^\infty s|Y(s)|^2\,\dd s + \|KY\|^2 > 0.
\]

For \eqref{eq:finitewall}, write $B=b\ge 1$, $L=1-\partial_x^2$, denote the solution by $(V,W)$ on
$x\in(0,\infty)$, and assume for contradiction that $t\le 0$. Put $\xi_t(x)=x-t\ge 0$, $u_v=KV$, and $u_h=KW$.
The key idea is to construct a velocity multiplier $Y$ satisfying $\xi_t Y+KY=V$, so that
$((\xi_t+K^*)V,Y)=\|V\|^2$ is purely real and annihilates the entire velocity transport term upon taking real
parts. Explicitly, define
\[
 \eta_v=\frac{u_v}{\xi_t},\qquad Y=\eta_v'+\eta_v,\qquad \varphi=\frac{u_h}{\xi_t}.
\]
Because $V,W\in H^2(0,\infty)$ with $V(0)=0$ and $W'(0)=W(0)$, we have $u_v,u_h\in H^3(0,\infty)$ with
$u_v(0)=u_v'(0)=u_h(0)=0$, while $L u_h=(1-\partial_x)W=W-W'\in H^1(0,\infty)$ satisfies $(Lu_h)(0)=0$.
Even when $t=0$, the identity $u(x)/x=\int_0^1 u'(\theta x)\,\dd\theta$ for $u(0)=0$ and Minkowski's integral
inequality yield $\|\partial_x^j(u(x)/x)\|_2\le \frac{2}{2j+1}\|u^{(j+1)}\|_2$ for $j=0,1,2$, so
$\eta_v,\varphi\in H^2(0,\infty)$ with $\eta_v(0)=0$ (while $Y(0)=\eta_v'(0)$ and $\varphi(0)=u_h'(0)$ may be
nonzero at $t=0$). Moreover, Hardy's inequality gives $\int_0^\infty |L u_h|^2/\xi_t\,\dd x<\infty$ because
$(L u_h)(0)=0$.

From $u_v=\xi_t\eta_v$ we obtain $V=u_v+u_v'=\xi_t Y+\eta_v$, $K Y=\eta_v$, and $V'=\xi_t Y'+2Y-\eta_v$.
Consequently,
\begin{align*}
 \bigl((\xi_t+K^*)V,Y\bigr)&=(V,\xi_t Y+KY)=\|V\|^2,\\
 \sR(V,Y)&=\int_0^\infty \xi_t|Y|^2\,\dd x+\|\eta_v\|^2.
\end{align*}
Integrating $\sR(LV,Y)=\sR(V,Y)+\sR(V',Y')+\sR(V'(0)\overline{Y(0)})$ by parts and substituting
$V'=\xi_t Y'+2Y-\eta_v$, note that $2\sR(Y,Y')=-|Y(0)|^2$ and
$-\sR(\eta_v,Y')=\sR(\eta_v',Y)=\sR(Y-\eta_v,Y)=\|Y\|^2-\|\eta_v\|^2$ (canceling $+\|\eta_v\|^2$ from
$\sR(V,Y)$). When $t<0$ we have $Y(0)=0$, whereas when $t=0$ we have $V'(0)=2Y(0)$ and thus
$\sR(V'(0)\overline{Y(0)})-|Y(0)|^2=|Y(0)|^2$. In either case,
\[
 \sR(LV,Y)=\int_0^\infty \xi_t(|Y'|^2+|Y|^2)\,\dd x + \|Y\|^2 + |Y(0)|^2.
\]
For the magnetic equation $(\sigma+\ii(\xi_t+K))W+\alpha_h LW=\ii B V$, observe that $K((\xi_t+K)W)=\xi_t u_h$
(since $J(\xi_t u_h)=(\xi_t+K)W$) and $K(LW)=Lu_h$ (since $(Lu_h)(0)=0$ and $J(Lu_h)=LW$).
Applying $K$ therefore produces
\[
 (\sigma+\ii\xi_t)u_h+\alpha_h Lu_h=\ii B u_v=\ii B\xi_t\eta_v.
\]
Integrating by parts with $u_h(0)=\eta_v(0)=0$ gives $(W,Y)=(u_h+u_h',\eta_v+\eta_v')=(Lu_h,\eta_v)$.
Substituting $\ii B\eta_v=(\sigma+\ii\xi_t)\varphi+\alpha_h(Lu_h)/\xi_t$ and noting
$\sR(Lu_h,\ii\xi_t\varphi)=\sR(Lu_h,\ii u_h)=0$, we find
\begin{align*}
 B\sI(W,Y)&=\sR(Lu_h,\ii B\eta_v)=\alpha_h\int_0^\infty\frac{|Lu_h|^2}{\xi_t}\,\dd x+\sigma\sR(Lu_h,\varphi),\\
 \sR(Lu_h,\varphi)&=\int_0^\infty \xi_t(|\varphi'|^2+|\varphi|^2)\,\dd x+\frac{1}{2}|\varphi(0)|^2,
\end{align*}
where the second line uses $u_h'=\xi_t\varphi'+\varphi$, $\sR(\varphi,\varphi')=-|\varphi(0)|^2/2$, and
$u_h'(0)=\varphi(0)$ at $t=0$ (and $\varphi(0)=0$ for $t<0$).
Finally, pairing the velocity equation in \eqref{eq:finitewall} with $Y$ and taking real parts yields
\[
 0=\alpha_v\sR(LV,Y)+\sigma\sR(V,Y)+B\sI(W,Y)\ge \alpha_v\|Y\|^2,
\]
forcing $Y=0$ and hence $V=W=0$. (All integrations above are justified by inserting a smooth tail cutoff at
infinity and using $\xi_t Y=V-\eta_v$, $\xi_t Y'=V'-2Y+\eta_v$, and $\xi_t\varphi=u_h$.)
\end{proof}

\subsection[Compactness at positive scaled diffusion]{Conditional normal compactness at positive scaled diffusion}
We now establish the conditional compactness reduction for $m\ge m_*>0$.
The proof hinges on a dichotomy in $B/\sqrt{n}=\sqrt{\Gamma}$: when $B/\sqrt{n}\to\infty$, the two Alfv\'en
critical layers $s=\pm B$ decouple faster than diffusion can link them, causing the shear production to
vanish; when $B/\sqrt{n}$ stays bounded, a signed multiplier traps the $H^1$ mass around $s=0$, forcing
compactness up to a wall or whole-line limit.

\begin{proposition}\label{prop:positive}
Fix $m_*>0$ and a family of oblique modes and diffusivities with $m\ge m_*$.
Consider every sequence in this family with $M\to 0$ along which $m$ and $\Gamma$ remain bounded, and take all
subsequential limits (including endpoints):
\begin{enumerate}
 \item If $n$ remains bounded, assume injectivity of \eqref{eq:finitewall} with $b=\lim B$ and
$\alpha_j=\lim\kappa_j$ on $\sR\lambda_0\ge 0$.
 \item If $n\to\infty$, assume injectivity of \eqref{eq:fastwall} with $\alpha=\lim m$, $\gamma=\lim\Gamma$,
and surviving component $w$ on $\sR\lambda_0\ge 0$.
\end{enumerate}
Then there exist constants $c,C,M_0>0$ depending only on the family such that for all $M\le M_0$, system
\eqref{eq:posnormal} is invertible and
\[
 \|X\|_{H_I\oplus H_I}\le \frac{C}{m+m^{1/3}}\|F\|_{H_I\oplus H_I}
 \qquad\text{whenever}\quad \sigma\ge -c(m+m^{1/3}).
\]
In physical variables, the normal resolvent norm is bounded by $C/r_{k\ell}$ on $\sR\lambda\ge -c r_{k\ell}$.
\end{proposition}
\begin{proof}
On a finite interval $I$, the form domains $\mathcal V_v,\mathcal V_h$ embed compactly into $H_I$, while all
non-diffusive terms in \eqref{eq:posnormal} are bounded on $H_I\oplus H_I$; hence \eqref{eq:posnormal} is
Fredholm of index zero. If the proposition fails, there exists a sequence with $M\to 0$,
$\|X\|_{H_I\oplus H_I}=1$, $\sigma\ge -o(m+m^{1/3})$, and $\|F\|_{H_I\oplus H_I}=o(m+m^{1/3})$.

For the real part of the shear transport term on $H_I\oplus H_I$, note that
$(T_h X_h,X_h)_{H_I}=\int_I s\,e(X_h)+\int_I X_h\overline{X_h'}$ while $T_v=T_h^*$ gives
$(T_v X_v,X_v)_{H_I}=\overline{(T_h X_v,X_v)_{H_I}}$. Thus
\[
 \sR\bigl(\ii(T_v X_v,X_v)_{H_I}+\ii(T_h X_h,X_h)_{H_I}\bigr)
 =\sR\left(\ii\int_I\bigl(X_h\overline{X_h'}-X_v\overline{X_v'}\bigr)\,\dd s\right),
\]
whose modulus is at most $\frac{1}{2}\|X\|_{H_I\oplus H_I}^2\le 1$.
Testing \eqref{eq:posnormal} against $X$ and taking real parts therefore yields
\[
 \sigma+\sum_{j=v,h}\kappa_j\|LX_j\|_2^2 \le 1+\|F\|_{H_I\oplus H_I}.
\]
Because $\sum_j\kappa_j\|LX_j\|_2^2\ge m\|X\|_{H_I\oplus H_I}^2=m$, both $m$ and $\sigma$ remain bounded.
Extracting a subsequence, we obtain $m\to m_0\ge m_*$, $\sigma\to\sigma_0\ge 0$, $F\to 0$, and $a\to\infty$
(since $m\le Ma^3$ and $M\to 0$). Labeling the component with diffusivity $n$ by $q$ and the other by $w$, we
have
\begin{equation}\label{eq:posbounds}
 \|X_w\|_{H^2(I)}+\sqrt{n}\,\|X_q\|_{H^2(I)}\le C.
\end{equation}

\emph{Case 1: Alfv\'en separation ($B/\sqrt{n}\to\infty$).}
In this regime $B\to\infty$. Introduce the rotated pair and shifted coordinates
\[
 f_\pm=\frac{X_v\pm X_h}{\sqrt{2}},\qquad s_\pm=s\mp B,\qquad \psi_B(u)=\frac{u}{B^2+u^2}.
\]
Fix $\eps\in(0,1/2)$ and choose a smooth concave cutoff $0\le\theta\le 1$ on $I$ ($\theta''\le 0$) vanishing
at $\partial I$ and equal to $1$ outside wall strips of width $\eps$, with $|\theta^{(j)}|\le C_\eps$ for
$j=1,2$. Because both $\theta$ and $f_\pm$ vanish at $\partial I$, the products
$\phi_\pm=\theta\psi_B(s_\pm)f_\pm$ satisfy $\phi_\pm=\phi_\pm'=0$ on $\partial I$, so their inverse
orthogonal transform $\Phi$ belongs to $\mathcal V_v\oplus\mathcal V_h$.
Using $|\psi_B|+|u\psi_B'|+|\psi_B''|\le C/B$ and \eqref{eq:posbounds}, we have $\|\Phi\|_{H^2}\le C_\eps/B$.
Testing \eqref{eq:posnormal} against $\Phi$ and taking imaginary parts, the diffusion terms cost at most
$C_\eps\sqrt{n}/B$ by \eqref{eq:posbounds}, while the bounded terms (including $T_v-T_h$) cost
$O_\eps(B^{-1})$. For each component $f=f_\pm$ with $u=s_\pm$, expanding $(uf,\theta\psi_B(u)f)_{H_I}$ yields
\[
 \sR(uf,\theta\psi_B(u)f)_{H_I}
 =\int_I \theta u\psi_B(u)e(f)\,\dd s
  +\sR\int_I u\psi_B(u)\theta' f'\bar f\,\dd s
  +O_\eps(B^{-1}).
\]
Integrating the second term by parts yields
\[
 -\frac{1}{2}\int_I\bigl(u\psi_B(u)\theta''+(u\psi_B(u))'\theta'\bigr)|f|^2\,\dd s \ge -C_\eps/B,
\]
since $\theta''\le 0$ and $u\psi_B(u)\ge 0$. Because $u\psi_B(u)\ge 1/2$ on $|u|\ge B$ and
$\|e(f_\pm)\|_\infty\le C$ on the wall strips by \eqref{eq:posbounds}, we obtain
\[
 \sum_\pm \int_{|s_\pm|\ge B} e(f_\pm)\,\dd s \le C\eps + C_\eps\frac{1+\sqrt{n}}{B}.
\]
Sending the sequence index to infinity before letting $\eps\downarrow 0$ concentrates $f_+$ in $|s-B|<B$ and
$f_-$ in $|s+B|<B$, which are disjoint. Substituting $X_v=(f_++f_-)/\sqrt{2}$ and $X_h=(f_+-f_-)/\sqrt{2}$
into the real shear production identity above cancels both diagonal terms:
\[
 X_h\overline{X_h'}-X_v\overline{X_v'} = -\bigl(f_+\overline{f_-'}+f_-\overline{f_+'}\bigr),
\]
so the total shear contribution is bounded by $C\int_I\sqrt{e(f_+)e(f_-)}\,\dd s=o(1)$, contradicting
$\sigma+\sum_j\kappa_j\|LX_j\|_2^2\ge m_*+o(1)$.

\emph{Case 2: Tightness and passage to the limit (bounded $B/\sqrt{n}$).}
Extract a subsequence with $B/\sqrt{n}\to\beta_0<\infty$. Let $\chi\in C^\infty(\RR)$ be real and equal to
$\operatorname{sgn}(s)$ for $|s|\ge 1$. Since $X_j$ vanishes at $\partial I$ (and $X_v'$ also vanishes at
$\partial I$), $\chi X_j\in\mathcal V_j$ is admissible. Testing each equation of \eqref{eq:posnormal} against
$\chi X_j$ and taking imaginary parts, the transport term gives $\int_I s\chi e(X_j)$ up to an $O(1)$ error,
diffusion is controlled via $L(\chi f)=\chi Lf-2\chi'f'-\chi''f$ and \eqref{eq:posbounds}, and the coupling
costs at most $CB\|X_w\|_{H_I}\|X_q\|_{H_I}\le C(B/\sqrt{n})\le C$. Thus
\begin{equation}\label{eq:postight}
 \int_I |s|\sum_{j=v,h} e(X_j)\,\dd s\le C.
\end{equation}

Because $|I|=2a\to\infty$ and \eqref{eq:postight} prevents the intervals from escaping to infinity, passing to
a subsequence produces either the whole line $\RR$ or a half-line (aligning any finite endpoint by
translation). Local $H^2\hookrightarrow H^1$ compactness (up to an aligned wall) combined with
\eqref{eq:postight} gives strong $H^1$ convergence after zero extension to a nonzero unit limit, while local
weak $H^2$ convergence preserves the clamped velocity trace and global form bounds pass by lower
semicontinuity. At a left wall converging to $s_0$, the inward coordinate $\tilde s=s-s_0$ produces
$\lambda_0=\sigma_0+\ii s_0$. At a right wall converging to $s_0$, reflecting by $\tilde s=s_0-s$, taking
complex conjugates, and reversing the magnetic sign ($X_h\mapsto -\bar X_h$) gives
$\lambda_0=\sigma_0-\ii s_0$ while preserving $T_v$ (since
$\overline{\ii((s_0-\tilde s)X_v-2\mathcal G_{\mathrm D}\partial_{\tilde s}X_v)}=-\ii s_0\bar X_v+\ii(\tilde s\bar X_v+2\mathcal G_{\mathrm D}\partial_{\tilde s}\bar X_v)$).
On the whole line take $\lambda_0=\sigma_0$. Passage to the limit in \eqref{eq:posnormal} uses compactly
supported form tests on the limiting domain, with the nonlocal term passing cleanly via
$(\mathcal G_{\mathrm D}f',g)_{H_I}=(f',g)_{L^2}$.

If $n$ stays bounded, then $B$ is bounded and $|\ell|$ is a fixed positive integer after extraction; as
$a\to\infty$, $V_*=a/|k|\to 1$ and $B\to b=|\ell|\in\mathbb N$.
On a half-line, the domain regularity argument of Subsection~\ref{sec:hl-tests} yields a nonzero solution of
\eqref{eq:finitewall}, contradicting hypothesis~(1). If $n\to\infty$, then $X_q\to 0$ in $H_I$ while
$Z=\sqrt{n}\,X_q$ stays bounded in its form domain; dividing the $q$-equation by $\sqrt{n}$ and passing to a
local weak limit $Z_0$ gives $A_q Z_0=\ii\beta_0 X_{w,0}$ (extending from compactly supported form tests to
the full form domain by cutoff approximation). Substituting into the $w$-equation yields
\[
 (\lambda_0+\ii T_w+m_0 A_w+\beta_0^2 A_q^{-1})X_{w,0}=0
\]
(the plus sign arising from $(-\ii)(\ii)=1$). On a half-line, this contradicts hypothesis~(2) with
$\gamma=\beta_0^2$.

Finally, suppose the limiting interval is the whole line $\RR$.
Using the Fourier convention $\widehat{\partial_s f}=\ii\xi\widehat f$ (so
$\widehat{sf}=\ii\partial_\xi\widehat f$) and setting $l(\xi)=1+\xi^2$, both diffusion operators act as $L$ on
$\RR$, and cancelling the common factor $l(\xi)$ from the $H_I$ inner product in tempered distributions
transforms $\ii T_h$ to $-\partial_\xi$ and $\ii T_v$ to $-\partial_\xi-2\xi/l$.
Setting $Y_j=\sqrt{l}\,\widehat X_{j,0}$ (so $-\partial_\xi(l^{-1/2}Y_j)=l^{-1/2}(-Y_j'+(\xi/l)Y_j)$) yields
the first-order system
\[
 Y_j'=\left(\sigma_0+\kappa_{j,0}l+\varsigma_j\frac{\xi}{l}\right)Y_j
 +\begin{cases}
  -\ii b Y_{j'}, & n\ \text{bounded},\\
  (\beta_0^2/l)Y_j, & n\to\infty,\ j=w,
 \end{cases}
\]
with $\kappa_{j,0}=\lim\kappa_j$, $\varsigma_v=-1$, and $\varsigma_h=1$.
In the coupled case, the off-diagonal coupling contributes zero to $\frac{\dd}{\dd\xi}\sum_j |Y_j|^2$.
Hence for all sufficiently large positive $\xi$, $(\sum_j|Y_j|^2)'\ge m_* l(\xi)\sum_j|Y_j|^2$ (since
$2(m_* l-\xi/l)\ge m_* l$). Square integrability of $Y_j$ forces $Y_j\equiv 0$ on a positive half-line, and
ODE uniqueness forces $Y_j\equiv 0$ identically, contradicting unit norm.
\end{proof}

\subsection{Uniform normal estimate for separated resonances}
When the Alfv\'en frequency separation satisfies $\Gamma m\ge C_0$ with $0<m\le 1$, we establish a uniform
$O(m^{-1/3})$ bound directly without any half-line hypothesis.
In this subsection we write $\|\cdot\|_1$ for the $H_I=H_0^1(I)$ norm and $\|\cdot\|$ for the $L^2(I)$ norm.

The proof proceeds in four phases in the rotated basis $f_\pm=(v\pm h)/\sqrt{2}$, where the two critical
layers $u_\pm=s\mp B$ lie distance $2B$ apart and diagonal shear production vanishes: (i)~a signed concave
wall cutoff drives the far-field weighted mass $W_0/B$ below $o(N_1+\mathcal E_0)$; (ii)~transferring
regularity to the smoother field $\tilde f$ at scale $H_*$ yields $\mathcal E_0 H_*=o(1+N_1 H_*)$;
(iii)~solving the singular weighted ODE $-(uU')'+uU=q$ drives $N_1 H_*\to 0$ and $H_*\to\infty$; and
(iv)~three complementary multipliers (outer $1\le|u|\le B/2$, a dual-Hardy primitive near a zero of $u$, and a
signed cutoff when $u$ has fixed sign) eliminate the remaining derivative mass.

\begin{proposition}[Separated frequencies]\label{prop:sep}
There exist absolute constants $C_0,C>0$ such that whenever $\Gamma m\ge C_0$, $0<m\le 1$, and $\sigma\ge 0$,
the normalized normal system \eqref{eq:posnormal} has inverse norm at most $C m^{-1/3}$ on $H_I\oplus H_I$.
\end{proposition}
\begin{proof}
Set $R_1=n/m\ge 1$, so $\Gamma m=B^2/R_1$. If the assertion fails, Fredholm index zero yields a sequence with
\[
 \frac{B}{\sqrt{R_1}}\longrightarrow\infty,\qquad \|X\|_1=1,\qquad J=\|F\|_1=o(m^{1/3}).
\]
In particular $B\to\infty$. Put $f_\pm=(v\pm h)/\sqrt{2}$ and $u_\pm=s\mp B$.
Let $f$ denote either rotated component, $g$ the complementary component, and $u=u_f$ its shifted coordinate.
For any single-component test $\phi\in H_0^2(I)$ (so $\phi=\phi'=0$ at both walls), its inverse rotation
$\Phi$ lies in $\mathcal V_v\oplus\mathcal V_h$. Integrating by parts using $v,h,\phi\in H_0^1(I)$ gives
$(T_h h,\phi)_1=\int s(h'\overline{\phi'}+h\bar\phi)-\int h'\bar\phi$ and
$(T_v v,\phi)_1=\int s(v'\overline{\phi'}+v\bar\phi)+\int v'\bar\phi$; taking the $\pm$ combinations cancels
the diagonal lower-order shear term identically and yields the rotated weak equation
\begin{equation}\label{eq:sepweak}
 \sigma(f,\phi)_1+\mathfrak d(X,\Phi)
 +\ii\int_I u(f'\overline{\phi'}+f\bar\phi)\,\dd s+\ii\int_I g'\bar\phi\,\dd s
 =(F,\Phi)_1,
\end{equation}
where $\mathfrak d(X,\Phi)=\sum_{j=v,h}\kappa_j(LX_j,L\Phi_j)$. Define
\[
 N_1=\|X\|^2,\qquad E_2^2=\sum_f\|Lf\|^2,\qquad \mathcal E_0=\mathfrak d(X,X)+\sigma+J.
\]
From $1=\|X\|_1^2=\sum_f(f,Lf)\le \sqrt{N_1}\,E_2$ and the real part of the original system tested against
$X$, we have $E_2^{-2}\le N_1\le 1$ and $m E_2^2\le\mathcal E_0\le 2J+C$.

\emph{Phase 1: Mass far from the two resonances.}
Fix $\eps\in(0,1/8)$ and set $\rho=\eps/E_2$. Letting $r_{\mathrm w}(s)=\operatorname{dist}(s,\partial I)$,
define the concave wall cutoff $\theta_h(s)=1-(1-r_{\mathrm w}(s)/h)_+^3$ and put $\theta=\theta_\rho$, noting
$|\theta'|\le 3/\rho$ and $-\theta''\ge 2|\theta'|/\rho$. Choose a smooth even cutoff $0\le\psi\le 1$
vanishing on $|u|\le 1/2$, equal to $1$ on $|u|\ge 1$, and satisfying $|\psi'|^2\le C\psi$.
Define the weighted far mass
\[
 W_0=\sum_f\int_I |u|\psi(u)\left(\theta e(f)+\frac{|\theta'|}{\rho}|f|^2\right)\,\dd s.
\]
We claim that
\begin{equation}\label{eq:sepW}
 \mathcal E_0\lesssim J+\sqrt{N_1 W_0/B},\qquad
 W_0\lesssim_\eps N_1+\sqrt{R_1}\,\mathcal E_0+\sqrt{N_1 W_0/B}.
\end{equation}
First observe that $\theta(r_{\mathrm w})\ge r_{\mathrm w}/\rho$ on $r_{\mathrm w}\le\rho$; by Hardy's
inequality at each wall and $E_2^{-2}\le N_1$,
\[
 \int_I\frac{|f|^2}{\theta}\,\dd s
 \le N_1+\rho\int_{r_{\mathrm w}\le\rho}\frac{|f|^2}{r_{\mathrm w}}\,\dd s
 \le N_1+4\rho^2\|f'\|^2\lesssim N_1.
\]
For the first bound in \eqref{eq:sepW}, take the real part of \eqref{eq:posnormal} tested against $X$, so
$\mathcal E_0\lesssim J+|\int g'\bar f|$. Insert a smooth partition $\zeta_1+\zeta_2=1$ with
$\operatorname{supp}\zeta_1\subset\{|u_g|\ge B/2\}$, $\operatorname{supp}\zeta_2\subset\{|u_g|\le B\}$, and
$|\zeta_2'|\lesssim B^{-1}$. On $\operatorname{supp}\zeta_1$ we have $\psi(u_g)=1$, so
$|\int\zeta_1 g'\bar f|\le (\int_{|u_g|\ge B/2}\theta|g'|^2)^{1/2}(\int|f|^2/\theta)^{1/2}\lesssim\sqrt{N_1 W_0/B}$.
On $\operatorname{supp}\zeta_2$ we have $|u_f|\ge B$, and integrating by parts gives
$\int\zeta_2 g'\bar f=-\int\zeta_2 g\overline{f'}-\int\zeta_2' g\bar f$: the first integral is again
$O(\sqrt{N_1 W_0/B})$, while $\operatorname{supp}\zeta_2'\subset\{B/2\le|u_g|\le B\}$ yields
$|\int\zeta_2' g\bar f|\lesssim B^{-1}\sqrt{N_1 W_0/B}\le\sqrt{N_1 W_0/B}$.

For the second bound in \eqref{eq:sepW}, take imaginary parts in \eqref{eq:sepweak} with the clamped test
$\phi=\theta\chi(u)f$, where $\chi(u)=\operatorname{sgn}(u)\psi(u)$.
By wall Poincar\'e and $\|f'\|_\infty^2\lesssim E_2$, we have $\|\phi\|_1\lesssim 1$ and
$\|L\phi\|\lesssim_\eps E_2$, so forcing and $\sigma$ cost $O(\mathcal E_0)$ (admissible since $R_1\ge 1$) and
diffusion costs $C_\eps\sqrt{n\mathcal E_0}\,E_2\le C_\eps\sqrt{R_1}\,\mathcal E_0$.
Integrating $\sR\int u\theta'\chi f'\bar f$ by parts gives
\[
 -\frac{1}{2}\int_I\bigl(u\chi\theta''+(\chi+u\chi')\theta'\bigr)|f|^2\,\dd s.
\]
Since $-\theta''\ge 2|\theta'|/\rho$ and $u\chi=|u|\psi\ge 0$, the first term controls the wall part of $W_0$.
The $\chi\theta'$ term is absorbed because $|u|\ge 1/2$ on $\operatorname{supp}\chi$ and $\rho\le\eps<1/8$.
On $\operatorname{supp}\chi'\subset\{1/2\le|u|\le 1\}$, using $|\chi'|^2\le C\psi$ and $\rho|\theta'|\le 3$,
Young's inequality bounds both $\int u\chi'\theta'|f|^2$ and $\int u\theta\chi' f'\bar f$ by a small fraction
of $W_0$ plus $CN_1$. Splitting $\int g'\bar\phi$ by the same partition $\zeta_1+\zeta_2$ handles the $f'$ and
$\zeta_2'$ terms as before, while when the derivative hits $\theta$ on $|u|\ge B$ we use $\rho|\theta'|\le 3$
to bound
$|\int\zeta_2 g\theta'\bar f|\le (\int_{|u|\ge B}(|\theta'|/\rho)|f|^2)^{1/2}(3N_1)^{1/2}\lesssim\sqrt{N_1 W_0/B}$.
This proves \eqref{eq:sepW}.

Applying Young's inequality to \eqref{eq:sepW} gives $W_0\lesssim_\eps N_1+\sqrt{R_1}\,J+(R_1/B)N_1$.
Dividing by $B$ and using $B/\sqrt{R_1}\to\infty$ yields, for each fixed $\eps$,
\[
 \frac{W_0}{B}=o(N_1+\mathcal E_0),\qquad \mathcal E_0\le C J+o(N_1).
\]
In particular, $\mathcal E_0\to 0$ and $m\le m E_2^2\le\mathcal E_0\to 0$.
On $|u|\ge B/2$, the $H^1$ mass of $f$ is at most $C W_0/B+C\eps$ (since $\|e(f)\|_\infty\lesssim E_2$ bounds
the wall strips of width $\rho=\eps/E_2$). Letting the sequence index tend to infinity before sending
$\eps\downarrow 0$ shows that each $f_\pm$ loses all $H^1$ mass on $|u_\pm|\ge B/2$; consequently
$(f_+,f_-)_1\to 0$ and both original fields satisfy $\|v\|_1^2,\|h\|_1^2\to 1/2$.

\emph{Phase 2: The scale of the more diffusive field.}
Put $H_*=\min(E_2,\sqrt{\mathcal E_0/n})$. Because the more diffusive original field has $H^1$ norm tending to
$1/\sqrt{2}$ and $E_2\ge 1$, we have $H_*\ge c>0$ and $\sqrt{n\mathcal E_0}\le\mathcal E_0/H_*$.
For each rotated component $f$, define $\tilde f=f$ if $H_*=E_2$, and otherwise choose $\tilde f=f\pm g$
proportional to the more diffusive original field. Since $g$ has $o(1)$ $H^1$-mass on $|u|\le B$, we have
\begin{equation}\label{eq:sepp}
 \|\tilde f\|_{H^2}\lesssim H_*,\qquad \|\tilde f\|\lesssim\sqrt{N_1},\qquad
 \|\tilde f-f\|_{H^1(|u|\le B)}=o(1),\qquad \tilde f|_{\partial I}=0.
\end{equation}
In particular, on any subinterval of length $w$, the total $H^1$ mass of $X$ is at most $C w H_*+o(1)$.
Moreover, $\mathcal E_0 H_*=o(1+N_1 H_*)$: if $J=o(N_1)$ then $\mathcal E_0=o(N_1)$ by \eqref{eq:sepW},
whereas along any subsequence with $N_1=O(J)$ we have $\mathcal E_0\lesssim J$ and
$H_*\le E_2\le\sqrt{\mathcal E_0/m}$, giving
$\mathcal E_0 H_*\lesssim J^{3/2}/\sqrt{m}=(J/m^{1/3})^{3/2}=o(1)$.

\emph{Phase 3: Excluding a large $L^2$ norm ($N_1 H_*\to 0$).}
Suppose for contradiction that $N_1 H_*\ge c_*>0$ along a subsequence.
Then $\mathcal E_0=o(N_1)$, $W_0/B=o(N_1)$, and $\sqrt{n\mathcal E_0}\le \mathcal E_0/H_*=o(N_1^2)$.
Fix a small $\eta_1>0$, set $t_*=\eta_1 N_1$, and choose $\eps\le\eta_1 c_*$ so that $\rho\le\eps/H_*\le t_*$.
Given any $q\in L^2(I)$ with $\|q\|=1$, solve the singular weighted ODE
\[
 -(u U')'+uU=q
\]
separately on each subinterval of $I$ where $u$ has fixed sign, imposing $U=0$ at nondegenerate physical
endpoints and finite weighted energy $\int|u|e(U)<\infty$ at $u=0$ (allowing independent one-sided values).
Integrating $(u|U|^2)'=|U|^2+2u\sR(U'\bar U)$ on each piece (first for smooth approximations in the weighted
completion) gives $\|U\|^2\le \int|u|e(U)$, so the variational equation yields $\int|u|e(U)\le 1$ and
$\|U\|\le 1$. We claim the uniform bounds
\[
 \|uU\|+\|uU'\|+\|uU'\|_\infty+\|U\|_\infty\le C.
\]
Testing against $uU$ and noting $|\int uU'\bar U|\le 1/2$ gives $\|uU\|+\|uU'\|\le C$.
The flux $P=uU'$ obeys $P'=uU-q\in L^2$, with $\|P'\|_2\le C$.
Whenever a piece meets $u=0$, continuity of $P$ and $\int|P|^2/|u|\le 1$ force $P(0)=0$, hence
$|P(u)|\le\sqrt{|u|}\,\|P'\|_2$. Because $|I|=2a\ge 2$, any piece of length $\ell_0<1$ must meet $u=0$;
integrating $|U'(u)|\le |u|^{-1/2}\|P'\|_2$ from its physical endpoint (where $U=0$) gives
$\|U\|_\infty\le 2\sqrt{\ell_0}\|P'\|_2$. On any piece of length $\ge 1$, Sobolev embedding gives
$\|P\|_\infty\le C$, and on $|u|\ge1$ we have $|U'|\le |P|$. On a portion of this set of length at least one
use Sobolev embedding, and on a shorter portion integrate from the outer physical endpoint where $U=0$.
In either case $\|U\|_{L^\infty(|u|\ge1)}\le C$. On $|u|<1$, if the piece meets $0$ then
$|U'(u)|\le C|u|^{-1/2}$ is integrable; otherwise its nearer physical wall lies at $|u|=u_0\in(0,1)$ with
$U(\pm u_0)=0$, and integrating $U'(u)=P(\pm u_0)/u+O(|u|^{-1/2})$ along that side from $|u|=u_0$ to $|u|=1$
yields $|P(\pm u_0)|\log(1/u_0)\le C$ and hence $\|U\|_{L^\infty(u_0\le|u|\le1)}\le C$.

Now define the clamped test $\phi=\eta_{\mathrm c} U$ with $\eta_{\mathrm c}=\theta_{t_*}\psi(u/t_*)$.
Since $t_*\ge\rho$, we have $\theta_{t_*}\le\theta$ and hence $\|\phi/\sqrt{\theta}\|\le\|U\|\le 1$.
On $\operatorname{supp}\phi$ we have $|u|\ge t_*/2$, so $|U'|\lesssim |u|^{-1}$ and $U''=U-(q+U')/u$ yield
\[
 \|\phi/\sqrt{\theta}\|\lesssim 1,\qquad \|\phi\|_1\lesssim t_*^{-1/2},\qquad \|L\phi\|\lesssim t_*^{-3/2}.
\]
Integrating by parts against $-(uU')'+uU=q$ yields
\[
 \int_I u(f'\overline{\phi'}+f\bar\phi)\,\dd s
 =\int_I \eta_{\mathrm c} f\bar q\,\dd s + \int_I u\eta_{\mathrm c}' f'\bar U\,\dd s - \int_I \eta_{\mathrm c}' f(u\overline{U'})\,\dd s.
\]
The deleted strips have total length $O(t_*)$. Since $\|f\|_\infty\lesssim1$, the first term differs from
$(f,q)$ by $O(\sqrt{t_*})$. For the last term we claim
\[
 \sup_{\operatorname{supp}\eta_{\mathrm c}'} |fP|\lesssim\sqrt{t_*},
 \qquad \|\eta_{\mathrm c}'\|_{L^1}\lesssim1 .
\]
On a wall strip this follows from $f|_{\partial I}=0$ and $\|P\|_\infty\lesssim1$.
On the central strip $t_*/2\le|u|\le t_*$ there are two possibilities.
If the interval meets $u=0$ in its closure, use $P(0)=0$ and $|P|\lesssim\sqrt{t_*}$.
Otherwise the nearer wall lies at $u_0=\min_{\bar I}|u|\le t_*$ whenever the strip is nonempty.
The zero trace then gives $|f|\le\sqrt{|u|-u_0}\|f'\|\lesssim\sqrt{t_*}$, so the uniform bound on $P$
suffices.

For the middle term we have $|u\eta_{\mathrm c}'U|\lesssim1$ on the central strip and on wall strips with
$|u|\le2t_*$. On the other wall strips, integration of $|U'|\lesssim|u|^{-1}$ from the physical endpoint
yields $|uU|\lesssim t_*$. Cauchy--Schwarz now gives $O(\sqrt{t_*})$ for this term as well.
On $|u|\ge B$, $\|uU'\|\lesssim1$ controls the derivative away from the walls.
When the derivative falls on the wall cutoff, integrate $U'$ from the endpoint on the strip, where
$|u|\ge B-t_*$.
This also gives $\|\phi'\|_{L^2(|u|\ge B)}\lesssim B^{-1}$. Splitting the $g'$ term in \eqref{eq:sepweak} as
before and taking the supremum over $\|q\|=1$ gives
\[
 \sqrt{N_1}\lesssim \sqrt{t_*} + \sqrt{W_0/B} + \frac{\sqrt{N_1}}{B} + \mathcal E_0 t_*^{-1/2} + \sqrt{n\mathcal E_0}\,t_*^{-3/2},
\]
with an implicit constant independent of $\eps,\eta_1$. Since every term after
$\sqrt{t_*}=\sqrt{\eta_1}\sqrt{N_1}$ is $o(\sqrt{N_1})$, choosing $\eta_1$ small yields a contradiction.
We conclude that
\begin{equation}\label{eq:sepsmall}
 N_1 H_*\longrightarrow 0,\qquad \mathcal E_0 H_*\longrightarrow 0,\qquad
 \frac{W_0}{B}=o(H_*^{-1}),\qquad H_*\longrightarrow\infty,
\end{equation}
where $H_*\to\infty$ follows from $N_1\to 0$ and
$1/2\approx \|X_{\mathrm{diff}}\|_1^2\le\|X_{\mathrm{diff}}\|\|L X_{\mathrm{diff}}\|\lesssim\sqrt{N_1}\,H_*$.

\emph{Phase 4: Excluding concentration of the derivatives.}
Set $w=\eps/H_*$ and $\Theta=\theta_w\le\theta$. First, to remove the intermediate region $1\le|u|\le B/2$,
test \eqref{eq:sepweak} with $\phi=\Theta\psi(u)\chi_0(u/B)\tilde f/u$, where $\chi_0\in C_c^\infty(-1,1)$
equals $1$ on $[-1/2,1/2]$ and takes values in $[0,1]$. Then $\|\phi\|_1\lesssim 1$,
$\|L\phi\|\lesssim_\eps H_*$ (so diffusion costs
$O_\eps(\sqrt{n\mathcal E_0}\,H_*)=O_\eps(\mathcal E_0)=o(1)$), and $\|u\phi'\|+\|u\phi\|\lesssim 1$ allows
replacing $f$ by $\tilde f$ via \eqref{eq:sepp}. Integrating
$\sR\int\Theta'\psi\chi_0\tilde f'\overline{\tilde f}$ by parts yields a nonnegative $-\Theta''$ bulk term
plus cutoff errors $O(\sqrt{N_1})$ (using $\|\Theta'\tilde f\|\lesssim 1$ by wall Poincar\'e).
Taking imaginary parts shows that the $H^1$ mass on $1\le|u|\le B/2$ outside the wall strips vanishes, while
the strips contribute $O(\eps)+o(1)$.

Next, suppose $u$ vanishes on $\bar I$. On each side of $u=0$, integrate from the corresponding physical
endpoint $s_e$ to define the clamped test
\[
 \phi(s)=\psi(u(s)/w)\int_{s_e}^s \frac{\Theta(t)\chi_0(u(t)/2)\tilde f'(t)}{u(t)}\,\dd t,
\]
extended by zero in the deleted central neighborhood $|u|\le w/2$.
By the dual Hardy inequality $\|\int_r^b F(t)\,\dd t/t\|_{L^2(0,b)}\le 2\|F\|_2$, the primitive $\Phi_0$
satisfies $\|\Phi_0\|\le 2\|\tilde f'\|\lesssim 1$, whence $\|u\phi'\|\lesssim 1$,
$\|\phi\|_1\lesssim w^{-1}$, and $\|L\phi\|\lesssim w^{-2}+H_*/w\lesssim_\eps H_*^2$.
Hence the forcing, $\sigma$, and diffusion terms in \eqref{eq:sepweak} cost $O_\eps(\mathcal E_0 H_*)=o(1)$ by
\eqref{eq:sepsmall}. Replacing $f'$ by $\tilde f'$ costs $o(1)$, the derivative hitting $\Phi_0$ recovers the
mass of $\tilde f'$ on $|u|\le 1$ outside strips of mass $O(\eps)+o(1)$, and the derivative hitting
$\psi(u/w)$ costs $O(\|\tilde f'\|_{L^2(|u|\le w)}\|\Phi_0\|)=O(\sqrt{\eps})+o(1)$, clearing $|u|\le 1$.

Finally, suppose $u$ has fixed sign on $I$ with $u_0=\min_{\bar I}|u|\le 1$.
Test \eqref{eq:sepweak} with $\phi=\operatorname{sgn}(u)\Theta\chi_1(u)\tilde f$, where
$\chi_1\in C_c^\infty(-3/2,3/2)$ takes values in $[0,1]$ and equals $1$ on $[-1,1]$, and set
$\mathcal I_0=\int_I |u|\Theta\chi_1|\tilde f'|^2\,\dd s$. Replacing $f'$ by $\tilde f'$ costs
$O(\sqrt{\mathcal I_0 W_0/B})$ since $\Theta\le\theta$. Since $\tilde f|_{\partial I}=0$, we again have
$\int|\tilde f|^2/\theta\lesssim N_1$, so the $g'$ term costs $O(\sqrt{N_1 W_0/B})$.
On the near wall strip, $|u|\le u_0+w\le 1+w$, where the replacement error in the $\Theta'$ term is
$o(u_0+w)$, concavity of $\Theta$ bounds the $\Theta'$ integral from below by $-Cw$, and because
$\chi_1'\equiv 0$ on $|u|\le 1$ the $C^2$ bound $|\chi_1'(u)|\le C(|u|-1)_+\le Cw$ ensures
$|\Theta'\chi_1'|\le C$ (so $\chi_1'$ errors cost $O(N_1+\sqrt{N_1 W_0/B})$).
Diffusion and forcing cost $O_\eps(\mathcal E_0)=o(H_*^{-1})$. By \eqref{eq:sepsmall} and Young's inequality,
\[
 \mathcal I_0 \le \frac{C\eps}{H_*} + o\bigl(u_0+H_*^{-1}\bigr).
\]
On the subregion $\{|u|\le 1\}\cap\{|u|\ge\max(u_0,\sqrt{\eps}/H_*)\}$, dividing by
$\max(u_0,\sqrt{\eps}/H_*)$ bounds $\int\Theta|\tilde f'|^2$ by $C\sqrt{\eps}+o_\eps(1)$.
The complementary subregion $\{|u|<\max(u_0,\sqrt{\eps}/H_*)\}$ is either empty (if $u_0\ge\sqrt{\eps}/H_*$)
or an interval of length at most $\sqrt{\eps}/H_*$, whose $H^1$ mass is at most $C\sqrt{\eps}+o(1)$ by
Phase~2. Summing over $f_\pm$ and letting the sequence tend to its limit before sending $\eps\downarrow 0$
contradicts $\|X\|_1=1$.
\end{proof}
\smallskip
\noindent\emph{Sharpness in the separated regime.}
Fix $k,\ell>0$ with $B^2\ge C_0$ and take $n=m\downarrow0$, so that $\Gamma m=B^2$. Put $\sigma=0$, $\omega=B$,
and $\delta=m^{1/3}$, and for a nonzero $\chi\in C_c^\infty(-1,1)$ set
\[
 f_+(s)=\delta^{1/2}\chi((s-B)/\delta),\qquad f_-=0 .
\]
Because the support stays away from the endpoints, both diffusion operators act as $L$. The resulting normal
pair has norm comparable to one, while
\[
 \|(s-B)f_+\|_1+m\|Lf_+\|_1\lesssim\delta,\qquad
 \|\mathcal G_{\mathrm D} f_+'\|_1\le\|f_+\|\lesssim\delta .
\]
Substitution into \eqref{eq:posnormal} therefore produces a source of norm $O(\delta)$, showing that the power
$m^{-1/3}$ cannot be improved in a uniform normal estimate over this regime.
\section{Half-line spectral injectivity}\label{sec:halfline}

To complete the positive-diffusion regime $m\ge m_*$ in Proposition~\ref{prop:positive}, we prove
injectivity in Problem~\ref{hyp:first} for all $\alpha_v,\alpha_h>0$ and real $b\ge1$, and in
Problem~\ref{hyp:second} for both choices of $w$, every $\alpha>0$ and every $\gamma\ge0$.
Throughout this section, $x>0$ denotes inward distance from the wall, $\lambda_0=\sigma-\ii t$
with $\sigma\ge0$, and unmarked norms and inner products are taken on $L^2(0,\infty)$.

The nonreal unit directions $z=c_1-\ii s_1$ used in the coercive estimates satisfy $c_1>s_1>0$,
so $\sR(\ii z)=s_1>0$ and $\sR(z^{-2})=c_2=c_1^2-s_1^2>0$. After justifying the deformation, we
restrict the ranges of the smaller diffusivity and the spectral parameter. The Dirichlet velocity
trace permits a direct argument when $\alpha_v\le\alpha_h$, whereas for $\alpha_h<\alpha_v$ the
Robin magnetic trace leads to an exponential moment. We show that this moment cannot vanish on the
imaginary axis and then vary the smaller diffusivity up to an injective endpoint. The same moment
calculation also treats the interior pole in Section~\ref{sec:contour_mixed}.

\subsection{Analytic dilation on a fixed form domain}\label{pos:dilation}
For $\sR z>0$, define the dilated exponential integral operators on $L^2(0,\infty)$ by
\[
 J_z f(x)=\int_0^x e^{-z(x-y)}f(y)\,\dd y,\qquad
 R_z f(x)=\int_x^\infty e^{-z(y-x)}f(y)\,\dd y,
\]
and write $L_z=1-z^{-2}\partial_x^2$. Let $L_{z,v}$ and $L_{z,h}$ denote the realizations of $L_z$ on
$H^2(0,\infty)$ subject to the Dirichlet condition $U(0)=0$ and the dilated Robin condition $W'(0)=zW(0)$,
respectively. Their integral kernels are
\[
 L_{z,h}^{-1}(x,y)=\frac{z}{2}e^{-z|x-y|},\qquad
 L_{z,v}^{-1}(x,y)=\frac{z}{2}\bigl(e^{-z|x-y|}-e^{-z(x+y)}\bigr),
\]
where the derivative jump at $x=y$ generates the Dirac mass and decay at infinity together with the wall trace
fixes the homogeneous correction. Under dilation, Problem~\ref{hyp:first} with coupling $B\ge 1$ takes the
form
\begin{equation}\label{pos:dilated}
\begin{aligned}
 (\lambda_0+\alpha_v L_z)U+\ii z(xU+R_z U)-\ii B W &= 0,\\
 (\lambda_0+\alpha_h L_z)W+\ii z(xW+J_z W)-\ii B U &= 0,
\end{aligned}
\end{equation}
while Problem~\ref{hyp:second} dilates in the same way, with $D_w,D_q^{-1}$ replaced by
$L_{z,w},L_{z,q}^{-1}$.

Consider the open sector $-\pi/4<\arg z<\pi/12$, and work on the fixed form spaces
$H_0^1(0,\infty)\cap L^2(x\,\dd x)$ for velocity and $H^1(0,\infty)\cap L^2(x\,\dd x)$ for the magnetic field.
Throughout this sector, the principal diffusion coefficient $z^{-2}$ and the transport coefficient $\ii z$
have argument difference
\[
 (\pi/2+\arg z)-(-2\arg z)=\frac{\pi}{2}+3\arg z\in\left(-\frac{\pi}{4},\frac{3\pi}{4}\right),
\]
whose modulus is strictly less than $\pi$. Locally in $z$, multiplying by a single constant phase rotates both
coefficients into the open right half-plane, so adding a positive mass term renders the principal form
coercive. Local Rellich compactness together with the confining weight $x$ gives compact embedding of each
form space into $L^2(0,\infty)$. Hence the mass shift, all bounded $L^2$ terms, the integral operators
$J_z,R_z$ (whose kernels and $z$-derivatives admit integrable majorants on compact subsets of the sector), and
the rank-one Robin boundary form $z^{-1}W(0)\overline{\Phi(0)}$ are compact perturbations from the form space
to its dual. Both Problems~\ref{hyp:first} and~\ref{hyp:second} therefore define analytic Fredholm families of
index zero throughout $-\pi/4<\arg z<\pi/12$.

For real $z>0$, the map $f(x)\mapsto \sqrt{z}\,f(zx)$ is unitary on $L^2(0,\infty)$ and conjugates the $z=1$
problem to the $z$-dilated problem. Consequently, a nontrivial kernel at $z=1$ produces a singularity along
the entire ray $(0,\infty)$. A local Schur complement at a positive $z$ is a finite square holomorphic matrix.
Its determinant vanishes on a real interval and hence throughout its neighborhood.
Overlapping local reductions propagate noninvertibility throughout the connected sector.
By Fredholm index zero, the bilinear transpose of \eqref{pos:dilated}---which interchanges $J_z$ and $R_z$
while preserving $z$, $\lambda_0$, and both boundary conditions $U(0)=0$ and $W'(0)=zW(0)$---also admits a
nontrivial kernel at every $z$ in the sector. We use solutions at several distinct rays without identifying
them pointwise.

Every nonreal dilation employed below lies on the unit circle with
\[
 |z|=1,\qquad z=c_1-\ii s_1,\qquad z^2=c_2-\ii s_2,\qquad \bar z^2=c_2+\ii s_2,\qquad c_1>s_1>0,
\]
so $c_2=c_1^2-s_1^2>0$ and $s_2=2c_1 s_1>0$. In particular, for any form solution solving
$(a_0 L_z+\ii z x)Y=F_{\mathrm{rhs}}$ with $a_0>0$ and $F_{\mathrm{rhs}}\in L^2(0,\infty)$, testing against
$g_N Y$ with $g_N(x)=x/(1+x/N)$ (which vanishes at $x=0$, removing the boundary trace) and taking real parts
yields
\[
 a_0 c_2\int_0^\infty g_N |Y'|^2\,\dd x + s_1\|g_N Y\|^2
 \le \|F_{\mathrm{rhs}}\|\,\|g_N Y\| + a_0\|Y'\|\,\|Y\|.
\]
Sending $N\to\infty$ gives $xY,\sqrt{x}\,Y'\in L^2(0,\infty)$, after which the equation gives
$Y\in H^2(0,\infty)$ and integration by parts recovers the Robin trace $W'(0)=zW(0)$.
Since $x\le y+|x-y|$ shows that $J_z$ and $R_z$ preserve the domain of multiplication by $x$, all weighted
integrations by parts below are justified by smooth tail cutoffs.

\subsection{A common restriction on the smaller diffusion}
We first exclude kernels whenever the smaller of the two positive diffusivities, or the sole surviving
diffusivity in Problem~\ref{hyp:second}, is at least $1/80000$.

\begin{lemma}\label{pos:commoncut}
Let $\sR\lambda_0\ge 0$. Problem~\ref{hyp:first} has only the zero solution whenever
$\min(\alpha_v,\alpha_h)\ge 1/80000$, and Problem~\ref{hyp:second} has only the zero solution whenever
$\alpha\ge 1/80000$. This holds for either assignment of the boundary conditions.
\end{lemma}
\begin{proof}
Parameterize the unit ray by $z=(1-\ii h)/(1+\ii h)=c_1-\ii s_1$ with $0<h<\tan(\pi/8)$, and take $h=0.396$
and $m_0=1/80000$. Taking real parts in \eqref{pos:dilated} with no phase cancels the coupling identically.
For the Robin component $W'(0)=zW(0)$, integrating $-z^{-2}W''\bar W$ by parts gives boundary contribution
$+\sR(z^{-1})|W(0)|^2=+c_1|W(0)|^2$; for the Dirichlet component $U(0)=0$, the boundary term vanishes and
$\int(R_z U)\bar U=\int(J_z\bar U)U$. Thus at diffusivity $m_0$ and $\sigma=0$, either component (putting
$f=\bar U$ or $f=W$, and $P=J_z f$) produces the quadratic form
\[
 \int_0^\infty\Bigl[m_0 c_2|f'|^2+(m_0+s_1 x)|f|^2+\sR\bigl((s_1+\ii c_1)P\bar f\bigr)\Bigr]\,\dd x + m_0 c_1|f(0)|^2.
\]
Set $h_{\mathrm{cut}}=0.01$ and rescale by $y=x/h_{\mathrm{cut}}$, $F(y)=f(x)$ and
$G(y)=P(x)/h_{\mathrm{cut}}$. With
\[
 \begin{gathered}
 c_*=\frac{m_0 c_2}{s_1 h_{\mathrm{cut}}^3},\qquad
 \eta=\frac{m_0}{s_1 h_{\mathrm{cut}}},\qquad
 \beta=\frac{m_0 c_1}{s_1 h_{\mathrm{cut}}^2},\\
 \zeta=h_{\mathrm{cut}} z,\qquad k_h=\frac{c_1}{s_1},
 \end{gathered}
\]
division by $s_1 h_{\mathrm{cut}}^2$ gives
\[
 \int_0^\infty\Bigl[c_*|F'|^2+(y+\eta)|F|^2+\sR\bigl((1+\ii k_h)G\bar F\bigr)\Bigr]\,\dd y + \beta|F(0)|^2,
\]
subject to $G'=F-\zeta G$ and $G(0)=0$.

Let $q_{\mathrm{den}}(y)=\sum_{j=0}^3 d_j y^j$ with $(d_0,d_1,d_2,d_3)=(400,550,65,1)$, and denote by a row
$(a_j)$ the cubic polynomial $10^{-3}\sum_{j=0}^3 a_j d_j y^j$:
\[
\begin{array}{c|rrrr}
% BEGIN EXACT cutoff
 p_N & -133 & 1377 & 4114 & 3156\\
 p_B & -1025 & 9 & 43 & -11\\
 p_I & 738 & 283 & 7 & 13\\
 p_R & -1839 & -729 & -371 & -46
% END EXACT cutoff
\end{array}
\]
Put $V=p_B+\ii p_I$ and $\mathcal A p = p'q_{\mathrm{den}} - p q_{\mathrm{den}}'$.
Writing $\Phi(y)=(p_N|F|^2+2\sR(V\bar F G)+p_R|G|^2)/q_{\mathrm{den}}$, we have $\Phi(\infty)=0$ (since
$F,G\in H^1$ and the rational coefficients are bounded) and $\Phi(0)=(p_N(0)/q_{\mathrm{den}}(0))|F(0)|^2$
(since $G(0)=0$). Using the identity $\int_0^\infty \mathcal I = \int_0^\infty(\mathcal I+\Phi')+\Phi(0)$ adds
$\Phi'$ to the integrand while replacing the wall trace coefficient $\beta$ by
$\beta+p_N(0)/q_{\mathrm{den}}(0)$. Expanding $\Phi'$ via $G'=F-\zeta G$ and completing the square
$c_*|F'+(p_N F+V G)/(c_* q_{\mathrm{den}})|^2$ leaves a Hermitian form on $(F,G)$ with matrix
$q_{\mathrm{den}}^{-2}\left(\begin{smallmatrix} E_{\mathrm c} & H_{\mathrm c}\\ \bar H_{\mathrm c} & L_{\mathrm c}\end{smallmatrix}\right)$,
where
\begin{equation}\label{pos:cutpoly}
\begin{aligned}
 E_{\mathrm c}&=(y+\eta)q_{\mathrm{den}}^2+\mathcal A p_N+2p_B q_{\mathrm{den}}-p_N^2/c_*,\\
 L_{\mathrm c}&=\mathcal A p_R-2(\sR\zeta)p_R q_{\mathrm{den}}-|V|^2/c_*,\\
 H_{\mathrm c}&=(1+\ii k_h)q_{\mathrm{den}}^2/2+\mathcal A V+(p_R-\zeta V)q_{\mathrm{den}}-p_N V/c_*.
\end{aligned}
\end{equation}
The determinant $\Delta=E_{\mathrm c}L_{\mathrm c}-|H_{\mathrm c}|^2$ is a polynomial of degree at most $13$.
Writing $p(y)=\sum_{j=0}^{13}p_j y^j$, form its Bernstein/shifted coefficients on $[0,6]$ and $[6,\infty)$,
\[
 L_k(p)=\sum_{j\le k}\binom{13-j}{k-j}6^j p_j,\qquad
 R_k(p)=\sum_{j\ge k}\binom{j}{k}6^{j-k}p_j,
\]
which are the coefficients of $(1+s)^{13}p(6s/(1+s))$ and $p(6+s)$, respectively.
With $W_*(y)=(1+0.03y)q_{\mathrm{den}}(y)^4$, define
\begin{align*}
 b_*&=\beta+\frac{p_N(0)}{q_{\mathrm{den}}(0)}, & e_*&=\frac{E_{\mathrm c}(0)}{q_{\mathrm{den}}(0)^2},\\
 l_*&=\min_{0\le k\le 13}\frac{L_k(\Delta)}{L_k(W_*)}, & r_*&=\min_{0\le k\le 13}\frac{R_k(\Delta)}{R_k(W_*)}.
\end{align*}
Exact rational evaluation yields $\lfloor 10^6(b_*,e_*,l_*,r_*)\rfloor=(78,12584,34,77)$, with minimizing
indices $k=6$ and $k=0$ for $l_*$ and $r_*$, respectively. Because every transformed coefficient of $W_*$ is
positive, $\Delta\ge 10^{-6}W_*>0$ on $[0,\infty)$, which together with $E_{\mathrm c}(0)>0$ and $b_*>0$
proves strict positivity of the quadratic form.

Increasing $\sigma\ge 0$ or the diffusivity above $m_0$ adds a nonnegative form.
In Problem~\ref{hyp:second}, the extra term is $\gamma\sR(L_{z,j}^{-1}Y,Y)$; setting $Y=L_{z,j}Z$ yields
$\gamma(\|Z\|^2+c_2\|Z'\|^2)$ plus $\gamma c_1|Z(0)|^2$ in the Robin case, which is also nonnegative.
Both assertions follow.
\end{proof}

\subsection{Scalar comparisons and the high-frequency test}\label{pos:comparisons}
We next assemble three real-variable tools parameterized by $z=(1-\ii h)/(1+\ii h)=c_1-\ii s_1$
($\bar z^2=c_2+\ii s_2$). Note that on $\RR$, the Fourier multipliers of $R_z$ and $R_{\bar z}$ are
$(c_1-\ii(\omega+s_1))^{-1}$ and $(c_1-\ii(\omega-s_1))^{-1}$, whose denominator moduli squared are
$1\pm 2s_1\omega+\omega^2$.

\begin{lemma}[Fourier quartic comparison]\label{lem:fourier_quartic}
For each row of the table
\begin{equation}\label{pos:ric}
\begin{array}{c|ccccc|ccc}
 & h & r_1 & r_2 & j_0 & P & H_1 & d_1 & k_0\\ \hline
% BEGIN EXACT fourier
 1 & 0.36 & 1 & 0 & [0,0.25] & 0 & 0.1 & 0.63 & 1.03\\
 2 & 0.36 & 4.5 & 0.55 & 1 & 1 & 0.12 & 3.29 & 4.12\\
 3 & 0.332 & 2.93 & 0.86 & 1 & 0.6 & 0.1 & d_* & k_*+1
% END EXACT fourier
\end{array}
\end{equation}
set $d_*=s_1 r_1+c_1 r_2$ and $k_*=c_1 r_1-s_1 r_2$. Then $d_*\ge d_1$, $|k_*+j_0|\le k_0$, and for every
$\omega\in\RR$,
\[
 \frac{r_2-k_*\omega}{1+2s_1\omega+\omega^2}
 +\frac{j_0(s_1-\omega)}{1-2s_1\omega+\omega^2}
 \ge \frac{P-(k_*+j_0)\omega}{1+\omega^2}.
\]
\end{lemma}
\begin{proof}
Clearing the three positive denominators leaves a quartic polynomial
$a_0+a_1\omega+a_2\omega^2+a_3\omega^3+a_4\omega^4$ with coefficients
\[
\begin{gathered}
 a_0=r_2+j_0 s_1-P,\qquad a_1=2s_1(j_0 s_1-r_2),\\
 a_2=2r_2+2s_1 k_*-P(2-4s_1^2),\\
 a_3=a_1-4s_1^2(k_*+j_0),\qquad a_4=r_2+2s_1 k_*-j_0 s_1-P.
\end{gathered}
\]
At every endpoint in \eqref{pos:ric}, direct rational evaluation gives $a_0\ge a_1^2$, $a_2>1/4$, $a_4>0$, and
$4(a_2-1/4)a_4>a_3^2$. Subtracting the square $(a_1+\omega/2)^2$ leaves a nonnegative polynomial, and affine
interpolation in $j_0\in[0,0.25]$ covers the full interval in row~1.
\end{proof}

\begin{lemma}[Weighted comparison form]\label{lem:comp_form}
For $a_*>0$, $d_1,H_1>0$, $P\ge 0$, $|k|\le k_0$, and $h_1(x)=H_1+d_1 x$, define
\begin{equation}\label{pos:scalar}
 \mathcal Q(v)=\int_0^\infty h_1|a_* v-v'|^2\,\dd x + \sR\int_0^\infty (P+\ii k)v\overline{(a_* v-v')}\,\dd x.
\end{equation}
Then $\mathcal Q(v)\ge 0$ for every $v\in H^1(0,\infty)$ with $\sqrt{x}\,(v,v')\in L^2$ in all three rows of
\eqref{pos:ric} with $a_*=1$.
\end{lemma}
\begin{proof}
Integrating by parts gives
\begin{align*}
 \mathcal Q(v)&=\int_0^\infty\Bigl[h_1|v'|^2+(a_*^2 h_1+a_* d_1+a_* P)|v|^2-k\sI(v'\bar v)\Bigr]\,\dd x\\
 &\quad + (a_* H_1+P/2)|v(0)|^2.
\end{align*}
Completing the square with $v'-\ii kv/(2h_1)$, using $|(|v|)'|\le |v'-\ii kv/(2h_1)|$, and changing variables
to $u=\log(h_1/H_1)$ with $w(u)=|v(x)|$ yields
\[
 \frac{\mathcal Q(v)}{d_1}\ge \int_0^\infty\bigl(|w_u|^2+(a_{\mathrm c} e^u+b_{\mathrm c} e^{2u}-c_{\mathrm c})|w|^2\bigr)\,\dd u + \beta_{\mathrm{bdry}}|w(0)|^2,
\]
where
\[
 (a_{\mathrm c},b_{\mathrm c},c_{\mathrm c},\beta_{\mathrm{bdry}})
 =\left(\frac{a_*(d_1+P)H_1}{d_1^2},\ \frac{a_*^2 H_1^2}{d_1^2},\ \frac{k_0^2}{4d_1^2},\ \frac{a_* H_1+P/2}{d_1}\right).
\]
To prove nonnegativity, it suffices to exhibit a real Riccati function $\varpi(u)$ satisfying
$\varpi(0)\le\beta_{\mathrm{bdry}}$ and
$\varpi'+\varpi^2\le a_{\mathrm c} e^u+b_{\mathrm c} e^{2u}-c_{\mathrm c}$, since completing the square
$|w_u-\varpi w|^2$ first on compactly supported approximations and passing to the limit in the weighted norm
avoids any boundary term at infinity. Setting $\sigma_0=a_* H_1/d_1$, $\sigma_u=\sigma_0 e^u$, and
$\theta_{\mathrm c}=1+P/d_1$, the potential is $\sigma_u^2+\theta_{\mathrm c}\sigma_u-c_{\mathrm c}$ and
$\beta_{\mathrm{bdry}}=\sigma_0+P/(2d_1)$.

In row~1 of \eqref{pos:ric} ($a_*=1$), we have $0.15<\sigma_0<0.24$, $\theta_{\mathrm c}\ge 1$, and
$c_{\mathrm c}\le\max(4\sigma_0,0.669)$. Choosing $v_0=0.7\sigma_0/\sigma_u$ and $\varpi=-\sigma_u-0.5+v_0$
gives $\varpi(0)=0.2-\sigma_0\le\beta_{\mathrm{bdry}}$ and, using $2v_0-v_0^2\ge 1.3v_0$,
\[
 \sigma_u^2+\theta_{\mathrm c}\sigma_u-c_{\mathrm c}-\varpi'-\varpi^2
 \ge 2\sqrt{0.91\sigma_0}+1.4\sigma_0-\max(4\sigma_0,0.669)-0.25>0,
\]
as this concave lower bound is strictly positive at both endpoints $\sigma_0=0.15$ and $0.24$.

In rows~2 and~3 ($a_*=1$), we have $\theta_{\mathrm c}\sigma_0>0.0475$, $\sigma_0^2>0.0013$,
$c_{\mathrm c}<0.393$, and $\beta_{\mathrm{bdry}}\ge 0.15$. Taking $\varpi(u)=0.15-0.37u+0.016u^2$ and using
fourth-order Taylor lower bounds for $e^u,e^{2u}$ gives
\begin{align*}
 &\sigma_u^2+\theta_{\mathrm c}\sigma_u-c_{\mathrm c}-\varpi'-\varpi^2\\
 &\qquad \ge 0.0033+0.1291u-0.11535u^2+0.02149u^3+\frac{15539}{6000000}u^4\\
 &\qquad \ge 0.0033+u\left(\frac{65747}{750000}-\frac{5267}{62500}u+0.02149u^2\right)>0,
\end{align*}
using $u^4-12u^2+16u=u(u-2)^2(u+4)\ge 0$ and the negative discriminant of the final quadratic.
\end{proof}

\begin{lemma}[High-frequency test]\label{lem:highfreq}
At the dilation $h=0.39388$, system \eqref{pos:dilated} admits no nonzero kernel whenever
$n=\max(\alpha_v,\alpha_h)\ge 0.014$, $t\ge 0.1$, and $\sigma\ge 0$.
The same exclusion holds when one component has zero diffusivity on the ray $h=0.39388$, provided the
undifferentiated pairings converge and the diffusive equation remains coupled to the nondiffusive one.
\end{lemma}
\begin{proof}
Set $g_0=0.007/t\in(0,0.07]$. Multiply the less diffusive equation directly by $(1+\ii g_0)\bar Z$ and the
more diffusive equation by $(1-\ii g_0)\bar Z_s$, integrate over $(0,\infty)$, and take real parts.
The coupling terms sum to $(-\ii B Z_s)(1+\ii g_0)\bar Z+(-\ii B Z)(1-\ii g_0)\bar Z_s$, which is purely
imaginary and drops out identically. The mass coefficient of the less diffusive component is at least
$\sR((-\ii t)(1+\ii g_0))=t g_0=0.007$, while that of the more diffusive component is at least
$n-t g_0\ge 0.014-0.007=0.007$; thus both mass coefficients are at least $H_1=0.007$.
Divided by their diffusivities, the derivative and magnetic trace coefficients are at least $c_2-0.07s_2>0$
and $c_1-0.07s_1>0$.

For either signed phase $\nu_{\mathrm s}=\pm g_0$, the remaining transport-plus-mass form is
\[
 \int_0^\infty\bigl[H_1+(s_1-\nu_{\mathrm s} c_1)x\bigr]|F|^2\,\dd x
 +\sR\int_0^\infty\bigl[s_1-\nu_{\mathrm s} c_1+\ii(c_1+\nu_{\mathrm s} s_1)\bigr](R_z F)\bar F\,\dd x
\]
(for $J_z$, exchanging integrations and conjugating $F$ yields the same expression).
Since $F=z R_z F-(R_z F)'$ implies $\sR(R_z F,F)\ge 0$, we may lower $s_1-\nu_{\mathrm s} c_1$ to
$d_1=s_1-0.07c_1$ in both terms. Writing $R_z F=e^{-\ii s_1 x}v$ converts this expression directly into
\eqref{pos:scalar} with $a_*=c_1$, $P=d_1$, and $k_0=c_1+0.07s_1$.
Here $\theta_{\mathrm c}=2$, $\sigma_0>0.00811$, and $c_{\mathrm c}<0.3815$. Put $x_1=1000\sigma_u$ and
\begin{align*}
 D_1(x_1)&=(x_1-1)(x_1+40)(x_1+400),\\
 N_1(x_1)&=50500+4035x_1-163.5x_1^2-1.16x_1^3.
\end{align*}
With $\varpi=-\sigma_u+N_1/D_1$, we have $\beta_{\mathrm{bdry}}-\varpi(0)>0.00204$, and
$D_1^2(\sigma_u^2+2\sigma_u-c_{\mathrm c}-\varpi'-\varpi^2)$ dominates
\[
 P_7(x_1)=(0.003x_1-0.3815)D_1^2+0.002x_1 N_1 D_1 - x_1 N_1' D_1 + x_1 N_1 D_1' - N_1^2
\]
(primes denoting $\partial_{x_1}$). The smallest coefficients of $(1+y)^7 P_7((a_1+b_1 y)/(1+y))$ for
$(a_1,b_1)=(8,20)$ and $(20,100)$, and of $P_7(100+y)$, are $51090407.56224$, $297265680$, and $0.00068$,
respectively. Hence $\mathcal Q\ge 0$ throughout $x_1\ge 8$, and the strictly positive derivative terms force
both components to vanish (when one diffusivity is zero, the strong derivative term still forces the strong
component, and hence by coupling the weak component, to vanish).
\end{proof}

\subsection{A necessary frequency window for both orderings}
In Problem~\ref{hyp:first} write $m=\min(\alpha_v,\alpha_h)$, $n=\max(\alpha_v,\alpha_h)$, $\delta=m^{1/3}$,
and $\tau=n/B^2$, and denote by $Z$ and $Z_s$ the less and more diffusive components (taking $Z=U$ if
$\alpha_v=\alpha_h$). To obtain an explicit necessary window on $(\lambda_0,\tau)$ uniformly in $B\ge 1$, we
first test \eqref{pos:dilated} with an off-diagonal matrix multiplier $P_B$ whose cross-entries match the
leading wall coupling while leaving all remaining cross-terms $O(1/B)$ (reducing $B\ge 1$ to $B=1$ by
convexity), and then apply a zero-integral test $F_0$ whose primitive vanishes at both ends of $[0,12\tau]$,
allowing integration by parts to trade $B\|Z_s\|$ for $B\|Z_s'\|$.

\begin{lemma}\label{pos:window}
Suppose \eqref{pos:dilated} at $z=1$ has a nonzero solution with $B\ge 1$ and $\sigma\ge 0$.
Set $\beta_*=13/7$. At the unit dilation $z=(56-33\ii)/65$, define
\[
\begin{gathered}
 H_0=\frac{c_1^2}{4c_2},\qquad E_U^2=0.91\|U\|^2+c_2\|U'\|^2,\\
 E_W^2=\|W\|^2+c_2\|W'\|^2+c_1|W(0)|^2.
\end{gathered}
\]
Take $(h_w,E)=(0.282,E_W)$ when $Z=U$ and $(h_w,E)=(0.274,E_U)$ when $Z=W$.
Then every kernel vector at this dilation normalized by $\|Z\|=1$ satisfies
\begin{equation}\label{pos:joint}
 \left(1-\frac{c_1}{\beta_* B}\right)\sigma + m(1+c_2\|Z'\|^2) + h_w\int_0^\infty x|Z|^2\,\dd x + \tau\bigl(BE-\sqrt{H_0}\bigr)^2 < H_0\tau.
\end{equation}
In particular, the parameters must satisfy
\begin{equation}\label{pos:freq}
 |\lambda_0+m|<17\tau,\qquad 0<t<0.238,\qquad
 \tau>
 \begin{cases}
  2.06\,\delta & (Z=U),\\
  0.88\,\delta & (Z=W).
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
Work with the original kernel order in \eqref{pos:dilated}. For $\Phi=(U,W)^{\mathsf T}$, test against
$P_B\Phi$ where
\[
 P_B=\begin{pmatrix} 1 & -c_1 J_{\beta_*}/B \\ -c_1 R_{\beta_*}/B & 1 \end{pmatrix}
 \ge \left(1-\frac{c_1}{\beta_* B}\right)I,
\]
since $\|J_{\beta_*}\|\le 1/\beta_*$ and $(J_{\beta_*}W)(0)=0$.
The real part of the spectral term is $\sigma(P_B\Phi,\Phi)$.

\emph{Step 1: Transport and coupling.}
Let $\mathcal T$ denote the real part of the transport and coupling terms combined; we prove
$\mathcal T>h_w\int_0^\infty x|Z|^2\,\dd x$ for all nonzero $\Phi$.
The direct coupling has zero real part, its product with the off-diagonal entries of $P_B$ is independent of
$B$, and the remaining cross-terms scale as $1/B$. Combining the forms on $(U,W)$ and $(U,-W)$ with convex
weights $(1\pm 1/B)/2$ therefore reduces all $B\ge 1$ to $B=1$.

Set $d_1=s_1-h_w\mathbf 1_{Z=U}$, $d_2=s_1-h_w\mathbf 1_{Z=W}$, and $b_{\mathrm c}=c_1 s_1$.
For $a\ge 0$, define the tail form
\[
 \mathcal B_a=\int_a^\infty\bigl(d_1|U|^2+d_2|W|^2-2b_{\mathrm c}\sR(\bar W R_{\beta_*}U)\bigr)\,\dd x.
\]
Writing $e_p(s)=e^{-ps}$ and $u_{\mathrm c}=z/(\beta_*-z)$, define the matrix kernel
\[
 \mathsf K(s)=\ii\begin{pmatrix}
  z e_z - c_1 e_{\beta_*} & 0\\
  c_1\bigl[-u_{\mathrm c}e_z + \bar u_{\mathrm c}e_{\bar z} + (u_{\mathrm c}-\bar u_{\mathrm c})e_{\beta_*} - z s e_{\beta_*}\bigr] & -\bar z e_{\bar z}+c_1 e_{\beta_*}
 \end{pmatrix},
\]
and set $R_{\mathsf K}\Phi(a)=\int_0^\infty \mathsf K(s)\Phi(a+s)\,\dd s$.
Using $R_{\beta_*}x=x R_{\beta_*}+R_{\beta_*}^2$ and $(\beta_*-z)R_z R_{\beta_*}=R_z-R_{\beta_*}$ together
with Fubini's theorem (justified by $\|\sqrt{x}\,R_{\beta_*}U\|\le \|\sqrt{x}\,U\|/\beta_*$), at $B=1$ we
obtain
\begin{equation}\label{pos:tails}
 \mathcal T - h_w\int_0^\infty x|Z|^2\,\dd x
 = \int_0^\infty \mathcal B_a\,\dd a + \sR\int_0^\infty \Phi^* R_{\mathsf K}\Phi\,\dd x.
\end{equation}
Translate $[a,\infty)$ to $[0,\infty)$ (taking the lower limit in $J_{\beta_*}$ at the translated origin).
For $0<\beta_1<\beta_*$ chosen below, set $\omega_{\mathrm c}=\beta_*^2-\beta_1^2$,
$\alpha_{\mathrm c}=b_{\mathrm c}^2/(d_2\omega_{\mathrm c})<d_1$, and $\eta_{\mathrm c}=b_{\mathrm c}/d_2$.
Completing the square yields
\[
 \mathcal B_a\ge \mathcal E_a = d_2\|W-\eta_{\mathrm c}R_{\beta_*}U\|^2 + \alpha_{\mathrm c}\bigl((I-\omega_{\mathrm c}J_{\beta_*}R_{\beta_*})U,U\bigr).
\]
Since $J_p R_p$ has kernel $(e^{-p|s-r|}-e^{-p(s+r)})/(2p)=(-\partial_s^2+p^2)_{\mathrm D}^{-1}$, we have
$I-\omega_{\mathrm c}J_{\beta_*}R_{\beta_*}\ge \beta_1^2/\beta_*^2$ with inverse
$I+\omega_{\mathrm c}J_{\beta_1}R_{\beta_1}$. For any matrix kernel $V=(V_1,V_2)$ given by columns, setting
$F_V=V_1+\eta_{\mathrm c}J_{\beta_*}V_2$ and
\begin{equation}\label{pos:tailgram}
 N(V)=d_2^{-1}\int_0^\infty V_2 V_2^*\,\dd s
 +\alpha_{\mathrm c}^{-1}\int_0^\infty\bigl[F_V F_V^* + \omega_{\mathrm c}(R_{\beta_1}F_V)(R_{\beta_1}F_V)^*\bigr]\,\dd s
\end{equation}
gives $|c^* R_V\Phi(a)|^2\le (c^* N(V)c)\mathcal E_a$ for every $c\in\mathbb C^2$.

Since $\mathsf K(0)=s_1 I$, the function $\mathsf H=R_{\mathsf K}\Phi$ satisfies
$\mathsf H'=-s_1\Phi-R_{\mathsf K'}\Phi$, so integration by parts gives
$\sR\int\Phi^*\mathsf H=|\mathsf H(0)|^2/(2s_1)-s_1^{-1}\sR\int\mathsf H^* R_{\mathsf K'}\Phi$.
For a constant $2\times 2$ matrix $\mathsf D_0$, putting $V=\mathsf K'+\mathsf D_0\mathsf K$ and applying the
dual bound with $c=\mathsf H(a)$ yields
\[
 \mathcal B_a - s_1^{-1}\sR(\mathsf H^* R_{\mathsf K'}\Phi)(a)\ge \frac{1}{4s_1^2}\mathsf H(a)^*\mathsf T\mathsf H(a),\qquad
 \mathsf T=2s_1(\mathsf D_0+\mathsf D_0^*)-N(V).
\]
Choosing
\[
\begin{array}{c|c|c|c}
 Z & \beta_1 & \alpha_{\mathrm c} & \mathsf D_0\\ \hline
 U & 4/3 & 4148928/18399875 & \tfrac{1}{3}\begin{pmatrix} 6-2\ii & 5+4\ii\\ 6+4\ii & 8+8\ii\end{pmatrix}\\[2mm]
 W & 27/20 & 1092833280/2171183053 & \tfrac{1}{2}\begin{pmatrix} 7+2\ii & 2+2\ii\\ 4+5\ii & 3+4\ii\end{pmatrix}
\end{array}
\]
gives $d_1-\alpha_{\mathrm c}>0.00020$ (for $Z=U$) and $>0.00435$ (for $Z=W$).
Evaluating \eqref{pos:tailgram} analytically via $J_{\beta_*}e_p=(e_p-e_{\beta_*})/(\beta_*-p)$
($p\ne\beta_*$), $J_{\beta_*}e_{\beta_*}=s e_{\beta_*}$, $R_{\beta_1}e_p=e_p/(\beta_1+p)$,
$R_{\beta_1}(s e_{\beta_*})=s e_{\beta_*}/(\beta_1+\beta_*)+e_{\beta_*}/(\beta_1+\beta_*)^2$, and
$\int_0^\infty s^j e_p\overline{s^k e_q}\,\dd s=(j+k)!/(p+\bar q)^{j+k+1}$ gives, after multiplying by $10^5$
and rounding down,
\[
\begin{array}{c|rrrr|r}
 Z & \mathsf T_{11} & \mathsf T_{22} & \sR\mathsf T_{12} & \sI\mathsf T_{12} & \det\mathsf T\\ \hline
 U & 178957 & 196147 & 185736 & -23102 & 705\\
 W & 181316 & 90104 & 121924 & -36550 & 1359
\end{array}
\]
Thus $\mathsf T>0$ in both cases. Equality in the transport bound would force $\mathsf H\equiv 0$, hence
$\int_0^\infty\mathcal E_a\,\dd a=0$ by \eqref{pos:tails} and $\Phi\equiv 0$.

\emph{Step 2: Diffusion for both orderings.}
Set $f=R_{\beta_*}U$, $V_0=J_{\beta_*}W$, and $r_{\mathrm d}=m/n\in(0,1]$.
Because $U(0)=0$ and $f'=\beta_* f-U$,
\[
 \int_0^\infty \overline{U'}V_0'\,\dd x = -\int_0^\infty\overline{f''}W\,\dd x = \int_0^\infty\overline{f'}W'\,\dd x + \beta_*\overline{f(0)}W(0),
\]
and $\|U\|^2=\|f'\|^2+\beta_*^2\|f\|^2+\beta_*|f(0)|^2$. The diagonal diffusion form is
$\alpha_v(\|U\|^2+c_2\|U'\|^2)+\alpha_h E_W^2$, while its cross-term is $-c_1/B$ times the real part of
\begin{equation}\label{pos:cross}
 (\alpha_v+\alpha_h)\int_0^\infty \bar f W\,\dd x + a_2\int_0^\infty \overline{f'}W'\,\dd x + b_2\overline{f(0)}W(0),
\end{equation}
where $a_2=\alpha_v z^2+\alpha_h\bar z^2$ and $b_2=\beta_*\alpha_v z^2+\alpha_h\bar z$.
For either ordering, $|a_2/n|^2=1+2r_{\mathrm d}(2c_2^2-1)+r_{\mathrm d}^2\le 1$ by convexity and $4c_2^2<1$.

If $\alpha_v=m$, then $|b_2/n|^2\le 1+\beta_*^2 r_{\mathrm d}^2$ because $\sR z^3<0$.
Weighted Cauchy--Schwarz together with $4c_2<\beta_*^2$ bounds the modulus of \eqref{pos:cross} by
$n E_W\|U\|\sqrt{L_0/c_2}$, where $L_0=\max\{1, c_2(1+\beta_*^2 r_{\mathrm d}^2)/(\beta_* c_1)\}$.
When $r_{\mathrm d}\ge 1/2$, completing the square costs $H_0 L_0/B^2$ in units of $n\|U\|^2$, which is
strictly less than $r_{\mathrm d}$ because $H_0=784/2047<1/2$ and the convex function
$c_1(1+\beta_*^2 r_{\mathrm d}^2)/(4\beta_*)-r_{\mathrm d}$ is negative at $r_{\mathrm d}=1/2$ and $1$,
immediately excluding a kernel via positive transport. When $r_{\mathrm d}<1/2$, we have $L_0=1$.

If $\alpha_h=m$, integrating the derivative term in \eqref{pos:cross} back to $\int\overline{U'}V_0'$ leaves
the trace coefficient $m(\bar z-\beta_*\bar z^2)$. Absorbing this term against $m c_1|W(0)|^2$ costs at most
\[
 \frac{m c_1|1-\beta_*\bar z|^2}{4B^2}|f(0)|^2
 \le \frac{m c_1(1+\beta_*^2-2\beta_* c_1)}{8\beta_* B^2}\|U\|^2
 < 0.084\,n\|U\|^2,
\]
using $|f(0)|^2\le\|U\|^2/(2\beta_*)$. The remaining integral in \eqref{pos:cross} has modulus at most
$n E_U\|W\|/\sqrt{c_2}$, since $\|V_0'\|^2+\beta_*^2\|V_0\|^2=\|W\|^2$ and $4c_2/0.91<\beta_*^2$.

Coupling ensures both components of a nonzero kernel are nonzero.
With $\|Z\|=1$, the strong component contributes at least
$nE^2-(c_1 n/(B\sqrt{c_2}))E=\tau(BE-\sqrt{H_0})^2-H_0\tau$, which combines with Step~1 and the spectral term
to establish \eqref{pos:joint}.

\emph{Step 3: Self-contained Airy bounds.}
For any $u_1,l_1>0$ we claim the Airy lower bound
\begin{equation}\label{pos:airy}
 u_1\|Z'\|^2+l_1\int_0^\infty x|Z|^2\,\dd x \ge g_{\mathrm{Ai}}(u_1 l_1^2)^{1/3}\|Z\|^2,
\end{equation}
with $g_{\mathrm{Ai}}=2.338$ for $Z(0)=0$ and $g_{\mathrm{Ai}}=1.018$ for an unrestricted trace.
Rescaling by $(u_1/l_1)^{1/3}$ reduces to $-\partial_x^2+x$ on $\RR_+$, whose lowest Dirichlet and Neumann
eigenvalues are the moduli of the first zeros of $\Ai$ and $\Ai'$~\cite[Table~9.9.1]{DLMF}.
For a self-contained rational verification, let $\phi''(s)=s\phi(s)$ with $\phi(0)=1$ and
$\phi'(0)=-h_*=-583/800$, and form partial sums $S_k(s)=\sum_{j=0}^k(a_j-h_* b_j)$ with $a_0=1, b_0=s$ and
$a_j=s^3 a_{j-1}/(3j(3j-1))$, $b_j=s^3 b_{j-1}/(3j(3j+1))$. Direct evaluation gives $S_5(-2.338)>0.0000289$,
$S_3'(-1.018)<-0.001034$, and $S_7'(7/2)>0.001221$; alternating-series monotonicity preserves the first two
signs for the full series, while $a_7'/b_7'>3/2$ and increasing ratios $(3j+3)(3j+1)/(3j(3j+2))>1$ preserve
$\phi'(7/2)>0$. Putting $g_{\mathrm D}=2.338$, any zero of $\phi$ in $[-g_{\mathrm D},0]$ would force two
zeros and a subsequent critical point (since $\phi(-g_{\mathrm D})>0, \phi(0)>0, \phi'(0)<0$), requiring total
length at least $3\pi/(2\sqrt{g_{\mathrm D}})>g_{\mathrm D}$ by Dirichlet and mixed Poincar\'e bounds.
On $(0,\infty)$, a first zero would force $\phi'<0$ and decreasing thereafter, contradicting $\phi'(7/2)>0$.
Hence $P(x)=\phi(x-g_{\mathrm{Ai}})>0$ on $[0,\infty)$ for either $g_{\mathrm{Ai}}$, and the identity
\[
 \|Z'\|^2+\int_0^\infty (x-g_{\mathrm{Ai}})|Z|^2\,\dd x
 = \int_0^\infty P^2|(Z/P)'|^2\,\dd x - \frac{P'(0)}{P(0)}|Z(0)|^2
\]
proves \eqref{pos:airy} by density (since $P'(0)<0$ at $g_{\mathrm{Ai}}=1.018$).
Applying \eqref{pos:airy} with $u_1=m c_2$ and $l_1=h_w$ in \eqref{pos:joint} gives the two lower bounds on
$\tau$ in \eqref{pos:freq}, because $g_{\mathrm{Ai}}(c_2 h_w^2)^{1/3}/H_0$ exceeds $2.06$ and $0.88$,
respectively.

\emph{Step 4: Zero-integral test for $|\lambda_0+m|<17\tau$.}
Put $X_0=\tau^{-1}\int_0^\infty x|Z|^2\,\dd x$, $Q_*=1-X_0/1.4$, and $u_0=H_0-h_w X_0$.
Since $H_0<0.384$ and $H_0<1.4 h_w$, \eqref{pos:joint} implies
\[
\begin{gathered}
 0\le u_0\le H_0 Q_*,\qquad 0\le Q_*\le 1,\\
 B\|Z_s'\|\le\frac{\sqrt{H_0}+\sqrt{u_0}}{\sqrt{c_2}},\qquad
 m(1+c_2\|Z'\|^2)\le\tau u_0.
\end{gathered}
\]
Set $L_{\mathrm{cut}}=12\tau$ and $y=x/L_{\mathrm{cut}}$, define $\chi(y)=(1-y)^2$ and $\psi(y)=6y(1-y)$ on
$[0,1]$ (zero for $y>1$), and put
\[
 c_0=L_{\mathrm{cut}}^{-1}\int_0^\infty \chi Z\,\dd x,\qquad F_0=\chi Z-c_0\psi,\qquad P_0(x)=\int_0^x F_0(s)\,\dd s.
\]
Then $F_0(0)=Z(0)$ and $P_0(0)=P_0(L_{\mathrm{cut}})=0$. Using $|c_0|\le(5L_{\mathrm{cut}})^{-1/2}$,
$\int\psi^2/x=3$, $\int x\psi^2=3L_{\mathrm{cut}}^2/5$, and $\sqrt{1-Q_*}\le 1-Q_*/2$,
\begin{align*}
 |(Z,F_0)| &\ge 1-X_0/6-\sqrt{X_0/20} \ge 0.501+0.365Q_*,\\
 |(xZ,F_0)|/\tau &\le X_0+\sqrt{36X_0/25} \le 2.82-2.11Q_*,\\
 \|F_0'\| &\le \|Z'\|+(2+\sqrt{12/5})/L_{\mathrm{cut}}.
\end{align*}
With $\Phi_R(y)=(1+2y)(1-y)^2$, we have
$P_0(L_{\mathrm{cut}}y)=L_{\mathrm{cut}}\int_0^1(1-r)^2[\Phi_R(y)-\mathbf 1_{r>y}]Z(L_{\mathrm{cut}}r)\,\dd r$,
whence
\begin{align*}
 \|P_0\|^2&\le \frac{L_{\mathrm{cut}}^2}{5}\int_0^1\bigl[\Phi_R^2+(1-2\Phi_R)(1-y)^5\bigr]\,\dd y\\
 &=\frac{L_{\mathrm{cut}}^2}{5}\left(\frac{13}{35}+\frac{1}{6}-\frac{11}{36}\right)
 <(2.588\tau)^2.
\end{align*}
Extending $Z$ by zero to $\RR$, the Fourier multipliers of $(J_z Z)'$ and $(R_z Z)'$ have squared modulus
$\xi^2/(c_1^2+(\xi\pm s_1)^2)\le c_1^{-2}$ (since $c_1^2+(\xi\pm s_1)^2-c_1^2\xi^2=(1\pm s_1\xi)^2\ge 0$ by
$c_1^2+s_1^2=1$), so $\|(J_z Z)'\|,\|(R_z Z)'\|\le 1/c_1$. Testing the $Z$-equation against $F_0$ and
integrating the exponential kernel and $Z_s$ against $P_0'$ by parts yields
\[
 |\lambda_0+m|\,|(Z,F_0)|
 \le |(xZ,F_0)|+\left(\frac{1}{c_1}+B\|Z_s'\|\right)\|P_0\| + m\|Z'\|\|F_0'\| + m|Z(0)|^2.
\]
Using $|Z(0)|^2\le 2\|Z'\|$ (the boundary term vanishes for $Z=U$) and $m<(\tau/0.88)^3$, the last two terms
divided by $\tau$ are bounded by
\[
 \frac{u_0}{c_2}+\frac{2u_0}{\sqrt{c_2}}+\frac{2+\sqrt{12/5}}{12}\sqrt{\frac{u_0}{0.88^3 c_2}}
 \le 1.90 Q_* + 0.32\sqrt{Q_*}.
\]
Since $1/c_1<1.161$, $c_1/(2c_2)<0.890$, and $\sqrt{0.384/c_2}<0.891$, the entire right-hand side divided by
$\tau$ is bounded by $8.13+2.63\sqrt{Q_*}-0.21Q_*<17(0.501+0.365Q_*)$, proving $|\lambda_0+m|<17\tau$.

Finally, Lemma~\ref{pos:sign} gives $t>0$. If $t\ge 0.238$, then $n\ge\tau>t/17\ge 0.014$, which contradicts
Lemma~\ref{lem:highfreq}. This establishes \eqref{pos:freq}.
\end{proof}

\subsection{Injectivity when velocity has the smaller diffusivity}
We now settle both half-line problems when $\alpha_v\le\alpha_h$ (or $w=v$ in Problem~\ref{hyp:second}).

\begin{proposition}\label{pos:weakv}
Let $\lambda_0=\sigma-\ii t$ with $\sigma\ge 0$ and $t\in\RR$.
On the domains of Section~\ref{sec:positive}, both of the following half-line problems admit only the zero
solution:
\begin{enumerate}
 \item Problem~\ref{hyp:first} with $0<\alpha_v\le\alpha_h$ and any real coupling $B\ge 1$ in place of $b$.
 \item Problem~\ref{hyp:second} with $w=v$, $q=h$, any $\alpha>0$, and any $\gamma\ge 0$.
\end{enumerate}
\end{proposition}

Take $\alpha_v=m\le n=\alpha_h$ in part~(1) and $\alpha=m$ in part~(2), and pass to the bilinear transpose of
\eqref{pos:dilated} with velocity $f$ and magnetic field $Y$.
Set $H_f=J_z f$ and $F=xf+H_f$, with $f(0)=0$ and $Y'(0)=zY(0)$. The transposed system reads
\begin{equation}\label{pos:transpose}
\begin{aligned}
 mL_z f+\ii z F+(\sigma-\ii t)f-\ii B Y &= 0,\\
 nL_z Y+\ii z(xY+R_z Y)+(\sigma-\ii t)Y-\ii B f &= 0.
\end{aligned}
\end{equation}
To cancel the $B$-coupling identically while keeping the $\sigma$-term nonnegative throughout $\sigma\ge 0$
and converting the inverse diffusion $L_{z,h}^{-1}$ in part~(2) into a positive Robin form, we multiply the
two equations directly by
\[
 Q_f=\bar F+(\mu_R+\ii\mu_I)\bar f,\qquad
 Q_Y=x\bar Y+R_z\bar Y+(\mu_R-\ii\mu_I)\bar Y,
\]
where the bar in $R_z\bar Y$ conjugates only $Y$ (not the kernel).
Exchanging integrations in $\int Y(J_{\bar z}\bar f)=\overline{\int f(R_z\bar Y)}$ gives the exact
cancellation identity
\begin{equation}\label{pos:cancel}
 \int_0^\infty Y Q_f\,\dd x = \overline{\int_0^\infty f Q_Y\,\dd x},
\end{equation}
so the coupling drops out of the combined real part. Furthermore, $(J_z g)'=g-z J_z g$ with $(J_z g)(0)=0$
implies $\sR\int g\overline{J_z g}=c_1\|J_z g\|^2$, and $\int Y R_z\bar Y=\int(J_z Y)\bar Y$ yields
\begin{equation}\label{pos:sigma}
\begin{aligned}
 \sigma\sR\int_0^\infty(f Q_f+Y Q_Y)\,\dd x
 &=\sigma\int_0^\infty(x+\mu_R)(|f|^2+|Y|^2)\,\dd x\\
 &\quad +\sigma c_1\bigl(\|J_z f\|^2+\|J_z Y\|^2\bigr)\ge 0
\end{aligned}
\end{equation}
whenever $\mu_R\ge 0$ and $\sigma\ge 0$. Set $z=(1-\ii h)/(1+\ii h)$ and $\delta=m^{1/3}$, and assign the
parameters (where $l_1$ enters the Airy bound \eqref{pos:airy} and $L_s$ sets the frequency scale):
\begin{equation}\label{pos:angles}
\begin{array}{c|ccccc}
 & h & \mu_R & \mu_I & l_1 & L_s\\ \hline
 0<t\le 3.5\delta & 0.36 & 14\delta & 0 & 3.1\delta & \delta\\
 t\ge 3.5\delta & 0.36 & 4.5t & 0.55t & 0.08t & t
\end{array}
\end{equation}

\begin{lemma}\label{pos:velocity}
For every $m>0$, $t>0$, and every nonzero $f$ of the regularity in Subsection~\ref{pos:dilation} with
$f(0)=0$, the parameters in \eqref{pos:angles} satisfy
\[
 \sR\int_0^\infty (m L_z f+\ii z F-\ii t f)Q_f\,\dd x > 0.
\]
\end{lemma}
\begin{proof}
Set $U_0=c_2\mu_R-s_2\mu_I>0$. Integrating by parts with $\overline{F'}=x\overline{f'}+2\bar f-\bar z\bar H_f$
and $-\bar z^3\int f'\bar H_f=\bar z^3\|f\|^2-\bar z^4\int f\bar H_f$ (both wall traces vanish since
$f(0)=H_f(0)=0$) gives
\begin{align*}
 \sR\int_0^\infty (L_z f)Q_f\,\dd x
 &=\int_0^\infty\bigl[(x+\mu_R+\sR z^3)|f|^2+(c_2 x+U_0)|f'|^2\bigr]\,\dd x\\
 &\quad -2s_2\sI\int_0^\infty f'\bar f\,\dd x + \sR\int_0^\infty(1-\bar z^4)f\bar H_f\,\dd x.
\end{align*}
Factor $H_f=e^{\ii s_1 x}v$, so $v(0)=0$, $f=e^{\ii s_1 x}(v'+c_1 v)$, and $\|f\|^2=\|v'\|^2+c_1^2\|v\|^2$.
Since $c_2^2+s_2^2=1$,
\[
 \sR\int_0^\infty(1-\bar z^4)f\bar H_f\,\dd x
 =2s_2^2 c_1\|v\|^2+2c_2 s_2\sI\int_0^\infty v'\bar v\,\dd x
 \ge \frac{s_2^2-s_2}{c_1}\|f\|^2,
\]
using the least eigenvalue of the real symmetric matrix
$\left(\begin{smallmatrix} 0 & -c_2 s_2\\ -c_2 s_2 & 2s_2^2\end{smallmatrix}\right)$ applied to
$(\|v'\|,c_1\|v\|)$. At $h=0.36$ we have $\sR z^3+(s_2^2-s_2)/c_1>-0.52$ and $\mu_R\ge 14\delta$, so
$m(\mu_R-0.52)\ge -(0.52^2/56)\delta^2>-0.005\delta^2$. Completing the square in $f'-\ii s_2 f/U_0$ and
applying the Dirichlet case of \eqref{pos:airy} gives
\[
 m\sR\int_0^\infty(L_z f)Q_f\,\dd x + l_1\int_0^\infty x|f|^2\,\dd x\ge c_*\|f\|^2,
\]
with $c_*=2.338\delta(U_0 l_1^2)^{1/3}-s_2^2\delta^3/U_0-0.005\delta^2$.

Putting $E_v=|v'|^2+c_1^2|v|^2$ and $J_v=\sI\int_0^\infty v'\bar v\,\dd x$, integration by parts gives
$\|F\|^2=\int x^2 E_v$, $\int F\bar f=\int x E_v-\ii J_v$, and $\int x|f|^2=\int x E_v-c_1\|v\|^2$.
Dropping the nonnegative term $c_1 l_1\|v\|^2$ yields
\[
 \sR\int_0^\infty(m L_z f+\ii z F-\ii t f)Q_f\,\dd x
 \ge \int_0^\infty P(x)E_v\,\dd x + q_{\mathrm p} J_v,
\]
where $P(x)=s_1 x^2+p_{\mathrm p}x+c_{\mathrm p}$ with $p_{\mathrm p}=s_1\mu_R-c_1\mu_I-l_1$,
$q_{\mathrm p}=c_1\mu_R+s_1\mu_I+t$, and $c_{\mathrm p}=t\mu_I+c_*$.
In the two rows of \eqref{pos:angles}, we have $p_{\mathrm p}/L_s\ge \tilde p_0$,
$c_{\mathrm p}/L_s^2\ge c_0$, and $|q_{\mathrm p}|/L_s\le q_0$, with triples
$(\tilde p_0,c_0,q_0)=(5.82,6.44,14.29)$ and $(2.36,0.54,4.82)$, respectively (using concavity of
$c_{\mathrm p}/t^2$ in $\delta/t\in[0,2/7]$ in row~2).

Change variables to $y=\int_0^x P(r)^{-1}\,\dd r\in(0,L_P)$. Since $v(0)=0$ and $v\in H^1(0,\infty)$ with
$\int P|v'|^2<\infty$, setting $w(y)=e^{\ii q_{\mathrm p}y/2}v(x)\in H_0^1(0,L_P)$ gives
\[
 \int_0^\infty P|v'|^2\,\dd x + q_{\mathrm p}J_v
 =\int_0^{L_P}\bigl(|w_y|^2-q_{\mathrm p}^2|w|^2/4\bigr)\,\dd y,
\]
which is nonnegative by Dirichlet Poincar\'e provided $|q_{\mathrm p}|L_P<2\pi$.
Putting $r=1-4s_1 c_0/\tilde p_0^2\in(0,1)$ and using $\xi=x/L_s$ followed by
$u=\tilde p_0/(2s_1\xi+\tilde p_0)$ gives $L_P\le (2/(\tilde p_0 L_s))\int_0^1(1-ru^2)^{-1}\,\dd u$.
For later reuse as well, note that for every real $r<1$,
\begin{equation}\label{pos:atanh}
 \frac{1}{1-r/3}\le\int_0^1\frac{\dd u}{1-ru^2}
 \le B(r):=\frac{3465-5460r+2163r^2-128r^3}{105(1-r)(33-30r+5r^2)}.
\end{equation}
The lower bound is Jensen's inequality. For the upper bound (equality at $r=0$), set
$\Pi_0(s)=s(1-s)(33s^2-30s+5)^2$. The roots of $33s^2-30s+5$ lie inside $(0,1)$, so $\Pi_0(1/r)<0$ for all
real $r<1, r\ne 0$ while $\Pi_0(s)\ge 0$ on $[0,1]$; thus the degree-$5$ polynomial
$(1-\Pi_0(s)/\Pi_0(1/r))/(1-rs)$ majorizes $(1-rs)^{-1}$ on $[0,1]$, and integrating at $s=u^2$ yields $B(r)$.
At $h=0.36$ we have $s_1=225/353$, giving $2q_0 B(r)/\tilde p_0<6.179$ and $6.247$ in the two rows, both
strictly below $2\pi$. Finally, $c_1^2\int P|v|^2>0$ for any nonzero $f$.
\end{proof}

Turning to the magnetic component, set $T_{\mathrm m}=R_z\bar Y$, so $T_{\mathrm m}'=z T_{\mathrm m}-\bar Y$
and $Q_Y'=(x+\mu_R-\ii\mu_I)\overline{Y'}+z T_{\mathrm m}$. Integrating by parts via
$\bar z\int Y' T_{\mathrm m}=-\bar z Y(0)T_{\mathrm m}(0)-\int Y T_{\mathrm m}+\bar z\|Y\|^2$ cancels both the
nonlocal part of the Robin trace and the mass term $\int Y T_{\mathrm m}$, leaving the strictly positive Robin
form
\begin{equation}\label{pos:robin}
\begin{aligned}
 \mathcal B_z(Y)&:=\sR\int_0^\infty (L_z Y)Q_Y\,\dd x\\
 &\phantom{:}=\int_0^\infty\bigl[(x+c_1+\mu_R)|Y|^2+(c_2 x+V_0)|Y'|^2\bigr]\,\dd x\\
 &\quad +(c_1\mu_R+s_1\mu_I)|Y(0)|^2,
\end{aligned}
\end{equation}
where $V_0=c_2\mu_R+s_2\mu_I>0$ for both rows of \eqref{pos:angles}.

\begin{proof}[Proof of Proposition~\ref{pos:weakv}, part~(2)]
If a nonzero kernel exists, then $t>0$ by Lemma~\ref{pos:sign}, and the dilated bilinear transpose at the
angle of \eqref{pos:angles} gives a nonzero $f$ solving
\[
 mL_z f+\ii z F+(\sigma-\ii t)f+\gamma Y=0,\qquad Y=L_{z,h}^{-1}f,
\]
since $L_{z,h}^{-1}$ is bilinearly symmetric and transfers $xf\in L^2$ to $xY,xY'\in L^2$ with $Y'(0)=zY(0)$.
By \eqref{pos:cancel} and \eqref{pos:robin},
\[
 \sR\int_0^\infty Y Q_f\,\dd x = \sR\int_0^\infty f Q_Y\,\dd x = \mathcal B_z(Y)\ge 0.
\]
Multiplying the equation by $Q_f$ and taking real parts therefore contradicts \eqref{pos:sigma} and
Lemma~\ref{pos:velocity}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pos:weakv}, part~(1)]
Suppose a nonzero kernel exists. Then Lemma~\ref{pos:window} supplies the parameter window \eqref{pos:freq},
and we take a nonzero solution of \eqref{pos:transpose} at the dilation \eqref{pos:angles}.
By \eqref{pos:cancel}, \eqref{pos:sigma}, and Lemma~\ref{pos:velocity}, it suffices to prove
\[
 n\mathcal B_z(Y)+\sR\int_0^\infty\bigl[\ii z(xY+R_z Y)-\ii t Y\bigr]Q_Y\,\dd x\ge 0.
\]
Put $M_Y=\|Y\|$ and $X_Y=\|xY\|$. Split $R_z=R_c+\ii R_s$ into real and imaginary parts and set
$K_0=R_c-(c_1/s_1)R_s$. Writing $u=xY+R_c Y$ and $v=R_s Y$, we have
$(u+\ii v)(\bar u+\ii\bar v)=|u|^2-|v|^2+2\ii\sR(u\bar v)$, so multiplying by $\ii z=s_1+\ii c_1$ and using
$c_1^2+s_1^2=1$ gives
\begin{equation}\label{pos:quadratic}
\begin{aligned}
 &\sR\left[\ii z\int_0^\infty(xY+R_z Y)(x\bar Y+R_z\bar Y)\,\dd x\right]
 =s_1\|xY+K_0 Y\|^2 - s_1^{-1}\|R_s Y\|^2\\
 &\qquad \ge W_0 X_Y^2,\qquad W_0=s_1\left(1-\frac{1}{4c_1^2}\right)>0.
\end{aligned}
\end{equation}
Indeed, the symmetric kernel of $2\sR\int x\bar Y K_0 Y$ is $\min(x,y)\sR(\ii z e^{-z|x-y|})/s_1$; writing
$\min(x,y)=\int_0^\infty\mathbf 1_{x>u}\mathbf 1_{y>u}\,\dd u$ and extending truncated functions by zero to
$\RR$, the convolution factor has nonnegative Fourier multiplier
$\sR(2\ii z^2/(s_1(z^2+\xi^2)))=2s_2\xi^2/(s_1|z^2+\xi^2|^2)\ge 0$.
Meanwhile, bounding $|\sin(s_1(y-x))|\le s_1(y-x)$ and writing $Y(y)=y^{-1}(yY(y))$ gives the Hilbert--Schmidt
bound
\[
 \|R_s Y\|^2\le X_Y^2\int_0^\infty e^{-2c_1 v}s_1^2 v^2\int_v^\infty y^{-2}\,\dd y\,\dd v
 =\frac{s_1^2}{4c_1^2}X_Y^2,
\]
proving \eqref{pos:quadratic}.

Setting $d_{\mathrm m}=s_1\mu_R+c_1\mu_I$ and $k_{\mathrm m}=c_1\mu_R-s_1\mu_I$, the remaining transport terms
are
\begin{equation}\label{pos:linear}
 d_{\mathrm m}\int_0^\infty x|Y|^2\,\dd x - t\mu_I M_Y^2
 +\sR\int_0^\infty\bigl[(d_{\mathrm m}+\ii k_{\mathrm m})R_z Y + \ii t R_{\bar z}Y\bigr]\bar Y\,\dd x,
\end{equation}
where $R_{\bar z}$ arises from conjugating $-\ii t Y R_z\bar Y$ prior to taking real parts.
At $h=0.36$, denote division by the magnetic scale $L_1$ with a hat, matching rows~1 and~2 of \eqref{pos:ric}:
\[
\begin{array}{c|c|c|c}
 & L_1 & (\widehat\mu_R,\widehat\mu_I,\widehat t) & (H_1,d_1,P,k_0)\\ \hline
 0<t\le 3.5\delta & 14\delta & (1,0,[0,1/4]) & (0.1,0.63,0,1.03)\\
 t\ge 3.5\delta & t & (4.5,0.55,1) & (0.12,3.29,1,4.12)
\end{array}
\]
We first bound $n\mathcal B_z(Y)+W_0 X_Y^2-t\mu_I M_Y^2$ from below by $H_1 L_1 M_Y^2$.
In row~1, \eqref{pos:freq} gives $n c_1>2.06\delta c_1>0.1 L_1$.
In row~2, integration by parts gives $2X_Y\|Y'\|\ge M_Y^2$, so
$n V_0\|Y'\|^2+W_0 X_Y^2\ge \sqrt{n V_0 W_0}\,M_Y^2$; using $n\ge\tau>t/17$ and $t<0.238$ from
\eqref{pos:freq},
\begin{align*}
 &\frac{n(c_1+\mu_R)-t\mu_I+\sqrt{n V_0 W_0}}{t}\\
 &\qquad \ge \frac{c_1}{17}+\left(\frac{4.5}{17}-0.55\right)0.238+\sqrt{\frac{(4.5c_2+0.55s_2)W_0}{17}} > 0.12.
\end{align*}
Extending $Y$ by zero to $\RR$ and using $c_1\widehat d_{\mathrm m}-s_1\widehat k_{\mathrm m}=\widehat\mu_I$,
Lemma~\ref{lem:fourier_quartic} (with $r_1=\widehat\mu_R$, $r_2=\widehat\mu_I$, $j_0=\widehat t$) bounds the
real Fourier symbol of the nonlocal terms in \eqref{pos:linear} divided by $L_1$:
\[
 \frac{\widehat\mu_I-\widehat k_{\mathrm m}\xi}{1+2s_1\xi+\xi^2}
 +\frac{\widehat t(s_1-\xi)}{1-2s_1\xi+\xi^2}
 \ge \frac{P-K_{\mathrm m}\xi}{1+\xi^2},\qquad K_{\mathrm m}=\widehat k_{\mathrm m}+\widehat t.
\]
The right-hand side is the real symbol of $(P+\ii K_{\mathrm m})R_1$.
Since $\widehat d_{\mathrm m}\ge d_1$ and $|K_{\mathrm m}|\le k_0$, the remaining lower bound divided by $L_1$
is
\[
 \int_0^\infty (H_1+d_1 x)|Y|^2\,\dd x + \sR\int_0^\infty(P+\ii K_{\mathrm m})(R_1 Y)\bar Y\,\dd x.
\]
Setting $v=R_1 Y$ gives $Y=v-v'$, so Lemma~\ref{lem:comp_form} with $a_*=1$ yields nonnegativity in both
ranges. Lemma~\ref{pos:velocity} then forces $f\equiv 0$, and \eqref{pos:transpose} gives $Y\equiv 0$ since
$B\ge 1$, a contradiction.
\end{proof}
\subsection[Magnetic wall modes and the frequency window]{Magnetic wall-mode restrictions and the imaginary-axis window}\label{sec:mag-window}
When $\alpha_h<\alpha_v$ (or $w=h$ in Problem~\ref{hyp:second}), the less diffusive field satisfies the Robin
condition $W'(0)=W(0)$, so the Dirichlet lower bound $g_{\mathrm{Ai}}=2.338$ in \eqref{pos:airy} is unavailable
for that component. Proposition~\ref{prop:weakmag} first restricts the spectral parameter in the closed right
half-plane, and Proposition~\ref{prop:mag-window} then narrows the imaginary axis to $0<t<0.1$ and $0<T<1.4$,
preparing for the moment method in Subsections~\ref{app:comparison}--\ref{sec:finiteinteger} and the
continuation in Subsection~\ref{sec:obligations}.

At the dilation $z=(56-33\ii)/65$ of Lemma~\ref{pos:window}, recall
\[
 c_{1,0}=\frac{56}{65},\qquad s_{1,0}=\frac{33}{65},\qquad
 H_0=\frac{c_{1,0}^2}{4(c_{1,0}^2-s_{1,0}^2)}=\frac{784}{2047}.
\]

\begin{proposition}[Restrictions on a magnetic wall mode]\label{prop:weakmag}
Let $\sR\lambda_0\ge 0$ with $\lambda_0=\sigma-\ii t$.
\begin{enumerate}
 \item In Problem~\ref{hyp:first} with $m=\alpha_h<\alpha_v=n$, $B=b\ge 1$, and $\Gamma=B^2/n$, any nonzero
solution must satisfy
 \begin{equation}\label{eq:magfinite}
  \Gamma\bigl(m+0.88 H_0 m^{1/3}\bigr)<H_0,\qquad
  |\lambda_0+m|<\frac{17}{\Gamma},\qquad 0<t<0.238.
 \end{equation}
 \item In Problem~\ref{hyp:second} with $w=h$, $q=v$, $\alpha>0$, and $\gamma\ge 0$, any nonzero solution
requires $\gamma>0$ and
 \begin{equation}\label{eq:magfast}
  \gamma<\frac{H_0}{\alpha+0.88 H_0\alpha^{1/3}},\qquad
  |\lambda_0+\alpha|<\frac{17}{\gamma},\qquad 0<t<0.238.
 \end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
For part~(1), apply Lemma~\ref{pos:window} with $Z=W$ and $\tau=1/\Gamma$.
Retaining the mass term $m$ in \eqref{pos:joint} and bounding $m c_2\|W'\|^2+0.274\int x|W|^2$ by the
free-trace Airy inequality \eqref{pos:airy} ($g_{\mathrm{Ai}}=1.018$) yields the first inequality of
\eqref{eq:magfinite}, since $1.018(c_2\cdot 0.274^2)^{1/3}>0.88 H_0$.
The remaining bounds follow directly from \eqref{pos:freq} and Lemma~\ref{pos:sign}.

For part~(2), if $\gamma=0$, applying $K$ to $(\lambda_0+\ii(x+K)+\alpha D_h)W=0$ gives
$(\lambda_0+\ii x+\alpha L)(KW)=0$ with $(KW)(0)=0$ (since $K(LW)=L(KW)$ by $W'(0)=W(0)$); taking real parts
against $KW$ forces $KW=0$ and hence $W=0$. Assume $\gamma>0$, and take a normalized dilated solution $W$
($\|W\|=1$) at each ray used in Lemma~\ref{pos:window}. Setting $V_z=L_{z,v}^{-1}W$, $B_N=\sqrt{\gamma N}$,
and $U_N=\ii B_N V_z/N$ gives an exact magnetic equation in \eqref{pos:dilated} with velocity diffusivity $N$
and magnetic diffusivity $\alpha$, while the velocity residual $[\lambda_0+\ii z(x+R_z)]U_N$ is $O(N^{-1/2})$
in $L^2$ because $L_{z,v}^{-1}$ preserves the first moment. Because the test pairs of Lemma~\ref{pos:window}
stay uniformly bounded as $N\to\infty$, \eqref{pos:joint} passes to the limit with a weak inequality and
$\tau=1/\gamma$, and the strict numerical margin $1.018(c_2\cdot 0.274^2)^{1/3}>0.88 H_0$ still holds.
Likewise, the zero-integral test acts only on the exact magnetic equation with $B_N\|U_N'\|=\gamma\|V_z'\|$,
giving $|\lambda_0+\alpha|<17/\gamma$, while for $t\ge 0.238$ the high-frequency test of
Lemma~\ref{lem:highfreq} leaves a strictly positive magnetic derivative term as $N\to\infty$, proving
\eqref{eq:magfast}.
\end{proof}

We now tighten the window on the imaginary axis $\sigma=0$.

\begin{proposition}\label{prop:mag-window}
Suppose there is a nonzero solution at $\lambda_0=-\ii t$ in either of the following cases:
\begin{enumerate}
 \item In \eqref{eq:finitewall}, take $m=\alpha_h<n=\alpha_v$, $B=b\ge 1$, and put $\tau=n/B^2$.
 \item In \eqref{eq:fastwall}, take $w=h$, $q=v$, $m=\alpha>0$, $\gamma>0$, and put $\tau=1/\gamma$.
\end{enumerate}
With $e=m^{1/3}$, $r=e/\tau$, and $T=t/\tau$, the parameters must satisfy
\begin{equation}\label{win:range}
\begin{gathered}
 0<m<\frac{1}{80000},\qquad e<0.02325,\qquad r<\frac{1}{0.88},\qquad \frac{m}{\tau}<0.001,\\
 0<t<0.1,\qquad 0<T<1.4.
\end{gathered}
\end{equation}
\end{proposition}

By Lemma~\ref{pos:commoncut} and Proposition~\ref{prop:weakmag}, we already have $0<m<1/80000$, $e<0.02325$,
$r<1/0.88$, $m/\tau=e^2 r<0.001$, and $0<t<\min(0.238,17\tau)$.
Moreover, just as in the proof of Proposition~\ref{prop:weakmag}, any exclusion for case~(1) that retains a
strictly positive term depending on the magnetic component $f$ alone extends automatically to case~(2) by
approximating with $n=N\to\infty$, $B=\sqrt{\gamma N}$, and $Y_N=\ii B L_{z,v}^{-1}f/N$ (whose velocity
residual is $O(N^{-1/2})$ in $L^2$ and pairs against $O(N^{-1/2})$ tests to give $O(N^{-1})$ error).

Pass to the bilinear transpose of \eqref{pos:dilated} at $\sigma=0$, denoting velocity by $Y$ ($Y(0)=0$) and
magnetic field by $f$ ($f'(0)=zf(0)$), and setting $H_f=R_z f$ and $F_f=xf+H_f$:
\begin{equation}\label{win:transpose}
\begin{aligned}
 mL_z f+\ii(z F_f-t f)-\ii B Y &= 0,\\
 nL_z Y+\ii z(xY+J_z Y)-\ii t Y-\ii B f &= 0.
\end{aligned}
\end{equation}
Testing the first equation against $\bar F_f$ forces the matching test $x\bar Y+J_z\bar Y$ in the second
equation to cancel the coupling, which requires the following lower bound on the quadratic velocity transport
form.

\begin{lemma}\label{win:quadratic}
At the dilation $h=0.332$ ($z=(1-\ii h)/(1+\ii h)=c_1-\ii s_1$), every $Y\in L^2(0,\infty)$ with $xY\in L^2$
satisfies
\[
 \sR\left[\ii z\int_0^\infty (xY+J_z Y)(x\bar Y+J_z\bar Y)\,\dd x\right] \ge -0.01\,s_1\|Y\|^2.
\]
\end{lemma}
\begin{proof}
Set $v=J_z J_{\bar z}Y$. Because $J_z$ and $J_{\bar z}$ commute, we have $v(0)=v'(0)=0$, $J_z Y=v'+\bar z v$,
$J_z\bar Y=\overline{J_{\bar z}Y}=\bar v'+\bar z\bar v$, and $Y=(J_z Y)'+z J_z Y=v''+2c_1 v'+v$.
Writing $U_1=xY+v'$, observe that
$(U_1+\bar z v)(\bar U_1+\bar z\bar v)=|U_1|^2+\bar z^2|v|^2+2\bar z\sR(U_1\bar v)$.
Multiplying by $\ii z$ and noting that $\ii z\cdot 2\bar z=2\ii$ is purely imaginary while
$\ii z\bar z^2=\ii\bar z=-s_1+\ii c_1$ yields
\[
 s_1^{-1}\sR\left[\ii z\int_0^\infty(xY+J_z Y)(x\bar Y+J_z\bar Y)\,\dd x\right]
 =\|xY+v'\|^2-\|v\|^2.
\]
Writing $xY+v'=(xv')'+2c_1 xv'+xv$ and integrating by parts using $v(0)=v'(0)=0$ shows
$\|(xv')'\|^2=\|xv''\|^2$, $\sR\int(xv')'(x\bar v')=0$, $2\sR\int(xv')'(x\bar v)=-2\|xv'\|^2+\|v\|^2$, and
$4c_1\sR\int x^2 v'\bar v=-4c_1\int x|v|^2$. Since $4c_1^2-2=2c_2$, we obtain
\[
 \|xY+v'\|^2-\|v\|^2 = \|xv''\|^2+2c_2\|xv'\|^2+\|xv\|^2-4c_1\int_0^\infty x|v|^2\,\dd x,
\]
and likewise $\|Y\|^2=\|v''\|^2+2c_2\|v'\|^2+\|v\|^2$. Set $P_x=x^2+0.01$ and $k_v=2c_1$, and add to the
integrand the derivative of $a|v|^2+2c\sR(\bar v v')+d|v'|^2$, where
\begin{align*}
 a(x)&=-1.21/x+0.44-1.68x+k_v x^2,\\
 c(x)&=-0.075/x+0.5-0.8x+x^2,\\
 d(x)&=-0.008/x+0.04-0.075x+k_v x^2.
\end{align*}
The boundary term vanishes at $x=0$ (since $v(0)=v'(0)=0$ and $v''\in L^2$) and at infinity by weighted
cutoff. The resulting Hermitian matrix on $(v,v',v'')$ is
\[
 \begin{pmatrix}
  P_x-4c_1 x+a' & a+c' & c\\
  a+c' & 2c_2 P_x+2c+d' & d\\
  c & d & P_x
 \end{pmatrix}.
\]
After congruence by $\operatorname{diag}(x,x,1)$, its leading principal minors at $x=0$ are $1.21$,
$0.004055$, and $0.00000811$, and its determinant $D_8(x)$ has degree at most $8$.
Forming $(1+y)^8 D_8((a_1+b_1 y)/(1+y))$ on $(a_1,b_1)=(0,0.045),(0.045,0.3),(0.3,2.2)$ and $D_8(2.2+y)$ gives
minimum coefficients (multiplied by $10^9$ and floored) equal to $255$, $255$, $337955$, and $140555872$,
respectively. Hence the matrix stays positive definite on $(0,\infty)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:mag-window}]
Suppose for contradiction that $T\ge T_0=1.4$, and set $u_{\mathrm m}=m/t^3$.
From $r<1/0.88$ and $e<0.02325$ we have
\[
 T u_{\mathrm m}\le T_0(0.88 T_0)^{-3},\qquad \frac{m}{t^2}\le M_1=0.0154,\qquad \frac{m}{t}\le M_2=0.00044.
\]
Fix the rational parameters
\[
\begin{gathered}
 h=0.332,\quad \mu_R=\mu_X=2.93,\quad \mu_I=0.79,\quad \mu_Y=0.86,\\
 \lambda_0^{\mathrm D}=0.28,\quad \lambda_1^{\mathrm D}=\frac{(\lambda_0^{\mathrm D})^2}{4\cdot 0.156},\quad W_{\mathrm m}=0.148,\quad H_b=0.1,\quad P_b=0.6.
\end{gathered}
\]
With $\zeta=\mu_R+\ii\mu_I$ and $\xi=\mu_X+\ii\mu_Y$, multiply the two equations of \eqref{win:transpose}
directly by
\[
 \bar F_f+t\zeta\bar f+\ii\lambda_0^{\mathrm D}B\bar Y,\qquad x\bar Y+J_z\bar Y+t\bar\xi\bar Y,
\]
integrate over $(0,\infty)$, and take the sum of real parts. Because
$\int Y\bar H_f=\overline{\int f J_z\bar Y}$, the leading coupling cancels, leaving the new mixed coupling and
magnetic transport terms
\[
 \lambda_0^{\mathrm D}B^2\|Y\|^2 + B\sR\int_0^\infty\bigl(-\lambda_0^{\mathrm D}z F_f + t w_0 f\bigr)\bar Y\,\dd x,\qquad
 w_0=\lambda_0^{\mathrm D}+\ii(\bar\zeta-\bar\xi)=0.21.
\]
Completing the square using $\lambda_1^{\mathrm D}B^2\|Y\|^2$
($0<\lambda_1^{\mathrm D}<\lambda_0^{\mathrm D}$) leaves the magnetic transport lower bound
\[
 \alpha_0\|F_f\|^2 + t\sR\int_0^\infty(p_{\mathrm m}+\ii Q_{\mathrm m})F_f\bar f\,\dd x + t^2 c_0\|f\|^2,
\]
where $\alpha_0=s_1-(\lambda_0^{\mathrm D})^2/(4\lambda_1^{\mathrm D})$,
$p_{\mathrm m}+\ii Q_{\mathrm m}=\ii(z\zeta+1)+\lambda_0^{\mathrm D}z\bar w_0/(2\lambda_1^{\mathrm D})$, and
$c_0=\mu_I-|w_0|^2/(4\lambda_1^{\mathrm D})=0.70225$.

For the diffusion forms, set $U_\zeta=c_2\mu_R-s_2\mu_I>0$, $V_\xi=c_2\mu_X+s_2\mu_Y>0$,
$k_w=c_1\mu_R-s_1\mu_I>0$, $d_*=s_1\mu_X+c_1\mu_Y$, and $k_*=c_1\mu_X-s_1\mu_Y$.
Using $H_f'=zH_f-f$ and $\int f'\bar H_f=-f(0)\bar H_f(0)-\bar z\int f\bar H_f+\|f\|^2$,
\begin{align*}
 &\sR\int_0^\infty (L_z f)(\bar F_f+t\zeta\bar f)\,\dd x\\
 &\qquad =\int_0^\infty\bigl[(x+t\mu_R+\sR\bar z^3)|f|^2+(c_2 x+t U_\zeta)|f'|^2\bigr]\,\dd x\\
 &\qquad\quad +\sR\int_0^\infty(1-\bar z^4)f\bar H_f\,\dd x + t k_w|f(0)|^2
  +\sR\bigl[(\bar z-\bar z^3)f(0)\bar H_f(0)\bigr].
\end{align*}
Extend $f$ by zero. For the term $\int f\bar H_f$, Plancherel gives the conjugate of the symbol
$r_z(\xi)=(z-\ii\xi)^{-1}$ of $R_z$. This symbol lies on the circle of center and radius $1/(2c_1)$.
Since $1-\bar z^4$ has real part $2s_2^2$ and modulus $2s_2$, the mass coefficient satisfies
\[
 \sR\{\bar z^3+(1-\bar z^4)\overline{r_z(\xi)}\}
 \ge c_1(1-4s_1^2)-s_2(1-s_2)/c_1.
\]
Completing the wall trace square costs $s_1^2|H_f(0)|^2/(t k_w)$.
For velocity, $(J_z\bar Y)'=\bar Y-z J_z\bar Y$ and $Y(0)=0$ yield
\begin{align*}
 &\sR\int_0^\infty(L_z Y)(x\bar Y+J_z\bar Y+t\bar\xi\bar Y)\,\dd x\\
 &\qquad =\int_0^\infty\bigl[(x+c_1+t\mu_X)|Y|^2+(c_2 x+t V_\xi)|Y'|^2-2s_2\sI(Y'\bar Y)\bigr]\,\dd x.
\end{align*}
The mixed diffusion term $m\sR\int(L_z f)(\ii\lambda_0^{\mathrm D}B\bar Y)$ integrates by parts (using
$Y(0)=0$) with cost at most $\lambda_0^{\mathrm D}m B\int(|fY|+|f'Y'|)$.
Absorbing the $fY$ piece against $0.0002\,t^2\|f\|^2$ and the $f'Y'$ piece against
$m\int(c_2 x+t U_\zeta)|f'|^2$ (using $m B^2/(n t^2)=T u_{\mathrm m}$ and $y=x/t$) leaves a velocity
derivative coefficient of at least
\[
 n t\left(c_2 y + V_\xi - \frac{(\lambda_0^{\mathrm D})^2 T_0(0.88 T_0)^{-3}}{4 U_\zeta}\right)
 \ge n t(c_2 y + V_1),\qquad V_1=1.466.
\]
Retaining $m t\mu_R\|f\|^2>0$, the magnetic losses are $t^2 L_1\|f\|^2+t L_2|H_f(0)|^2$, while
Lemma~\ref{win:quadratic} and $B\ge 1$ leave a velocity mass coefficient from
$\lambda_0^{\mathrm D}B^2\|Y\|^2$ of at least $B^2 W_0\|Y\|^2$, where
\begin{align*}
 L_1&=0.0002 + M_1\bigl[s_2(1-s_2)/c_1 - c_1(1-4s_1^2)\bigr]_+, & L_2&=\frac{M_1 s_1^2}{k_w},\\
 W_0&=\lambda_0^{\mathrm D}-\lambda_1^{\mathrm D}-\frac{(\lambda_0^{\mathrm D})^2 M_2^2}{0.0008}-0.01 s_1 > W_{\mathrm m}.
\end{align*}

We now verify nonnegativity of the magnetic transport, velocity diffusion, and velocity transport pieces using
the Riccati criterion for
\begin{equation}\label{win:scalar}
 \int_0^\infty\bigl(P_{\mathrm r}|v'|^2+\mathcal L_{\mathrm r}|v|^2\pm 2\sqrt{\mathcal K_{\mathrm r}}\sI(v'\bar v)\bigr)\,\dd x + \beta_{\mathrm r}|v(0)|^2\ge 0,
\end{equation}
which holds whenever a real function $\varpi$ satisfies
$P_{\mathrm r}(\mathcal L_{\mathrm r}-\varpi')-\varpi^2-\mathcal K_{\mathrm r}\ge 0$ and
$\varpi(0)\le\beta_{\mathrm r}$ (or $\varpi|v|^2\to 0$ at $0$ when $v(0)=0$).

\emph{(i) Magnetic transport.} Factor $H_f=e^{-\ii s_1 x}v$, so $f=e^{-\ii s_1 x}(c_1 v-v')$ and
$E_v=|v'|^2+c_1^2|v|^2$, giving $\|F_f\|^2=\int x^2 E_v+\int(4c_1 x+2)|v|^2$, $\|f\|^2=\int E_v+c_1|v(0)|^2$,
$\sR\int F_f\bar f=\int x E_v+2c_1\|v\|^2+|v(0)|^2/2$, and $\sI\int F_f\bar f=\sI\int v'\bar v$.
Scaling $y=x/t$, dividing by $t$, and dropping nonnegative terms gives \eqref{win:scalar} with
$P_{\mathrm r}=\alpha_0 y^2+p_{\mathrm m}y+c_0-L_1$, $\mathcal L_{\mathrm r}=2\alpha_0$,
$\mathcal K_{\mathrm r}=Q_{\mathrm m}^2/4$, and $\beta_{\mathrm r}=p_{\mathrm m}/2-L_2$.
Substitution gives $\alpha_0>0.442$, $p_{\mathrm m}>1.306$, $c_0-L_1>0.6959$, $\beta_{\mathrm r}>0.65$, and
$|Q_{\mathrm m}|/2<1.8404$. Choosing $\varpi=N_1/D_1=(0.325-1.14y-2.86y^2-0.88y^3)/(0.5+1.78y+y^2)$ yields
$\varpi(0)=0.65\le\beta_{\mathrm r}$, positive coefficients for $D_1^2(0.884-\varpi')$, and
\begin{align*}
 D_1^2\bigl[P_{\mathrm r}(\mathcal L_{\mathrm r}-\varpi')-\varpi^2-\mathcal K_{\mathrm r}\bigr]
 &\ge 0.00064 + y(0.038-0.083y+0.07y^2)\\
 &\quad + y^3(0.236-0.186y+0.045y^2) > 0,
\end{align*}
as both quadratic factors have negative discriminant.

\emph{(ii) Velocity diffusion.} Allocate $(T_0/T)B^2 W_{\mathrm m}\|Y\|^2=n T_0 W_{\mathrm m}\|Y\|^2/t$ to the
velocity derivative term. Rescaling by $y=x/t$, dividing by $n$, setting $x_1=c_2 y/V_1$, and dividing by
$c_2$ yields \eqref{win:scalar} with $v(0)=0$, $P_{\mathrm r}=1+x_1$,
$\mathcal L_{\mathrm r}=T_0 W_{\mathrm m}V_1/c_2^2>3.75$, and $\mathcal K_{\mathrm r}=s_2^2/c_2^2<11.35$.
Taking $\varpi(x_1)=1/x_1+(0.8-4.25x_1)/(2+x_1)$ (no boundary cost since $|v|^2/x_1\to 0$) yields
\begin{align*}
 &x_1(2+x_1)^2\bigl[P_{\mathrm r}(\mathcal L_{\mathrm r}-\varpi')-\varpi^2-\mathcal K_{\mathrm r}\bigr]\\
 &\qquad \ge (0.8-2.34x_1+2x_1^2)+x_1^2(8.2-10.6625x_1+3.75x_1^2)>0.
\end{align*}

\emph{(iii) Velocity transport.} After Lemma~\ref{win:quadratic}, the remaining velocity transport terms equal
$-t^2\mu_Y\|Y\|^2$ plus
\[
 t\left[d_*\int_0^\infty x|Y|^2\,\dd x + \sR\int_0^\infty\bigl((d_*+\ii k_*)J_z Y + \ii J_{\bar z}Y\bigr)\bar Y\,\dd x\right].
\]
Exchanging integration order applies row~3 of Lemma~\ref{lem:fourier_quartic} and Lemma~\ref{lem:comp_form} to
$\bar Y$, bounding the bracketed expression from below by $-H_b\|Y\|^2$.
Combining the leftover $(1-T_0/T)B^2 W_{\mathrm m}\|Y\|^2$, the velocity diffusion mass
$n(c_1+t\mu_R)\|Y\|^2=(B^2 t/T)(c_1+t\mu_R)\|Y\|^2$, and the transport loss $-t(H_b+t\mu_Y)\|Y\|^2$, the total
velocity mass coefficient multiplied by $T/B^2$ is at least
\[
 W_{\mathrm m}(T-T_0) + t\bigl[c_1+t\mu_R - T(H_b+t\mu_Y)/B^2\bigr] > 0,
\]
because $B\ge 1$, $c_1>T_0 H_b$, $\mu_R>T_0\mu_Y$, and $W_{\mathrm m}>0.238(H_b+0.238\mu_Y)>t(H_b+t\mu_Y)$.
Together with $m t\mu_R\|f\|^2>0$, this gives a contradiction, proving $T<1.4$.

Finally, if $n<0.014$ then $t<1.4n/B^2<0.1$, while if $n\ge 0.014$ then Lemma~\ref{lem:highfreq} excludes
$t\ge 0.1$. This completes the proof of \eqref{win:range}.
\end{proof}

Setting $m=0$ in the same proof immediately yields the degenerate-diffusivity corollary required in
Section~\ref{sec:contour_mixed}.

\begin{corollary}\label{win:zero}
Suppose $B\ge 1$, $n>0$, $\tau=n/B^2$, and $0<t<\min(0.238,17\tau)$.
If the original and transposed pairs \eqref{pos:dilated} and \eqref{win:transpose} at the nonreal dilations
used above admit nontrivial kernels with $m=0$, $xf,xY\in L^2$, and only velocity subject to its diffusive
domain, then $T=t/\tau<1.4$ and $t<0.1$.
\end{corollary}
\begin{proof}
Omit magnetic and mixed diffusion in \eqref{win:transpose} prior to integration (no boundary condition is
imposed on $f$), set $L_1=L_2=0$, and note $V_\xi>V_1$ and
$\lambda_0^{\mathrm D}-\lambda_1^{\mathrm D}-0.01s_1>W_{\mathrm m}$.
All three scalar comparisons still apply because the magnetic transport calculation uses only $H_f'=zH_f-f$
and $H_f(0)$, while the strict velocity mass contradicts $Y\ne 0$.
Lemma~\ref{lem:highfreq} similarly requires only the strong derivative.
\end{proof}

\subsection[Exponential moments and the interior pole]{Exponential moment lower bound and interior-pole formulation}\label{app:comparison}
Applying the operator $\mathcal T=1-z^{-1}\partial_x$ converts the Robin trace $f'(0)=zf(0)$ into a Dirichlet
condition and turns $V_0(0)=0$ into a vanishing exponential moment. We begin with the limiting distributional
form arising when the smaller diffusivity vanishes.

\begin{lemma}[Sokhotski--Plemelj form convergence]\label{lem:sokhotski}
For any $T>0$ and $-\pi/4<\arg z<0$, consider the multiplication form $\mathcal V_z=-\ii/(zy-T)$ on
$H^1(0,\infty)$. As $z\to 1$ from below, $T/z$ approaches $T$ from the upper half-plane, and $\mathcal V_z$
converges in $H^1(0,\infty)\to (H^1(0,\infty))^*$ norm to the compact distributional form
\begin{equation}\label{mx:polevalue}
 \mathcal V_1 = -\ii\,\operatorname{pv}\,(y-T)^{-1} + \pi\delta_T,
\end{equation}
which satisfies $\sR\langle\mathcal V_1 v,v\rangle=\pi|v(T)|^2\ge 0$.
The same form-norm convergence holds for an endpoint collision $T=0$ provided at least one factor in the
pairing vanishes at $y=0$ (in which case the point mass disappears).
\end{lemma}
\begin{proof}
For $u,v\in H^1(0,\infty)$, put $G=u\bar v$ and $N=\|u\|_{H^1}\|v\|_{H^1}$, and write $T/z=a+\ii b$ with $b>0$.
Fix $0<\eps<T/2$, set $I_\eps=(T-\eps,T+\eps)$, and take $|a-T|<\eps/2$.
To accommodate tangential approach to the real axis, split
\[
 G(y)-G(T)=(G(y)-G(a))+(G(a)-G(T)).
\]
Since $|G(y)-G(a)|\le CN|y-a|^{1/2}$, the absolute integral of the first difference against $(y-a-\ii b)^{-1}$
is $O(N\sqrt\eps)$. The second difference is constant, and
\[
 \left|\int_{I_\eps}\frac{\dd y}{y-a-\ii b}\right|
 \le \log3+\pi ,
\]
so the two remainders together contribute $O(N\sqrt\eps)$ uniformly as $z\to1$, while the integral of
$(y-a-\ii b)^{-1}$ over $I_\eps$ tends to $\ii\pi$ and produces the positive point mass after multiplication by
$-\ii/z$. Outside $I_\eps$ the multipliers converge uniformly on compact sets and have an $O(1/y)$ tail.
Letting $\eps\downarrow0$ proves convergence in form norm. To see compactness of the limit, retain
the rank-one term at $T$ and truncate the principal value to $[0,R]\setminus I_\eps$ for $R>T+\eps$.
The truncated form is compact by the local compact embedding into $L^2$. Subtraction of $G(T)$ bounds
the error on $I_\eps$ by $O(\sqrt\eps)$ in form norm, and the tail tends to zero as $R\to\infty$.
For $T=0$ and one vanishing trace, $|G(y)|\le CN\sqrt y$ near $0$, so the same small-interval bound
holds without a point mass.
\end{proof}

Set $(\tau,\chi)=(n/B^2,B^{-2})$ for case~(1) of Proposition~\ref{prop:mag-window} and
$(\tau,\chi)=(1/\gamma,0)$ for case~(2) (with $m=\alpha$), and put
\[
\begin{gathered}
 e=m^{1/3},\qquad r=\frac{e}{\tau},\qquad \rho=r^3=\frac{m}{\tau^3},\\
 q=\frac{t}{e},\qquad T=\frac{t}{\tau}=qr,\qquad \eta=\chi\tau^2.
\end{gathered}
\]
In the bilinear transpose \eqref{win:transpose} (or its one-component limit
$mL_z f+\ii(zx-t)f+\ii zR_z f+\gamma V_0=0$ with $V_0=L_{z,v}^{-1}f$), write the velocity variable as
$\ii B V_0/n$ and the magnetic variable as $f$, so $f'(0)=zf(0)$ and $V_0(0)=0$.
With $\mathcal T=1-z^{-1}\partial_x$, direct computation gives $[\mathcal T,zx]=-1$, $\mathcal T(z R_z)=1$,
$\mathcal T(z J_z)=2z J_z-1$, and $L_{z,v}^{-1}\mathcal T V_0=z J_z V_0$ (since
$L_z(z J_z V_0)=(1-z^{-1}\partial_x)V_0=\mathcal T V_0$ and $(z J_z V_0)(0)=0$). Consequently,
\begin{align*}
 \mathcal T\bigl[(zx+z R_z)f\bigr] &= zx\mathcal T f,\\
 \mathcal T\bigl[(zx+z J_z)V_0\bigr] &= zx\mathcal T V_0 - 2z^{-1}\partial_x L_{z,v}^{-1}\mathcal T V_0.
\end{align*}
Rescaling by $x=\tau y$, $u(y)=(\mathcal T V_0)(\tau y)$, and $w(y)=\tau^2(\mathcal T f)(\tau y)$, define
\[
\begin{gathered}
 L^{(\tau)}=\tau^2-z^{-2}\partial_y^2,\qquad \mathcal G_z=(L^{(\tau)}_{\mathrm D})^{-1},\qquad P_z=zy-T,\\
 \mathcal D_\rho=\rho L^{(\tau)}+\ii P_z,\qquad \phi=e^{-\tau zy},
\end{gathered}
\]
and $K_z[f]=P_z f-2z^{-1}(\mathcal G_z f)'=L^{(\tau)}(P_z\mathcal G_z f)$.
Applying $\mathcal T$ before rescaling turns the transposed system into
\begin{equation}\label{cmp:system}
 L^{(\tau)}u+\ii\eta K_z[u]=w,\quad \mathcal D_\rho w=-u,\quad
 w(0)=0,\quad \int_0^\infty \phi(y)u(y)\,\dd y=0,
\end{equation}
where the moment equals $V_0(0)/(\tau z)=0$ by integration by parts, and $\mathcal T$ is injective on
$L^2(0,\infty)$ since $e^{zx}\notin L^2$.

Dropping the moment constraint, setting $\eta=0$, and normalizing the remaining trace defines the uncoupled
comparison profile $(U_z,W_z)$:
\begin{equation}\label{cmp:profile}
 L^{(\tau)}U_z=W_z,\qquad \mathcal D_\rho W_z=-U_z,\qquad U_z(0)=1,\quad W_z(0)=0.
\end{equation}
When $m=\rho=0$ and $T>0$, we instead use the interior-pole comparison profile
\begin{equation}\label{cmp:singprof}
 (L^{(\tau)}+\mathcal V_z)U_z=0,\qquad U_z(0)=1,
\end{equation}
where $\mathcal V_z=-\ii/(zy-T)$ for $-\pi/4<\arg z<0$. For real $s>0$, applying
Lemma~\ref{lem:sokhotski} with $z/s\to1$ and pole parameter $T/s$ gives the boundary value
\[
 \mathcal V_s=-\frac{\ii}{s}\operatorname{pv}\frac{1}{y-T/s}
                +\frac{\pi}{s}\delta_{T/s}.
\]

For $m>0$, the rotated form argument of Subsection~\ref{pos:dilation} gives invertibility of
$\mathcal D_{\rho,\mathrm D}$, and the nonnegative real part of the original form makes the inverse
accretive. For $U_z=\phi+U_{\mathrm{rem}}$ with $\phi=e^{-\tau zy}$, the form of
$L^{(\tau)}+\mathcal D_{\rho,\mathrm D}^{-1}$ on $H_0^1$ controls
$\sR(z^{-2})\|U_{\mathrm{rem}}'\|^2+\tau^2\|U_{\mathrm{rem}}\|^2$. This gives a unique solution with
the prescribed trace. For $m=0$ and $T>0$ the same argument applies to $L^{(\tau)}+\mathcal V_z$,
since $\sR\mathcal V_z\ge0$ in the open sector and
$\sR\langle\mathcal V_s v,v\rangle=(\pi/s)|v(T/s)|^2$ for $s>0$. In both cases local inversion gives
holomorphic dependence in the open sector and continuity up to the positive real axis.

\smallskip
\noindent\emph{Weights and invariance of the comparison moment.}
Assume $-\pi/4<\arg z\le0$. For fixed positive diffusivities, each component $h$ of the dilated system satisfies
an equation with principal part $b_0L_z+\ii zx$ ($b_0>0$), while the right-hand operators preserve integer
polynomial weights through their exponential kernels; for $W_z$ in \eqref{cmp:profile} we use
$U_z=\phi+\mathcal G_zW_z$ together with the analogous principal part $\rho L^{(\tau)}+\ii zy$. We carry out
the induction in $x$, allowing implicit constants to depend on the fixed parameters and locally on $z$.

Suppose all components satisfy $x^jh\in L^2$, and set $g_N=x/(1+x/N)$. Taking real parts against $g_N^{2j}h$,
the derivative cross term is bounded for $j\ge1$ by
\[
 2jb_0|z|^{-2}\|g_N^jh'\|\,\|g_N^{j-1}h\| ,
\]
whence $x^jh'\in L^2$ (the base case $j=0$ being immediate from the form domain). Since the commutator with
$g_N^j$ involves only $(g_N^j)'h'$ and $(g_N^j)''h$, which are bounded in $L^2$ by the lower weights, setting
$v=g_N^jh$ and taking imaginary parts against $g_Nv$ (where the diffusion square has nonnegative imaginary
coefficient and differentiating $g_N$ costs $O(\|v'\|\|v\|)$) yields
\[
 (\sR z)\|g_N v\|^2\le (\sR z)\int xg_N|v|^2
 \lesssim 1+\|g_N v\| .
\]
Cutting off the tests at infinity for fixed $N$ and passing to the limit establishes the next polynomial weight,
and the equation recovers the higher derivatives. For the zero-diffusion comparison \eqref{cmp:singprof},
applying the real-part test to $U_z$ with a cutoff supported beyond $2T+1$ (at unit $z$) and absorbing the cross
term into the mass and derivative terms yields arbitrary polynomial weights on the tail, with $-\mathcal V_1 U_1$
interpreted distributionally at the real pole.

Under $y\mapsto sy$ with $s>0$, the factor $s^2$ from the second derivative cancels the change from
$z^{-2}$ to $(sz)^{-2}$, and $P_{sz}(y)=P_z(sy)$. Since the real pole form obeys the same scaling,
uniqueness with prescribed trace gives $U_{sz}(y)=U_z(sy)$ and, for $m>0$, $W_{sz}(y)=W_z(sy)$.
For any polynomial $F$ consider
\[
 M_F(h)=z\int_0^\infty\phi F(\tau zy)h(y)\,\dd y,\qquad h=U_z\ \text{or, for }m>0,\ h=W_z .
\]
The substitution $x=sy$ makes this moment constant along each ray. Since the profiles depend
holomorphically on $z$ and the test function decays exponentially, locally uniformly in $z$, the
moment is holomorphic in the open sector. Constancy on any one interior ray therefore implies constancy
throughout the sector by the identity theorem, and continuity extends the result to every $z>0$. We write
\[
 \mathfrak m=M_1(U_z)=z\int_0^\infty e^{-\tau zy}U_z(y)\,\dd y,\qquad
 \mathfrak M=\sqrt{1+4\tau^2}\,|\mathfrak m|.
\]

\begin{lemma}\label{cmp:moment}
Let $\tau>0$, $0\le T\le 7/5$, $0\le t=\tau T\le 0.1$, and $\max(m,m/\tau)\le 0.001$.
For the comparison solution of \eqref{cmp:profile} ($m>0, \rho=m/\tau^3$) or \eqref{cmp:singprof}
($m=0, T>0$),
\begin{equation}\label{cmp:lower}
 \mathfrak M=\sqrt{1+4\tau^2}\,|\mathfrak m| > 0.18\max(1,2T).
\end{equation}
\end{lemma}
\begin{proof}
Put $\rho_\tau=\max(1,\tau)$, rescale by $x=\rho_\tau y$, and set
\[
\begin{gathered}
 \lambda=\frac{1}{\rho_\tau},\qquad a=\frac{\tau}{\rho_\tau},\qquad \Theta=\rho_\tau T,\qquad t=a\Theta,\\
 \mu_*=\rho\rho_\tau^3,\qquad p_*=\mu_* a^2=\frac{m}{a},\qquad d_z=a^2 z^2.
\end{gathered}
\]
Note $0\le p_*\le 0.001$. Setting $U(x)=U_z(x/\rho_\tau)$, $V=U'$, $F=U''-d_z U$, and $f=1/(\ii z^3)$,
$c=\ii z$, $b_z=\bar z\Theta$, $\eps_z=p_* f(\bar z^2-z^2)$, $w=b_z+\eps_z$, on the nonreal rays of
\eqref{cmp:regions} we obtain
\begin{equation}\label{cmp:fourth}
 \mathcal L=\mu_* f(F''-d_z F)+(b_z-x)F-\lambda c U=0,\qquad U(0)=1,\qquad \mu_* F(0)=0
\end{equation}
(for $m>0$, write $W_z(x/\rho_\tau)=-\rho_\tau^2 z^{-2}F$ and multiply the second equation of
\eqref{cmp:profile} by $-\ii z/\rho_\tau$; for $m=0$, \eqref{cmp:singprof} gives \eqref{cmp:fourth} directly).
Put $U_0=U(0)$, $V_0=V(0)$, and $\varphi=e^{-azx}$. Integrating by parts using
$\varphi''=a^2 z^2\varphi=d_z\varphi$ and $(x\varphi)''-d_z x\varphi=-2az\varphi$ gives
\[
\begin{gathered}
 \int_0^\infty\varphi F=-V_0-azU_0,\qquad
 \int_0^\infty x\varphi F=U_0-2az\int_0^\infty\varphi U,\\
 \mu_*\int_0^\infty\varphi(F''-d_z F)=-\mu_* F'(0).
\end{gathered}
\]
Multiplying \eqref{cmp:fourth} by $\varphi$, integrating over $(0,\infty)$, and using $b_z az=a\Theta=t$
yields
\begin{equation}\label{cmp:third}
 -\mu_* f F'(0)=(1+t)U_0+b_z V_0+E,\qquad
 E=(\lambda c-2az)\int_0^\infty\varphi U=\ii(1+2\ii\tau)\mathfrak m,
\end{equation}
where $|E|=\sqrt{1+4\tau^2}\,|\mathfrak m|=\mathfrak M$. For $\tau\ge 1$, row~5 of \eqref{cmp:regions} applies
($\Theta=t\le 0.1$, $T\le 0.1$). For $\tau\le 1$, rows~1, A, B, C of \eqref{cmp:regions} apply with $\Theta=T$
(noting $a^2\le(0.1/T)^2\le 16/81$ in row~B and $\le 25/576$ in row~C).
Convexity gives $\Delta\ge 0.18\max(1,2T)$ throughout, and \eqref{cmp:fourth}--\eqref{cmp:third} match
\eqref{cmp:local} identically. Lemma~\ref{cmp:algebra} (Appendix~\ref{app:algebra}) therefore yields
$|E|>\Delta$ since $U_0=1$.
\end{proof}

As an immediate consequence, the one-component magnetic problem has no imaginary-axis kernel.

\begin{proposition}\label{cmp:fast}
Case~(2) of Proposition~\ref{prop:mag-window} admits no nonzero imaginary-axis solution.
\end{proposition}
\begin{proof}
By \eqref{win:range}, Lemma~\ref{cmp:moment} applies. With $\eta=0$ in \eqref{cmp:system}, $u(0)=0$ would
force $(u,w)=0$ by uniqueness for \eqref{cmp:profile}; otherwise normalizing $u(0)=1$ identifies $(u,w)$ with
the comparison solution $(U_z,W_z)$, whose strictly nonzero moment \eqref{cmp:lower} contradicts
$\int_0^\infty \phi u=0$ in \eqref{cmp:system}.
\end{proof}

\subsection[Real-axis moment exclusion]{Real-axis moment exclusion for coupled pairs and interior poles}\label{sec:finiteinteger}
We now work directly on the real axis $z=1$ to rule out both the coupled magnetic crossing (case~(1) of
Proposition~\ref{prop:mag-window}) and the $m=0$ interior-pole moment problem needed in
Section~\ref{sec:contour_mixed}: on the real axis, the vanishing moment $m_u=0$ pins the center of mass of the
solution density at $y=T$, while convexity yields a uniform $L^2$ normalization that controls both wall
derivatives.

\begin{proposition}\label{prop:finiteinteger}
Case~(1) of Proposition~\ref{prop:mag-window} admits no nonzero imaginary-axis solution for any real $B\ge 1$.
\end{proposition}

\begin{proposition}\label{cmp:poleex}
Let $B\ge 1$, $\tau>0$, $\chi=B^{-2}$, $\eta=\chi\tau^2$, $0<T<1.4$, and $0<t=\tau T<0.1$.
Set $\mathcal X=H^1(0,\infty)\cap L^2(y\,\dd y)$ and $\mathcal X_0=\{u\in\mathcal X:u(0)=0\}$.
At $z=1$ with $\mathcal V_1$ defined by \eqref{mx:polevalue}, the problem
\begin{equation}\label{mx:polepair}
 (L^{(\tau)}+\ii\eta K_1+\mathcal V_1)u=0\quad\text{in }\mathcal X_0^*,\qquad \int_0^\infty e^{-\tau y}u(y)\,\dd y=0,
\end{equation}
has only the zero solution in $\mathcal X$.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:finiteinteger} and~\ref{cmp:poleex}]
\emph{Step 1: Center-of-mass identity, convexity, and $L^2$ normalization.}
Set $z=1$, $g=\mathcal G_1 u$, $K=K_1$, $u_0=u(0)$, $m_u=M_1(u)=g'(0)$, and $P_1(y)=y-T$.
For $\rho>0$ we work with \eqref{cmp:system} ($w(0)=0$) and set $f=|(u,\sqrt{\rho}\,w)|$; for $\rho=0$ we work
with \eqref{mx:polepair} (writing $w=-\mathcal V_1 u$, so $P_1 w=\ii u$) and set $f=|u|$.
Allowing also the comparison solutions \eqref{cmp:profile}--\eqref{cmp:singprof} ($\eta=0$, without assuming
$m_u=0$), we claim
\begin{equation}\label{cmp:center}
 \int_0^\infty P_1 f^2\,\dd y = |m_u|^2 - T\sR(u_0\bar m_u).
\end{equation}
When $\rho>0$, testing the imaginary part of $\mathcal D_\rho w=-u$ against $g$ and $w$ gives
$\sR(w,P_1 g)=-\rho\sI(w,u)=-\rho\int P_1|w|^2$; when $\rho=0$, $\sR\langle w,P_1 g\rangle=\sR(\ii u,g)=0$.
Put $h=P_1 g$ (so $h(0)=0$, $h'(0)=-T m_u$, and $L^{(\tau)}h=P_1 u-2g'=Ku$) and test the first equation
against $\chi_R h$ with a smooth cutoff $\chi_R=1$ on $[0,R]$ ($R>2T+1$) and $0$ past $2R$.
Since $\sqrt{1+y}(g,g')\in L^2$, we have $|\sI(L^{(\tau)}h,\chi_R h)|\lesssim R^{-1}\int_R^{2R}|h'||h|=o(1)$
as $R\to\infty$, while integrating $-\int u''\chi_R\bar h$ twice by parts gives the boundary term
$-u(0)\overline{h'(0)}=+T u_0\bar m_u$:
\[
 (L^{(\tau)}u,\chi_R h)=(u,\chi_R(P_1 u-2g')-2\chi_R' h'-\chi_R'' h)+T u_0\bar m_u.
\]
Sending $R\to\infty$ and using $2\sR(u,g')=2\sR(\tau^2 g-g'',g')=|g'(0)|^2=|m_u|^2$ establishes
\eqref{cmp:center}.

Next, in the distributional sense on $(0,\infty)$,
\begin{equation}\label{cmp:convex}
 f''\ge -2\eta|g'|.
\end{equation}
For $\rho>0$, differentiating $f_\eps=(|u|^2+\rho|w|^2+\eps^2)^{1/2}$ twice and noting that the local
cross-terms in $\sR(u''\bar u+\rho w''\bar w)=\tau^2 f^2+2\eta\sI(g'\bar u)$ cancel identically gives
$f_\eps''\ge -2\eta|g'|$. For $\rho=0$, testing $L^{(\tau)}u+\ii\eta Ku=-\mathcal V_1 u$ locally against
$\psi u/f_\eps$ ($\psi\in C_c^\infty(0,\infty), \psi\ge 0$) leaves a purely imaginary principal-value
contribution and a nonnegative point mass $+\pi\psi(T)|u(T)|^2/f_\eps(T)$, yielding \eqref{cmp:convex} as
$\eps\downarrow 0$.

Every nonnegative convex function $H$ on $[0,4]$ obeys $\int_0^4(2-s)H(s)^2\,\dd s\le 4H(0)^2/3$: replacing
$H$ by the positive part of its secant through $0$ and $2$ increases the integral on both sides of $2$, and
normalizing $H(0)=1$ with line $1-bs$ yields $4/3-64(1/4-b)^2/3$ for $b\le 1/4$ and $2l/3-l^2/12$
($l=1/b\le 4$) for $b>1/4$. If $H(0)=0$, apply the estimate to $H+\eps$ and let $\eps\downarrow0$.
For the comparison solution ($\eta=0$, so $|\Psi|$ is convex where $\Psi=(U,\sqrt{\rho}\,W)$ or $U$), setting
$\delta_T=0.18\max(1,2T)$, $\mathfrak h=\mathfrak M/\delta_T>1$ (by Lemma~\ref{cmp:moment}),
$Y=\|\Psi\|/\mathfrak h$, and $J=\|\sqrt{y}\,\Psi\|/\mathfrak h$, applying this inequality to
$H(s)=|\Psi(as)|$ with $a=3\|\Psi\|^2/4$ and combining with \eqref{cmp:center} yields
\begin{equation}\label{cmp:YJ}
\begin{aligned}
 \frac{3}{4}Y^4 &\le J^2\le T Y^2+\delta_T^2+T\delta_T,\\
 Y &\le Y_*=\left[\frac{2}{3}\bigl(T+\sqrt{T^2+3(\delta_T^2+T\delta_T)}\bigr)\right]^{1/2},\\
 J &\le J_*=(T Y_*^2+\delta_T^2+T\delta_T)^{1/2}.
\end{aligned}
\end{equation}

For a nonzero kernel vector ($m_u=0$), put $N_f=\|f\|$, $X=N_f/\sqrt{T}$, $F_0(s)=f(Ts)$, $b_0=|u_0|$, and
$d_0=8\chi t^2 T/15$. By \eqref{cmp:center}, $\|\sqrt{y}\,f\|^2=T N_f^2$, so
$\int_0^\infty(2-s)F_0^2\,\dd s=X^2$. Since $g'(0)=m_u=0$ and $\|g''\|\le \|L^{(\tau)}g\|\le N_f$, we have
$|g'(Ts)|\le\sqrt{Ts}\,N_f=T\sqrt{s}\,X$, so \eqref{cmp:convex} gives $F_0''(s)\ge -2\chi t^2 T\sqrt{s}\,X$,
meaning $F_0+d_0 X s^{5/2}$ is convex. Letting $\ell(s)=b_0-bs$ join $F_0(0)$ and $F_0(2)$ and setting
$p(s)=2^{3/2}s-s^{5/2}$, we have $F_0\le \ell+d_0 Xp$ on $[0,2]$ and $F_0\ge (\ell+d_0 Xp)_+$ on $[2,\infty)$.
On $2\le s\le4$ use
$(\ell+d_0Xp)_+^2\ge\ell_+^2+2d_0Xp\ell_+$, since $p\le0$ there.
Discarding the nonpositive tail beyond $4$ yields
\[
\begin{gathered}
 X^2\le I_0 + 2d_0 X J_0 + d_0^2 X^2\int_0^2(2-s)p^2\,\dd s,\\
 (I_0,J_0)=\int_0^4(2-s)(\ell_+^2,p\ell_+)\,\dd s.
\end{gathered}
\]
Setting $b_-=(b_0/4-b)_+$, direct integration gives $I_0\le 4b_0^2/3-64b_-^2/3$,
$\int_0^2(2-s)p^2\,\dd s=2336/693<4$, and
$J_0\le (1024/231)b_0+(14336/99-128\sqrt{2}/3)b_-\le (1024/231)b_0+85 b_-$.
Completing the square in $b_-$ (using $4+3\cdot 85^2/64<343$) yields
\[
 (1-343d_0^2)X^2 - 9d_0 b_0 X - \frac{4}{3}b_0^2 \le 0.
\]
Since $T<1.4$ and $t<0.1$, we have $d_0<0.0075$, so $1-343d_0^2>0$ forces $b_0>0$, and evaluating at
$X=1.21 b_0$ gives a positive left-hand side. We may therefore normalize
\begin{equation}\label{cmp:size}
 u_0=1,\qquad N_f\le c_f\sqrt{T},\qquad c_f=1.21.
\end{equation}

\emph{Step 2: Wall identities and polynomial recursion.}
Set $d_1=u-U$ and $v=w-W$ (using $W=-\mathcal V_1 U$ when $\rho=0$, and omitting all $\rho$-multiplied terms
in that case), so $L^{(\tau)}d_1=v-\ii\eta K[u]$, $\mathcal D_\rho v=-d_1$ (or $P_1 v=\ii d_1$), and
$d_1(0)=0$. With $\xi=\tau y$ and $P(\xi)=\xi^2/2+(1/2-t)\xi$, bilinear integration gives
\begin{equation}\label{cmp:wall}
 (1+2\ii\tau)M_1(d_1)=\ii T d_1'(0)-\rho v'(0)+\chi M_P(u),\qquad
 d_1'(0)=-\ii\eta\int_0^\infty U K[u]\,\dd y.
\end{equation}
Indeed, take $\phi=e^{-\tau y}$ and use $L^{(\tau)}(\phi P_1)=2\tau\phi$ and
$L^{(\tau)}(\phi P)=2\tau^3\phi P_1$. Since $g(0)=g'(0)=d_1(0)=0$,
\[
 \int\phi P_1 K[u]=\tau^{-2}M_P(u),\qquad
 \int\phi P_1 L^{(\tau)}d_1=2\tau M_1(d_1)-T d_1'(0).
\]
Substitute these identities in the bilinear pairing of $\mathcal D_\rho v=-d_1$ with $\phi$.
For the second formula, integrate $U L^{(\tau)}d_1-d_1 L^{(\tau)}U$ and use
$\int Uv=\int Wd_1$. At $\rho=0$ this is the symmetry of the pole form with the conjugation removed.
One can first subtract a smooth lift of the wall value of $U$.
No derivative of $v$ at the wall is used in this case.

For any polynomial $F(\xi)$ with $F(0)=0$, put $\mathcal D_\xi=2\partial_\xi-\partial_\xi^2$, solve
$\mathcal D_\xi R_F=(\xi-t)\mathcal D_\xi((\xi-t)F)$ with $R_F(0)=0$, and set
$q_F=[F-P+\ii\tau\mathcal D_\xi((\xi-t)F)-\chi R_F]_{\ne 0}$ (removing the constant term).
Testing $\mathcal D_\rho w=-u$ (or $\ii P_1 w=-u$) against $\phi F$ and using $M_1(u)=0$, $u_0=1$,
$L^{(\tau)}(\phi F)=\tau^2\phi\mathcal D_\xi F$,
$\int\phi F P_1 L^{(\tau)}u=\tau M_{\mathcal D_\xi((\xi-t)F)}(u)+t F'(0)$, and
$\int\phi F P_1 K[u]=\tau^{-2}M_{R_F}(u)$ yields
\begin{equation}\label{cmp:recursion}
 M_P(u)=-\rho\tau^2 M_{\mathcal D_\xi F}(w)-\ii t F'(0)-M_{q_F}(u).
\end{equation}
Set $R_e=0.0233$, $L_F=|F'(0)|$, $D_F=\|e^{-s}\mathcal D_\xi F(s)\|_2$, and $Q_F=\|e^{-s}q_F(s)/\sqrt{s}\|_2$.
Since $M_1(d_1)=-\mathfrak m$ and $|(1+2\ii\tau)\mathfrak m|=\mathfrak M=\mathfrak h\delta_T$, dividing
\eqref{cmp:wall} by $\chi\mathfrak h$ and bounding \eqref{cmp:recursion} via \eqref{cmp:size} and $e<R_e$
yields the necessary inequality
\begin{equation}\label{cmp:needed}
 B^2\delta_T \le \frac{\rho|v'(0)|+T|d_1'(0)|}{\chi\mathfrak h}
 + t L_F + c_f\sqrt{T R_e^3}\,D_F + c_f T Q_F.
\end{equation}

\emph{Step 3: Bounds on the wall derivatives.}
Put $\mathcal D_{\mathrm{diff}}^2=\|d_1'\|^2+\tau^2\|d_1\|^2$,
$\mathcal V_{\mathrm{diff}}^2=\rho(\|v'\|^2+\tau^2\|v\|^2)$ for $\rho>0$ (and $0$ for $\rho=0$), and
$\mathcal H_{\mathrm{diff}}=\sqrt{\mathcal D_{\mathrm{diff}}^2+\mathcal V_{\mathrm{diff}}^2}/(\chi\tau\mathfrak h)$.
Testing the difference equations and adding real parts gives
$\mathcal D_{\mathrm{diff}}^2+\mathcal V_{\mathrm{diff}}^2\le\eta\sI(K[u],d_1)$ (discarding
$+\pi|d_1(T)|^2\ge 0$ when $\rho=0$). For any $h\in H_0^1(0,\infty)$, expanding
$0\le\|h'-h/y+\sigma h\|^2=\|h'\|^2+\sigma^2\|h\|^2-2\sigma\int|h|^2/y$ (where $\pm\int|h|^2/y^2$ cancels
identically) and minimizing over $\sigma>0$ yields the weighted Hardy inequality
$\int_0^\infty|h|^2/y\,\dd y\le\|h'\|\|h\|$. Applying this first to $g$ gives
\[
 \|g'\|^2+\tau^2\|g\|^2\le \|\sqrt y\,u\|\,\|g/\sqrt y\|
 \le\sqrt T\,N_f\sqrt{\|g'\|\|g\|}.
\]
Write $x=\|g'\|/(\tau\|g\|)$. Maximizing $2x^{3/2}/(1+x^2)$ and then applying the same Hardy inequality to
$g'\in H^1_0$ with $\|g''\|\le N_f$ gives
\[
 2\|g'\|\le \frac{3^{3/4}}{2}\sqrt{\frac{T}{\tau}}\,N_f\le \frac{1.14\,c_f T}{\sqrt{\tau}},\qquad
 2\|g'/\sqrt{y}\|\le 1.51\,c_f T t^{-1/4}.
\]
With $s_0=\max(1,2T)$ (so $\delta_T=0.18 s_0$), \eqref{cmp:YJ} gives $Y\le 0.93\sqrt{s_0}$ and
$J\le 0.745 s_0$, whence
\[
\begin{gathered}
 Z=1.51 c_f J\le 1.37 s_0,\qquad A_{\mathrm f}=Z+1.51 c_f^2 T\le 2.47 s_0,\\
 D_*=c_f(J+\sqrt{T}\,Y)\le 1.70 s_0.
\end{gathered}
\]
Pairing $K[u]=P_1 u-2g'$ with $U$ and $u$ yields $|\int U K[u]|,|(K[u],U)|\le\mathfrak h T(Z t^{-1/4}+D_*)$
and
\[
 \frac{T|d_1'(0)|}{\chi\mathfrak h s_0}\le P_0(t):=1.37 t^{7/4}+1.70 t^2,\qquad
 \frac{\mathcal H_{\mathrm{diff}}^2}{B^2}\le T(A_{\mathrm f} t^{-1/4}+D_*).
\]
For $\rho>0$, using $t>0.88 e T$ and $e<R_e=0.0233$ gives
$(e\mathcal H_{\mathrm{diff}}/(B s_0))^2\le 2.47(R_e^7/(8\cdot 0.88))^{1/4}+0.85 R_e^2<0.051^2$.
For $\psi=e^{-\lambda y/r}$, $a_\lambda=\sR\lambda>0$, let $Ih(y)=\int_y^\infty h(s)\,\dd s$.
Using $e=\tau r$, $T=qr$ and $\rho=r^3$ gives
\[
 I\psi=\frac r\lambda\psi,\qquad
 I\mathcal D_\rho\psi=\frac{r^2}{\lambda}
 \left[e^2-\lambda^2+\ii(y/r+1/\lambda-q)\right]\psi .
\]
The bilinear test of $\mathcal D_\rho v=-d_1$ with $\psi$ gives
$\rho v'(0)=-\int(d_1'I\psi+v'I\mathcal D_\rho\psi)$.
Under the normalized weight $|\psi|^2$, the variable $y/r$ has mean and standard deviation $1/(2a_\lambda)$.
Thus Cauchy--Schwarz with $(d_1',\sqrt\rho\,v')$ yields
\[
\begin{gathered}
 \frac{\rho|v'(0)|}{\chi\mathfrak h}\le e\mathcal H_{\mathrm{diff}}\mathfrak G,\\
 \mathfrak G^2=\frac{r+|e^2-\lambda^2+\ii(1/\lambda+1/(2a_\lambda)-q)|^2+1/(4a_\lambda^2)}{2a_\lambda|\lambda|^2}.
\end{gathered}
\]
Taking $\lambda=3/2$ for $q\le 2$ gives $\mathfrak G^2\le(1/0.88+81/16+1+1/9)/(27/4)<1.041^2$, while taking
$\lambda^2=e^2-\ii q$ for $q\ge 2$ gives $a_\lambda\ge\sqrt{q/2}$ and $r=T/q<1.4/q$. Now
\[
 \left|\lambda^{-1}+(2a_\lambda)^{-1}\right|^2
 =2/|\lambda|^2+1/(4a_\lambda^2).
\]
Thus the numerator in $\mathfrak G^2$ is at most $4.4/q$, giving
$\mathfrak G\le G_+(q)=\sqrt{4.4/\sqrt{2}}\,q^{-5/4}$.

\emph{Step 4: A polynomial test uniform in the field strength.}
Put $X=B^2-1\ge 0$, $\omega=1+X/3$, $a=2T/s_0\le 1$, and $b=2t/s_0=\tau a\le 0.2$.
Choose the rescaled polynomial test $F_B=(1+X)F/\omega$ in \eqref{cmp:needed}; because $\chi(1+X)=1$, defining
\begin{align*}
 \mathfrak R_F&=[a(F-P-R_F)+\ii b\mathcal D_\xi((s-t)F)]_{\ne 0},\\
 \mathfrak S_F&=[a(F-P/3)+\ii b\mathcal D_\xi((s-t)F)]_{\ne 0}
\end{align*}
gives $a\omega q_{F_B}=\mathfrak R_F+X\mathfrak S_F$. For each $\tau$-interval below, $(a,b)$ lies in the
triangle spanned by the origin and the two vertices $(a,b)_1,(a,b)_2$.
Forming the three Bernstein coefficients of $(\mathfrak R_F,\mathfrak S_F)$ in $t\in[0,0.1]$ at each vertex
gives six pairs $(\mathfrak R_i,\mathfrak S_i)$. Writing $\|\cdot\|_*$ for the weighted $L^2$ norm with weight
$e^{-2s}/s$, the table bounds
$L_F,D_F,\|\mathfrak R_i\|_*^2,\sR(\mathfrak R_i,\mathfrak S_i)_*,\|\mathfrak S_i\|_*^2$:
\[
\renewcommand{\arraystretch}{1.15}
\begin{array}{c|cc|ccccc}
 \tau & (a,b)_1 & (a,b)_2 & L & D & A & C & E\\ \hline
% BEGIN EXACT triangles
 (0,0.1] & (1,0) & (1,0.1) & 0.174 & 1.45 & 0.0282 & 0.028 & 0.138\\
 {[0.1,0.21]} & (1,0.1) & (1,0.21) & 0.437 & 1.05 & 0.016 & 0.021 & 0.115\\
 {[0.21,\infty)} & (20/21,0.2) & (0,0.2) & 0.270 & 0.56 & 0.0235 & 0.024 & 0.066
% END EXACT triangles
\end{array}
\]
Here $10^4 F(s)=\sum_{j\ge 0}(u_j+\ii v_j)(-2)^j s^{j+1}/(j+1)!$ has consecutive $(u,v)$ rows for the three
intervals:
{\scriptsize\setlength{\arraycolsep}{1.5pt}
\[
\begin{array}{rrrrrrrrrrr}
% BEGIN EXACT moments
1216&-17448&-79448&-137914&-147340&-108604&-56967&-21083&-5266&-800&-56\\
-1233&7626&13606&11095&3953&-1249&-2372&-1406&-465&-86&-7\\
986&-3451&-32082&-58896&-62455&-44947&-22902&-8223&-1993&-294&-20\\
-4248&5054&10619&6985&-450&-4618&-4206&-2107&-645&-114&-9\\
-147&-432&-8871&-11700&-7757&-3002&-652&-62&0&0&0\\
-2688&2043&4646&3956&2036&663&127&11&0&0&0
% END EXACT moments
\end{array}
\]}
Solving the triangular system for $R_F$ in descending powers and integrating via
$\int_0^\infty e^{-2s}s^j\,\dd s=j!/2^{j+1}$ yields $\|\mathfrak R_F+X\mathfrak S_F\|_*^2\le A+2CX+EX^2$ by
convexity ($X\ge 0$).

Multiply \eqref{cmp:needed} by $\chi/s_0$ and use $c_f\sqrt{R_e^3/2}<0.0031$.
For $\rho>0$ the part of the resulting upper bound that still depends on $q,t$ is
\[
 \frac{0.051\,\mathfrak G}{\sqrt{1+X}}+\frac{P_0(t)}{1+X}+\frac{tL}{\omega},
 \qquad t=e q\le\min(R_e q,0.1).
\]
Let $q_*=0.1/R_e$. For $q\le2$ use $(\mathfrak G,t)\le(1.041,2R_e)$ componentwise.
For $q\ge q_*$ use $(0.286,0.1)$, since $G_+(q_*)<0.286$. On $[2,q_*]$ replace
$(\mathfrak G,t)$ by $(G_+(q),R_e q)$. The \emph{sum} is then convex in $q$ and $G_+(2)<1.041$,
so one of the two complete endpoint bounds applies. For $\rho=0$ use the second bound,
omitting the $v'$ and $D_F$ terms. Rounding $0.051\,\mathfrak G$ and $P_0(t)$ upwards at these endpoints,
we find that at least one triple
\[
 (A_j,B_j,x_j)\in\{(0.0532,0.0102,0.0466),\ (0.0146,0.0414,0.1)\}
\]
satisfies
\[
 0.18 \le \frac{A_j}{\sqrt{1+X}}+\frac{B_j}{1+X}+\frac{x_j L+0.0031 D}{\omega}
 +\frac{0.605\sqrt{A+2CX+EX^2}}{(1+X)\omega}.
\]
Multiply by $(1+X)\omega$ and use $\sqrt{1+X}\le 1+X/2$. The polynomial on the left after collecting terms is
\[
 0.18(1+X)\omega-[A_j(1+X/2)+B_j]\omega-(x_jL+0.0031D)(1+X).
\]
For both triples, using $L\ge0.174$, a coefficientwise lower bound gives
\[
\begin{gathered}
 p_{\mathrm c}+(p_{\mathrm c}+0.075)X+0.05X^2 \le 0.605\sqrt{A+2CX+EX^2},\\
 p_{\mathrm c}=0.124-0.1L-0.0031D>0.
\end{gathered}
\]
In every row, however, $10^5$ times the difference between the squares of the left-hand and right-hand sides
dominates $7+X(800-1200X+1500X^2)+250X^4$ coefficientwise, which is strictly positive for all $X\ge 0$.
This contradiction proves both propositions.
\end{proof}

\subsection[Continuation and unconditional compactness]{Continuation to an injective endpoint and unconditional compactness for \texorpdfstring{$m\ge m_*$}{m >= m*}}\label{sec:obligations}
We now use the imaginary-axis exclusions of Propositions~\ref{cmp:fast} and~\ref{prop:finiteinteger} and
the compact parameter bounds of Proposition~\ref{prop:weakmag} to treat $\alpha_h<\alpha_v$ in
Problem~\ref{hyp:first} and $w=h$ in Problem~\ref{hyp:second} throughout the closed right half-plane.

\begin{proposition}\label{prop:magnetic}
Let $\sR\lambda_0\ge 0$. Problem~\ref{hyp:first} with $0<\alpha_h<\alpha_v$ and $b\ge 1$, and
Problem~\ref{hyp:second} with $w=h$, $q=v$, $\alpha>0$, and $\gamma\ge 0$, both admit only the zero solution.
\end{proposition}
\begin{proof}
Along the imaginary axis $\sR\lambda_0=0$, every nonzero solution is already excluded:
Proposition~\ref{prop:finiteinteger} rules out Problem~\ref{hyp:first} for all real $b\ge 1$, while
Proposition~\ref{cmp:fast} (for $\gamma>0$) and the direct Dirichlet test in Proposition~\ref{prop:weakmag}
(for $\gamma=0$) rule out Problem~\ref{hyp:second}.

For $\gamma=0$ the Dirichlet test on $KW$ in Proposition~\ref{prop:weakmag} applies throughout the closed
right half-plane. Lemma~\ref{pos:commoncut} also disposes of any starting diffusivity at or above its cutoff.
In the remaining cases we continue the smaller diffusivity upward. In Problem~\ref{hyp:first}, hold $(n,B)$
fixed and increase $m=\alpha_h$ up to $n=\alpha_v$, where Proposition~\ref{pos:weakv} applies. In
Problem~\ref{hyp:second} with $\gamma>0$, hold $\gamma$ fixed and increase $m=\alpha$ up to the injective
endpoint $1/80000$ of Lemma~\ref{pos:commoncut}.
Along each path, $\tau=n/B^2$ or $\tau=1/\gamma$ is constant, so the uniform bound $|\lambda_0+m|<17\tau$ of
Proposition~\ref{prop:weakmag} confines all singular pairs $(m,\lambda_0)$ in the closed right half-plane to a
compact set (using the continuous index-zero Fredholm family of Subsection~\ref{pos:dilation} and the domain
recovery of Subsection~\ref{sec:hl-tests}).

If any singular pair exists, select one $(m_*,\lambda_*)$ with maximal diffusion parameter $m_*$.
Since the imaginary axis is excluded, $\sR\lambda_*>0$. At fixed $m_*$, the pencil is invertible for large
positive real $\lambda_0$ by coercivity, so its singularities in $\sR\lambda_0>0$ are isolated.
Choose a small closed disk $\bar D(\lambda_*,r)\subset\{\sR\lambda_0>0\}$ whose boundary contains no
singularities at $m_*$. By local Schur/Lyapunov--Schmidt reduction, singularities near $(m_*,\lambda_*)$
coincide with zeros of a scalar determinant $d(m,\lambda_0)$ that is analytic in $\lambda_0$, continuous in
$m$, nonvanishing on $\partial D(\lambda_*,r)$ at $m_*$, and has positive zero count inside $D(\lambda_*,r)$
at $m_*$. By Rouch\'e's theorem, this positive zero count persists for $m>m_*$ sufficiently close to $m_*$,
contradicting the maximality of $m_*$.
\end{proof}

Combining Propositions~\ref{prop:positive}, \ref{pos:weakv}, and~\ref{prop:magnetic} yields the unconditional
normal resolvent bound for all $m\ge m_*$.

\begin{corollary}\label{cor:positive}
For every fixed $m_*>0$, the conclusion of Proposition~\ref{prop:positive} holds unconditionally on $m\ge m_*$
for either ordering of the diffusivities.
\end{corollary}
\begin{proof}
Along any sequence in Proposition~\ref{prop:positive} with bounded $n$ and bounded $\Gamma$,
$B=\sqrt{n\Gamma}$ stays bounded; since $V_*^2-1=\Gamma M V_*$ and $M\to 0$, we have $V_*\to 1$, so passing to
a subsequence fixes $|\ell|$ and yields $b=\lim B=|\ell|\in\mathbb N$.
Proposition~\ref{pos:weakv} settles $\alpha_v\le\alpha_h$ and Proposition~\ref{prop:magnetic} settles
$\alpha_h<\alpha_v$. When $n\to\infty$, the same two propositions settle both choices of surviving component
$w\in\{v,h\}$ for every $\gamma=\lim\Gamma\ge 0$.
\end{proof}

Observe that whenever $m\ge m_*$ and $\Gamma m\le C_0$, the identity $V_*^2-1=\Gamma M V_*$ implies
$V_*=1+O_{m_*,C_0}(M)$, so $r_{k\ell}=(m+m^{1/3})/V_*$ is bounded below independently of $d$ and $M$.
On these modes the normal resolvent norm has a uniform upper bound, and the admissible strip can be chosen to
have a uniform positive width. Both bounds may depend on $m_*$ and $C_0$.
\section{Common contour estimates, mixed diffusivities, and spectral exclusion}\label{sec:contour_mixed}

When $0<m\le n\ll1$, we deform the spatial interval below both critical layers $s=\pm B$ and control
the Fourier evolution of the particular solution together with the boundary corrections. When $m\to0$
and $n$ stays bounded away from zero, we eliminate the weakly diffusing component through the scalar
resolvent $\mathcal R_{\mathrm D}$. The final subsection combines these estimates with
Sections~\ref{sec:positive} and~\ref{sec:halfline} to exclude the closed right half-plane for every oblique
mode.

\subsection{Two critical wall equations}

On a common contour that bends slightly into the lower half-plane, rescaling around a zero-frequency wall
produces two fourth-order critical-layer equations on a complex ray.
Throughout this subsection, $x$ denotes a complex coordinate on the ray $W\RR_+$ with $-\pi/12<\arg W<0$ (or
$W=1$ when indicated), primes denote complex $x$-derivatives, and $C(x)=c+\ii x$ with $\sR c\ge 0$.

\begin{lemma}\label{sb:critical}
Let $\beta>0$, allowing also $W=1$. Neither of the boundary-value problems
\begin{align}
 \beta U''''-CU''+U&=0,& U(0)&=U'(0)=0,\label{sb:A}\\
 (CF)''-\beta F''''-F&=0,& F''(0)&=0,\qquad \beta F'''(0)=cF'(0)\label{sb:B}
\end{align}
admits a nonzero solution in $L^2(W\RR_+)$. For $\beta=0$ and $-\pi/12<\arg W<0$, the same exclusion holds for
\eqref{sb:B} with only $F'(0)=0$ when $c\ne 0$, and with no boundary condition beyond square integrability
when $c=0$.
\end{lemma}

\begin{proof}
We treat the inviscid limit $\beta=0$ first, then construct the two-dimensional decaying subspaces for
$\beta>0$, and finally rule out both sets of boundary traces.

\smallskip
\noindent\emph{The case $\beta=0$.}
Set $y=-C(x)$ with continuous argument in $[-3\pi/2,-\pi/2]$, and introduce $Z=2\sqrt{y}$, so that
$\partial_x=-\ii\partial_y=-(2\ii/Z)\partial_Z$ and the second-order equation $(CF)''=F$ transforms into
$F_{ZZ}+(3/Z)F_Z-F=0$. Define
\begin{equation}\label{sb:bessel}
 R_0(Z)=\int_1^\infty e^{-Zt}\sqrt{t^2-1}\,\dd t
 =\sqrt{2}\,e^{-Z}Z^{-3/2}\int_0^\infty e^{-u}\sqrt{u}\left(1+\frac{u}{2Z}\right)^{1/2}\,\dd u.
\end{equation}
For $\sR Z>0$, differentiating under the integral sign and integrating by parts once verifies
\begin{align*}
 (R_0)_{ZZ}+\frac{3}{Z}(R_0)_Z-R_0
 &=\int_1^\infty e^{-Zt}\left((t^2-1)^{3/2}-\frac{3}{Z}t\sqrt{t^2-1}\right)\,\dd t\\
 &=\frac{1}{Z}\int_1^\infty \frac{\dd}{\dd t}\bigl(-e^{-Zt}(t^2-1)^{3/2}\bigr)\,\dd t=0.
\end{align*}
Substituting $t=1+u/Z$ for $Z>0$ yields the second representation in \eqref{sb:bessel}, which continues $R_0$
analytically to $|\arg Z|<\pi$. For the limit at zero first write
\[
 Z^2R_0(Z)=e^{-Z}\int_0^\infty e^{-u}\sqrt u\,\sqrt{u+2Z}\,\dd u.
\]
For $|Z|\le1$ and $|\arg Z|\le3\pi/4$ the integrand is bounded in modulus by
$e^{-u}\sqrt{u(u+2)}$, so $Z^2R_0(Z)\to1$. At infinity the second representation gives
$R_0(Z)\sim\sqrt{\pi/2}\,e^{-Z}Z^{-3/2}$.
Along each ray $-\pi/5\le\arg x<0$, and on the real ray if $C$ has no real zero,
$\sR Z\asymp |x|^{1/2}$ at infinity. Thus $R_0(Z)$ and its derivative are
$O(\exp(-c_*|x|^{1/2}))$ for some $c_*>0$.

On $W\RR_+$, any square-integrable solution $F$ of $(CF)''=F$ and its derivative are bounded at infinity by
its local $L^2$ norm on unit intervals: normalizing the initial data in a contradicting sequence would yield a
nonzero affine limit with zero norm, because the lower-order coefficients of the normalized equation vanish at
infinity. Consequently the weighted Wronskian $C^2(F'R_0-F R_0')$ vanishes at infinity and hence identically,
so $F$ must be a scalar multiple of $R_0(Z)$. Since $R_0(Z)\sim Z^{-2}=-(4C)^{-1}$ is non-integrable near
$x=0$ when $c=0$, no nonzero $L^2$ solution exists for $c=0$.
When $c\ne 0$, set $U=CF$ (continuing \eqref{sb:bessel} along the lower rays when $\sR c=0$ so as never to
cross an interior real zero of $C$). Then $CU''=U$, and $F'(0)=0$ translates to $cU'(0)=\ii U(0)$, which is
subsumed in the transposed-trace proof below.

\smallskip
\noindent\emph{Decaying subspaces for $\beta>0$.}
Consider the two Laplace-type contour integrals
\[
 U_j(x)=\int_{\mathcal C_j} p^{-2}\exp\bigl\{px-\ii\bigl(cp-\beta p^3/3+1/p\bigr)\bigr\}\,\dd p\qquad (j=1,2),
\]
where $\mathcal C_1$ is the ray from $0$ to $\infty$ at angle $\arg p=3\pi/4$, and $\mathcal C_2$ enters from
$\infty$ along $\arg p=3\pi/4$, follows the unit circle counterclockwise to $\arg p=17\pi/12$, and departs
radially along $\arg p=17\pi/12$. On both rays $\sR(\ii\beta p^3/3)=-\beta|p|^3/(3\sqrt2)$ gives cubic decay
at infinity.
Only $\mathcal C_1$ reaches $0$, with $\sR(-\ii/p)=-1/(\sqrt2|p|)$ there.
Moreover, for $-\pi/5\le\arg x\le 0$, one has $\arg(px)\in[11\pi/20,3\pi/4]$ on $\mathcal C_1$ and
$\arg(px)\in[11\pi/20,17\pi/12]$ on $\mathcal C_2$, whence $\sR(px)\le -c_0|p||x|$ on both contours.
Applying $C\partial_x^2-\beta\partial_x^4-1$ to the integrand produces $\ii\partial_p\exp\{\cdots\}$, whose
boundary contributions vanish; hence $U_1,U_2$ solve the differential equation in \eqref{sb:A} and decay
rapidly together with all derivatives throughout $-\pi/5\le\arg x\le 0$.

To verify linear independence, put $a(p)=p^{-2}\exp\{-\ii(cp-\beta p^3/3+1/p)\}$.
If $d_1U_1+d_2U_2\equiv 0$, taking the Laplace transform on $x>0$ yields
\[
 Q(\lambda)=\sum_{j=1}^2 d_j\int_{\mathcal C_j}\frac{a(p)}{\lambda-p}\,\dd p=0\qquad (\sR\lambda>0).
\]
Both sides of the segment of $\mathcal C_1$ inside the unit disk belong to the connected component of
$\mathbb C\setminus(\mathcal C_1\cup\mathcal C_2)$ containing the right half-plane; deforming a small arc
across the pole shows that the jump across this segment is $\pm 2\pi\ii d_1 a$, forcing $d_1=0$.
The complement of $\mathcal C_2$ then consists of two components, one containing $\sR\lambda>0$ (where
$Q\equiv 0$) and the other given by $|\lambda|>1$ with $3\pi/4<\arg\lambda<17\pi/12$, where analytic
continuation across $\mathcal C_2$ identifies $Q=\pm 2\pi\ii d_2 a$.
Along the interior ray $\lambda=r e^{7\pi\ii/6}$ ($r\to\infty$), the Cauchy integral decays as $O(r^{-1})$,
whereas $|a(\lambda)|=r^{-2}\exp(\beta r^3/3+O(r))$ grows super-exponentially, forcing $d_2=0$.
By rapid decay, $U_1''$ and $U_2''$ are also linearly independent and solve the differential equation in
\eqref{sb:B}.

The bilinear concomitant
\[
 \mathcal W(F,U)=CFU'-(CF)'U-\beta\bigl(FU'''-F'U''+F''U'-F'''U\bigr)
\]
is constant in $x$ and nondegenerate on the four-dimensional Cauchy data at $x=0$.
Any $L^2(W\RR_+)$ solution of either fourth-order equation has derivatives through order three of at most
polynomial growth: rescaling intervals of length $(1+|x|)^{-1}$ and normalizing the four rescaled initial
values, any subsequence whose $L^2$ norm on the unit interval tends to zero would limit to a nonzero cubic
polynomial of zero norm. Pairing with the two rapidly decaying solutions of the adjoint equation therefore
shows that each $L^2(W\RR_+)$ solution space has dimension at most two, identifying
$\operatorname{span}(U_1,U_2)$ and $\operatorname{span}(U_1'',U_2'')$ throughout the sector.
Taking annihilators under the nondegenerate pairing $\mathcal W$ converts the boundary conditions in
\eqref{sb:B} into the equivalent transposed conditions on $U\in\operatorname{span}(U_1,U_2)$:
\[
 U''(0)=0,\qquad \beta U'''(0)=cU'(0)-\ii U(0).
\]

\smallskip
\noindent\emph{Clamped and transposed traces.}
For \eqref{sb:A}, every $L^2$ solution lies in $\operatorname{span}(U_1,U_2)$ and therefore has rapid decay of
all derivatives on $-\pi/5\le\arg x\le 0$. Applying Lemma~\ref{lem:clampedray} with $\rho=1$ immediately
forces $U\equiv 0$.

For the transposed problem (both $\beta>0$ and $\beta=0$), write $c=s-\ii\alpha$ with $s\ge 0$ and
$\alpha\in\RR$. If $\alpha\le 0$, there is no pole on the positive real ray, and testing the equation against
$\bar U$ along $x>0$ and taking imaginary parts yields
\[
 \alpha\|U'\|_{L^2(\RR_+)}^2 = \int_0^\infty x|U'(x)|^2\,\dd x + \frac{1}{2}|U(0)|^2
\]
upon substituting the boundary relation, which forces $U\equiv 0$. Hence we may assume $\alpha>0$.
For each parameter row in \eqref{cmp:regions}, rotate to $x=z\xi$ ($\xi>0$) at the angle specified there, and
invoke the algebraic identity of Lemma~\ref{cmp:algebra} with $c_E=\ii z$, $V=U'$, $F_2=V'=U''$
(differentiated in $\xi$), $b=\bar z(\alpha+\ii s)$, and $f=1/(\ii z^3)$.
In these variables the equation and boundary conditions take the exact form
\[
 \beta f F_2''+(b-\xi)F_2-c_E U=0,\qquad -\beta f F_2'(0)=U_0+bV_0,\qquad \beta F_2(0)=0.
\]
We apply Lemma~\ref{cmp:algebra} with $\mu_*=\beta$, $\lambda=1$, and $d=p=t=\eps=E=0$ (for $\beta=0$, all
terms invoking $F_2(0)=0$ vanish identically). Applying the flux identity at the true parameter $b$, we
compare the resulting bulk and wall quadratic forms with those evaluated at $b_0=\bar z\min(\alpha,0.48)$,
where rows $1,\mathrm A,\mathrm B,\mathrm C$ of Lemma~\ref{cmp:algebra} apply sequentially without requiring a
differential equation at $b_0$: row~$1$ uses $Q=1$, preserving homogeneous cancellation even if $U_0=0$, while
rows $\mathrm A,\mathrm B,\mathrm C$ take $e_b=0$. For a positive shift $b-b_0=r\sigma\bar z$ ($r\ge 0$), the
difference between the forms at $b$ and $b_0$ equals
\[
 r\left[a\|V\|^2+l\|F_2\|^2+\sR\left\{\sigma\bar z L_*\left(\int_0^\infty F_2\bar V\,\dd\xi+|V_0|^2\right)\right\}\right],
\]
where $a=-\sR(\sigma\bar z H)$ and $l=\sR(\sigma\bar z K)$. Integrating $(|V|^2)'=2\sR(F_2\bar V)$ gives
$\int_0^\infty F_2\bar V\,\dd\xi+|V_0|^2=-\overline{\int_0^\infty F_2\bar V\,\dd\xi}$.
Direct substitution for $(r,\sigma)=(s,\ii)$ in all four rows, and for $(r,\sigma)=((\alpha-0.48)_+,1)$ in
row~$\mathrm C$, yields $a>1$, $l>0.49$, and $4al-|L_*|^2>2$.
Thus both parameter increments are nonnegative, and the strict positivity of the $U$-term in
Lemma~\ref{cmp:algebra} forces $U\equiv 0$. In particular, for $\beta=0$ and $c\ne 0$ we obtain
$R_0'(2\sqrt{-c})\ne 0$ on the branch \eqref{sb:bessel}.
\end{proof}

\subsection{A priori estimate on a common contour}

We estimate the scaled normal system on a finite interval when both diffusivities are small.
Deforming $I$ along $z_{\mathrm c}(x)=x-\ii\eps\theta(x)$ gives the transport coefficient
$\gamma=\sigma+\ii z_{\mathrm c}$ a positive real part in the interior, including at $x=\pm B$ when these
points are inside $I$. Quadratic contact $\theta=r_{\mathrm w}^2$ at a wall with both $\Lambda_e$ and $d_e$
large keeps the pressure bracket real in the derivative energy.
The following estimate concerns data on the contour itself. We use analytic continuation only for the
homogeneous solution or a remainder with entire forcing.

Retain the scaling \eqref{eq:scale}--\eqref{eq:posnormal}, fix $C_0>0$, and assume
\[
 \Gamma m\le C_0,\qquad 0\le\sigma\le 1,\qquad |\omega|\le 4\Lambda,\qquad \omega=V_*\sI\lambda,\qquad \Lambda=1+a+B.
\]
Write $I=(\omega-a,\omega+a)$, $D=m^{-1/3}$, $N=n^{-1/3}$, $\delta=D^{-1}=m^{1/3}$, $d_c=\sqrt{\Gamma m}$, let
$r_{\mathrm w}=\operatorname{dist}(x,\partial I)$ be the distance to the nearer endpoint, and put
$\rho=\min(r_{\mathrm w},1)$. Write $X=(v,h)$. Fix two smooth contact profiles once and for all.
Independently at each endpoint $e\in\partial I$, choose either linear contact $\theta=r_{\mathrm w}$ or
quadratic contact $\theta=r_{\mathrm w}^2$ for $r_{\mathrm w}\le 1/4$, joined smoothly and positively to
$\theta=1$ for $r_{\mathrm w}\ge 1/2$. For a fixed small constant $\eps>0$, define
\[
 \begin{gathered}
 z_{\mathrm c}=x-\ii\eps\theta(x),\qquad w=\frac{\dd z_{\mathrm c}}{\dd x},\qquad \partial=w^{-1}\partial_x,\\
 L=1-\partial^2,\qquad \gamma=\sigma+\ii z_{\mathrm c},\qquad Y=(p_v,q_h)=\partial X,
 \end{gathered}
\]
with $\eps$ small enough that $|\arg w|<\pi/12$ on $I$, and integrate all $L^2$ norms with respect to $\dd x$.
Consider the inhomogeneous contour system
\begin{equation}\label{sb:pathsys}
 \begin{aligned}
  (\gamma+\kappa_v L)Lv-\ii B Lh&=f,\qquad (\gamma+\kappa_h L)h-\ii Bv=g,\\
  v=h&=0\qquad\text{on }\partial I.
 \end{aligned}
\end{equation}
At each endpoint $e\in\partial I$, set
\[
 \gamma_e=\sigma+\ii e,\qquad \Lambda_e=|\gamma_e|,\qquad d_e=\min_\pm|\gamma_e\pm\ii B|,\qquad r_e=\sqrt{\frac{m}{\Lambda_e+\delta+d_c}}.
\]

\begin{lemma}\label{sb:path}
Let $f=F+Lf_0$ with $F\in L^2(I)$, $f_0$ smooth, and $g\in H^1(I)$, where all functions and derivatives are
evaluated on the selected contour. Put $P_h^*=\kappa_h^{-1/3}$.
For either row of the table below (both rows are valid when $\kappa_v=\kappa_h=n$) and arbitrary wall slopes
$p_v(e)$,
\[
 \begin{array}{c|c|c}
  & \text{restriction on } f_0 & \lambda_e \\ \hline
  \kappa_v=n & \text{none} & d_e+N^{-1} \\
  \kappa_h=n & f_0=0 & \sqrt{m/r_e}
 \end{array}
\]
if $n$ is sufficiently small (with $C_0$, the two profiles and $\eps$ fixed), then at least one of the four
contour choices works simultaneously for all admissible data and all applicable rows, with quadratic contact
used at $e$ only when $\Lambda_e\ge 1$ and $d_e\ge 1$. Every solution on that contour satisfies
\begin{equation}\label{sb:pathest}
 \begin{aligned}
  \mathcal E^2&=\|X\|^2+\int_I \rho|Y|^2\,\dd x+\sum_{j\in\{v,h\}}\kappa_j\|Y_{j,x}\|^2,\\
  \mathcal E&\lesssim \|F\|+\|g\|+\bigl\|(\rho+1/P_h^*)^{-1/2}\partial g\bigr\|\\
  &\quad +\sum_{e\in\partial I}\bigl(P_h^*|g(e)|+\lambda_e|p_v(e)|\bigr)
  +\sqrt{\log(2N)}\bigl(\|f_0\|_1+\|\partial f_0\|_\infty\bigr).
 \end{aligned}
\end{equation}
In particular, homogeneous data ($f=g=0$) with clamped velocity slopes ($p_v(e)=0$) forces $X\equiv 0$
throughout this parameter regime.
\end{lemma}

\begin{proof}
Suppose to the contrary that there exists a sequence with $n\to 0$ along which the optimal constants on all
admissible contours diverge. For each admissible contour select a failing row.
Even if $m=n$, the number of choices is finite, so a subsequence fixes the selected row for each contour that
occurs. Take extended limits in $[0,\infty]$ of $\Lambda_e$ and $d_e$ at each endpoint $e\in\partial I$.
Select quadratic contact at $e$ if and only if both $\Lambda_e\to\infty$ and $d_e\to\infty$; this choice is
admissible once $n$ is small. On this contour and for its selected row, normalize a sequence of solutions so
that $\mathcal E=1$ while the right-hand side of \eqref{sb:pathest} tends to zero.

\smallskip
\noindent\emph{Step 1: Basic bounds, contour Green kernels, and the derivative system.}
Translating the boundary strip $r_{\mathrm w}<\kappa_j^{1/3}$ onto $[\kappa_j^{1/3},2\kappa_j^{1/3}]$ and
using $\sqrt{\kappa_j}\,\|Y_{j,x}\|\le 1$ yields the global layer bounds
\[
 \|Y_j\|\lesssim \kappa_j^{-1/6},\qquad \|Y_j\|_\infty\lesssim \kappa_j^{-1/3},\qquad \int_I (\rho+\kappa_j^{1/3})|Y_j|^2\,\dd x\lesssim 1.
\]
Integrating $Y$ inward from the interior gives the logarithmic majorant
$|X(r_{\mathrm w})|\lesssim 1+\sqrt{|\log r_{\mathrm w}|}$ near each wall.
Since $-\kappa_h\partial q_h(e)=g(e)$ and $P_h^*|g(e)|=o(1)$, the magnetic wall flux paired with $q_h(e)$ is
$o(1)$; similarly, pairing $\partial g$ with any bounded multiple of $q_h$ is $o(1)$ by the weighted $L^2$
bound on $q_h$. In particular, writing $r_{\mathrm w}$ for the inward coordinate at either wall $e$,
Cauchy--Schwarz yields
\begin{equation}\label{sb:gtrace}
 |g(r_{\mathrm w})-g(e)|\le o(1)\sqrt{r_{\mathrm w}^2+r_{\mathrm w}/P_h^*}.
\end{equation}

Because the endpoints of the contour remain real, the contour Green kernels of $L_{\mathrm D}$ and
$L_{\mathrm N}$ (acting with contour measure $w(y)\,\dd y$) share the real denominator $\sinh(2a)$, and both
kernels together with their piecewise first derivatives are bounded by $Ce^{-|x-y|}$.
Decompose $J_f=L_{\mathrm D}^{-1}f=J_F+J_c$, where $J_F=L_{\mathrm D}^{-1}F=o(1)$ in $H^2$ and
$J_c=f_0-\sum_e f_0(e)\phi_e$ with $L\phi_e=0$ and $\phi_e(e')=\mathbf 1_{e=e'}$.
Only in row~$1$ can $\partial J_c$ be nonzero, where
$\|\partial J_c\|+\|\partial J_c\|_\infty=o(1/\sqrt{\log(2N)})$, so its pairing with any bounded multiple of
$p_v$ is $o(1)$ (splitting into the weighted wall layers via $\rho+N^{-1}$ and the unweighted interior).

To derive the derivative system, observe that if $u=L_{\mathrm D}^{-1}p_v$, then
$L(\partial u+v)=L\partial u+Lv=\partial(Lu)+Lv=\partial p_v+v-\partial p_v=v$ and
$\partial(\partial u+v)=\partial^2 u+p_v=u=0$ on $\partial I$, which proves the exact identity
$\partial L_{\mathrm D}^{-1}p_v=L_{\mathrm N}^{-1}v-v$. Combining this with $[L,\gamma]=-2\ii\partial$ yields
\begin{align}
 (\gamma+\kappa_v L)v-\ii B h&=\Phi_{\mathrm{har}}-2\ii L_{\mathrm D}^{-1}p_v+J_f,\notag\\
 (\gamma+\kappa_v L)p_v-\ii B q_h&=\ii v+R,\qquad R=\partial\Phi_{\mathrm{har}}-2\ii L_{\mathrm N}^{-1}v+\partial J_f,\label{sb:dy}\\
 (\gamma+\kappa_h L)q_h-\ii B p_v&=-\ii h+\partial g,\notag
\end{align}
where $\Phi_{\mathrm{har}}=\sum_{e\in\partial I} c_e\phi_e\in\ker L$ is the harmonic pressure.
Notice that evaluating the first line of \eqref{sb:dy} at an endpoint $e\in\partial I$ (where
$v=h=L_{\mathrm D}^{-1}p_v=J_f=0$) gives the exact velocity-flux relation
$-\kappa_v\partial p_v(e)=\Phi_{\mathrm{har}}(e)=c_e$.

Let $J_0=\bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$ and
$\mathcal M_A=\gamma I-\ii B J_0$. Integration by parts gives $\|L_{\mathrm D}^{-1}p_v\|\lesssim\|v\|$, so the
first line of \eqref{sb:dy} and the magnetic equation read
\begin{equation}\label{sb:algebra}
 \mathcal M_A X = e_v\Phi_{\mathrm{har}}+E_0,\qquad
 E_0=\binom{-2\ii L_{\mathrm D}^{-1}p_v+J_f-\kappa_v Lv}{g-\kappa_h Lh},\qquad \|E_0\|\lesssim 1,
\end{equation}
where $e_v=(1,0)^{\mathsf T}$ and $\|\kappa_j LX_j\|\lesssim\sqrt{\kappa_j}$.
Projecting \eqref{sb:algebra} onto the eigenvector of $\mathcal M_A(e)$ corresponding to its eigenvalue of
smaller modulus $d_e$ yields $\|\Phi_{\mathrm{har}}\|_{r_{\mathrm w}<1/4,e}\lesssim 1+d_e$.
Since the basis $\{\cosh(z_{\mathrm c}-e),\sinh(z_{\mathrm c}-e)\}$ has a uniformly positive Gram matrix on
this segment, we obtain
\[
 |c_e|+\|R-\partial J_c\|_{H^1(\mathrm{loc})}\lesssim 1+d_e
\]
on the fixed end segment near $e$.

\smallskip
\noindent\emph{Step 2: Velocity wall flux.}
We claim that $|\Phi_{\mathrm{har}}(e)|\lesssim\lambda_e$ in both rows, independently of the slope $p_v(e)$.
In row~$1$ ($\kappa_v=n$), the Gram bound already suffices if $d_e\ge 1/2$.
Otherwise $\Lambda_e\asymp B$; testing the magnetic derivative equation in \eqref{sb:dy} against $\chi^2 q_h$
for a fixed cutoff $\chi$ equal to $1$ near $e$ gives
\[
 \Lambda_e\|\chi q_h\|^2\lesssim 1+\|\chi q_h\|+B\|\chi p_v\|\|\chi q_h\|,
\]
because freezing $\gamma$ at $e$ costs $O(\int r_{\mathrm w}|\chi q_h|^2)$ and the magnetic flux is already
controlled. Using $\|p_v\|\lesssim N^{1/2}$ gives $\|\chi q_h\|\lesssim\sqrt{N}$, whence $|v|+|h|\lesssim 1$
on $r_{\mathrm w}\le N^{-1}$. Projecting \eqref{sb:algebra} onto the smaller eigenvalue of $\mathcal M_A(e)$
and averaging over $r_{\mathrm w}\in[0,N^{-1}]$, transport costs $O(d_e+N^{-1})$, diffusion costs
$O(\sqrt{nN})=O(N^{-1})$, the identity $\partial L_{\mathrm D}^{-1}p_v=L_{\mathrm N}^{-1}v-v$ bounds
$L_{\mathrm D}^{-1}p_v=O(N^{-1})$, and $J_f,g$ satisfy the same bound by \eqref{sb:gtrace}.
Since $\partial\Phi_{\mathrm{har}}$ is locally bounded, this proves
$|\Phi_{\mathrm{har}}(e)|\lesssim d_e+N^{-1}=\lambda_e$.

In row~$2$ ($\kappa_h=n$, $f_0=0$), average the first component of \eqref{sb:algebra} on
$r_{\mathrm w}\in[r_e,2r_e]$ against a complex window of integral $1$ annihilating $z_{\mathrm c}-e$ and
$(z_{\mathrm c}-e)^2$. Rescaling by $r_e$, $(z_{\mathrm c}-e)/r_e$ converges along subsequences to a nonzero
multiple of the scaled variable, so the $3\times 3$ moment Gram matrices remain uniformly invertible, giving a
window with bounded $L^1$ norm and $L^2$ norm $O(r_e^{-1/2})$.
Subtracting the linear Taylor polynomials in $z_{\mathrm c}-e$ from $v$ and $h$ removes both constant traces
and makes the subtracted terms in $\gamma v$ and $Bh$ integrate to zero; the remainders satisfy
$O(r_e^{3/2}\|p_{v,x}\|)$ and $O(r_e^{3/2}\|q_{h,x}\|)$. The diffusion $mLv$ costs $O(\sqrt{m/r_e})$, while
$L_{\mathrm D}^{-1}p_v$ and $J_f$ vanish at $e$ and have $L^2$ second derivatives contributing
$O(\sqrt{D}\,r_e^{3/2})$. Since $\partial^2\Phi_{\mathrm{har}}=\Phi_{\mathrm{har}}$ and
$|\Phi_{\mathrm{har}}|\lesssim 1+\Lambda_e+B$, we obtain
\[
 |\Phi_{\mathrm{har}}(e)|\lesssim \sqrt{m/r_e}+(\Lambda_e+r_e)\frac{r_e^{3/2}}{\sqrt{m}}+\sqrt{\Gamma}\,r_e^{3/2}+\sqrt{D}\,r_e^{3/2}+(1+\Lambda_e+B)r_e^2\lesssim\lambda_e,
\]
using $r_e\le\delta$ and $r_e^2(\Lambda_e+\delta+d_c)=m$ (in particular
$Br_e^2/\lambda_e=\sqrt{nr_e}\,r_e^2 d_c/m\le\sqrt{nr_e}$). Thus the velocity boundary term
$-\kappa_v\partial p_v(e)\overline{p_v(e)}=\Phi_{\mathrm{har}}(e)\overline{p_v(e)}=o(1)$ in the derivative
energy in both rows.

\smallskip
\noindent\emph{Step 3: Local derivatives and far-endpoint approximation.}
Fix a cutoff $\chi$ supported on the end segment near $e$ and equal to $1$ near $e$.
Set $P_j=\|\chi Y_j\|$, $P=P_v+P_h$, and let $s\in\{v,h\}$ denote the component with $\kappa_s=n$.
When $d_e>0$, test \eqref{sb:dy} against $d_e(\mathcal M_A(e)^*)^{-1}e_s\chi^2\alpha^2 Y_s$, where $\alpha$
vanishes for $r_{\mathrm w}<\sqrt{n}$, equals $1$ past $2\sqrt{n}$, and obeys $|\alpha'|\lesssim n^{-1/2}$.
Putting $Q=\|\chi\alpha Y_s\|$, freezing $\mathcal M_A$ costs $O(Q)$, diffusion costs $O(1+Q)$ since
$\sqrt{n}\|(\chi^2\alpha^2 Y_s)_x\|\lesssim 1+Q$, and the $\partial g$ pairing is controlled via
$\|(\rho+\kappa_h^{1/3})^{1/2}\chi^2\alpha^2 Y_s\|\lesssim 1$ ($\kappa_h^{1/3}\le n^{1/3}$).
Hence $d_e Q^2\lesssim 1+(1+d_e)Q$, and translation by $2\sqrt{n}$ gives $P_s\lesssim 1+d_e^{-1}$.

Next pair the two equations of \eqref{sb:dy} with $\chi^2 p_v$ and $\chi^2 q_h$, conjugate the magnetic
identity, and add so the $B$-coupling cancels. The magnetic equation gives
$B\|v\|_{\mathrm{loc}}\lesssim 1+\Lambda_e$, so integrating the pressure term by parts against
$\bar v_x/\bar w$ costs at most $C(1+d_e)\|v\|_{\mathrm{loc}}\lesssim 1+\Lambda_e$.
Freezing costs $O(\int r_{\mathrm w}\chi^2|Y|^2)$ and both wall fluxes are $o(1)$.
Setting $Z_e=\gamma_e P_v^2+\bar\gamma_e P_h^2$, we have
$|Z_e|^2=\Lambda_e^2(P_v^2-P_h^2)^2+4\sigma^2 P_v^2 P_h^2$, whence
\[
 \Lambda_e P|P_v-P_h|\le |Z_e|\lesssim 1+\Lambda_e+P.
\]
Consequently $P\lesssim 1$ whenever $\Lambda_e$ and $d_e$ stay bounded away from zero; if $d_e\to 0$, then
$\Lambda_e\asymp B$ and $d_e P\lesssim 1$ (with $P\lesssim n^{-1/6}$ for this localized norm even at $d_e=0$);
if $\Lambda_e\to 0$, we only need $P_s\lesssim 1$.

If $d_e\to\infty$, then $a\to\infty$ (since $|\omega|\le 4\Lambda$ and $B\le a^2$).
Freezing \eqref{sb:algebra} after multiplying by $e^{-|x-e|/2}$ and setting $V_e=\mathcal M_A(e)^{-1}e_v c_e$
yields
\begin{equation}\label{sb:far}
 \bigl\|e^{-|x-e|/2}(X-V_e\phi_e)\bigr\|\lesssim d_e^{-1},\qquad \frac{|c_e|}{\sqrt{2}\,d_e}\le |V_e|\le \frac{|c_e|}{d_e},
\end{equation}
because the coefficient variation times the weight is bounded and the opposite wall contributes
$O((1+a^2)e^{-a})$. Whenever $P$ stays bounded, $\|X\|_{0<r_{\mathrm w}<r}\lesssim r$ while
$\|\phi_e\|_{0<r_{\mathrm w}<r}\gtrsim\sqrt{r}$, so letting $r\downarrow 0$ after the sequence limit forces
$|c_e|/d_e\to 0$. If $\Lambda_e\to 0$ in row~$2$, the same argument applies directly to $h$ since
$P_h\lesssim 1$, and $|V_{e,v}|\lesssim\Lambda_e/B$. In row~$1$, we first recover the magnetic trace.

\smallskip
\noindent\emph{Step 4: The zero-frequency wall in row~$1$.}
Assume $\kappa_v=n$ and $\Lambda_e\to 0$ (so $d_e\asymp B$). At the right endpoint, reflect by
$\tilde z_{\mathrm c}=-\bar z_{\mathrm c}$ and replace $(v,h)$ by $(\bar v,-\bar h)$, which conjugates the
shear term and restores the left-wall orientation; drop tildes.
In the inward coordinate $u=r_{\mathrm w}$ with $z_{\mathrm c}-e=Wu$ ($W=1-\ii\eps$), set
\[
 l_c=\frac{n}{B^2},\qquad \beta=\frac{m}{l_c^3},\qquad t=\frac{u}{l_c},\qquad \mathcal D=W^{-1}\partial_t.
\]
Integrating the velocity derivative equation in \eqref{sb:dy} from $e$ gives
\begin{equation}\label{sb:flux}
 \frac{n}{B}\partial p_v+\ii h=C_e+\frac{\gamma+n}{B}v-\frac{1}{B}\int_e^{z_{\mathrm c}}(2\ii v+R)\,\dd z_{\mathrm c},\qquad C_e=\frac{n}{B}\partial p_v(e).
\end{equation}
The first term has $L^2$ norm $O(\sqrt{l_c})$ and local derivative norm $O(1+\delta^{-1/2})$ by \eqref{sb:dy}.
If $\delta/l_c\to\infty$, trace interpolation immediately gives
$|C_e|\lesssim\sqrt{l_c}+(l_c/\delta)^{1/4}=o(1)$. Otherwise pass to $\beta\to\beta_0<\infty$ and define
$V(t)=Bv(l_c t)/l_c$, $H_1(t)=h(l_c t)$, and $F=\mathcal D^2 V$. Then
\[
 \begin{gathered}
  \|F\|^2+\int t|H_1'|^2\,\dd t+\beta\|\mathcal D^2 H_1\|^2\lesssim 1,\\
  V(0)=0,\qquad \mathcal D V(0)=Bp_v(e)=o(1),
 \end{gathered}
\]
and on every fixed interval $[0,T]$,
\begin{align*}
 F+\ii H_1&=C_e+o(1),\\
 \ii V&=\bigl(\gamma_e/l_c+\ii Wt+m/l_c\bigr)H_1-\beta\mathcal D^2 H_1-g(l_c t)/l_c,
\end{align*}
where the slope bound uses $d_e\asymp B$, the first error is uniform by \eqref{sb:flux} and $\|R/B\|$, and the
last forcing is $o(1)$ by \eqref{sb:gtrace}, $|g(e)|=o(\delta)$, and $\delta/l_c=O(1)$.
Testing the second equation against a smooth nonnegative unit-integral window on $[1,2]$, subtracting the
weighted mean from $H_1$, and integrating $\mathcal D^2 H_1$ once by parts bounds both the mean and $C_e$ (the
mean's coefficient has real part at least $\eps$, or tends to $1$ after dividing by $\gamma_e/l_c$ when
unbounded), giving $|H_1(t)|\lesssim_T 1+\sqrt{|\log t|}$. Extracting limits in $C^1[0,T]$ for $V$ and in
$L^2(0,T)$ (and locally uniformly on $(0,\infty)$) for $H_1,F$ yields a limit $F\in L^2(\RR_+)$.

If $\Lambda_e/l_c\to\infty$, dividing the second equation by $\gamma_e/l_c$ gives $H_1=0$, forcing the
constant $F$ to vanish. Otherwise let $\gamma_e/l_c\to c$ ($\sR c\ge 0$) and $C_e\to C_*$; in the complex
coordinate $x=Wt$,
\[
 (c+\ii x)F-\beta_0 F''=(c+\ii x)C_*+V,\qquad V''=F.
\]
If $\beta_0=0$ and $c\ne 0$, this yields $F'(0)=0$; if $\beta_0>0$, local $H^2$ control up to $0$ gives
$H_1(0)=0$, hence $F(0)=C_*$, $F''(0)=0$, and $\beta_0 F'''(0)=cF'(0)$.
Differentiating twice and invoking Lemma~\ref{sb:critical} forces $F=V=C_*=H_1=0$.
Thus $C_e\to 0$ in all cases, so \eqref{sb:flux} and $P_v\lesssim 1$ give $\limsup\|h\|_{0<u<r}\lesssim r$,
completing the proof that $c_e/d_e\to 0$ at every endpoint with $d_e\to\infty$.

\smallskip
\noindent\emph{Step 5: Elimination of outer limits.}
Interior $H^1$ control together with the integrable logarithmic majorant near $\partial I$ gives local $L^2$
compactness up to the walls. When $B\to B_0<\infty$, set $\zeta=z_{\mathrm c}-\ii\lim\sigma$; on bounded
windows the limiting system reduces to $v=\zeta h/B_0$ and $((B_0^2-\zeta^2)h')'=(B_0^2-\zeta^2)h$
(transferring one $L$ onto the test function in $\kappa_v Lv\to 0$ and $Lf_0\to 0$).
When $B\to\infty$, localize on windows around $sB$ ($s=\pm 1$) with $\zeta=z_{\mathrm c}-sB-\ii\lim\sigma$:
here $\Phi_{\mathrm{har}}$ stays bounded by \eqref{sb:far} and $d_e\lesssim 1+|x-e|$, the non-resonant
eigenprojection of \eqref{sb:algebra} gives $v-sh\to 0$, and adding the velocity equation to $s$ times the
magnetic equation and applying $L$ eliminates $\Phi_{\mathrm{har}}$, giving $(\zeta f_*')'=\zeta f_*$ for
$f_*=\lim v$ (primes denoting complex $\zeta$-derivatives).

Set $H_*=(B_0^2-\zeta^2)^{1/2}h$ or $H_*=\zeta^{1/2}f_*$ in the two respective cases, so that
$H_*''=(1-\mathcal V)H_*$ with $\mathcal V=B_0^2/(\zeta^2-B_0^2)^2$ or $1/(4\zeta^2)$.
At a regular endpoint the trace vanishes by Step~3, with Step~4 supplying the magnetic trace when
$\Lambda_e\to0$ in row~$1$. At a simple resonance, the analytic branch of $(Pf')'=Pf$ is nonzero at the pole
while reduction of order produces a logarithmic singularity in the second branch, excluded by
$\int r_{\mathrm w}|f'|^2<\infty$, so $H_*=c_*\sqrt{r_{\mathrm w}}+O(r_{\mathrm w}^{3/2})$ with differentiated
expansion. On horizontal tails, the multiplier $B_0(B_0^2-\zeta^2)^{1/2}/\zeta$ taking $v$ to $H_*$ and its
derivative are bounded at infinity when $B_0<\infty$, whereas for $B\to\infty$ testing with
$\pm\chi^2\bar f_*$ (for $\pm\sR\zeta>0$) gives $\int_{\mathrm{far}}|\zeta|(|f_*|^2+|f_*'|^2)<\infty$; hence
$H_*,H_*'\in L^2$ on the tails in both cases.

For this limiting ODE alone, deform the contour to depth $\lim\sigma+\rho$ in the $\zeta$-plane (keeping the
endpoints fixed and staying below the real poles in the interior).
On each infinite tail, propagating $(H_*,H_*')$ along vertical segments of bounded length preserves square
integrability, since the coefficients there are uniformly bounded.
With $w_*=\dd\zeta/\dd x$, the equation reads $-(w_*^{-1}H_{*,x})_x+w_*(1-\mathcal V)H_*=0$.
On horizontal segments, $|\mathcal V|\le 1/4$ since
$|\zeta^2-B_0^2|^2=(|\zeta|^2-B_0^2)^2+4B_0^2(\sI\zeta)^2$. On sloping segments, $w_*=1\pm\ii$, and expanding
\[
 \frac{B_0^2}{(\zeta^2-B_0^2)^2}
 =\frac{1}{4}\sum_\pm(\zeta\pm B_0)^{-2}+\frac{1}{4B_0}\left(\frac{1}{\zeta+B_0}-\frac{1}{\zeta-B_0}\right)
\]
(using vertical distance $\ge r_{\mathrm w}$ to the nearer pole, horizontal distance $\ge B_0$ to the farther,
and the elementary maxima $1/2$, $(5+3\sqrt3)/8<1.3$ at $t=2-\sqrt3$, and $A_0=(1+\sqrt{2})/2$ of
$(t^2-1+2t)/(1+t^2)^2$, $(1-t^2+2t)/(1+t^2)^2$, and $(1+t)/(1+t^2)$ on $t\ge 0$) yields
\[
 \sR(w_*\mathcal V)\le \frac{1}{8r_{\mathrm w}^2}+\frac{A_0}{4r_{\mathrm w}}+\frac{1.3+A_0}{4}.
\]
Setting $r_*=A_0/2$ and $g_*=(1-r_* r_{\mathrm w})^2/(2r_{\mathrm w})$, completing the derivative square with
coefficient $1/2$ leaves a nonnegative boundary term at $r_{\mathrm w}=1$ and
\[
 \frac{-g_*'-g_*^2}{2}=\frac{1}{8r_{\mathrm w}^2}+\frac{A_0}{4r_{\mathrm w}}-r_*^2+\frac{r_*^3 r_{\mathrm w}}{2}-\frac{r_*^4 r_{\mathrm w}^2}{8}.
\]
To apply the square completion at a resonance, write $r=r_{\mathrm w}$ and let $\chi$ rise from $0$ to $1$
logarithmically on $[\eta^2,\eta]$. Test the equation with $\chi^2\bar H_*$ and compare the derivative term
with the square for $\chi H_*$. The expansion above gives $|H_*|^2=O(r)$ and
$\sI(\bar H_*\partial_r H_*)=O(r)$. Thus the two errors are bounded by constants times
\[
 \int_{\eta^2}^{\eta}|\chi'|^2r\,\dd r=O(|\log\eta|^{-1}),\qquad
 \int_{\eta^2}^{\eta}|\chi\chi'|r\,\dd r=o(1).
\]
Tail cutoffs pass by square integrability. Since $1-r_*^2-(1.3+A_0)/4>0.008$, the resulting real-part
inequality forces $H_*\equiv0$. Every outer limit therefore vanishes.

At endpoints with bounded $d_e$, projecting \eqref{sb:algebra} onto the near branch and noting
$L_{\mathrm D}^{-1}p_v\to 0$ locally (by integration by parts and exponential kernel decay) yields $c_e\to 0$
via the Gram bound. Putting $D_x=\min_\pm|x\pm B|$ and inverting \eqref{sb:algebra} outside the windows via
$d_e\le 1+D_x+|x-e|$ gives
\[
 \|X\|_{D_x\ge T}\lesssim T^{-1}+\sum_{e\in\partial I}\frac{|c_e|}{1+d_e}\qquad (T\ge 1).
\]
Sending $T\to\infty$ after the sequence limit establishes $\|X\|\to 0$.

\smallskip
\noindent\emph{Step 6: Derivative energy and resonant wall shear.}
Take the real part of \eqref{sb:dy} tested against $(p_v,q_h)$.
The coupling cancels, diffusion controls $\sum_j\kappa_j\|Y_{j,x}\|^2$ up to
$O(\sum_j\kappa_j\|Y_{j,x}\|\|Y_j\|)=o(1)$ and the two wall fluxes already proved to be $o(1)$,
$L_{\mathrm N}^{-1}v$ and $\partial J_F$ integrate by parts against $\bar v_x$ at cost
$O(\|v\|^2+\|F\|\|v\|)=o(1)$, and $\partial J_c$ was controlled in Step~1.
For $\Phi_{\mathrm{har}}$, integrating by parts before applying \eqref{sb:far} when $d_e\to\infty$ gives
\[
 \int_I c_e\partial\phi_e\bar p_v\,\dd x
 =c_e\overline{V_{e,v}}\left(\int_I|\partial\phi_e|^2\,\dd x-\Bigl[\frac{(\partial\phi_e)\bar\phi_e}{\bar w}\Bigr]_{\partial I}\right)+O\left(\frac{|c_e|}{d_e}\right).
\]
When $\Lambda_e\to\infty$, quadratic contact makes $w(e)=1$ real so the bracket is real (with
$\partial\phi_e(e)=\pm\coth(2a)$), while
$\sR(c_e\overline{V_{e,v}})=\frac{1}{2}\sigma|c_e|^2\sum_\pm|\gamma_e\pm\ii B|^{-2}=o(1)$.
When $\Lambda_e$ is bounded, $|c_e V_{e,v}|\lesssim\Lambda_e|c_e|^2/B^2=o(1)$.
When $d_e$ is bounded, integration by parts uses $c_e\to 0$.

It remains to show that the shear production $\int\ii(v\bar p_v-h\bar q_h)\,\dd x$ vanishes near resonant
($d_e\to 0$) and zero-frequency ($\Lambda_e\to 0$) walls. At a resonant wall, choose $s\in\{\pm 1\}$ with
$d_e=|\gamma_e-\ii sB|$ and set $r_v=v-sh$. Inserting $\chi^2$ and integrating the second term of
$r_v\bar p_v+sh\overline{\partial r_v}$ by parts, then substituting
$\ii B r_v=(\gamma-\ii sB+\kappa_h)h-\kappa_h\partial q_h-g$ and grouping distance factors with derivatives,
bounds the contribution by
\[
 C\left[\|X\|^2+\left(1+\frac{d_e P}{B}\right)\|X\|+\frac{\sqrt{\kappa_h}}{B}(1+P)+\frac{1}{B}\int_I\chi^2|g||Y|\,\dd x\right]=o(1),
\]
using $P\lesssim\sqrt{N}$, $\int_{\mathrm{end}}|Y|\lesssim\sqrt{\log(2N)}$ (splitting at $N^{-1}$),
$|g(e)|=o(N^{-1})$, and $|g(r_{\mathrm w})-g(e)|\lesssim\sqrt{r_{\mathrm w}}\,\|\partial g\|$.

At a zero-frequency wall ($\Lambda_e\to 0$), let $f_w$ denote $h$ in row~$1$ and $v$ in row~$2$; the shear of
the other component vanishes by the local derivative bound. Dividing the more diffusive derivative equation in
\eqref{sb:dy} by $B$ and testing with $\chi^2 f_w$, only the diffusion term can survive besides the target
shear. If $\delta/l_c\to\infty$, integrating by parts costs $C\sqrt{l_c}(1+\delta^{-1/2})=o(1)$.
Otherwise insert a cutoff vanishing on $[0,Tl_c]$ and equal to $1$ past $2Tl_c$, whose cost is at most
\begin{align*}
 C\sqrt{l_c}&\left[1+(Tl_c)^{-1/2}+(Tl_c)^{-1}\|f_w\|_{L^2(Tl_c,2Tl_c)}\right]\\
 &\qquad \le \frac{C}{\sqrt{T}}+o(1)+\frac{C}{T}\|f_w(l_c\,\cdot)\|_{L^2(T,2T)}.
\end{align*}
Thus it suffices to prove $f_w(l_c\,\cdot)\to 0$ on compact intervals of $(0,\infty)$ and control the shear on
$[0,2Tl_c]$.

\smallskip
\noindent\emph{Step 7: Two-scale exclusion at a zero-frequency wall.}
In row~$1$ ($f_w=h$), when $\beta_0>0$ the convergence in Step~4 holds in $C^1[0,2T]$ and finishes at once.
When $\beta_0=0$ (so $\delta=o(l_c)$), the portion $[\eta l_c,2Tl_c]$ vanishes by pairing $\int u|q_h|^2$ with
$\int_\eta^{2T}|H_1|^2\,\dd t/t\to 0$. On the thinner scale $H_\delta(t)=h(\delta t)$, using $B|p_v(e)|=o(1)$
and $B|v(u)-Wup_v(e)|\lesssim Bu^{3/2}\|p_{v,u}\|\lesssim u^{3/2}/\sqrt{l_c}$, the bounds
$\|H_\delta''\|^2+\int t|H_\delta'|^2\lesssim 1$, $H_\delta(0)=0$, and local derivative control on $[1,2]$
give local $H^2$ control up to $0$, and
\[
 -W^{-2}H_\delta''+\left(\frac{\gamma_e}{\delta}+\delta^2+\ii Wt\right)H_\delta
 =\frac{\ii Bv(\delta t)+g(\delta t)}{\delta}=o(1)
\]
uniformly on compacts by \eqref{sb:gtrace}. If $\Lambda_e/\delta\to\infty$, dividing by this ratio forces
$H_\delta\to 0$; otherwise any limit $H_*$ tested with a squared cutoff times $\bar H_*$ (using
$\sR W^{-2}>0$, $\sR(\ii Wt)>0$, and cutoff cost $O((1+\log T)/T)$) vanishes.
Hence $H_\delta\to 0$ in $C^1_{\mathrm{loc}}[0,\infty)$, eliminating $[0,R_*\delta]$ for fixed $R_*>2$.
Between scales ($R_*\delta\le u\le\eta l_c$), split $h=P+E$ with
\[
 P=\frac{\ii B p_v(e)Wu}{\gamma_e+m+\ii Wu},\qquad
 E=\frac{\ii B(v-Wup_v(e))+g+m\partial q_h}{\gamma_e+m+\ii Wu}.
\]
Because $|\gamma_e+m+\ii Wu|\asymp|\gamma_e+m|+u$, integration by parts gives
$\int_0^{1/4}|g(u)-g(e)|^2(u+\delta)^{-3}\,\dd u\lesssim\int_0^{1/4}|g_u|^2(u+\delta)^{-1}\,\dd u=o(1)$, and
therefore
\[
 \int_{R_*\delta}^{\eta l_c}|E|^2\frac{\dd u}{u}\lesssim \eta+\frac{m}{(R_*\delta)^3}+o(1)=\eta+R_*^{-3}+o(1),
\]
controlling $\int E\bar q_h$ via $\int u|q_h|^2$. Since
$\|P\|_\infty+\|P'\|_{L^1}+\|\sqrt{u}\,P'\|\lesssim B|p_v(e)|=o(1)$, integrating $\int P\bar q_h$ by parts
(substituting $h=P+E$ in the bulk) leaves endpoint terms that vanish by the two compactness limits at
$R_*\delta$ and $\eta l_c$; letting $R_*\to\infty$ and $\eta\to 0$ after the sequence limit finishes row~$1$.

In row~$2$ ($f_w=v$), keep $t=u/l_c$ and define $V(t)=v(l_c t)$ and $Q(t)=Bq_h(l_c t)-\ii R(l_c t)$.
The exact equations are
\begin{align}
 \left(\frac{\gamma_e}{l_c}+\ii Wt+\frac{m}{l_c}\right)\mathcal D V-\beta\mathcal D^3 V&=\ii(V+Q),\label{sb:mid}\\
 \mathcal D Q&=-\ii V+\frac{(\gamma+n)h-g}{B}-\ii l_c\partial R.\notag
\end{align}
On expanding wall intervals, $\int t|V_t|^2+\beta\|\mathcal D^2 V\|^2\lesssim 1$ and
$\|\mathcal D Q\|\lesssim B\sqrt{l_c}\|q_{h,x}\|+\sqrt{l_c}\|R\|_{H^1(\mathrm{loc})}\lesssim 1$, while on
$[0,T]$ the error terms in the second equation vanish in $L^2$ (since $|h(l_c t)|\lesssim\sqrt{l_c t}$ and
$\|l_c\partial R(l_c\,\cdot)\|_{L^2(0,T)}\lesssim\sqrt{n}$). Thus $\limsup\|V\|_{L^2(0,T)}\lesssim 1$
uniformly in $T$, yielding a limit $V_\infty\in L^2(\RR_+)$ with convergence in $L^2(0,T)$ and uniformly on
compact subsets of $(0,\infty)$. Testing \eqref{sb:mid} with a unit-integral window on $[1,2]$ and integrating
$\mathcal D^3 V$ once gives $|Q(0)|\lesssim 1+\Lambda_e/l_c$ via $|Q(t)-Q(0)|\lesssim\sqrt{t}$.
If $\Lambda_e/l_c\to\infty$, dividing by this ratio makes $\mathcal D V_\infty$ constant, forcing
$V_\infty=0$. Otherwise take $\gamma_e/l_c\to c$ and $Q\to Q_*$ uniformly on compacts with
$\mathcal D Q_*=-\ii V_\infty$; differentiating in $x=Wt$ gives
\[
 (c+\ii x)V_\infty''-\beta_0 V_\infty''''-V_\infty=0.
\]
If $\beta_0>0$, local $H^2$ control up to $0$ preserves both traces ($l_c\lesssim\delta\le\lambda_e$ gives
$\mathcal D V(0)=l_c p_v(e)=o(1)$), and Lemma~\ref{sb:critical} forces $V_\infty=0$.

If $\beta_0=0$, set $L_0=1$ when $\Lambda_e/l_c$ is bounded with $c\ne 0$, and $L_0=\Lambda_e/l_c$ when
unbounded. Putting $Z=\mathcal D[v(Lt)]$, $a_j=(\gamma_e/L+\ii Wt+m/L)/L_0$, and $b_j=m/(L^3 L_0)$ (at scale
$L=l_c$, and also at $L=s_0$ below), the limiting phase of $a_j(0)$ differs from that of $W^{-2}$ by less than
$\pi$; rotating \eqref{sb:mid} by a fixed phase so both real parts are positive on $[0,2t_0]$ and testing with
$\psi^2\bar Z$ (with $\psi$ cutting off on $[t_0,2t_0]$) yields
\begin{equation}\label{sb:phase}
 \|Z\|_{0,t_0}^2+b_j\|\psi Z_t\|^2\lesssim\bigl\|(V+Q)/L_0\bigr\|_{0,2t_0}^2+b_j\|Z\|_{t_0,2t_0}^2+o(1)\lesssim 1,
\end{equation}
because the wall term satisfies $b_j|W|^{-2}|Z_t(0)Z(0)|=|\Phi_{\mathrm{har}}(e)p_v(e)|/(|W|L_0)$, which is
$o(1)$ by Step~2. This gives unweighted derivative control up to $0$ and preserves $V_\infty(0)=0$.

In the doubly degenerate case $\beta_0=c=0$, rescale by $s_0=\max(\Lambda_e,\delta)=o(l_c)$, setting
$U(\xi)=v(s_0\xi)$ and $\mathcal D_\xi=W^{-1}\partial_\xi$, and pass to limits $\gamma_e/s_0\to C_0$ and
$m/s_0^3\to b_1$ with $\max(|C_0|,b_1)=1$. Since $Q(s_0\xi/l_c)\to Q_*(0)$ on compacts and
$\int\xi|U_\xi|^2+(m/s_0^3)\|\mathcal D_\xi^2 U\|^2\lesssim 1$, testing on $[1,2]$ bounds the mean of $U$ and
yields a limit $U_*$ solving
\[
 (C_0+\ii W\xi)\mathcal D_\xi U_*-b_1\mathcal D_\xi^3 U_*=\ii\bigl(U_*+Q_*(0)\bigr).
\]
If $b_1=0$, applying \eqref{sb:phase} at scale $L=s_0$ ($L_0=1$) gives $U_*(0)=0$, while differentiating gives
$U_*''=0$, forcing $U_*=0$ by $\int\xi|U_*'|^2<\infty$. If $b_1>0$, both zero traces persist ($s_0=O(\delta)$
and $\delta\le\lambda_e$), so $Y=U_*''$ satisfies Lemma~\ref{sb:airy} with $\int_0^\infty Y=0$ (from
$U_*'(0)=0$ and $\int\xi|U_*'|^2<\infty$), forcing $U_*=0$ and hence $Q_*(0)=0$.
Returning to the intermediate scale, $t(V_\infty)_t-V_\infty=Q_*(t)=O(\sqrt{t})$ integrates backward to
$V_\infty=O(\sqrt{t})$. Thus in every finite-$c$ case with $\beta_0=0$,
\[
 -W^{-2}(V_\infty)_{tt}+\frac{V_\infty}{c+\ii Wt}=0,\qquad V_\infty(0)=0,
\]
with finite first-derivative trace even at $c=0$ (since $(V_\infty)_{tt}=O(t^{-1/2})$).
Testing against a squared cutoff times $\bar V_\infty$ (using $\sR W^{-2}>0$ and $\sR(1/(c+\ii Wt))\ge 0$)
forces $V_\infty=0$.

Finally, to exclude shear concentration between $s_0$ and $l_c$ in the doubly degenerate case, pick
$u_*\in[\eta l_c,2\eta l_c]$ with $|m\partial p_v(u_*)|\lesssim\sqrt{m/(\eta l_c)}$, and set $F_*=v+Q(0)$ and
$g_*=\gamma+m$. Rewriting \eqref{sb:mid} in unscaled coordinates as
$g_*\partial F_*-\ii F_*=m\partial^2 p_v+\ii(Q(u/l_c)-Q(0))$ gives the exact integrating-factor identity
\[
 \partial\left(\frac{F_*}{g_*}\right)=\frac{m\partial^2 p_v+\ii(Q(u/l_c)-Q(0))}{g_*^2}.
\]
On $R_* s_0\le u\le u_*$ ($R_*>2$), where $|g_*|\asymp u$, integrating backward from $u_*$, integrating
$m\partial^2 p_v$ by parts once, and using $|Q(u/l_c)-Q(0)|\lesssim\sqrt{u/l_c}$ yields
\begin{align*}
 |F_*(u)|&\lesssim \frac{u}{u_*}\left(|F_*(u_*)|+\frac{|m\partial p_v(u_*)|}{u_*}\right)\\
 &\quad +\sqrt{\frac{u}{l_c}}+\frac{|m\partial p_v(u)|}{u}+\sqrt{m}\,u^{-3/2},\\
 \int_{R_* s_0}^{u_*}|F_*|^2\frac{\dd u}{u}&\lesssim |F_*(u_*)|^2+\frac{m}{u_*^3}+\eta+R_*^{-3}.
\end{align*}
Pairing $F_*$ with $\bar p_v$ via $\int u|p_v|^2$ while integrating the constant term explicitly as
$Q(0)[\overline{v(u_*)}-\overline{v(R_* s_0)}]/\bar W$ avoids any logarithmic loss.
Combining this with compactness below $R_* s_0$ and $\int_\eta^{2T}|V|^2\,\dd t/t\to 0$ above $u_*$, then
sending $T,R_*\to\infty$ and $\eta\to 0$ after the sequence limit, eliminates all shear terms.

Hence the real derivative energy forces $\int\theta|Y|^2+\sum_j\kappa_j\|Y_{j,x}\|^2\to 0$.
At a quadratic-contact endpoint, the local unweighted bound $P\lesssim 1$ loses at most $Cr$ in the
$\rho$-integral over $r_{\mathrm w}<r$, while $\rho\lesssim_r\theta$ elsewhere.
Letting $r\downarrow 0$ contradicts $\mathcal E=1$ and proves \eqref{sb:pathest}.
Since \eqref{sb:pathest} makes the linear map from six initial values to the six homogeneous boundary traces
invertible on the selected contour, variation of constants also gives existence for all admissible data.
\end{proof}

\subsection{Fourier evolution and the particular solution on the line}

For the sharp imaginary-axis asymptotics in Sections~\ref{sec:vel_asymp}--\ref{sec:mag_asymp}, we stay in the
regime $0<m\le n\ll1$, set $\sigma=0$ and fix $c_0>0$. On the whole real line, taking the Fourier transform of
the scaled system and setting
\[
 \begin{gathered}
  U(\xi)=\sqrt{l}\,\widehat X(\xi),\qquad l=1+\xi^2,\qquad q_\xi=\frac{\xi}{l},\\
  D_{\mathrm F}=\operatorname{diag}(1,-1),\qquad \mathcal K=\operatorname{diag}(\kappa_v,\kappa_h),
 \end{gathered}
\]
converts energy data $(f_{\mathrm{in}},g_{\mathrm{in}})$ (with strong sources $Lf_{\mathrm{in}}$ and
$g_{\mathrm{in}}$) into the first-order frequency ODE
\[
 -U'+\mathsf A_{\mathrm F}U=S,\qquad \mathsf A_{\mathrm F}=l\mathcal K-\ii B J_0-q_\xi D_{\mathrm F},\qquad S=\sqrt{l}\,\widehat{(f_{\mathrm{in}},g_{\mathrm{in}})},
\]
obtained by commuting $\partial_\xi$ past $\sqrt{l}$ and $1/\sqrt{l}$.
Zero extension of $H_0^1(I)$ data satisfies $\|S\|=J$.

Let $\mathcal U(\xi,\eta)$ denote the evolution operator for $U'=\mathsf A_{\mathrm F}U$ with $\xi\le\eta$,
and write $\sigma_y=\bigl(\begin{smallmatrix} 0 & -\ii \\ \ii & 0 \end{smallmatrix}\bigr)$.
The key algebraic mechanism behind both Fourier metrics in this subsection and the next is the exact
diagonalization
\[
 \sigma_y(-\ii B J_0)=B\operatorname{diag}(-1,1)=-B D_{\mathrm F}.
\]
On $|\xi|\le\Gamma$, choosing the Hermitian metric $\mathsf M_0(\xi)=I-(q_\xi/B)\sigma_y$ (which lies between
$I/2$ and $3I/2$ since $|q_\xi|\le 1/2\le B/2$ and has $\int|\mathsf M_0'(\xi)|\,\dd\xi\lesssim 1$) cancels
the shear term identically:
\[
 \mathsf M_0(-\ii B J_0-q_\xi D_{\mathrm F})=-\ii B J_0 + q_\xi D_{\mathrm F}-q_\xi D_{\mathrm F}+\frac{q_\xi^2}{B}\sigma_y D_{\mathrm F}.
\]
Extracting the common diffusion $mlI$ and absorbing the off-diagonal excess diffusion
$-(q_\xi/B)\sigma_y(n-m)l\operatorname{diag}(\mathbf 1_{\kappa_v=n},\mathbf 1_{\kappa_h=n})$ into half of the
diagonal excess diffusion incurs a loss of at most $Cnl(q_\xi/B)^2\le C/\Gamma$ per unit frequency, which
integrates to $O(1)$ across $|\xi|\le\Gamma$. On $|\xi|>\Gamma$, we switch to the Euclidean metric: since
$nl\ge 4|q_\xi|$, the Hermitian part of $\mathsf A_{\mathrm F}$ is bounded below by $ml/2+q_\xi$ when
$\kappa_h=m$ and by $ml/2-q_\xi$ when $\kappa_v=m$. Setting $w_\Gamma(\xi)=\max(\sqrt{l},\sqrt{1+\Gamma^2})$,
Gr\"onwall's inequality therefore gives
\[
 \|\mathcal U(\xi,\eta)\|\lesssim e^{-cm\int_\xi^\eta(1+s^2)\,\dd s}
 \begin{cases}
  w_\Gamma(\xi)/w_\Gamma(\eta), & \kappa_h=m,\\
  w_\Gamma(\eta)/w_\Gamma(\xi), & \kappa_v=m,
 \end{cases}
\]
with both cases valid when $m=n$. Notice that for $t=\eta-\xi\ge 0$, the exponent satisfies
$\int_\xi^\eta(1+s^2)\,\dd s=t+t^3/12+t(\xi+t/2)^2\gtrsim t+t^3+t\xi^2$.

When $\Gamma\ge c_0 D$ and $\|S\|\le D^{-1/2}$, define the whole-line particular solution
$U^p(\xi)=\int_\xi^\infty\mathcal U(\xi,\eta)S(\eta)\,\dd\eta$ and $\widehat X^p=U^p/\sqrt{l}$.
Both weight ratios are bounded by $1+t/\Gamma$, which is absorbed by $e^{-cm t^3}$ since $m\Gamma^3\ge c_0^3$.
Applying Young's inequality with the $L^2_t$ kernel bound, and then taking the real part of
$-U^p{}'+\mathsf A_{\mathrm F}U^p=S$ (splitting the shear weight $|\xi|/l$ at $D$, first for compactly
supported $S$ and then by approximation), yields
\begin{equation}\label{np:line}
 \|U^p\|_\infty+D^{-1/2}\|U^p\|\lesssim 1,\qquad \sum_{j\in\{v,h\}}\kappa_j\|\sqrt{l}\,U_j^p\|^2\lesssim\mathcal L=\log(2D).
\end{equation}
Splitting the inverse Fourier integral at $D$ gives $\|X^p\|_\infty\lesssim\mathcal L$, and splitting at
$\kappa_j^{-1/3}$ with Cauchy--Schwarz on the exterior gives
$\|(X_j^p)'\|_\infty\lesssim\kappa_j^{-1/3}\sqrt{\mathcal L}$.

For the second construction, used in Section~\ref{sec:vel_asymp} when $\Gamma\le D$, assume $S$ is
band-limited and $\kappa_h=m$. We define $U^p$ by the same integral for $\xi\ge 0$, extend it homogeneously to
$[-1,0]$, and multiply on $[-1,0]$ by a smooth cutoff equal to $1$ near $0$ and $0$ near $-1$.
Then the residual $S_r=S-(-\partial_\xi+\mathsf A_{\mathrm F})U^p$ has compact support in $(-\infty,0]$;
setting $(\widehat f_r,\widehat g_r)=S_r/\sqrt{l}$, the remainder $X^0=X-X^p$ satisfies the differential
equations in \eqref{sb:pathsys} with entire forcing $(f,g)=(Lf_r,g_r)$ (zero in the first construction).
Its traces are $X^0(e)=-X^p(e)$. We lift these values before invoking Lemma~\ref{sb:path}.
Solving the magnetic equation for $(h^0)''$ and then the velocity equation for $(v^0)^{(4)}$ shows that $X^0$
solves a linear ODE with entire coefficients and entire forcing, so $X^0$ extends to an entire function.
Moreover, for any function supported on nonpositive frequencies $\xi\le 0$, its values along the
lower-half-plane contour $z_{\mathrm c}=x-\ii\eps\theta(x)$ are Poisson extensions of its real-axis values, so
the $L^2$ maximal inequality (via dyadic annuli and the Hardy--Littlewood maximal theorem) bounds its contour
$L^2$ and first-derivative norms by the corresponding real-axis norms.

\subsection[Fourier bands and wall polynomials]{Intermediate Fourier bands, wall-polynomial recovery, and high-frequency absorption}

To bridge the gap between the low-frequency wall scale $N$ and the magnetic scale $\Gamma$, we use the same
$\sigma_y$-diagonalization with a positive weight to transfer strong diffusion into an effective damping
$\lambda_\Xi$ on the weaker component. On either dyadic band $\Xi\le|\xi|\le 2\Xi$ with
$C_1 N\le\Xi\le c_1\Gamma$, define
\[
 \lambda_\Xi=m\Xi^2+\min\bigl(n\Xi^2,\Gamma/\Xi^2\bigr),\qquad
 \mathsf P_\Xi=I+\eps\min\bigl(nl/B,B/(nl)\bigr)\sigma_y
\]
when $\kappa_v=n$ (for $\kappa_h=n$, reverse the sign of $\eps$ in $\mathsf P_\Xi$ and interchange $v,h$
below). For fixed small $\eps>0$, $\mathsf P_\Xi$ is uniformly positive definite.
Multiplying $-\ii B J_0$ by $\eps\min(nl/B,B/(nl))\sigma_y$ adds the diagonal Hermitian term
$\eps B\min(nl/B,B/(nl))\operatorname{diag}(-1,1)$ to $\mathsf P_\Xi\mathsf A_{\mathrm F}$ when $\kappa_v=n$
(and its negative when $\kappa_h=n$), while absorbing the off-diagonal excess diffusion into a fraction of
$nl|U_v|^2$ costs at most $C\eps^2\min(nl,\Gamma/l)|U_h|^2$. The $O(\Xi^{-1})$ errors from $\mathsf P_\Xi'$
and the shear term are absorbed by taking $C_1$ large and $c_1$ small (also on a slightly enlarged band).
Hence, almost everywhere on the band,
\begin{equation}\label{nv:metric}
 (U^*\mathsf P_\Xi U)'\ge c\bigl(n\Xi^2|U_v|^2+\lambda_\Xi|U_h|^2\bigr)-C|S||U|.
\end{equation}
Denote by $A_\Xi^2$ the integral of $n\Xi^2|U_v|^2+\lambda_\Xi|U_h|^2$ over the band.
If $\|U\|_\infty\lesssim 1$ and $\|S\|\lesssim D^{-1/2}$, absorbing half of the positive term, integrating
backward over a buffer of length comparable to $\Xi$ to control the right endpoint, and then integrating
across the band yields
\begin{equation}\label{nv:bandmetric}
 A_\Xi\lesssim (\lambda_\Xi D)^{-1/2}+\exp(-c\lambda_\Xi\Xi).
\end{equation}
If instead $\|U\|_\infty+\|S\|_{L^1}\lesssim E_b$, integrating the resulting differential inequality for
$(U^*\mathsf P_\Xi U)^{1/2}$ yields $\int_{\mathrm{band}}|U|\,\dd\xi\lesssim E_b/\lambda_\Xi$.

We next recover the boundary jump polynomials of an entire remainder $X^0$ on $I$ and transfer bounds from
positive to negative frequencies. Put $\chi_I=\mathbf 1_I$, $U^0=\sqrt{l}\,\widehat{\chi_I X^0}$,
$c_F=(2\pi)^{-1/2}$, $\eps_e=1$ at the left wall and $-1$ at the right wall, and $p_e[u]=u'(e)+\ii\xi u(e)$ on
the real axis. Since $(\chi_I u)''=\chi_I u''+\sum_e\eps_e[u'(e)\delta_e+u(e)\delta_e']$ and
$\gamma\delta_e'=\gamma_e\delta_e'-\ii\delta_e$, taking the Fourier transform of \eqref{sb:pathsys} yields
\begin{align}
 (-\partial_\xi+\mathsf A_{\mathrm F})U^0&=\mathcal F_b+\sum_{e\in\partial I}\frac{e^{-\ii e\xi}}{\sqrt{l}}P_e,\label{sb:freq}\\
 \mathcal F_b&=l^{-1/2}\binom{\widehat{\chi_I f}}{\widehat{\chi_I g}-\ii\xi\widehat{\chi_I g'}},\notag\\
 \frac{P_e}{c_F\eps_e}&=\binom{-(\gamma_e+\kappa_v l)p_e[v^0]+\ii v^0(e)-\kappa_v p_e[Lv^0]+\ii Bp_e[h^0]}{-\kappa_h l p_e[h^0]-\ii\xi g(e)},\notag
\end{align}
where all boundary traces apply to the entire remainder $X^0$ and require no derivative traces on the original
data.

If $\mathcal E(X^0)\le E_b$ on the contour, we deform the Fourier integral for $\xi\ge 0$ downward onto the
contour. On each sloping end piece, the weighted derivative controls the $L^1$ norm of $Y^0$ on
$r_{\mathrm w}\ge D^{-1}$ at cost $C\sqrt{\mathcal L}\,E_b$, while translating $r_{\mathrm w}<D^{-1}$ by
$D^{-1}$ (using $\|Y^0_x\|\le m^{-1/2}E_b$) controls the remaining strip at cost $CE_b$ in $L^1$.
Together these estimates and the fixed interior trace bound give $|X^0(e)|\lesssim\sqrt{\mathcal L}\,E_b$.
On the horizontal segment, extracting $e^{-\eps\xi}$ and applying Plancherel after one integration by parts
yields
\[
 \|U^0\|_{L^2(\Xi,2\Xi)}\lesssim\sqrt{\Xi\mathcal L}\,E_b\qquad (\Xi\ge 1),
\]
together with the same bound for $\Xi=1$ on $[0,1]$.

To transfer these positive-frequency estimates to negative frequencies, fix a large dyadic scale $\Xi_0$ and
let $\Xi=\Xi_0 2^j$ ($j\ge 0$). Define
\[
 A_e=(\sigma+\Xi^{-1}+\ii e)I+l\mathcal K-\ii B J_0,\qquad Z_e=A_e^{-1}\frac{P_e}{\sqrt{l}}.
\]
Writing $u,v>0$ for the real diagonal entries of $A_e$, we have $\det A_e=uv+B^2-e^2+\ii e(u+v)$.
If $e^2\le uv/2$, then $\sR\det A_e\ge uv/2+B^2$ and $|\sI\det A_e|=|e|(u+v)$, so
$uv+|e|(u+v)\lesssim|\det A_e|$; if $e^2>uv/2$, then $|e|(u+v)\ge 2|e|\sqrt{uv}>\sqrt{2}\,uv$, so
$|\sI\det A_e|$ controls both terms directly. For $1\le|t|\le 2$ with $t=\xi/\Xi$, the first two
$t$-derivatives of $\det A_e$ are bounded by $C|\det A_e|$, and since $\sR A_e\ge\Xi^{-1}I$, the adjugate
formula bounds $A_e^{-1}$ and its first two $t$-derivatives by $C\Xi$.
After dividing numerator and denominator of $Z_e(\Xi t)$ by $\Xi|\det A_e(\Xi)|$, the denominator stays
bounded above and below with bounded derivatives, while the numerator is a polynomial of degree at most five
whose coefficient norm $J_e$ satisfies $|\partial_t^k Z_e(\Xi t)|\lesssim J_e$ ($k\le 2$).
Choosing a fixed smooth nonnegative window $\psi$ supported in $(1,2)$ and positive on a subinterval,
equivalence of polynomial norms gives $\int\psi|Z_e(\Xi t)|^2\,\dd t\gtrsim J_e^2$ (and at $\Xi_0$ the upper
bounds extend to $|t|\le 2$ with $\Xi_0$-dependent constants).

Multiply \eqref{sb:freq} by $e^{\ii e\xi}A_e^{-1}$ and test against $\psi Z_e$.
Integrating $-\partial_\xi$ by parts costs $\Xi^{-1}$ against the $O(\Xi)$ inverse bound, so apart from the
opposite wall $e'$ the pairing is bounded by $CJ_e M_\Xi$, where
\[
 M_\Xi=\Xi^{-1/2}\|U^0\|_{L^2(\Xi,2\Xi)}+\sqrt{\Xi}\,\|\mathcal F_b\|_{L^2(\Xi,2\Xi)}.
\]
At the opposite wall $e'$, using $A_e^{-1}A_{e'}=I+\ii(e'-e)A_e^{-1}$ and integrating the oscillatory factor
$e^{\ii(e-e')\xi}$ twice by parts bounds its contribution by
\[
 C\frac{1+|e'-e|\Xi}{(|e'-e|\Xi)^2}J_e J_{e'}.
\]
Because $|e'-e|=2a\ge 2$, summing over both endpoints and taking $\Xi_0$ large absorbs this cross-term, giving
$|Z_e|+\Xi|Z_e'|\lesssim M_\Xi$ on both positive and negative bands $\Xi\le|\xi|\le 2\Xi$.

On each negative band $[-2\Xi,-\Xi]$, subtract the lift $\sum_e e^{-\ii e\xi}Z_e$ from $U^0$.
The source retains the original band forcing. The additional term from the lift is, up to sign, the phased sum
of $-Z_e'-(\Xi^{-1}I+q_\xi D_{\mathrm F})Z_e$, whose $L^1$ norm is $O(M_\Xi)$, while the interface jumps
between adjacent bands cost the sum of the two adjacent $M_\Xi$ bounds (using the $\Xi_0$-lift on
$[-\Xi_0,\Xi_0]$, with $M_{\Xi_0}$ augmented by the corresponding norms on $[0,\Xi_0]$).
Starting from a point in $[0,1]$ where $|U^0|\le\|U^0\|_{L^2(0,1)}$ and propagating each band error directly
to the target band by the evolution bound for $\mathcal U$, the amplification from band $J_1$ to band $\Xi$ is
$O(W(\Xi)/W(J_1))$, where $W(\Xi)=1+\Xi/\Gamma$ for $\kappa_h=m$ and $W(\Xi)=1$ for $\kappa_v=m$ (either works
at $m=n$). Consequently,
\begin{equation}\label{sb:transfer}
 \sup_{\Xi\le r\le 2\Xi}|U^0(-r)|
 \lesssim W(\Xi)\sum_{J_1\le\Xi}\frac{M_{J_1}+\|\mathcal F_b\|_{L^1(-2J_1,-J_1)}}{W(J_1)},
\end{equation}
where $[-{\Xi_0},0]$ is included in the first integral and the estimate holds on $[-\Xi_0,0]$ as well with
$\Xi=\Xi_0$. In particular, when $\Gamma\ge c_0 D$ and $\mathcal F_b=0$, combining \eqref{sb:transfer} with
the positive-frequency bound yields $\|U^0\|_{L^2(\mathcal B_\Xi)}\le C(K_0)\sqrt{\Xi}\,\mathcal L^{3/2}E_b$
on all bands up to $K_0 D$.

Finally, we record the high-frequency absorption lemma that closes the energy estimate once all dyadic bands
up to $K_0 D$ are controlled.

\begin{lemma}\label{lem:tail}
For the full normal solution $X$ of \eqref{eq:posnormal}, put $A=\|X\|_{H\oplus H}$, $C_X=\|X\|$,
$J=\|F\|_{H\oplus H}$, and $\mathfrak D=\sum_j\kappa_j\|LX_j\|^2$.
Let $\mathcal B_\Xi=\{\Xi\le|\xi|<2\Xi\}$ for dyadic $\Xi\ge 2$ and $\mathcal B_1=\{|\xi|<2\}$.
All sums below are over dyadic $1\le\Xi\le K_0D$. If $U=\sqrt{l}\,\widehat{\chi_I X}$ satisfies
$\|U\|_{L^2(\mathcal B_\Xi)}\le\sqrt{\Xi}\,B_\Xi$ for all dyadic $1\le\Xi\le K_0 D$ with $K_0$ sufficiently
large (fixed independently of the parameters), then
\begin{equation}\label{nv:tail}
 \frac{A^2}{D}+\mathfrak D\lesssim JA+\sum_\Xi B_\Xi^2,\qquad
 C_X\lesssim\left(\sum_\Xi \frac{B_\Xi^2}{\Xi}\right)^{1/2}+\frac{A}{D}.
\end{equation}
\end{lemma}
\begin{proof}
Set $K=K_0 D$ and $Z^2=\sum_j\|LX_j\|^2$. Taking the real part of \eqref{eq:posnormal} and applying Plancherel
to the zero extension $\chi_I X$ yields
\[
 mZ^2\le\mathfrak D\le JA+\int_{\RR}\frac{|\xi|}{l}|U|^2\,\dd\xi\le JA+C\sum_\Xi B_\Xi^2+\frac{A^2}{K}.
\]
Because $X_j$ vanishes on $\partial I$, the distributional second derivative of $\chi_I X_j$ differs from
$\chi_I X_j''$ by two point masses $\pm X_j'(e)\delta_e$, whose squared amplitudes sum to at most $CAZ$ by
trace interpolation. Integrating $l^{-1}|l\widehat{\chi_I X_j}|^2$ over $|\xi|>K$ therefore gives
\[
 \int_{|\xi|>K}|U|^2\,\dd\xi\le C K^{-2}Z^2+C K^{-1}AZ.
\]
By Young's inequality, $A^2\le CK\sum_\Xi B_\Xi^2+CK^{-2}Z^2$.
Substituting this into the $\mathfrak D$-bound yields a tail coefficient $CK^{-3}Z^2=CK_0^{-3}mZ^2$ with $C$
independent of $K_0$; fixing $K_0$ sufficiently large absorbs $CK_0^{-3}mZ^2$ into $mZ^2/2$ and gives the
first estimate of \eqref{nv:tail}. Dividing each band by $l\asymp\Xi^2$ (and $|\xi|>K$ by $K^2$) gives the
second estimate.
\end{proof}
\subsection[Elimination and convergence at a pole]{Mixed-diffusivity elimination and interior/wall pole convergence}

We now turn to the mixed-diffusivity regime in which the larger scaled diffusivity $n$ stays bounded below
while $m$ and $M$ are small. We prove the following quantitative estimate together with its dual-source
corollary (Corollary~\ref{mx:dualwall}), which will also supply the wall control needed for tangential forcing
in Section~\ref{sec:mag_asymp}.

\begin{proposition}[One scaled diffusivity bounded below]\label{hyp:mixed}
Fix $n_0,C_0>0$. There exist constants $c,C,m_*,M_*>0$, depending only on $n_0$ and $C_0$, such that whenever
$n\ge n_0$, $\Gamma m\le C_0$, $m\le m_*$, and $M\le M_*$, the normal system \eqref{eq:posnormal} satisfies,
for either ordering of $\nu$ and $\mu$,
\[
 \|X\|_{H\oplus H}\le C m^{-1/2}J\qquad (\sigma\ge -c m^{1/3}).
\]
\end{proposition}

\noindent\emph{Proof of Proposition~\ref{hyp:mixed}.}
We first derive a common system and its scalar limits. The next subsection handles bounded $\Gamma$.
The two subsequent subsections treat $\Gamma\to\infty$, first at the walls and then in the moving resonant
intervals.
Throughout the mixed-diffusivity analysis of this and the next three subsections, fix $n_0,C_0>0$, let
$n\ge n_0$ and $\Gamma m\le C_0$, retain the scaling \eqref{eq:scale} with $k,\ell>0$, and write
\[
 \begin{gathered}
  x=ay,\qquad I=(-a,a),\qquad H=H_0^1(I),\qquad L=1-\partial_x^2,\\
  s=x+\omega,\qquad g=\sigma+\ii s,\qquad \delta=m^{1/3},
 \end{gathered}
\]
where $\sigma+\ii\omega=V_*\lambda$. Write $\|\cdot\|,\|\cdot\|_1$ for the $L^2,H^1$ norms on $I$ and
$H^{-1}=H^*$. In every contradiction argument below, failure of a uniform estimate across all small strips and
thresholds supplies a sequence with $m,M\to 0$ and $\sigma\ge -\eps_j\delta$ ($\eps_j\downarrow 0$), along
which $a\to\infty$ since $n\le M a^3$.

For $\nu=M$ we keep \eqref{eq:posnormal}, whereas for $\mu=M$ we take its adjoint in $H\oplus H$, conjugate, and
then order the components by decreasing diffusivity. In velocity--magnetic order before reordering, the signs on
the left-hand side transform as follows (while the diffusion forms remain unchanged):
\[
 \begin{array}{c|cc}
 & \text{normal transport pair}&\text{coupling}\\ \hline
 \text{original} &(\sigma+\ii T_v,\sigma+\ii T_h)&-\ii B\\
 \text{Hilbert adjoint}&(\sigma-\ii T_h,\sigma-\ii T_v)&+\ii B\\
 \text{conjugated adjoint}&(\sigma+\ii T_h,\sigma+\ii T_v)&-\ii B
 \end{array}
\]
We write $(U,Z)$ for the components of diffusivities $(n,m)$ and $(q,w)$ for their physical types, so that
$(q,w)=(v,h)$ in the original system and $(h,v)$ in the reordered conjugated adjoint. The norm of the full
inverse transfers directly by adjunction, while componentwise estimates retain the indicated input and output
ordering.
For $u\in D(A_j)$, $(Lu-A_j u,L\phi)=0$ for all form tests $\phi$; thus $Lu-A_v u\in\ker L$ while $Lu-A_h u=0$
(as $L$ maps the magnetic form domain onto $L^2$). Setting
\[
 \begin{gathered}
  \mathcal L_m=g+mL,\qquad \mathcal R_{\mathrm D}=(g+mL_{\mathrm D})^{-1},\\
  T=L+\frac{g}{n}+\frac{2\ii}{n}L_{\mathrm D}^{-1}\partial_x,\qquad
  b_U=LU-A_q U,\qquad b_Z=m(LZ-A_w Z),
 \end{gathered}
\]
both components vanish on $\partial I$ and satisfy the eliminated system
\begin{equation}\label{mx:elim}
 \begin{aligned}
  Z&=\mathcal R_{\mathrm D}(F_Z+\ii BU+b_Z),\\
  TU+\Gamma\mathcal R_{\mathrm D}U&=\frac{F_U}{n}+\frac{\ii B}{n}\mathcal R_{\mathrm D}(F_Z+b_Z)+b_U.
 \end{aligned}
\end{equation}
When $\nu=M$, $U'=0$ on $\partial I$, $b_Z=0$, and the $U$-equation integrates by parts against tests with
unrestricted boundary traces. When $\mu=M$, $Z'=0$ on $\partial I$, $b_U=0$, and tests in the $U$-equation
vanish on $\partial I$. Whichever harmonic correction is nonzero takes the form
$\sum_{e\in\partial I} c_e\phi_e(r)$ with $\phi_e(r)=\sinh(2a-r)/\sinh(2a)$ in the inward distance
$r=\operatorname{dist}(x,e)$. For any local argument at the right endpoint, reflecting and conjugating
restores $g=g_e+\ii r$.

Lemma~\ref{new:scalar} applies to $\mathcal R_{\mathrm D}$ in translated coordinates (with $q=s$).
In the last line of \eqref{mx:sc}, the product vanishes on $\partial I$: $b_Z$ appears only against zero-trace
tests, whereas when tests have free traces the scalar inputs $U,F_Z$ vanish on $\partial I$.
For negative shifts $-\eps_j\delta\le\sigma<0$, applying the second line of \eqref{mx:sc} and its adjoint to
the resolvent identity bounds the change in $(\mathcal R_{\mathrm D}f,\varphi)$ from $\sigma=0$ by
$C\eps_j\delta(\delta^{-1/2})^2\|f\|_1\|\varphi\|_1=C\eps_j\|f\|_1\|\varphi\|_1$; in particular
$\sR(\mathcal R_{\mathrm D}f,f)\ge -C\eps_j\|f\|_1^2$.

We record the interior and endpoint convergence properties of $\mathcal R_{\mathrm D}$ as $m\downarrow 0$.
For $\sigma\to 0$ and an interior pole $p=-\omega\to p_*$, the limiting multiplier in $H^1\to(H^1)^*$ is
\begin{equation}\label{mx:pole}
 -\ii\,\operatorname{pv}\,(x-p_*)^{-1}+\pi\delta_{p_*},
\end{equation}
while for $\sigma\to\sigma_*>0$ it is the ordinary reciprocal $(\sigma_*+\ii(x-p_*))^{-1}$.
Indeed, localizing by a fixed interior cutoff $\eta$ produces a commutator $m[L,\eta]\mathcal R_{\mathrm D}f$
of $L^2$ norm $O(\delta^{3/2})$ for bounded $H^1$ data. On the whole line with $\sigma\ge 0$, the Fourier
kernel of $\mathcal R_{\mathrm D}$ is
\[
 \mathbf 1_{r\ge\xi}\exp\left(-(\sigma-\ii p)(r-\xi)-m\int_\xi^r(1+u^2)\,\dd u\right).
\]
Using the elementary identity
$\int_\xi^r u^2\,\dd u=\frac{1}{12}(r-\xi)[(r-\xi)^2+3(r+\xi)^2]\ge(r-\xi)^3/12$, its $L^2$-operator norm is
$O(\delta^{-1})$. Its difference from the limiting kernel is bounded by $C\min(1,\eta_0(1+|r|+|\xi|))$ with
$\eta_0=\delta+|p-p_*|+|\sigma-\sigma_*|$; dividing by $\sqrt{1+r^2}\sqrt{1+\xi^2}$ yields a squared
Hilbert--Schmidt norm $O(\eta_0)$, proving local $H^1\to(H^1)^*$ norm convergence.
The sign in \eqref{mx:pole} matches $\lim_{\eps\downarrow 0}(\eps+\ii s)^{-1}$.
Away from the pole, testing after division by $\bar g$ and excising strips of width $\delta^2$ at any walls
costs $O(\delta^{1/2})$ in the strips and $O(m\delta^{-3/2}\delta^{-1})=O(\delta^{1/2})$ from diffusion.

At a wall in inward coordinates $s=x-p$ with $p,\sigma\to 0$ ($\sigma\ge 0$), put $h_0=4(|p|+\sigma+\delta)$.
For $f\in H$ and $\varphi\in H^1$,
\begin{equation}\label{mx:collision}
 \bigl|(\mathcal R_{\mathrm D}f-f/(\ii x),\varphi)\bigr|\lesssim\sqrt{h_0}\,\|f\|_1\|\varphi\|_1.
\end{equation}
To see this, omit both wall cutoffs in the approximation $w$ of Lemma~\ref{new:scalar}.
For $\|f\|_1=1$, $|f(x)|\le\sqrt{x}$ gives $\|f-gw\|\lesssim\sqrt{\delta(|p|+\delta)}$ and
$\delta^{3/2}\|w\|_1\lesssim\sqrt{|p|+\delta}$ (integrating $x/|x-p|^4$ on $|x-p|\ge\delta$), and
\eqref{mx:sc} pairs the residual. On $|x-p|\le h_0$ extend $f\bar\varphi$ by zero across the wall and subtract
its value at $p$.
For a unit test, the constant part costs $O(\sqrt{|p|})$ by symmetric integration.
The H\"older remainder costs $O(\int_0^{h_0}r^{-1/2}\,\dd r)=O(\sqrt{h_0})$ even when $p=0$.
Also, $\int_0^{h_0}|f|/x\,\dd x=O(\sqrt{h_0})$; the strip between $h_0$ and $p+h_0$ has the same bound for
either integrand. On $x>h_0$, $|1/g-1/(\ii x)|\lesssim h_0/x^2$. Thus a wall collision carries no point mass.
All of these limits remain valid for weakly convergent $H^1$ inputs with uniformly bounded global norms
against fixed admissible tests.

\subsection[Half-line exclusion for bounded coupling]{Bounded coupling ratio and the mixed half-line exclusion}

Suppose $\Gamma\le G_0<\infty$. When $n\to\infty$, the only possible obstruction is a clamped velocity limit,
which we rule out via a boundary moment on a quarter-circle; when $n$ remains bounded, we exclude a whole-line
limit by Fourier evolution and reduce the half-line problem to a real spectral parameter, where at negative
frequency a first-order transformation and bilinear transposition allow us to invoke the comparisons of
Section~\ref{sec:halfline}.

We first establish the estimate
\begin{equation}\label{mx:original}
 \|U\|_1\lesssim E_F,\qquad E_F=\frac{\|F_U\|_1}{n}+\frac{B}{n}\|F_Z\|_1.
\end{equation}
Suppose \eqref{mx:original} fails, so along a sequence we have $\|U\|_1=1$ and $E_F=o(1)$.
Since $V_*^2-1=\Gamma M V_*$, we have $V_*\to 1$. Write $\Lambda_e=|g_e|$ and
$\rho_e=\sqrt{m/(\Lambda_e+\delta)}$. When $\mu=M$, bilinearly testing the $Z$-equation by the scalar wall
test $\psi_{\mathrm w}$ of Lemma~\ref{mx:walltest} gives $\int\psi_{\mathrm w}(F_Z+\ii BU+b_Z)=0$.
With $K=\max_e|b_Z(e)|$, $|b_Z(r)-b_Z(e)|\lesssim rK$ and \eqref{mx:moment} yield
\[
 |b_Z(e)|\lesssim\sqrt{\rho_e}\,\|F_Z+\ii BU\|_1+\rho_e K;
\]
absorbing at the larger endpoint forces $(B/n)\|b_Z\|_1=o(1)$.

When $\nu=M$, set $K=\max_e|b_U(e)|$. If $\Lambda_e/n$ is bounded, testing the $U$-equation in \eqref{mx:elim}
against a smooth unit average of small width $r_0$ near $e$ (using $U'(e)=0$ to integrate by parts) and
applying \eqref{mx:sc} gives $|b_U(e)|\le C_{r_0}+Cr_0 K$. If $\Lambda_e/n\to\infty$, choose
$\alpha^2=1+g_e/n$ with $l=1/|\alpha|$ and $\sR\alpha\gtrsim 1/l$, and test bilinearly with
$\psi=\eta e^{-\alpha r}/\int\eta e^{-\alpha r}$. The frozen operator $L+g_e/n$ cancels up to an exponentially
small cutoff error, while the variable part and nonlocal term cost $O((l^{3/2}+\sqrt{l})/n)$ (using
$\|L_{\mathrm D}^{-1}U'\|_1\le\|U\|$). Moreover, for any $f\in H^1$,
\[
 \left|\int\psi\mathcal R_{\mathrm D}f\right|
 \lesssim \|f\|_1\left[\sqrt{\delta}+\Lambda_e^{-1}\bigl(l^{-1/2}+\delta^{3/2}l^{-3/2}+\sqrt{\delta}\,l^{-2}\bigr)\right],
\]
obtained by excising $r\le\delta^2 l^2$ at cost $O(\sqrt{\delta})$ and testing
$\mathcal L_m\mathcal R_{\mathrm D}f=f$ with $\chi(r/(\delta^2 l^2))\psi/g$ (whose $L^2$ and $H^1$ norms are
bounded by $C\Lambda_e^{-1}l^{-1/2}$ and $C\Lambda_e^{-1}(l^{-3/2}+\delta^{-1}l^{-2})$).
Since $\Lambda_e^{-1}\lesssim l^2/n_0$, the bracket is $o(1)$, giving $|b_U(e)|\le o(1)+ClK$.
Choosing the larger endpoint first yields $K=O(1)$ and $b_U(e)=o(1)$ whenever $\Lambda_e/n\to\infty$.

Pairing the $U$-equation in \eqref{mx:elim} with $U$ and taking real parts (bounding only the shear term in
absolute value) gives
\begin{equation}\label{mx:mass}
 1+\frac{\max(\sigma,0)}{n}\|U\|^2\le \frac{2}{n}\|U\|^2+C\|b_U\|\|U\|+o(1).
\end{equation}
We treat divergent and finite limits of $n$ separately.

\subsubsection*{The case $n\to\infty$: Coulomb-type wall exclusion}
By \eqref{mx:mass}, only $\nu=M$ can occur, and $b_U$ must remain nonzero.
At an endpoint realizing $\max_e|b_U(e)|$, pass to a subsequence with $b_U(e)\to C\ne 0$, $g_e/n\to p$
($\sR p\ge 0$), and $\Gamma\to\gamma\ge 0$. A local weak $H^1$ limit $u$ satisfies the limiting weak equation
even for tests with nonzero wall values, so $u(0)=u'(0)=0$. If $|g_e|\to\infty$, the scalar pairing vanishes
locally by the preceding cutoff estimate at fixed width, yielding $Lu+pu=Ce^{-x}$; bilinear testing against
$e^{-\sqrt{1+p}\,x}$ gives $C/(1+\sqrt{1+p})=0$, a contradiction.

Otherwise $g_e\to\ii s_0$ with $\sI s_0\le 0$. By \eqref{mx:pole} and \eqref{mx:collision}, $u$ solves
\begin{equation}\label{mx:coulomb}
 -u''+\left(1-\frac{\ii\gamma}{x+s_0}\right)u=Ce^{-x},
\end{equation}
with lower boundary value at any real interior pole (and when $s_0=0$, Hardy's inequality gives $u/x\in L^2$,
so local $H^2$ regularity recovers $u'(0)=0$ as well). At an interior real pole the lower boundary value of
$-\ii/(x+s)$ has point mass
$\pi\delta_{-s}$, so the coefficient in \eqref{mx:coulomb} contributes $\pi\gamma\delta_{-s}$.
The form is norm continuous up to the boundary by Lemma~\ref{lem:sokhotski} away from the endpoint.
At $s=0$ one factor must have zero trace, and then the point mass vanishes.

For every $s$ with $\sI s\le 0$, let $U_s\in H^1(0,\infty)$ be the unique solution (by coercivity on $H_0^1$
after subtracting a lift) of
\[
 \left(L-\frac{\ii\gamma}{x+s}\right)U_s=0,\qquad U_s(0)=1,\qquad J(s)=\int_0^\infty e^{-x}U_s(x)\,\dd x.
\]
Bilinearly pairing this equation with \eqref{mx:coulomb} yields $CJ(s_0)=0$: the singular forms are symmetric,
the clamped traces $u(0)=u'(0)=0$ cancel all boundary terms, and $u/x\in L^2$ covers $s_0=0$.
We show that $J(s_0)\ne 0$.

Put $p(s)=U_s'(0)$ for $s\ne 0$. Testing $(L-\ii\gamma/(x+s))U_s=0$ bilinearly against $(x+s)e^{-x}$ and
integrating by parts twice (noting $L((x+s)e^{-x})=2e^{-x}$, $(x+s)e^{-x}|_0=s$, and
$\partial_x((x+s)e^{-x})|_0=1-s$) yields
\begin{equation}\label{mx:coulombid}
 (2-\ii\gamma)J(s)=1-s(1+p(s)),\qquad (2-\ii\gamma)J(0)=1.
\end{equation}
Hence any zero $s$ of $J$ must satisfy $s\ne 0$ and $1+p(s)=1/s$.
On the other hand, testing the equation for $U_s$ against $\bar U_s$ and taking real parts gives
$-\sR p(s)\ge 1+\|U_s'+U_s\|^2$ (after rewriting $\|U_s'\|^2+\|U_s\|^2=\|U_s'+U_s\|^2+|U_s(0)|^2$); since
$1=\bigl|\int_0^\infty e^{-x}(U_s'+U_s)\,\dd x\bigr|\le 2^{-1/2}\|U_s'+U_s\|$ by Cauchy--Schwarz, we obtain
$\|U_s'+U_s\|^2\ge 2$ and thus
\[
 1-\sR\left(\frac{1}{s}\right)=-\sR p(s)\ge 1+\|U_s'+U_s\|^2\ge 3.
\]
Consequently $\sR s<0$ and $\rho=|s|\le 1/2$. By the form estimate and local wall regularity, $p$ and $J$ are
holomorphic in $\{\sI s<0\}$ and continuous up to $\RR\setminus\{0\}$.
Uniqueness of the Dirichlet problem gives $U_s(r+x)=U_s(r)U_{s+r}(x)$ for $r>0$; splitting $J(s)$ at $r$ and
differentiating at $r=0$ yields $J'=(1-p)J-1$.

Now trace the quarter-circle arc $z(\theta)=-\rho e^{\ii\theta}$ from the zero $s$ ($\theta_0\in[0,\pi/2)$) to
$-\ii\rho$ ($\theta=\pi/2$). Let $H_{\mathrm{arc}}$ solve $H_{\mathrm{arc}}'=p H_{\mathrm{arc}}$ with
$H_{\mathrm{arc}}(s)=1$, and set $Y=H_{\mathrm{arc}} J/z$. Using
$(H_{\mathrm{arc}} J)'=H_{\mathrm{arc}} J-H_{\mathrm{arc}}$ and \eqref{mx:coulombid} to eliminate $p$, direct
differentiation in $\theta$ ($\partial_\theta=\ii z\partial_z$) yields
\[
 Y_{\theta\theta}+\bigl[1+z^2+(1-\ii\gamma)z\bigr]Y=0.
\]
Because $\rho\le 1/2$ and $\theta\in[0,\pi/2]$, the real part of the bracket satisfies
\begin{align*}
 1+\rho^2\cos(2\theta)&-\rho\cos\theta-\gamma\rho\sin\theta\\
 &=1-\rho\cos\theta(1-\rho\cos\theta)-\rho^2\sin^2\theta-\gamma\rho\sin\theta<1.
\end{align*}
Since the angular interval has length at most $\pi/2$ and $Y(\theta_0)=0$ with
$Y_\theta(\theta_0)=-\ii H_{\mathrm{arc}}(s)\ne 0$, integrating by parts against $\bar Y$ and applying the
one-ended Poincar\'e inequality ($\|Y_\theta\|^2\ge\|Y\|^2$ on an interval of length $\le\pi/2$) forces
$\sR(Y_\theta\bar Y)>0$ at the terminal point $z=-\ii\rho$. At $z=-\ii\rho$, put $a_0=1+p(-\ii\rho)$ and
$U=U_{-\ii\rho}$. Testing with $e^{-x}$ and taking real parts against $\bar U$ give
\[
 a_0=\ii\gamma\int_0^\infty\frac{e^{-x}U}{x-\ii\rho}\,\dd x,\qquad
 -\sR a_0=\|U'+U\|^2+\gamma\rho\int_0^\infty\frac{|U|^2}{x^2+\rho^2}\,\dd x.
\]
By Cauchy--Schwarz on $e^{-x}$ ($\int_0^\infty e^{-2x}\,\dd x=1/2$),
$\rho^2|a_0|^2\le -\frac{1}{2}\gamma\rho\sR a_0$. Substituting $J=(1+\ii\rho a_0)/(2-\ii\gamma)$ from
\eqref{mx:coulombid} yields the exact identity
\[
 (4+\gamma^2)\bigl(\sR J-|J|^2\bigr)=1-\gamma\rho\sR a_0-\rho^2|a_0|^2\ge 1.
\]
Yet at $z=-\ii\rho$, $Y_\theta=\ii z(H_{\mathrm{arc}} J/z)'=\ii H_{\mathrm{arc}}(J-1-J/z)$ implies
$\sR(Y_\theta\bar Y)=|H_{\mathrm{arc}}|^2(|J|^2-\sR J)/\rho<0$, contradicting $\sR(Y_\theta\bar Y)>0$.
Thus $J(s_0)\ne 0$, excluding $n\to\infty$.

\subsubsection*{Finite limits of $n$ and reduction to the mixed half-line test}
Pass now to finite positive limits $n\ge n_0$ and $B\ge 1$. By \eqref{mx:mass}, $\|U\|\gtrsim 1$ and
$\sigma=O(1)$. Testing the imaginary part of \eqref{mx:elim} with $sU/\sqrt{1+s^2}$ gives
$\int|s||U|^2\lesssim 1$ by \eqref{mx:sc}, so zero extension and local compactness in $s$ yield strong $L^2$
convergence to a nonzero limit $U$. If both walls recede to infinity, the harmonic term disappears; putting
$V=\widehat U$ and $l_\xi=1+\xi^2$ on $\RR$, we have $V\in L^1$ and
\[
 Y(\xi)=\int_\xi^\infty e^{-\sigma(r-\xi)}V(r)\,\dd r,\qquad V'=\left(\sigma+n l_\xi-\frac{l_\xi'}{l_\xi}\right)V+B^2 Y.
\]
Using the integrating factor along a sequence where $V$ is bounded at $+\infty$ gives
\[
 |V(\xi)|\le B^2\int_\xi^\infty\frac{l_r}{l_\xi}e^{-n\int_\xi^r l_t\,\dd t}\,\dd r\int_\xi^\infty|V(p)|\,\dd p
 =\frac{B^2}{n l_\xi}\int_\xi^\infty|V(p)|\,\dd p;
\]
integrating over $[R,\infty)$ with $R>B^2/n$ forces $V\equiv 0$ on $[R,\infty)$, and ODE uniqueness with
$Y'=\sigma Y-V$ gives $V\equiv 0$, a contradiction.

Thus one wall remains at finite distance, yielding in inward coordinates the half-line problem
\begin{equation}\label{mx:half}
 nLU+\ii(x+s_0)U+2\ii L_{\mathrm D}^{-1}U'-\frac{\ii B^2 U}{x+s_0}=Ce^{-x},\qquad \sI s_0\le 0,
\end{equation}
with $U\in\mathcal V_0=H_0^1(\RR_+)\cap L^2(x\,\dd x)$ and the singular multiplier interpreted by
\eqref{mx:pole} (with $U'(0)=0$ and $C\in\mathbb C$ unknown if $\nu=M$, and $C=0$ if $\mu=M$).
We exclude \eqref{mx:half} for every $B\ge 1$ and $n>0$ in both orientations.

\smallskip
\noindent\emph{Step 1: Analytic dilation and reduction to real $s_0$.}
For $-\pi/3<\arg z<0$ and $L_z=1-z^{-2}\partial_x^2$, dilate \eqref{mx:half} to
\begin{equation}\label{mx:dil}
 nL_z U+\ii(zx+s_0)U+\frac{2\ii}{z}L_{z,\mathrm D}^{-1}U'-\frac{\ii B^2 U}{zx+s_0}=Ce^{-zx}.
\end{equation}
Let $\mathcal V=H^1(\RR_+)\cap L^2(x\,\dd x)$. The two realizations of \eqref{mx:dil} are
\[
 \begin{array}{ll}
 \mathcal V_0\longrightarrow\mathcal V_0^*, &\mu=M,\\
 \mathcal V_0\times\mathbb C\longrightarrow\mathcal V^*, &\nu=M .
 \end{array}
\]
In the second realization, the extra column is $-Ce^{-zx}$ and the free test trace enforces the derivative
condition on $U$. On $\mathcal V_0$, the arguments of $nz^{-2}$ and $\ii z$ differ by less than $\pi$, so a
phase rotation and an added mass give coercivity; moreover, the embedding $\mathcal V\hookrightarrow L^2$ is
compact and $L_{z,\mathrm D}^{-1}\partial_x:L^2\to H_0^1$ is holomorphic.

We verify that the pole term defines a compact map from $\mathcal V_0$ to $\mathcal V^*$ (which in particular
covers the smaller test space), where the zero trace of $U$ is essential at $s_0=0$. Away from $0$ we use the
interior subtraction of Lemma~\ref{lem:sokhotski} together with the compactness of regular truncations. For a
pole $x_*+\ii y_*=-s_0/z$ with $|x_*+\ii y_*|<\eps/2$, the contribution of $0<x<\eps$ is
$O(\sqrt\eps)\|U\|_{H^1}\|\phi\|_{H^1}$, locally uniformly for $z$ near a positive real value: when $x_*\le0$
this follows from $|x-x_*-\ii y_*|\ge x$, while for $x_*>0$ we extend $U\bar\phi$ by zero to $[-\eps,0]$ and
subtract its value at $x_*$ on $[-\eps,\eps]$. The H\"older remainder satisfies the asserted bound, and the
constant term is $O(\sqrt{x_*})$ for unit norms with a Cauchy integral uniformly bounded after rescaling the
interval to $[-1,1]$. This yields compactness and form-norm continuity up to $z>0$ (including continuity in
$s_0$ up to $\sI s_0=0$ at $z=1$), with holomorphy inside the open sector.

The zero-trace realization thus has Fredholm index zero. In the second realization, the extra
column and the scalar row corresponding to the free test trace change the index by $+1$ and $-1$,
respectively, so the index is again zero.

If either realization had a nontrivial kernel at $z=1$, dilation would give a nontrivial kernel
for that realization at every real $z>0$. Near any such point, finite-dimensional Schur reduction
gives a local determinant that is continuous up to the real interval, holomorphic below it and, under
this assumption, zero on the interval. Its extension by zero above the interval is holomorphic by
Morera's theorem and hence vanishes also in a lower neighborhood by the identity theorem. The
analytic Fredholm alternative would then imply noninvertibility throughout $-\pi/3<\arg z<0$.

Fix $B\ge 1$ and $n\ge n_->0$, and evaluate at $z=(12-5\ii)/13$, where $|zx+s_0|\ge(x+|s_0|)/\sqrt{26}$ and
$\sR[-\ii/(zx+s_0)]\ge 0$. Normalizing $\|U\|_1=1$, in the clamped case testing bilinearly with
$e^{-\alpha x}$ ($\alpha=z\sqrt{1+\ii s_0/n}$, $R=|\alpha|\ge 1$, $\sR\alpha\ge 3R/8$) eliminates
$nL_z+\ii s_0$ and bounds
\[
 |C|\lesssim R\int_0^\infty e^{-3Rx/8}\sqrt{x}\left(x+1+\frac{B^2}{x+|s_0|}\right)\dd x\lesssim_{B,n_-} 1.
\]
Taking real parts of \eqref{mx:dil} yields
\[
 \frac{119}{169}n-\sI s_0\,\|U\|^2+\frac{5}{13}\int_0^\infty x|U|^2\,\dd x\lesssim_{B,n_-}\|U\|,
\]
which bounds $n$, $-\sI s_0$, and $\int x|U|^2$ above and $\|U\|$ below; taking imaginary parts with
$\|U/x\|\le 2\|U'\|$ bounds $|\sR s_0|$.
Suppose there is no real $s_0$ giving a kernel for any $n\ge n_-$.
The singular pairs $(n,s_0)$ form a compact set by these bounds and form-norm continuity at $z=1$.
If nonempty, choose a pair with maximal $n$. For this $n$ the pencil on $\sI s_0<0$ is holomorphic Fredholm
and invertible for large $|s_0|$, so this interior root is isolated.
A local Schur determinant and Rouch\'e's theorem, as in the proof of Proposition~\ref{prop:magnetic}, preserve
a root for slightly larger $n$, a contradiction. It remains to exclude real $s_0$.

\smallskip
\noindent\emph{Step 2: First-order reformulation and exclusion of $s_0\ge 0$.}
Take $z=1$ when $s_0\ge 0$, and a fixed unit ray $-\pi/4<\arg z<0$ when $s_0=-t<0$.
Put $v=U$, $\partial=z^{-1}\partial_x$, $g=zx+s_0$, $\mathcal J=zJ_z$, $\mathcal R=zR_z$, and
\[
 V=(1+\partial)v,\qquad h=\frac{v}{g},\qquad Y=(1+\partial)h,\qquad b_0=h(0).
\]
When $s_0=0$, Hardy's inequality gives $h\in L^2$, bootstrapping to $v\in H^2_{\mathrm{loc}}$,
$h(x)=\int_0^1 v'(\theta x)\,\dd\theta\in H^1_{\mathrm{loc}}$, and $v\in H^3_{\mathrm{loc}}$,
$h\in H^2_{\mathrm{loc}}$. In all cases $V,Y\in L^2$, $\mathcal J V=v$, and $\mathcal J Y=h-b_0 e^{-zx}$.
Applying $L_z$ to \eqref{mx:dil} via $L_z(gv)=gL_z v-2\partial v$ and $(1-\partial)(gV+\mathcal R V)=gL_z v$
(discarding the growing kernel $e^{zx}$ of $1-\partial$) yields
\begin{equation}\label{mx:firstorder}
 (g+\mathcal J)Y=V-b_0 e^{-zx},\qquad nL_z V+\ii(g+\mathcal R)V-\ii B^2 Y=0,
\end{equation}
with $V\ne 0$. At $x=0$, $V(0)=0$ when $\nu=M$, whereas evaluating \eqref{mx:dil} when $\mu=M$ yields
\begin{equation}\label{mx:Robin}
 n\bigl(\partial V(0)-V(0)\bigr)=-\ii B^2 b_0.
\end{equation}
Write $F_V=(nL_z+\ii zx)V\in L^2$. A squared cutoff times $V$ first gives $V'\in L^2$.
Let $g_N=x/(1+x/N)$. On a nonreal ray the real part with $g_NV$ controls
$\|\sqrt{g_N}V'\|^2+\|\sqrt{xg_N}V\|^2$, as in Subsection~\ref{pos:dilation}.
At $z=1$ first take the real part against $\ii g_NV$. Since $g_N(0)=0$, $0\le g_N'\le1$ and $g_N\le x$,
\[
 \|g_NV\|^2\le\int xg_N|V|^2\,\dd x
 \le\|F_V\|\|g_NV\|+n\|V'\|\|V\|.
\]
This gives $xV\in L^2$ uniformly in the cutoff limit. The real part against $g_NV$ now yields
$\sqrt x\,V'\in L^2$. In either case the equation implies $V\in H^2(\RR_+)$.

For $s_0\ge 0$ ($z=1$): if $\nu=M$, then $b_0=0$ (even at $s_0=0$), and pairing the second equation of
\eqref{mx:firstorder} with $Y$ (using $((g+\mathcal R)V,Y)=\|V\|^2$, $V=gY+h$, and $gY'=V'-2Y+h$ as in
Lemma~\ref{pos:sign}) gives
\[
 0=\sR(LV,Y)=\int_0^\infty g(|Y'|^2+|Y|^2)\,\dd x+\|Y\|^2+|Y(0)|^2,
\]
since $\sR(V'(0)\overline{Y(0)})-|Y(0)|^2=|Y(0)|^2$ ($Y(0)=0$ for $s_0>0$ and $V'(0)=2Y(0)$ for $s_0=0$).
Thus $V\equiv 0$. If $\mu=M$, testing against $P=(g+\mathcal R)V$ (using $P'=gV'+\mathcal R V$ and
$\sR((V'+V)\overline{\mathcal R V})=(\sR(V\overline{\mathcal R V}))'+|V|^2$) gives
\begin{align*}
 \sR(LV,P)&=\int_0^\infty (g+1)|V|^2\,\dd x+\int_0^\infty g|V'|^2\,\dd x+s_0|V(0)|^2\\
 &\quad +\sR\bigl[(V'(0)-V(0))\overline{P(0)}\bigr],\\
 (Y,P)&=\|V\|^2-b_0\overline{(\mathcal R V)(0)}.
\end{align*}
By \eqref{mx:Robin}, the sum of the boundary pairings equals $\sR[-\ii B^2 s_0 b_0\overline{V(0)}]=0$ (as
$s_0 b_0=v(0)=0$), again forcing $V\equiv 0$.

\smallskip
\noindent\emph{Step 3: Negative $s_0=-t<0$ and bilinear transposition.}
Now $s_0=-t<0$ and $b_0=0$. On each nonreal ray $-\pi/4<\arg z<0$, $|g|\gtrsim_{z,t} 1+x$, and on
$\{Y:(1+x)Y\in L^2\}$ the operators $g+\mathcal J$ and $g+\mathcal R$ have explicit bounded inverses from
$L^2$:
\begin{equation}\label{mx:inverses}
 (g+\mathcal J)^{-1}V=\frac{V}{g}-\frac{\mathcal J V}{g^2},\qquad
 (g+\mathcal R)^{-1}V=\frac{V}{g}-\mathcal R\left(\frac{V}{g^2}\right).
\end{equation}
Indeed, $(1+\partial)(g\mathcal J Y)=gY+\mathcal J Y$ with $(g\mathcal J Y)(0)=0$, so
$\mathcal J V=g\mathcal J Y$ whenever $V=(g+\mathcal J)Y$, and conversely
$Y=(1+\partial)(\mathcal J V/g)=V/g-(\mathcal J V)/g^2$ is a right inverse; bilinear transposition in
$\int UV\,\dd x$ gives the second formula. Eliminating $Y$ from \eqref{mx:firstorder} leaves the index-zero
Fredholm operator
\[
 nL_z+\ii(g+\mathcal R)-\ii B^2(g+\mathcal J)^{-1}
\]
on $\mathcal V_0$ (Dirichlet form, when $\nu=M$) or on $\mathcal V$ (natural Robin form
$(V,\phi)+z^{-2}(V',\phi')+z^{-1}V(0)\overline{\phi(0)}$, when $\mu=M$).
By Riesz identification with complex conjugation $J_c$, its bilinear transpose $J_c A^* J_c$ has the same
kernel dimension, exchanges $\mathcal J$ and $\mathcal R$, preserves $z$ and the strong boundary condition,
and recovers the weak component via \eqref{mx:inverses} with no trace imposed.

In velocity--magnetic order, $(V,BY)$ solves \eqref{pos:dilated} with $(\alpha_v,\alpha_h)=(n,0)$ when
$\nu=M$, while $(BY,V)$ solves its transpose with $(\alpha_v,\alpha_h)=(0,n)$ when $\mu=M$.
For each fixed diffusivity ordering this gives nonzero kernels for the system and its bilinear transpose at
every required angle, with the same $t,n,B$. The transposition exchanges the two integral operators but leaves
the ordering of the diffusivities unchanged. Setting $\tau=n/B^2$, we obtain the frequency window
\begin{equation}\label{mx:negwindow}
 0<t<\min(0.238,17\tau).
\end{equation}
Indeed, the transport test for \eqref{pos:joint} at $m=0$ uses only $xU,xW\in L^2$ (in the notation of
Lemma~\ref{pos:window}). With $\beta_*=13/7$, when $\alpha_v=0$ the cross-term \eqref{pos:cross} (writing
$f=R_{\beta_*}U$) reduces, before the factor $-c_1/B$, to
\[
 n\left(\int_0^\infty\bar f W\,\dd x+\bar z^2\int_0^\infty\overline{f'}W'\,\dd x+\bar z\overline{f(0)}W(0)\right),
\]
bounded by $n E_W\|U\|/\sqrt{c_2}$ via $\|U\|^2=\|f'\|^2+\beta_*^2\|f\|^2+\beta_*|f(0)|^2$ and
$c_2<\beta_* c_1$; when $\alpha_h=0$, setting $v_1=J_{\beta_*}W$ ($v_1(0)=0$) and using $c_2<0.91\beta_*^2$
gives $n E_U\|W\|/\sqrt{c_2}$. In Step~4 of Lemma~\ref{pos:window}, both diffusion errors vanish in the weak
$L^2$ test, giving $t<17\tau$, while Lemma~\ref{lem:highfreq} excludes $t\ge 0.238$.

When $\mu=M$, apply the transpose test \eqref{pos:cancel} at $h=0.36$ with $\mu_R=4.5t$ and $\mu_I=0.55t$.
For the weak velocity $f$, writing $J_z f=e^{\ii s_1 x}w$ ($w(0)=0$), the undiffused transport form equals
\[
 \int_0^\infty(s_1 x^2+p_1 t x+0.55 t^2)\bigl(|w'|^2+c_1^2|w|^2\bigr)\,\dd x+q_1 t\,\sI\int_0^\infty w'\bar w\,\dd x,
\]
where $p_1=4.5 s_1-0.55 c_1$ and $q_1=4.5 c_1+0.55 s_1+1$. Use only the change of variable and the Poincar\'e
inequality in the proof of Lemma~\ref{pos:velocity}, with the displayed quadratic weight and no diffusion
term. By \eqref{pos:atanh}, this form is strictly positive for $f\ne 0$ because
$2q_1 B(1-4s_1\cdot 0.55/p_1^2)/p_1<6.14<2\pi$, while the strong magnetic form is nonnegative by the
calculation following \eqref{pos:linear} (which uses only $n>t/17$ and $t<0.238$).
Coupling cancellation yields a contradiction.

When $\nu=M$, Corollary~\ref{win:zero} sharpens \eqref{mx:negwindow} to $0<t<0.1$ and $0<T=t/\tau<1.4$.
Writing the strong velocity as $\ii B V_0/n$ and the weak magnetic field as $f$ in the transposed system gives
\[
 L_z V_0+\frac{\ii}{n}(g+\mathcal J)V_0=f,\qquad \ii(g+\mathcal R)f=-\frac{V_0}{\tau},\qquad V_0(0)=0.
\]
Setting $\mathcal T=1-\partial$, $x=\tau y$, $u(y)=(\mathcal T V_0)(\tau y)$, $\chi=B^{-2}$, and
$\eta=\tau^3/n=\chi\tau^2$, the exact kernel identities $\mathcal T\mathcal R=1$,
$\mathcal T\mathcal J=2\mathcal J-1$, $L_{z,\mathrm D}^{-1}\mathcal T V_0=\mathcal J V_0$, and
$[\mathcal T,g]=-1$ give $\tau^2(\mathcal T f)(\tau y)=\ii u/(zy-T)$ and reduce
$u\in\mathcal X=H^1\cap L^2(y\,\dd y)$ (nonzero since $e^{zx}\notin L^2$) directly to the dilated
interior-pole problem
\[
 (L^{(\tau)}+\ii\eta K_z+\mathcal V_z)u=0,\qquad \int_0^\infty e^{-\tau zy}u(y)\,\dd y=0,\qquad
 \mathcal V_z=-\frac{\ii}{zy-T},
\]
with $K_z u=(zy-T)u-2z^{-1}((L^{(\tau)}_{\mathrm D})^{-1}u)'$.
Consider the associated operator $\mathcal X\to\mathcal X_0^*\times\mathbb C$, where
$\mathcal X_0=\{u\in\mathcal X:u(0)=0\}$, and verify its index directly at $z=1$. On $\mathcal X_0$ the
principal diagonal form is
\[
 z^{-2}\|u'\|^2+\tau^2\|u\|^2+\ii\eta z\|\sqrt y\,u\|^2 .
\]
Because $\eta>0$, rotation by $e^{-\ii\pi/4}$ ensures coercivity at $z=1$ and in a neighborhood thereof; the
remaining $L^2$ terms are compact by the compact embedding of $\mathcal X$, and the interior pole is compact by
the form approximation in Lemma~\ref{lem:sokhotski}. Adjoining a lift of the free trace $u(0)$ and one scalar
moment row preserves Fredholm index zero. Since these operators converge in operator norm as $z\to1$ from below
to \eqref{mx:polepair} with \eqref{mx:polevalue}, openness of invertibility implies noninvertibility at $z=1$,
and index zero therefore produces a nonzero kernel, contradicting Proposition~\ref{cmp:poleex} (note that this
limit only requires the weak component as a pole form).

Thus \eqref{mx:half} has no nontrivial solution for any $B\ge 1$ in either orientation, establishing
\eqref{mx:original}. Returning to \eqref{mx:elim}, since $B/n\le\sqrt{G_0/n_0}$ and $\Gamma\le G_0$, combining
\eqref{mx:original}, the wall bound, and \eqref{mx:sc} gives
$(1+B)\|U\|_1+\sqrt{\delta}\,\|Z\|+\delta^{3/2}\|Z\|_1\lesssim J$.
Index zero and transposition invariance of the full inverse norm therefore prove Proposition~\ref{hyp:mixed}
for all bounded $\Gamma$.

\subsection[Wall corrections for unbounded coupling]{Unbounded coupling ratio: magnetic and velocity wall corrections}

It remains to exclude failing sequences with $\Gamma\to\infty$.
By index zero and transposition invariance of the inverse norm, we may normalize
\begin{equation}\label{mx:bad}
 \mathcal A^2=\|U\|_1^2+\|Z\|_1^2=1,\qquad J=o(\sqrt{m}).
\end{equation}
The real and imaginary parts in $H\oplus H$ force $\sigma\le 1$ and $|\omega|\le 4(1+a+B)$ (since shear
production is at most $\mathcal A^2/2$); in particular $B\le a^2$ and $n\le M a^3$, so $\Gamma$ and $|g|$ grow
at most polynomially in $a$ (with no restriction on $1/m$). For the rest of the unbounded-$\Gamma$ analysis,
put
\[
 d_c=\sqrt{\Gamma m},\qquad \ell_h=(m/\Gamma)^{1/4},\qquad Z=\ii BY,\qquad E=\frac{F_U}{n},\qquad
f=\frac{F_Z}{\ii B},
\]
so that $d_c=\Gamma\ell_h^2$, $m=d_c\ell_h^2$, and $\ell_h/\delta=(\Gamma\delta)^{-1/4}$.
System \eqref{mx:elim} becomes
\begin{equation}\label{mx:pair}
 TU+\Gamma Y=E+b_U,\qquad
 \mathcal L_m Y=U+f+b_Y,\qquad b_Y=\frac{b_Z}{\ii B}.
\end{equation}
For the normal input of Proposition~\ref{hyp:mixed} we have
\[
 \|E\|_1+\sqrt{\Gamma}\,\|f\|_1\le \frac{J}{n}+\frac{J}{\sqrt n}
 \lesssim_{n_0}\frac{J}{\sqrt n}.
\]
The separate source class for Corollary~\ref{mx:dualwall} below will use only the equations in
\eqref{mx:pair}.

The wall terms in \eqref{mx:pair} require different estimates in the two orderings.
For $\mu=M$, Lemma~\ref{mx:walltest} controls $b_Y$. For $\nu=M$, we first subtract the outer response to
$b_U$.
The resulting systems will have the common form \eqref{mx:common}.

\subsubsection*{The magnetic wall correction ($\mu=M$)}
When $\mu=M$, $b_U=0$, $b_Y=b=\sum_e b_e\phi_e$, and $U=Y=Y'=0$ on $\partial I$.
Dividing by $\mathcal N=(\|U\|_1^2+d_c^2\|Y\|_1^2)^{1/2}$ (noting $\mathcal A\le\sqrt{n/m}\,\mathcal N$)
produces
\begin{equation}\label{mx:magscale}
 \|U\|_1^2+d_c^2\|Y\|_1^2=1,\qquad \|E\|_1+\sqrt{\Gamma}\,\|f\|_1=o(1).
\end{equation}
For Corollary~\ref{mx:dualwall} we also treat a second class of sources.
We keep the unit normalization in \eqref{mx:magscale} and replace all source smallness conditions by
\begin{equation}\label{mx:dualsource}
 \sigma=0,\qquad f=0,\qquad E\in L^2,\qquad \|E\|_{H^{-1}}+\frac{mB}{n^2}\|E\|=o(1),
\end{equation}
with no bound on $\omega$ and no $H^1$ smallness assumption on $E$.

At each wall put $\Lambda_e=|g_e|$ and $\rho_e=\sqrt{m/(\Lambda_e+\delta)}$.
Testing $\mathcal L_m Y=U+f+b$ bilinearly with $\psi_{\mathrm w}$ from Lemma~\ref{mx:walltest} gives
$\int\psi_{\mathrm w}(U+f+b)=0$, whence $|b_e|\lesssim\sqrt{\rho_e}+\rho_e\max|b_e|$.
Absorbing at the larger endpoint and substituting back gives
\begin{equation}\label{mx:be}
 \max_e|b_e|\lesssim\sqrt{\delta},\qquad |b_e|\lesssim\sqrt{\rho_e},\qquad
 |b_e|\lesssim\rho_e R_{\mathrm w}^{-1/2}+\sqrt{\rho_e}\,\|f\|_1+\rho_e\sqrt{\delta},
\end{equation}
where the last inequality holds whenever $\|U'\|_{L^\infty(0,R_{\mathrm w})}\lesssim R_{\mathrm w}^{-1/2}$ in
inward wall coordinates (since then $|U(r)|\lesssim r/\sqrt{R_{\mathrm w}}$ for all $r>0$ via
$|U|\le\sqrt{r}$). We claim the three sharper bounds
\begin{equation}\label{mx:sharpwall}
 |b_e|=o(\sqrt{\ell_h}),\qquad \min\left(\frac{\Lambda_e}{n},\frac{\Gamma}{\Lambda_e}\right)|b_e|=o(1),\qquad \Gamma|(Y,b)|=o(1),
\end{equation}
interpreting the middle factor as $0$ if $\Lambda_e=0$.

For the first bound of \eqref{mx:sharpwall}, since $\rho_e/\ell_h=\sqrt{d_c/(\Lambda_e+\delta)}$, only
$\Lambda_e=O(d_c)$ with $\Gamma\delta\gtrsim 1$ requires proof.
Setting $r=\ell_h t$, $u_j=U/\sqrt{\ell_h}$, $y_j=d_c Y/\sqrt{\ell_h}$, $A_j=g_e/d_c$, and
$s_j=\ell_h/d_c=(\Gamma\delta)^{-3/4}$, the derivatives $u_j',y_j'$ are bounded in $L^2$ and
\[
 -y_j''+(A_j+\ii s_j t+\ell_h^2)y_j=u_j+\frac{f(\ell_h t)+b(\ell_h t)}{\sqrt{\ell_h}}.
\]
Here $f(\ell_h t)/\sqrt{\ell_h}\to 0$ in $H^1_{\mathrm{loc}}$, $b(\ell_h t)-b_e=O(\ell_h t\sqrt{\delta})$, and
testing against a unit average on $[1,2]$ bounds $b_e/\sqrt{\ell_h}$.
In the strong equation, $\ell_h^2(1+g/n)\to 0$ locally, $\|L_{\mathrm D}^{-1}U'\|_1\le\|U\|$, and
$\ell_h^{3/2}E(\ell_h t)\to 0$ in $H^{-1}_{\mathrm{loc}}$ in both source classes (as its unscaled test
$\sqrt{\ell_h}\,\varphi(r/\ell_h)$ has bounded $H_0^1$ norm), giving $-u_j''+y_j=o(1)$ in
$H^{-1}_{\mathrm{loc}}$. The weak equation gives local $H^2$ control up to $0$, preserving $y_j'(0)=0$.
Any subsequential limit $(u,y,A,s_1,b_0)$ satisfies $\sR A\ge 0$ and
\[
 \begin{gathered}
  u''=y,\qquad -y''+(A+\ii s_1 t)y=u+b_0,\\
  u(0)=y(0)=y'(0)=0,\qquad u',y'\in L^2(\RR_+).
 \end{gathered}
\]
If $s_1>0$, setting $\xi=t/s_1$, $c=A/s_1^2$, and $\beta=s_1^{-4}$ yields $\beta y''''-[(c+\ii\xi)y]''+y=0$.
Pairing with the two rapidly decaying solutions $P_1,P_2$ of the differential equation in \eqref{sb:A},
constructed before imposing the clamped traces in Lemma~\ref{sb:critical} (valid since
$|u|+|y|\lesssim\sqrt{t}$ implies polynomial growth of derivatives up to order three) leaves only
$\beta[y'''(0)P_j(0)-y''(0)P_j'(0)]=0$; the trace columns $(P_j(0),P_j'(0))^{\mathsf T}$ are linearly
independent by the clamped exclusion of Lemma~\ref{sb:critical}, forcing $y''(0)=y'''(0)=0$ and hence
$y=u=b_0=0$. If $s_1=0$, $\zeta^4-A\zeta^2+1=0$ has no imaginary roots, so $y'\in L^2$ selects the decaying
subspace, and testing against $\bar y$ forces $y=u=b_0=0$.

For the second bound of \eqref{mx:sharpwall}, only $\Lambda_e\to\infty$ with $\Lambda_e\le\Gamma$ is
nontrivial. Set $R_{\mathrm w}=(1+\Lambda_e/n+\Gamma/\Lambda_e)^{-1/2}$, so $R_{\mathrm w}^2\gtrsim 1/\Gamma$,
$m/d_c\lesssim R_{\mathrm w}^2$, and $\rho_e=o(R_{\mathrm w})$.
On $[0,2R_{\mathrm w}]$, $\|U\|+\|f\|\lesssim R_{\mathrm w}$ and
$\|b\|\lesssim\sqrt{R_{\mathrm w}}(\sqrt{\rho_e}+R_{\mathrm w}\sqrt{\delta})\lesssim R_{\mathrm w}$.
Testing the weak equation against a squared cutoff on $[0,2R_{\mathrm w}]$ (equal to $1$ on
$[0,R_{\mathrm w}]$) times $Y$ and taking signed imaginary parts ($|\sI g|\gtrsim\Lambda_e$) yields
\[
 \Lambda_e\|Y\|_{L^2(0,R_{\mathrm w})}\lesssim R_{\mathrm w}+\frac{m}{R_{\mathrm w}}\|Y'\|\lesssim R_{\mathrm w},\qquad
 \|U''\|_{L^2(0,R_{\mathrm w})}\lesssim R_{\mathrm w}^{-1}+\|E\|.
\]
Integrating $(|U'|^2)'$ from a point of $(0,R_{\mathrm w})$ where $|U'|^2$ does not exceed its average gives
$\|U'\|_{L^\infty(0,R_{\mathrm w})}^2\lesssim R_{\mathrm w}^{-1}+\|E\|$, so the last bound of \eqref{mx:be}
holds with an added $C\rho_e\sqrt{\|E\|}$. Put $\pi_e=\min(\Lambda_e/n,\Gamma/\Lambda_e)\le\sqrt{\Gamma/n}$.
Bounding $R_{\mathrm w}^{-1/2}\lesssim(\Gamma/\Lambda_e)^{1/4}$ for $\Lambda_e\le B$ and
$R_{\mathrm w}^{-1/2}\lesssim(\Lambda_e/n)^{1/4}$ for $\Lambda_e>B$ gives the following bound, since the
piecewise upper bound for the \emph{product} $\pi_e\rho_e R_{\mathrm w}^{-1/2}$ peaks at
$\Lambda_e=B=\sqrt{n\Gamma}$,
\[
 \pi_e\rho_e R_{\mathrm w}^{-1/2}\lesssim\sqrt{m}\,\Gamma^{3/8}n^{-7/8}=d_c\Gamma^{-1/8}n^{-7/8}=o(1),
\]
while the $f$ and $\sqrt{\delta}$ terms remain $o(1)$ after multiplying by $\pi_e$, and
\[
 (\pi_e\rho_e)^2\le m\min\left(\frac{\Lambda_e}{n^2},\frac{\Gamma^2}{\Lambda_e^3}\right)\le \frac{mB}{n^2}=\frac{m\sqrt{\Gamma}}{n^{3/2}}\le\sqrt{\frac{C_0 m}{n_0^3}}
\]
makes $\pi_e\rho_e\sqrt{\|E\|}=o(1)$ in both source classes. In particular, when $n$ is bounded and
$B/4\le\Lambda_e\le 3B$, we have $B|b_e|\to 0$.

For the third bound of \eqref{mx:sharpwall}, pair $Y$ with $b_e\phi_e$.
On $r\le 2\ell_h$,
$\Gamma|b_e|\|Y\|_{L^1(0,2\ell_h)}\lesssim\Gamma|b_e|\ell_h^{3/2}/d_c=|b_e|/\sqrt{\ell_h}=o(1)$.
Outside $2\ell_h$ (with a cutoff rising on $[\ell_h,2\ell_h]$), if $\Lambda_e\le B$ test the strong equation
with the cut-off $\phi_e$ at cost $C|b_e|(\ell_h^{-1/2}+1+\Lambda_e/n)=o(1)$.
If $\Lambda_e>B$, insert a second cutoff on $[\Lambda_e/4,\Lambda_e/2]$: on the near piece test the weak
equation with the cut-off $\phi_e/\bar g$ (where $|g|\ge\Lambda_e/2$) at cost
$C(\Gamma|b_e|/\Lambda_e)[1+(m/d_c)(1+\ell_h^{-1/2})]=o(1)$, and on the far piece test the strong equation on
the exponential tail at cost $C|b_e|(1+\Lambda_e/n)e^{-c\Lambda_e}=o(1)$.
In all strong tests, $E$ contributes at most $C|b_e|(1+\ell_h^{-1/2})\|E\|_{H^{-1}}=o(1)$.
This proves \eqref{mx:sharpwall}.

\subsubsection*{The clamped velocity wall correction ($\nu=M$)}
Suppose now $\nu=M$, so $U=U'=Y=0$ on $\partial I$, $b_U=\sum_e b_e\phi_e$, and $b_Y=0$.
We construct the outer corrections in original coordinates (reflecting and conjugating only for local blow-up
limits at the right wall). Fix $\eta_e=1$ on $r\le a/4$, supported in $r\le a/2$, smooth on scale $a$.
For the first two types below, use tildes for the columns before applying this cutoff and put
\[
 \widetilde U_e=\mathcal L_m\widetilde Y_e,\qquad
 \widetilde R_e=T\widetilde U_e+\Gamma\widetilde Y_e-b_e\phi_e.
\]
Pass to a subsequence at each wall. We first distinguish bounded and divergent $\Lambda_e=|g_e|$.
Only in the latter case do we use $P_e=g_e/n+\Gamma/g_e$.

\begin{itemize}
 \item \emph{Type~I ($\Lambda_e$ bounded).} Set $\tau=\max(\Lambda_e,d_c,1/\Gamma)$, $l=\sqrt{\tau/\Gamma}$,
$\beta_e=b_e l^{3/2}$, and $K=b_e/\Gamma=\beta_e\sqrt{l}/\tau$, and define
 \[
  Y_e=K\eta_e\bigl\{\phi_e-\Gamma^{-1}T(g\phi_e)\bigr\},\qquad U_e=\mathcal L_m Y_e.
 \]
 Here $L_{\mathrm D}^{-1}\partial_x$ inside $T$ is defined by zero-trace tests.
 Since $L\phi_e=0$, the uncut residual is
 $\widetilde R_e=-(K/\Gamma)T\mathcal L_m T(g\phi_e)$.
 The exponential tails give $\|\widetilde R_e\|\lesssim |K|/\Gamma\le|\beta_e|/\sqrt\Gamma$.
 \item \emph{Type~II ($\Lambda_e\to\infty$ and $|P_e|\to\infty$).} Set $\tau=\Lambda_e$, $l=|P_e|^{-1/2}$,
$\beta_e=b_e l^{3/2}$, and $K=b_e/P_e$ ($|K|=|\beta_e|\sqrt{l}$), and define
 \[
  Y_e=K\eta_e\frac{\phi_e}{g_e},\qquad U_e=\mathcal L_m Y_e.
 \]
 Group $P_e$ before estimating the separate terms to retain the cancellation near resonance.
The uncut residual
 \[
  \widetilde R_e=K\left[L\left(\frac{g}{g_e}\phi_e\right)+\frac{g^2-g_e^2}{n g_e}\phi_e+\frac{2\ii}{n}L_{\mathrm D}^{-1}\left(\frac{g}{g_e}\phi_e\right)'\right]
 \]
 has norm at most $C|K|(\Lambda_e^{-1}+n^{-1})$.
 \item \emph{Type~III ($\Lambda_e\to\infty$ and $P_e$ bounded).} Set $l=1$, $\beta_e=b_e$, and subtract no
correction.
\end{itemize}
For Types~I and~II set $\Delta Y_e=(\eta_e-1)\widetilde Y_e$. The exact residual on the full interval is
\[
 R_e=TU_e+\Gamma Y_e-b_e\phi_e
 =\widetilde R_e+T\mathcal L_m\Delta Y_e+\Gamma\Delta Y_e .
\]
Indeed, because we first cut off $Y_e=\eta_e\widetilde Y_e$ and then set $U_e=\mathcal L_m Y_e$, the weak
equation remains exact. Moreover, $\Delta Y_e$ is supported on $r\ge a/4$, where the exponential kernels of the
Dirichlet inverse and the governing ODE bound $\|\Delta Y_e\|_{H^4}$ by $O(|\beta_e|a^C e^{-ca})$. In this
velocity ordering, the initial frequency bound makes $\Gamma$, $|g|$, and the coefficient of $\beta_e$ in $K$ at
most polynomial in $a$, so applying $\|L_{\mathrm D}^{-1}\partial_x h\|_1\le\|h\|$ to the nonlocal part bounds
the last two terms of $R_e$ in $L^2$ by $O(|\beta_e|a^C e^{-ca})$ without losing any inverse power of $m$.

For Types~I and~II, let $\chi_e=1$ on $r\le l$ and $0$ past $2l$ (smooth on scale $l$), and define the
corrected pair and combined norm
\begin{equation}\label{mx:corr}
 \begin{aligned}
  W&=U-\sum_{\mathrm{I,II}}(1-\chi_e)U_e,& V&=Y-\sum_{\mathrm{I,II}}(1-\chi_e)Y_e,\\
  \mathcal N^2&=\|W\|_1^2+d_c^2\|V\|_1^2+\sum_{e\in\partial I}|\beta_e|^2.
 \end{aligned}
\end{equation}
On $r\le 2l$, direct inspection gives $|U_e|+l|U_e'|\lesssim|\beta_e|\sqrt{l}$ and
$|Y_e|+l|Y_e'|\lesssim|\beta_e|\sqrt{l}/\tau$ (using $l\le\tau$, $m/\tau=(d_c/\tau)^2 l^2$, $|g|\lesssim\tau$,
$|K|\le|\beta_e|\sqrt{\Gamma}$, and $d_c|K|\le|\beta_e|\sqrt{l}$ in Type~I, and $|g/g_e|\lesssim 1$ in
Type~II). Thus the cutoff derivatives cost $O(|\beta_e|)$ and $O(|\beta_e|/\tau)$ in $L^2$, which together
with $d_c/\tau\lesssim 1$, $\Gamma m\le C_0$, and $n\ge n_0$ implies
$\|U\|_1\lesssim(1+\sqrt{\Gamma})\mathcal N$, $d_c\|Y\|_1\lesssim\mathcal N$, and
$\mathcal A\lesssim\sqrt{n/m}\,\mathcal N$. Dividing by $\mathcal N>0$ yields
\begin{equation}\label{mx:velscale}
 \mathcal N=1,\qquad \|E\|_1+\sqrt{\Gamma}\,\|f\|_1=o(1)
\end{equation}
by \eqref{mx:bad} and the normal input estimate following \eqref{mx:pair}.
We now prove $\beta_e\to 0$ for all three types.

\smallskip
\noindent\emph{Type~I blow-up.}
Rescale $r=lt$ and set $u_j=U/\sqrt{l}$, $y_j=\tau Y/\sqrt{l}$, $d_j=d_c/\tau$, $s_j=l/\tau$, and
$A_j=g_e/\tau$, so $\max(d_j,s_j,|A_j|)=1$ and $\delta/\tau=(d_j s_j)^{2/3}$.
Pass to limits $(d_0,s_1,A,\beta)$ with $\sR A\ge 0$, and put $C(t)=A+\ii s_1 t$.
The rescaled outer profiles converge locally with derivatives to $\beta C$ and $\beta$, while \eqref{mx:corr}
bounds $u_j',d_j y_j'$ locally in $L^2$ and gives
\begin{equation}\label{mx:tail}
 (u-\beta C)'\in L^2(\RR_+),
\end{equation}
along with $y'\in L^2$ when $d_0>0$. The rescaled equations read
\begin{equation}\label{mx:inner}
 \begin{aligned}
  -u_j''+y_j&=\beta_e\phi_e(lt)+o_{L^2_{\mathrm{loc}}}(1),\\
  -d_j^2 y_j''+(A_j+\ii s_j t+m/\tau)y_j&=u_j+\frac{f(lt)}{\sqrt{l}},
 \end{aligned}
\end{equation}
where the nonlocal term vanishes via the $W$-bound, $l^{3/2}|K|=O(1/\Gamma)$, and exponential decay from the
opposite wall.

If $d_0>0$, \eqref{mx:inner} gives local $H^2$ bounds preserving $u(0)=u'(0)=y(0)=0$.
Setting $F_0=y-\beta=(u-\beta C)''$, we have $F_0'\in L^2$. To see that $F_0\in L^2$, write $w=u-\beta C$ and
integrate $w''$ against $\chi_R^2\bar F_0$, where $\chi_R=1$ on $[0,R]$ and vanishes past $2R$, with
$|\chi_R'|\lesssim1/R$. Then
\[
 \|\chi_R F_0\|^2\le |w'(0)F_0(0)|+
 \|w'\|\bigl(\|F_0'\|+2\|\chi_R'\|_\infty\|\chi_R F_0\|\bigr).
\]
The bound is uniform by \eqref{mx:tail}. Now $u=Cy-d_0^2 y''$ and $y(0)=0$ yield
\[
 (CF_0)''-d_0^2 F_0''''-F_0=0,\qquad F_0''(0)=0,\qquad d_0^2 F_0'''(0)=A F_0'(0).
\]
For $s_1>0$, rescaling by $\xi=t/s_1$ ($c=A/s_1^2$, $\beta_{\mathrm{crit}}=d_0^2/s_1^4$) and invoking the
second exclusion of Lemma~\ref{sb:critical} forces $F_0\equiv 0$; for $s_1=0$, $d_0^2\zeta^4-A\zeta^2+1=0$ has
no imaginary roots, and testing on the decaying subspace against $\bar F_0$ forces $F_0\equiv 0$.
Hence $\beta=-F_0(0)=0$.

If $d_0=0$ and $s_1>0$, multiply $y_j$ by an outer cutoff on a fixed longer interval extending past any pole
(commutator $O(d_j)$ in $L^2$). Dividing by $s_j$ gives scalar diffusivity $\mu_j=d_j^2/s_j$ and real shift
$\sR A_j/s_j+(m/\tau)/s_j-\mu_j\ge -\eps_j\mu_j^{1/3}-\mu_j$, so \eqref{mx:sc} bounds the commutator response
by $O(d_j^{1/3})$. By \eqref{mx:pole} and \eqref{mx:collision}, $y_j\to u/C$ against wall-meeting tests, with
lower boundary value $\frac{1}{\ii s_1}\operatorname{pv}(t-t_*)^{-1}+\frac{\pi}{s_1}\delta_{t_*}$ if
$A=-\ii s_1 t_*$ ($t_*>0$) and no wall mass at $A=0$. If $d_0=s_1=0$, then $|A|=1$, and testing the second
equation of \eqref{mx:inner} with a squared cutoff times $y_j$ bounds $y_j$ locally in $L^2$, again giving
$y=u/C$. Integrating the first equation of \eqref{mx:inner} once by parts preserves $u'(0)=0$.
Thus $w=u-\beta C$ satisfies
\begin{equation}\label{mx:wronsk}
 w''=\frac{w}{C},\qquad w(0)=-\beta A,\qquad w'(0)=-\ii s_1\beta,\qquad w'\in L^2(\RR_+).
\end{equation}
If $s_1=0$, only the decaying exponential is allowed and $w'(0)=0$ forces $\beta=0$.
If $s_1>0$, set $Z_0=2\sqrt{-C/s_1^2}$ and $H_{\mathrm{Bes}}=C R_0(Z_0)$ using \eqref{sb:bessel}, so
$H_{\mathrm{Bes}}''=H_{\mathrm{Bes}}/C$ decays rapidly at $+\infty$.
Replace $A$ by $A+\eps$ and approach the pole from the same side as in \eqref{mx:wronsk}.
The limit $Z_0^2R_0\to1$ keeps $H_{\mathrm{Bes}}$ bounded. Integrating the equation for $H_{\mathrm{Bes}}''$
from fixed regular points on the two sides toward the pole gives
$|H_{\mathrm{Bes}}'|\lesssim1+|\log|C+\eps||$ locally.
The logarithmic majorant is square integrable uniformly in the limit, so convergence is strong in local $H^1$.
The same argument is one-sided at an endpoint. Bilinearly pairing the two equations cancels both principal
values and point masses, showing that the Wronskian $w'H_{\mathrm{Bes}}-w H_{\mathrm{Bes}}'$ is constant; it
vanishes at infinity along a sequence where $w'$ is bounded (as $w=O(1+\sqrt{t})$).
Evaluating at $t=0$ gives $\beta A^2\partial_t[R_0(Z_0)](0)=0$ when $A\ne 0$ (forcing $\beta=0$ by
Lemma~\ref{sb:critical}) and $-\ii s_1\beta(-s_1^2/4)=0$ when $A=0$ (as $H_{\mathrm{Bes}}(0)=-s_1^2/4$ and
$w H_{\mathrm{Bes}}'\to 0$). Thus $\beta=0$ in all Type~I subcases.

\smallskip
\noindent\emph{Types~II and~III blow-up.}
Near the wall, \eqref{mx:corr} gives $\|U'\|+d_c\|Y'\|\lesssim 1$ (since $|K|\le\sqrt{l}$ in Type~II), so
$|U|+|f|\lesssim\sqrt{r}$ and $|Y|\lesssim\sqrt{r}/d_c$. Bilinearly testing $\mathcal L_m Y=U+f$ against
$\eta e^{-\alpha r}$ ($\alpha^2=(g_e+m)/m$, $\sR\alpha\gtrsim 1/\rho_e$) isolates the wall flux:
\[
 m|Y'(e)|\lesssim\rho_e^{3/2}+\frac{\rho_e^{5/2}}{d_c}+\frac{m}{d_c}(1+\rho_e^{-1})e^{-c/\rho_e}\lesssim\rho_e^{3/2}
\]
(using $\rho_e/d_c\lesssim(\Gamma\Lambda_e)^{-1/2}$ and $m/d_c=\ell_h^2$).
Substituting $\Gamma Y=(\Gamma/g)(U+f)-(d_c^2/g)LY$ into the strong equation, rescaling $r=lt$ and
$u_j=U/\sqrt{l}$, and multiplying by $l^{3/2}$, integrating $LY$ by parts against a compactly supported
wall-meeting test costs $O(d_c/\Lambda_e)$ in the bulk and $O(\sqrt{l}\,\Gamma m^{3/4}\Lambda_e^{-7/4})=o(1)$
at the wall (using $\Gamma m^{3/4}=d_c^{3/2}\Gamma^{1/4}$ when $\Gamma/\Lambda_e^2$ is bounded, and
$l\asymp\sqrt{\Lambda_e/\Gamma}$ giving $O((d_c/\Lambda_e)^{3/2})$ when $\Gamma/\Lambda_e^2\to\infty$).
The weak source costs $o(l^2\sqrt{\Gamma}/\Lambda_e)=o(1)$, so both velocity traces persist.
Note also $\Gamma/\Lambda_e^2\le |P_e|/\Lambda_e+1/n$ and $\sR P_e=\sigma(1/n+\Gamma/\Lambda_e^2)$.

In Type~II, pass to $l^2 P_e\to p$ ($|p|=1$, $\sR p\ge 0$). On bounded $t$-intervals,
$l^2(g/n+\Gamma/g-P_e)=O(l^3(1/n+\Gamma/\Lambda_e^2))=o(1)$ and the nonlocal term vanishes, giving
$-u''+pu=\beta$ with $u(0)=u'(0)=0$ and $u'\in L^2(\RR_+)$, which excludes the growing exponential and forces
$\beta=0$.

In Type~III, pass to $P_e\to p$ ($\sR p\ge 0$) and $1/n\to\alpha_0\ge 0$; then $\Gamma/g_e^2=-1/n+o(1)$ and
$g/n+\Gamma/g\to p+2\ii\alpha_0 t$, giving
\[
 Lu+(p+2\ii\alpha_0 t)u+2\ii\alpha_0 L_{\mathrm D}^{-1}u'=\beta e^{-t},\qquad u(0)=u'(0)=0,\qquad u\in H^1(\RR_+).
\]
We invoke a general energy identity on either $\RR_+$ or $\RR$: whenever $u\in H_0^1$, $c_1>0$,
$\alpha_0\ge0$, $\sR p\ge 0$, and $c_1 Lu+(p+2\ii\alpha_0 t)u+2\ii\alpha_0 L_{\mathrm D}^{-1}u'=F_0\in L^2$,
one has
\begin{equation}\label{mx:energy}
 c_1\|Lu\|^2+\sR p\,\|u\|_1^2=\sR(F_0,Lu).
\end{equation}
Indeed, when $\alpha_0>0$, testing against $\ii\psi_K u$ with $\psi_K(t)=t/(1+|t|/K)$ (using
$\psi_K^2\le t\psi_K$, $|\psi_K'|\le 1$, and an outer cutoff) bounds
$2\alpha_0\|\psi_K u\|^2\le C(1+\|\psi_K u\|)$, proving $tu\in L^2$ and hence $Lu\in L^2$.
Testing $Lu$ against a bounded truncation of $|t|u$ then gives
$\int |t||u'|^2<\infty$, since $tu\in L^2$ and the weight has bounded derivative.
If $\alpha_0=0$, only $Lu\in L^2$ is needed and follows directly from the equation.
For $\alpha_0>0$ use $(L_{\mathrm D}^{-1}u',Lu)=(u',u)$ by Dirichlet self-adjointness.
Pairing the equation with $Lu$ now gives
\begin{align*}
 \sR\bigl(2\ii\alpha_0(tu+L_{\mathrm D}^{-1}u',Lu)\bigr)
 &=2\alpha_0\,\sR\left[\ii\int\bigl(t(|u|^2+|u'|^2)+u'\bar u+u\overline{u'}\bigr)\right]\\
 &=2\alpha_0\,\sR\left[\ii\int(u\overline{u'}+u'\bar u)\right]=0,
\end{align*}
since the two cross terms are conjugates. In Type~III, $(e^{-t},Lu)=0$ because $u(0)=u'(0)=0$, so
\eqref{mx:energy} forces $u\equiv 0$ and $\beta=0$.

\subsubsection*{The common corrected system}
Having proved $\beta_e\to 0$ at both walls, we combine both orderings into
\begin{equation}\label{mx:common}
 TW+\Gamma V=F,\qquad \mathcal L_m V=W+f+J_0,\qquad \|W\|_1^2+d_c^2\|V\|_1^2=1-o(1).
\end{equation}
When $\nu=M$, \eqref{mx:corr} gives
\begin{align*}
 F&=E+\sum_{\mathrm{III}}b_e\phi_e+\sum_{\mathrm{I,II}}\bigl\{\chi_e b_e\phi_e-(1-\chi_e)R_e+[T,\chi_e]U_e\bigr\},\\
 J_0&=\sum_{\mathrm{I,II}}m[L,\chi_e]Y_e,
\end{align*}
which satisfy
\begin{equation}\label{mx:errors}
 \|F\|_{H^{-1}}+\frac{\Gamma}{d_c}\|J_0\|_{H^{-1}}=o(1).
\end{equation}
Indeed, $\|R_e\|=o(1)$; for any unit test $\varphi\in H_0^1$, $|\varphi(r)|\le\sqrt{r}$ bounds the pairings of
$\chi_e b_e\phi_e$ and $[L,\chi_e]U_e=-2\chi_e'U_e'-\chi_e''U_e$ by $O(|\beta_e|)$; for the nonlocal
commutator, $\|L_{\mathrm D}^{-1}(\chi_e U_e)'\|_1\lesssim|\beta_e|l$ while $\chi_e L_{\mathrm D}^{-1}U_e'$
costs $O(l^{3/2}|K|)$ (bounded by $O(|\beta_e|/\Gamma)$ in Type~I and $O(|\beta_e|l^2)$ in Type~II); and the
weak commutator costs $O(|\beta_e|m/\tau)$ with $(\Gamma/d_c)(m/\tau)=d_c/\tau\lesssim 1$.
When $\mu=M$, take $W=U$, $V=Y$, $F=E$, and $J_0=b$, using \eqref{mx:sharpwall} in place of \eqref{mx:errors}.
In both orderings,
\begin{equation}\label{mx:smallpair}
 \|F\|_{H^{-1}}+\sqrt{\Gamma}\,\|f\|_1=o(1),\qquad \Gamma|(V,J_0)|=o(1).
\end{equation}

\subsection[Small negative shifts and moving resonant intervals]{Small negative shifts, moving resonant intervals, and the dual wall corollary}

Take a real cutoff $\chi$ equal to $1$ on $|g|\le B$ and $0$ on $|g|\ge 2B$, with $|\chi'|=O(B^{-1})$.
Testing $\Gamma V=F-TW$ against $\chi f$ and $\mathcal L_m V=W+f+J_0$ against $(1-\chi)f/\bar g$ (both
zero-trace tests, using that $W,f,J_0,mLV$ are bounded in $H^{-1}$) yields
\begin{equation}\label{mx:forcing}
 \Gamma|(V,f)|\lesssim\left(1+\frac{B}{n}+\frac{\Gamma}{B}\right)\|f\|_1=o(1),
\end{equation}
since $B/n=\Gamma/B=\sqrt{\Gamma/n}$.

We next show that $\Gamma\delta\|V\|^2\lesssim 1$ (so $\Gamma\sigma_-\|V\|^2=o(1)$ along the sequence
$\sigma\ge -\eps_j\delta$). If $\sigma\ge\delta$, adding the real parts of \eqref{mx:common} tested against
$W$ and $\Gamma V$ gives the bound directly by \eqref{mx:smallpair}--\eqref{mx:forcing}.
If $|\sigma|\le\delta$ and $\Gamma\delta\ge 1$, testing the strong equation with $V$ and substituting
$\bar g V=2\sigma V-W-f-J_0+mLV$ gives $\Gamma\|V\|^2\lesssim 1+d_c^{-1}$, and
$\delta/d_c=(\Gamma\delta)^{-1/2}\le 1$.

If $|\sigma|\le\delta$ and $\Gamma\delta\le 1$, set $R_\Gamma=1/\Gamma\ge\delta$ and extend $F_1=W+f$ by zero
outside $I$ in the $s$-variable. We first claim
\begin{equation}\label{mx:center}
 |F_1(0)|\lesssim\sqrt{R_\Gamma}.
\end{equation}
If $s=0$ is interior to $I$, pick a smooth unit average $\psi_R$ supported at distance
$[R_\Gamma/4,3R_\Gamma/4]$ toward the longer side of $I$, so $\|\psi_R\|_1\lesssim R_\Gamma^{-3/2}$ and
$\|\bar g\psi_R\|_1\lesssim R_\Gamma^{-1/2}$. Test the strong equation against $\bar g\psi_R$.
On the support $|g|\lesssim R_\Gamma$, hence
\[
 |(gV,\psi_R)|\lesssim\Gamma^{-1}R_\Gamma^{-1/2}=\sqrt{R_\Gamma}.
\]
In the weak equation the diffusion cost is at most
$Cm d_c^{-1}R_\Gamma^{-3/2}=C(d_c/\Gamma)R_\Gamma^{-3/2}\le C\sqrt{R_\Gamma}$
because $d_c\Gamma=(\Gamma\delta)^{3/2}\le1$. The velocity correction has the same bound by \eqref{mx:errors}.
The magnetic correction is $O(\sqrt\delta)$ pointwise by \eqref{mx:be}.
Since $F_1$ oscillates by $O(\sqrt{R_\Gamma})$ over distance $R_\Gamma$, \eqref{mx:center} follows (and is
trivial if $s=0\notin I$). Now set $X_V=\|V\|$, $Y_1=\|V'\|$, and $Q_V=(\Gamma\delta)^{-1/2}=\delta/d_c$ (so
$\delta Y_1\lesssim Q_V$), and test the imaginary part of the weak equation with $\theta(s/\delta)V/s$, where
$\theta$ vanishes on $[-1,1]$ and equals $1$ for $|s/\delta|\ge 2$.
The excised strip costs $C\delta X_V Y_1$, the diffusion commutator costs $Cm\delta^{-2}X_V Y_1$, Hardy's
inequality applied on each side of $0$ to $F_1-F_1(0)$ with \eqref{mx:center} gives
$\|\theta(s/\delta)F_1/s\|\lesssim\|F_1'\|+|F_1(0)|/\sqrt{\delta}\lesssim Q_V$, the magnetic correction obeys
$\|\theta(s/\delta)b/s\|\lesssim 1$, and the velocity correction costs
$C(d_c/\Gamma)(\delta^{-2}X_V+\delta^{-1}Y_1)\lesssim Q_V(X_V+Q_V)$.
Hence $X_V^2\lesssim Q_V X_V+Q_V^2$, proving $\Gamma\delta\|V\|^2\lesssim 1$ and $\Gamma\sigma_-\|V\|^2=o(1)$
in all cases.

For the dual source class \eqref{mx:dualsource}, both $\sigma_-$ and $f$ are identically zero, so we proceed
directly from \eqref{mx:sharpwall}. Adding the real parts of \eqref{mx:common} tested against $W$ and
$\Gamma V$ cancels the coupling, and \eqref{mx:smallpair}--\eqref{mx:forcing} yield
\begin{equation}\label{mx:mass2}
 1\le \frac{2}{n}\|W\|^2+o(1).
\end{equation}
Thus $n\to\infty$ is impossible; pass to a finite limit $n\to n_\infty\ge n_0$.
Then $\|W\|$ stays bounded below, $B\asymp\sqrt{\Gamma}$, and $B\|f\|_1=o(1)$.

Set $P_B=g^2+B^2$ and $H_1=nF-nLW-2\ii L_{\mathrm D}^{-1}W'$, so $gW+B^2 V=H_1$ and in distributions
\begin{equation}\label{mx:windows}
 P_B W=gH_1+B^2 mLV-B^2(f+J_0),\qquad \|H_1\|_{H^{-1}}\lesssim 1.
\end{equation}
For fixed $R\ge 2$, let $\chi_R$ vanish on $\min_\pm|s\pm B|\le R$ and equal $1$ where both distances exceed
$2R$, with $|\chi_R'|=O(R^{-1})$. Partial fractions give $\|\chi_R g/P_B\|_{W^{1,\infty}}\lesssim R^{-1}$ and
$\|\chi_R B^2/P_B\|_{W^{1,\infty}}\lesssim B/R$. Multiply \eqref{mx:windows} in distributions by $\chi_R/P_B$
and pair with $W$.
Equivalently the Hermitian test is $\chi_R W/\overline{P_B}$, so the left side is $\int_I\chi_R|W|^2$.
The $H_1$ term costs $O(R^{-1})$; $Bm\|V\|_1\lesssim Bm/d_c=\sqrt{nm}\to 0$; the velocity correction satisfies
$B\|J_0\|_{H^{-1}}=o(1)$; and for the magnetic correction $b$, $B^2/P_B$ is bounded on $|s|\le B/2$ and
$|s|\ge 2B$ (where $\|b\|\lesssim\sqrt{\delta}$), while on the intermediate band $B/2\le|s|\le 2B$ any wall
with $B/4\le\Lambda_e\le 3B$ satisfies $B|b_e|\to 0$ by \eqref{mx:sharpwall} and all other walls lie at
distance at least $cB$ (so their exponential tails vanish even after multiplying by $B$).
Therefore $\int_I\chi_R|W|^2\le C/R+o(1)$. Fixing $R$ large enough relative to \eqref{mx:mass2}, at least one
of the two moving resonant intervals $|s\mp B|\le 2R$ retains positive mass.

Translate to $t=s\mp B$ in that interval and pass to $\sigma\to\sigma_\infty\ge 0$.
Zero extension yields a weak $H^1$ limit $W_*\ne 0$ by local strong $L^2$ convergence, defined on $\RR$ or a
half-line with zero trace at any finite endpoint. On compact interior tests, divide \eqref{mx:windows} by $g$:
since $|g|\asymp B$, all error terms vanish, and the exact identity
\[
 g+\frac{B^2}{g}=\frac{P_B}{g}=\frac{(\sigma+\ii t)\bigl(\sigma+\ii(t\pm 2B)\bigr)}{\sigma+\ii(t\pm B)}\longrightarrow 2(\sigma_\infty+\ii t)
\]
gives the limiting transport coefficient. For the inverse term, $L_{\mathrm D}^{-1}W'$ is uniformly bounded in
$H_0^1$. Every weak limit of its zero extension has zero trace at a finite endpoint and solves $LZ=W_*'$ on
interior tests. Thus $Z=L_{\mathrm D}^{-1}W_*'$, yielding
\[
 n_\infty LW_*+2(\sigma_\infty+\ii t)W_*+2\ii L_{\mathrm D}^{-1}W_*'=0.
\]
For a right half-line $(t_0,\infty)$ translate $t=t_0+r$, so $p=2(\sigma_\infty+\ii t_0)$ in
\eqref{mx:energy}. For a left half-line $(-\infty,t_0)$ use $\overline{W_*(t_0-r)}$.
Conjugation and reflection preserve the sign of the nonlocal derivative term and give
$p=2(\sigma_\infty-\ii t_0)$. In each case $\alpha_0=1$.
By \eqref{mx:energy}, $n_\infty\|LW_*\|^2+2\sigma_\infty\|W_*\|_1^2=0$, forcing $W_*\equiv 0$, a
contradiction. This excludes \eqref{mx:bad} for unbounded $\Gamma$.
Since every failing sequence has either a bounded or a divergent subsequence of $\Gamma$, both regimes
together prove Proposition~\ref{hyp:mixed} with fixed constants (and surjectivity follows from Fredholm index
zero).
\qed

\begin{corollary}\label{mx:dualwall}
In the magnetic ordering ($\mu=M$), let $n\ge n_0$, $\Gamma m\le C_0$, $M,m\to 0$, and $\Gamma\to\infty$.
Let $\omega\in\RR$ be arbitrary, $\sigma=0$, $f=0$, and $E\in L^2(I)$.
Every solution $(U,Y)\in H_0^1(I)^2$ of \eqref{mx:pair} with $b_U=0$, $Lb_Y=0$, and $U=Y=Y'=0$ on $\partial I$
satisfies
\[
 \bigl(\|U\|_1^2+d_c^2\|Y\|_1^2\bigr)^{1/2}\lesssim \|E\|_{H^{-1}}+\frac{mB}{n^2}\|E\|.
\]
Here $Y\in H^2(I)$ by the second equation, and the implicit constant is independent of $\omega$.
\end{corollary}
\begin{proof}
Failure of the bound after normalizing by $\mathcal N=(\|U\|_1^2+d_c^2\|Y\|_1^2)^{1/2}$ produces
\eqref{mx:dualsource}. The wall bounds \eqref{mx:sharpwall} yield \eqref{mx:mass2}, forcing $n$ to stay
bounded, so $nE\to 0$ in $H^{-1}$ inside \eqref{mx:windows}. The moving-interval argument then produces the
same contradiction.
\end{proof}

\subsection[Spectral exclusion on oblique modes]{Right half-plane spectral exclusion for all oblique modes}

We now assemble the four regime exclusions established in
Sections~\ref{sec:positive}--\ref{sec:contour_mixed}---unconditional large-$m$ exclusion
(Corollary~\ref{cor:positive}), separated resonances $\Gamma m\ge C_0$ (Proposition~\ref{prop:sep}), mixed
diffusivities $n\ge n_0$ (Proposition~\ref{hyp:mixed}), and the small-diffusivity common contour $n\le n_0$
(Lemma~\ref{sb:path})---to show that the closed right half-plane lies in the resolvent set of every oblique
mode and of their orthogonal sum. This spectral exclusion is completely independent of Theorems~\ref{thm:main}
and~\ref{new:main} and justifies reducing the sharp norm asymptotics in
Sections~\ref{sec:vel_asymp}--\ref{sec:mag_asymp} to the imaginary axis.

\begin{proposition}\label{prop:blockright}
For all sufficiently small $M>0$ and all $0<d\le M$, the closed right half-plane $\{\sR\lambda\ge 0\}$ lies in
the resolvent set of every oblique Fourier block and of their orthogonal sum $\mathcal O$.
At fixed diffusivities $(\nu,\mu)$, the resolvent on $\mathcal O$ is uniformly bounded on
$\{\sR\lambda\ge 0\}$.
\end{proposition}
\begin{proof}
Fix $C_0>0$ from Proposition~\ref{prop:sep}, then choose $n_0>0$ small enough for Lemma~\ref{sb:path} at this
value of $C_0$, and then fix $m_*<\min(1,n_0)$ small enough for Proposition~\ref{hyp:mixed} at $(n_0,C_0)$.
Finally apply Corollary~\ref{cor:positive} with this fixed $m_*$.
The resulting smallness threshold on $M$ is independent of the oblique wavevector $(k,\ell)$ and the
diffusivity ratio $d/M$.

Suppose a fixed oblique block admits a nonzero homogeneous solution with $\sigma=V_*\sR\lambda\ge 0$.
Because the perpendicular diffusion has strictly positive real part, the normal pair $X=(v,h)$ cannot vanish
identically. Corollary~\ref{cor:positive} rules out $m\ge m_*$; for $m<m_*$, Proposition~\ref{prop:sep} rules
out $\Gamma m\ge C_0$, and Proposition~\ref{hyp:mixed} rules out $n\ge n_0$.
Thus we are left with $m<m_*$, $\Gamma m<C_0$, and $n<n_0$. Put $\omega=V_*\sI\lambda$ and $\Lambda=1+a+B$.
Taking the real part of \eqref{eq:posnormal} forces $\sigma<1$, since the shear term costs at most
$\|X\|_{H\oplus H}^2/2$; taking the imaginary part forces $|\omega|\le 4\Lambda$, since $|s-\omega|\le a$ and
the derivative and coupling terms cost at most $(1+B)\|X\|_{H\oplus H}^2$.

In this remaining parameter window, the homogeneous normal pair solves the strong system \eqref{sb:pathsys} on
the real interval $I$ with $f=g=0$ and clamped velocity slopes $v'=0$ on $\partial I$.
Because both diffusivities are strictly positive, the magnetic equation expresses $h''$ linearly in terms of
$(v,h)$ and the velocity equation then expresses $v^{(4)}$ linearly in terms of $(v,v',v'',h,h')$; interior
regularity holds in distributions, and the resulting first-order system for $(v,v',v'',v^{(3)},h,h')$ has
polynomial coefficients. Therefore $(v,h)$ extends to a pair of entire functions retaining the same boundary
values and slopes on $\partial I$. Restricting this entire pair to the contour furnished by
Lemma~\ref{sb:path}, the right-hand side of \eqref{sb:pathest} vanishes identically, forcing $(v,h)\equiv 0$.

This establishes injectivity of $\lambda-G$ on every oblique block and hence, by orthogonal Fourier
projection, on $\mathcal O$. Since the generator on $\mathcal O$ has compact resolvent, $\lambda-G$ has
Fredholm index zero, so injectivity implies invertibility throughout $\{\sR\lambda\ge 0\}$.
Finally, at fixed $(\nu,\mu)$, analyticity of the parabolic semigroup provides the sectorial bound
$\|(\lambda-G)^{-1}\|\lesssim_{\nu,\mu}|\lambda|^{-1}$ for large $|\lambda|$ in $\{\sR\lambda\ge 0\}$, and
continuity on the remaining compact subset yields uniform boundedness on the closed right half-plane.
\end{proof}
\section{Sharp imaginary-axis asymptotics for \texorpdfstring{$\nu\ge\mu$}{nu >= mu}}\label{sec:vel_asymp}

Proposition~\ref{prop:plane} establishes the planar limit \eqref{new:plane}. We now reduce the oblique resolvent
supremum to the imaginary axis and introduce the common variables for both diffusivity orderings; after removing
two negligible regimes, Proposition~\ref{new:velocity} treats the velocity ordering $\nu=M$ with
$\Gamma\to\infty$, leaving bounded $\Gamma$ and the magnetic ordering to Section~\ref{sec:mag_asymp}.

\subsection[Imaginary axis and the conjugated adjoint]{Reduction to the imaginary axis, adjoint formulation, and negligible regimes}\label{new:base}

Fix positive diffusivities $\nu,\mu$ within the threshold of Proposition~\ref{prop:blockright}, so that the
resolvent on the oblique orthogonal sum $\mathcal O$ is analytic and uniformly bounded on the closed right
half-plane $\{\sR\lambda\ge 0\}$. For any pair of unit vectors $f,g\in\mathcal O$ and any $\eps>0$, applying
the maximum principle on expanding half-disks $\{|\lambda|\le R,\ \sR\lambda\ge 0\}$ to the bounded analytic
function $(1+\eps\lambda)^{-1}\big((\lambda-G)^{-1}f,g\big)$ (whose circular-arc contribution vanishes as
$R\to\infty$) and then letting $\eps\downarrow 0$ shows that
\[
 \sup_{\sR\lambda\ge 0}\|(\lambda-G)^{-1}|_{\mathcal O}\|
 =\sup_{\tau\in\RR}\|(\ii\tau-G)^{-1}|_{\mathcal O}\|.
\]
By orthogonality of the Fourier blocks, the supremum over oblique wavevectors $(k,\ell)$ and over $\tau\in\RR$
may be taken in either order. Crucially, this reduction relies only on fixed-diffusivity boundedness and
requires no uniform-in-$(\nu,\mu)$ bound beforehand.

By the reflections following \eqref{eq:scale}, we restrict to $k,\ell>0$ on oblique modes, write
$\omega=V_*\sI\lambda$, and retain
\[
 \begin{gathered}
  K^3=a^2 V_*,\quad m=dK^3=\delta^3,\quad n=MK^3,\quad D=\delta^{-1},\quad N=n^{-1/3},\\
  \Pi=\Gamma\delta,\quad d_c=\sqrt{\Gamma m},\quad \Lambda=1+a+B,\quad I=(\omega-a,\omega+a),\\
  g=\ii s,\quad \mathcal L_m=g+mL,\quad \mathcal G_{\mathrm D}=L_{\mathrm D}^{-1},\quad \mathcal R_{\mathrm D}=(g+mL_{\mathrm D})^{-1}.
 \end{gathered}
\]
The critical point $s=0$ may lie outside $I$. Here $B=\ell V_*$ and $\Gamma=B^2/n=\ell^2/(Mak)$.
The frequency scales $D,N$ correspond to the weaker and stronger diffusion, respectively, and $d_c^2=\Gamma m$
measures their coupling. The following conventions distinguish the two calculations.
\[
 \begin{array}{c|c|c|c}
  \text{ordering}&\text{system used}&\text{normal velocity, field}&
  \text{strong, weak}\\ \hline
  \nu=M&\text{original}&(v,h)&(v,h)\\
  \mu=M&\text{conjugated adjoint}&(Z,U)&(U,Z)
 \end{array}
\]
In the second row $(\psi,\eta)$ denotes the tangential output in velocity--magnetic order.
The coupling on the left of the normal equations is $-\ii B$ in both rows.
The spatial factor $a^{-1/2}$ cancels between the input and output norms, so the physical resolvent norm is
$V_*$ times the scaled one.
Write $\mathcal R_{k,\ell}=\sup_{\sR\lambda\ge 0}\|R_{k,\ell}(\lambda)\|$ for the physical resolvent norm on a
single Fourier block, and let $J$ denote the norm of the scaled data (or of the normal data alone when
specified). To convert scaled estimates back into the physical normalizations of Theorem~\ref{new:main}, we
introduce
\begin{equation}\label{new:units}
 \begin{aligned}
  q_*&=\frac{\sqrt{V_*}}{a},\qquad D_0=\frac{B\sqrt{V_*}}{a^2},\qquad \sqrt{d}\,V_*=q_*\delta^{3/2},\\
  A_{\mathrm{mag}}&=\frac{V_* B}{aK^2 M^{7/6}}=\ell^{-4/3}\Gamma^{7/6}V_*^{1/6},\qquad
  A_{\mathrm{mag}}\sqrt{\delta}=\left(\frac{d}{M^7}\right)^{1/6}D_0.
 \end{aligned}
\end{equation}
The two identities in the second line of \eqref{new:units} follow directly from $B=\ell V_*$, $K^3=a^2 V_*$,
and $\Gamma=B^2/(MK^3)=\ell^2 V_*/(Ma^2)$, which give
$aK^2 M^{7/6}=a^{7/3}V_*^{2/3}M^{7/6}=\ell^{7/3}V_*^{11/6}\Gamma^{-7/6}$ and
$A_{\mathrm{mag}}\sqrt{\delta}=\frac{V_* B}{a K^2 M^{7/6}} d^{1/6} K^{1/2}=\left(\frac{d}{M^7}\right)^{1/6}\frac{V_* B}{a K^{3/2}}=\left(\frac{d}{M^7}\right)^{1/6}D_0$.
Consequently, to show that a regime contributes $o(\max\{d^{-1/2},M^{7/6}d^{-2/3}\})$, it suffices to prove
convergence to zero after multiplying $\mathcal R_{k,\ell}$ by
\[
 \rho_*=\min\bigl\{\sqrt{d},\ d^{2/3}M^{-7/6}\bigr\}.
\]
Denote the endpoints of $I$ by $e\in\partial I$ and set $\Lambda_e=|e|$.
Whenever $|\omega|>4\Lambda$, the imaginary parts of \eqref{eq:posnormal} and Lemma~\ref{lem:tang} bound both
diagonal inverses by $O(\Lambda^{-1})$ (since $\|T_v-s\|\le 2$ and coupling costs $B$), and the triangular
coupling contributes $O(B/(a\Lambda^2))$ in scaled units. Because $V_*\le a$, frequencies with
$|\omega|>4\Lambda$ never enter a nonzero limit, so we restrict to $|\omega|\le 4\Lambda$ below unless
otherwise noted.

\smallskip
\noindent\emph{The conjugated adjoint and shifted normal unknown.}
When $\mu=M$, we work with the adjoint of the complete triangular block system followed by complex
conjugation. Denote its input by $(F,F_U^0,f,f_r)\in H\oplus H\oplus L^2\oplus L^2$ and its output by
$(Z,U,\psi,\eta)$ (in velocity--magnetic order within each pair).
The tangential equations and a convenient rescaling $(Q_{\mathrm{tan}},\phi)$ read
\begin{equation}\label{new:tangentdata}
 \begin{aligned}
  \mathcal L_m\psi&=f+\ii B\eta,\qquad (g+nL_{\mathrm N})\eta=f_r+\ii B\psi,\\
  \phi&=\sqrt{\delta}\,\psi,\qquad Q_{\mathrm{tan}}=\frac{n\sqrt{\delta}}{\ii B}\eta,\\
  \left(L_{\mathrm N}+\frac{g}{n}+\Gamma\mathcal R_{\mathrm D}\right)Q_{\mathrm{tan}}&=\sqrt{\delta}\,\mathcal R_{\mathrm D}f+\frac{\sqrt{\delta}}{\ii B}f_r,\\
  \phi&=\left(L_{\mathrm N}+\frac{g}{n}\right)Q_{\mathrm{tan}}-\frac{\sqrt{\delta}}{\ii B}f_r,
 \end{aligned}
\end{equation}
where $\psi$ carries the Dirichlet trace. In the eliminated normal system \eqref{mx:elim}, the adjoint normal
inputs are $F_Z=F-(B/a)\mathcal G_{\mathrm D}\psi$ and $F_U=F_U^0+(B/a)\mathcal G_{\mathrm D}\eta$ (each
carrying $\mathcal G_{\mathrm D}$ because the normal space is $H$).
Notice that tangential forcing injects $(B/a)\mathcal G_{\mathrm D}\eta$ into the strong normal equation; to
cancel this injection cleanly and place both normal and tangential inputs into the same two-component model,
define
\[
 T=L+\frac{g}{n}+\frac{2\ii}{n}\mathcal G_{\mathrm D}\partial_s,\qquad P_m=U+\frac{\ii}{a}\mathcal G_{\mathrm D}\psi.
\]
Since $g\mathcal G_{\mathrm D}\psi$ vanishes on $\partial I$ and
$L(g\mathcal G_{\mathrm D}\psi)=gL\mathcal G_{\mathrm D}\psi-2\ii\partial_s\mathcal G_{\mathrm D}\psi=g\psi-2\ii\partial_s\mathcal G_{\mathrm D}\psi$,
applying $\mathcal G_{\mathrm D}$ gives
$g\mathcal G_{\mathrm D}\psi+2\ii\mathcal G_{\mathrm D}\partial_s\mathcal G_{\mathrm D}\psi=\mathcal G_{\mathrm D}(g\psi)$
and therefore the exact commutator identity
\[
 T\mathcal G_{\mathrm D}\psi=\psi+\frac{1}{n}\mathcal G_{\mathrm D}(g\psi).
\]
Substituting $\mathcal G_{\mathrm D}(g\psi)=\mathcal G_{\mathrm D}f+\ii B\mathcal G_{\mathrm D}\eta-m\psi$
from \eqref{new:tangentdata} cancels the $\mathcal G_{\mathrm D}\eta$ term identically and yields the shifted
system
\begin{equation}\label{new:shift}
 \begin{aligned}
  Z&=\mathcal R_{\mathrm D}(F+\ii B P_m+b_Z),\qquad Z=Z'=0\ \text{on }\partial I,\\
  TP_m-\frac{\ii B}{n}Z&=\frac{F_U^0}{n}+\frac{\ii}{an}\mathcal G_{\mathrm D}f+\frac{\ii}{a}\left(1-\frac{m}{n}\right)\psi.
 \end{aligned}
\end{equation}
Both pure normal data and pure tangential data therefore reduce to the unified auxiliary system
\begin{equation}\label{new:aux}
 \begin{gathered}
  TY+\Gamma W=E,\qquad \mathcal L_m W=Y+b,\qquad Lb=0,\\
  Y=W=W'=0\qquad\text{on }\partial I,
 \end{gathered}
\end{equation}
taking $(Y,W,b)=(F+\ii BU,Z,b_Z)$ and $E=TF+\ii BF_U^0/n$ for normal data alone, and
\[
 (Y,W,b)=\left(\frac{a\sqrt{\delta}}{\ii}P_m,\ -\frac{a\sqrt{\delta}}{B}Z,\ -\frac{a\sqrt{\delta}}{B}b_Z\right),\qquad
 E=\left(1-\frac{m}{n}\right)\phi+\frac{\sqrt{\delta}}{n}\mathcal G_{\mathrm D}f
\]
for tangential data alone.
For normal data $TF$ may lie only in $H^{-1}$. For this reason the proof of Lemma~\ref{new:mixed}
uses Corollary~\ref{mx:dualwall}, which also requires control of $\|E\|$, only for purely tangential data.
The normal data are estimated directly by Proposition~\ref{hyp:mixed}.

We also record a localization identity used repeatedly in Section~\ref{sec:mag_asymp}.
Whenever $(L_\#+g/n+\Gamma\mathcal R_{\mathrm D})z=h_1$ (for either Dirichlet or Neumann form domain $L_\#$),
testing against $\chi_1^2 z$ for any real Lipschitz multiplier $\chi_1$ and taking real parts yields
\begin{equation}\label{sm:cut}
 \|\chi_1 z\|_1^2+\Gamma m\|\chi_1\mathcal R_{\mathrm D}z\|_1^2
 =\sR\langle h_1,\chi_1^2 z\rangle+\|\chi_1' z\|^2+\Gamma m\|\chi_1'\mathcal R_{\mathrm D}z\|^2.
\end{equation}
Indeed, $\sR(L_\# z,\chi_1^2 z)=\|\chi_1 z\|_1^2-\|\chi_1' z\|^2$ directly, while substituting
$z=(g+mL_{\mathrm D})\mathcal R_{\mathrm D}z$ into $\sR(\mathcal R_{\mathrm D}z,\chi_1^2 z)$ (using $\sR g=0$
and the zero trace of $\mathcal R_{\mathrm D}z$) gives
$m\|\chi_1\mathcal R_{\mathrm D}z\|_1^2-m\|\chi_1'\mathcal R_{\mathrm D}z\|^2$.
This finite-interval identity requires no smallness of $n$ or $\Pi$.

\smallskip
\noindent\emph{Two negligible regimes.}
We first confirm that $\sqrt{d}\,\mathcal R_{k,\ell}=o(1)$ whenever $M\to 0$ and either (i) $m\ge m_*>0$, or
(ii) $m\to 0$ with $\Gamma m\to\infty$.

In case~(i) ($m\ge m_*$), Corollary~\ref{cor:positive}, Lemma~\ref{lem:tang}, and coercivity for large $m$
bound both the scaled normal and perpendicular inverses by $O_{m_*}(m^{-1})$, and the normal real part gives
$\sum_j\kappa_j\|LX_j\|^2\lesssim_{m_*} m^{-1}$ for unit forcing.
Substituting into the triangular correction \eqref{eq:Q}, when $\mu=M$ we use $n\|Lh\|\lesssim\sqrt{n/m}$,
while when $\nu=M$ we transfer one derivative onto the Dirichlet component of the dual tangential solution,
whose $H^1$ norm is $O((mn)^{-1/2})$. Multiplying by $\sqrt{d}\,V_*$ gives
\[
 \sqrt{d}\,\mathcal R_{k,\ell}\lesssim_{m_*} q_* m^{-1/2}+\frac{\sqrt{M}}{km}=o(1),
\]
since $a\to\infty$ as $M\to 0$ with $m=d a^2 V_*\ge m_*$.

In case~(ii) ($m\to 0$ and $\Gamma m\to\infty$), we likewise have $a\to\infty$ (as
$B^2/n\cdot m\le B^2\le a^4$). Proposition~\ref{prop:sep} bounds the scaled normal inverse by $CD$, and the
real part gives $\sum_j\kappa_j\|LX_j\|^2\lesssim D^2$. When $n\to 0$, Lemma~\ref{lem:tang} bounds the
tangential inverse by $CD$, so the correction \eqref{eq:Q} costs at most $CV_* D(1+\sqrt{n}D/a)$ in physical
units; after multiplying by $\sqrt{d}$, the second term is $O(\sqrt{V_*}n^{1/3}/a^{4/3})=o(1)$ since
$nD^3\le B^2\le a^4$. When $n$ is bounded below, Lemma~\ref{lem:tang} yields $K_t=O(1)$ and the corresponding
bound $CV_* D(1+\sqrt{n}/a)$, which again vanishes after multiplying by $\sqrt{d}$.

\subsection[Larger scaled diffusivity bounded below]{Velocity-dominated oblique estimate: \texorpdfstring{$n\ge n_*$}{n >= n*}}

We now prove the main estimate for the velocity-dominated ordering $\nu\ge\mu$.

\begin{proposition}\label{new:velocity}
Suppose $\nu=M$, $\mu=d$, $M,m\to 0$, $\Gamma\to\infty$, and $\Gamma m\le C_0$.
On oblique modes, if either $n\to 0$ or $n\ge n_*>0$, then
\[
 \sqrt{d}\,\mathcal R_{k,\ell}=o(1),\qquad \mathcal R_{k,\ell}=\sup_{\sR\lambda\ge 0}\|R_{k,\ell}(\lambda)\|.
\]
\end{proposition}

By Subsection~\ref{new:base}, it suffices to work on the imaginary axis ($\sigma=0$) with
$|\omega|\le 4\Lambda$ in the forward system, converting scaled bounds to $\sqrt{d}\,\mathcal R_{k,\ell}$ via
$\sqrt{d}\,V_*=q_* D^{-3/2}$. Notice that by Lemma~\ref{lem:tang}, the perpendicular inverse has norm at most
$CD$, and a source in its velocity equation can be measured in $(H_0^1)^*$ at cost $C\sqrt{D/n}$ (from the
real part of the adjoint perpendicular equation). We first prove Proposition~\ref{new:velocity} for
$n\ge n_*$, and then treat $n\to 0$ in the next two subsections (splitting at $\Gamma=D$).

\begin{proof}[Proof of Proposition~\ref{new:velocity} for $n\ge n_*$]
Since $n\ge n_*$ and $M\to 0$, we have $a\to\infty$. Retain the wall-corrected decomposition \eqref{mx:pair}
and \eqref{mx:corr}, writing $V_c$ for the corrected magnetic profile (called $V$ in \eqref{mx:corr}) to avoid
confusion with $V_*$, and $\mathcal N^2=\|W\|_1^2+d_c^2\|V_c\|_1^2+\sum_e|\beta_e|^2$.
Define the gain factor $H_*$ by setting $H_*=1$ in the outer window $|\omega|>2a$ or along a subsequence with
bounded $V_*$, and $H_*=V_*\min(M^{-1},\sqrt{V_*})$ along a subsequence with $V_*\to\infty$ and
$|\omega|\le 2a$. For unit normal data $J\le 1$, we claim
\begin{equation}\label{nv:gain}
 \mathcal N\lesssim (nH_*)^{-1/2},\qquad \|W\|+B\|V_c\|\lesssim\sqrt{D/H_*}.
\end{equation}

Suppose the first bound of \eqref{nv:gain} fails, and normalize by dividing by $\mathcal N$ so that
$\mathcal N=1$. The rescaled data satisfy
\[
 \|E\|_1=o\bigl(\sqrt{H_*/n}\bigr),\qquad \|f\|_1=o\bigl(\sqrt{H_*/\Gamma}\bigr),\qquad \bigl(1+\sqrt{H_*/n}\bigr)\|f\|_1=o(1),
\]
using in the growing-$H_*$ regime that $B\asymp aV_*$, $\Gamma\asymp V_*/M$, $H_*\lesssim\Gamma$, and
$H_*/B\lesssim V_*^{-1/2}$. When $H_*=1$, the wall-correction analysis starting at \eqref{mx:velscale} applies
verbatim. When $H_*\to\infty$, we have $\Lambda_e\le 3a=o(B)$: in Types~I and~II, $l_e^2\lesssim a/\Gamma$
gives $l_e^2 H_*/n\lesssim aH_*/B^2=o(1)$, so $l_e^{3/2}E(l_e t)\to 0$ locally, $f(l_e t)/\sqrt{l_e}\to 0$ in
$H^1_{\mathrm{loc}}$ (Type~I), and $l_e^2(\Gamma/\Lambda_e)\|f\|_1=o(1)$ (Type~II); in Type~III,
$\Gamma/\Lambda_e=O(1)$ implies $H_*/n\lesssim aH_*/B^2=o(1)$.
Both velocity traces therefore persist in the three limits of Section~\ref{sec:contour_mixed}.
In the degenerate Type~I case the derivative condition follows by passing in the once-integrated equation
against tests meeting the wall, as in \eqref{mx:wronsk}. The three exclusions give $\beta_e=o(1)$ at both
walls. By \eqref{mx:errors},
\begin{equation}\label{nv:corr}
 \begin{gathered}
  TW+\Gamma V_c=E+E_1,\qquad (g+mL)V_c=W+f+J_v,\\
  \|E_1\|_{H^{-1}}+\frac{\Gamma}{d_c}\|J_v\|_{H^{-1}}=o(1).
 \end{gathered}
\end{equation}
If $H_*=1$, \eqref{mx:forcing}, the summed real part, and \eqref{mx:windows} contradict $\mathcal N=1$.
If $H_*\to\infty$, put $x_0=\|W\|$ and $L_*=1+\sqrt{H_*/n}$. Pairing the first equation of \eqref{nv:corr}
with $\bar g W$, substituting the second, and using $|g|\le 3a$ and $m\|V_c\|_1\le d_c/\Gamma$ gives
\[
 x_0^2\lesssim \frac{a}{\Gamma}+\frac{a^2}{B^2}+\frac{d_c}{\Gamma}+\left(\frac{a}{\Gamma}\|E\|+\|f\|\right)x_0.
\]
If $H_*/n$ is bounded then $L_* x_0$ is bounded; otherwise multiplying by $L_*^2$ and using $aH_*/B^2=o(1)$
and $H_* a^2/(nB^2)\lesssim 1/(n\sqrt{V_*})$ yields $L_* x_0=O(1)$ as well. Therefore $(E,W)=o(1)$ and
\[
 \Gamma|(V_c,f)|\lesssim\left(1+\|E\|+\frac{a}{n}x_0\right)\|f\|_1=o(1),
\]
using $a\sqrt{H_*/\Gamma}/(nL_*)\le a/B$. The nonlocal term in the real part costs at most
$2x_0^2/n=O(1/H_*)=o(1)$, so adding the real parts in \eqref{nv:corr} contradicts
$\|W\|_1^2+d_c^2\|V_c\|_1^2=1-o(1)$. This proves the first bound of \eqref{nv:gain}.

Return to the solution for $J\le1$ and divide the corrected equations by $(nH_*)^{-1/2}$.
By the first estimate in \eqref{nv:gain}, the data and error bounds in \eqref{nv:corr} now hold with
$O(\cdot)$ in place of $o(\cdot)$. If $\Pi=\Gamma\delta\ge 1$, testing the first equation with $V_c$ and substituting
$\bar g V_c=-W-f-J_v+mLV_c$ yields $\Gamma\|V_c\|^2\lesssim 1+d_c^{-1}+\|E\|\|V_c\|$; multiplying by $\delta$
absorbs the last term at cost $C\delta H_*/B^2$ (with $\delta/d_c=\Pi^{-1/2}\le 1$).
If $\Pi\le 1$, set $r_\Gamma=1/\Gamma$. When $0\in I$, testing against $\bar g\psi_r$ (for a smooth unit
average $\psi_r$ at distance $[r_\Gamma/4,3r_\Gamma/4]$ on the longer side) gives
$|(gV_c,\psi_r)|\lesssim (r_\Gamma^{-1/2}+\sqrt{r_\Gamma}\,\|E\|)/\Gamma\lesssim\sqrt{r_\Gamma}$, while in the
second equation the errors cost $O((d_c/\Gamma)r_\Gamma^{-3/2})=O(\sqrt{r_\Gamma})$ since
$d_c\Gamma=\Pi^{3/2}\le 1$. Thus the zero extension of $W+f$ has value $O(\sqrt{r_\Gamma})$ at $0$ (trivially
if $0\notin I$). Applying \eqref{new:weight}, Hardy's inequality, and the $(H_0^1)^*\to L^2$ bound after
\eqref{mx:sc} yields
\[
 \|V_c\|\lesssim 1+\sqrt{r_\Gamma/\delta}+\delta^{-2}\frac{d_c}{\Gamma}\lesssim\Pi^{-1/2}.
\]
Restoring the $(nH_*)^{-1/2}$ factor yields the second bound of \eqref{nv:gain}.

To estimate the perpendicular variables in the inner window ($|\omega|\le 2a$), decompose $U=W+U_w$ and
$Z=\ii B V_c+Z_w$, where $(g+mL)Z_w=\ii B U_w-\ii B J_v$. Shifting only the perpendicular velocity
$q\mapsto q+Z_w/(\ii a)$ transforms the two perpendicular sources into
\[
 F_q-\frac{B}{a}W+\frac{n-m}{\ii a}LZ_w-\frac{B}{a}J_v,\qquad F_r+\frac{B}{a}\ii B V_c.
\]
From \eqref{mx:corr}, $\|Z_w\|_1\lesssim B\sum_{\mathrm{I,II}}|\beta_e|/\tau_e$ and
$\|J_v\|_{H^{-1}}\lesssim m\sum_{\mathrm{I,II}}|\beta_e|/\tau_e$, with $\tau_e\ge\delta$ in both types (since
$\max(1/\Gamma,d_c)\ge\delta$ in Type~I). Applying the velocity $(H_0^1)^*$-duality estimate $C\sqrt{D/n}$ to
the $Z_w,J_v$ terms and restoring $q$ via $\|Z_w\|\le\|Z\|+B\|V_c\|$ and Proposition~\ref{hyp:mixed} bounds
the perpendicular output by
\[
 C\left(D+\frac{B D^{3/2}}{a\sqrt{H_*}}+\frac{D^{3/2}}{a}\right).
\]
In the outer window ($|\omega|>2a$), Type~I cannot occur; the Type~II velocity profile has norm
$O(|\beta_e|)$, giving $\|U\|\lesssim n^{-1/2}$, and the imaginary part of the weak equation gives
$\|Z\|\lesssim\sqrt{\Gamma}/a$. Lemma~\ref{lem:tang} with $K_t\lesssim_{n_*,C_0}\min(D,d_c^{-1})$ (so
$\sqrt{\Gamma}\,K_t\lesssim_{n_*,C_0} D^{3/2}$) gives the perpendicular bound $C(D+D^{3/2}B/a^2+D^{3/2}/a)$.
Multiplying by $q_* D^{-3/2}$ makes every term (including the normal output) tend to zero: $q_*\to 0$,
$B\le a^2$, and in the inner window when $V_*\to\infty$, using $B=\ell V_*\le aV_*$ and $q_*=\sqrt{V_*}/a$,
\[
 \frac{q_* B}{a\sqrt{H_*}}\le \frac{V_*^{3/2}}{a\sqrt{H_*}}=\frac{1}{k}\sqrt{\frac{V_*}{H_*}}\longrightarrow 0,
\]
while for bounded $V_*$ we use $B/a\le V_*$. This finishes the case $n\ge n_*$.
\end{proof}

\subsection[Small scaled diffusivities above the frequency cutoff]{Velocity-dominated oblique estimate: \texorpdfstring{$n\to 0$}{n -> 0} with \texorpdfstring{$\Gamma\ge D$}{Gamma >= D}}

When $n\to 0$, we combine the common contour estimate of Lemma~\ref{sb:path} (row~1, $\kappa_v=n$) with the
Fourier-band machinery of Section~\ref{sec:contour_mixed}. When $\Gamma\ge D$, the whole-line Fourier
evolution \eqref{np:line} absorbs the growth ratio $1+t/\Gamma$ directly into the cubic exponential
$e^{-cm t^3}$. When $\Gamma\le D$ (treated in the next subsection), an unsplit source would incur a $\log D$
loss at the walls, so we first iterate an explicit high-frequency solver and strip a $1/\Gamma$ wall layer
before applying Lemma~\ref{sb:path}.

\begin{proof}[Proof of Proposition~\ref{new:velocity} for $n\to 0$ and $\Gamma\ge D$]
Normalize $J=D^{-1/2}$, write $\mathcal L=\log(2D)$ (allowing fixed powers $\mathcal L^C$), and take the
whole-line particular solution $X^p=(v^p,h^p)$ of \eqref{np:line}.
At each endpoint $e\in\partial I$ (with $d_e=\min_\pm|e\pm B|$ and $\Lambda_e=|e|$), we first establish the
weighted velocity trace bound
\begin{equation}\label{nv:slope}
 (d_e+N^{-1})\bigl(|v^p(e)|+|(v^p)'(e)|\bigr)\lesssim\left(1+\frac{d_e}{B}\right)\left(\frac{\Gamma}{D}\right)^{1/8}\mathcal L^C.
\end{equation}
Define the intermediate dyadic thresholds
\[
 \Xi_c=\sqrt{B/n},\qquad \Xi_h=(\Gamma D^3)^{1/4},\qquad \Xi_0=\sqrt{\frac{\min\bigl(B,\max(d_e,N^{-1})\bigr)}{n}},
\]
so that $N\le\Xi_0\le\Xi_c\le\Xi_h\le\Gamma$. The $N^{-1}$ term in \eqref{nv:slope} follows directly from the
derivative bound $\|(v^p)'\|_\infty\lesssim N\sqrt{\mathcal L}$.
On $|\xi|\le\Xi_0$, integrate the first-order frequency ODE $-U^p{}'+\mathsf A_{\mathrm F}U^p=S$ against
$e^{\ii e\xi}/\sqrt{l}$ and $e^{\ii e\xi}\ii\xi/\sqrt{l}$. Integrating by parts extracts $\ii e I-\ii B J_0$
(whose smallest singular value is $d_e$), while endpoint terms, multiplier derivatives, and shear cost
$O(\mathcal L)$, the source costs $O(\sqrt{\Xi_0/D})$, diffusion on $|\xi|\le C_1 N$ is controlled by total
dissipation \eqref{np:line}, and each intermediate band $C_1 N\le\Xi\le\Xi_0$ contributes at most
$C\sqrt{n\Xi^3}\,A_\Xi\lesssim 1+\sqrt{\Xi/D}$ by \eqref{nv:bandmetric}.

For $|\xi|>\Xi_0$, we bound $d_e\int_{\mathrm{band}}|U_v^p|\,\dd\xi\lesssim d_e A_\Xi/\sqrt{n\Xi}$ directly:
on $\Xi_0\le\Xi\le\Xi_c$ we use $d_e\le(1+d_e/B)n\Xi^2$, and on $\Xi_c\le\Xi\le c_1\Gamma$ we write
$(d_e/B)\sqrt{\Gamma/\Xi}\,A_\Xi$. Here the exponential term in \eqref{nv:bandmetric} stays bounded since
$\lambda_\Xi\Xi\ge c\Gamma/\Xi$, while the algebraic term is bounded by
\[
 C\frac{d_e}{B}\min\left\{\sqrt{\frac{\Xi}{D}},\ \sqrt{\frac{\Gamma D^2}{\Xi^3}}\right\},
\]
whose two branches meet at $\Xi=\Xi_h$ with value $(\Gamma/D)^{1/8}$.
(If $\Xi_0<C_1 N$, then $d_e\lesssim N^{-1}$ and total dissipation already covers $|\xi|\le C_1 N$.) Finally,
the tail $|\xi|>c_1\Gamma$ costs at most $C d_e\sqrt{\mathcal L}/\sqrt{n\Gamma}$ by Cauchy--Schwarz and
\eqref{np:line}. Summing over the $O(\mathcal L)$ intermediate bands (as $\Gamma\lesssim D^3$) proves
\eqref{nv:slope}.

For the magnetic wall trace, note the kernel integral bound
\begin{equation}\label{nv:magtrace}
 \int_{-\infty}^\eta m\sqrt{l(\xi)}\exp\left(-cm\int_\xi^\eta l(t)\,\dd t\right)\dd\xi\lesssim (D+|\eta|)^{-1},
\end{equation}
proved by rescaling by $D$ when $|\eta|\le 2D$, and using $l\gtrsim|\eta|^2$ on $\eta-\xi\le|\eta|/2$ together
with the cubic exponential farther out when $|\eta|>2D$ (the weight ratio $1+O((\eta-\xi)/D)$ is absorbed by
the exponential). Pairing with $|S|$ in $L^2$ gives $m|Lh^p(e)|\lesssim D^{-1}$.
Lifting both wall values of $X^0=X-X^p$ by $-\sum_e X^p(e)\phi_e$ incurs no velocity source, while in the
magnetic equation the wall combination $\ii e h^p(e)-\ii B v^p(e)=-mLh^p(e)$ (using zero trace of the magnetic
input) and the interior term $\ii(z_{\mathrm c}-e)h^p(e)\phi_e$ has derivative $O(\mathcal L)$ with
exponential decay. Since $|d_e-d_{e'}|\le 2a$ and opposite-wall derivatives decay exponentially,
\eqref{nv:slope} controls the lift slopes, and Lemma~\ref{sb:path} yields the contour energy bound
\[
 \mathcal E(X^0)\lesssim E_b:=\left(1+\frac{a}{B}\right)\left(\frac{\Gamma}{D}\right)^{1/8}\mathcal L^C.
\]

Because $X^0$ solves the homogeneous equations, contour deformation and \eqref{sb:transfer} yield
$\|U^0\|_{L^2(\mathcal B_\Xi)}\lesssim\sqrt{\Xi}\,E_b$ for all dyadic $\Xi\le K_0 D$ (increasing the exponent
of $\mathcal L$). For the restriction of $X^p$ to $I$, restricting its derivative contracts $L^2$ on adjacent
bands $|\eta|\le 4\Xi$, while the convolution kernel costs $C/|\eta|$ for $|\eta|>4\Xi$ (using the $L^\infty$
bound up to $D$ and the $L^2$ bound above $D$), and the two endpoint jumps cost $O(\sqrt{\Xi}\,\mathcal L)$.
Thus the full transform satisfies Lemma~\ref{lem:tail} with $B_\Xi\lesssim E_b$ and $J=D^{-1/2}$, giving
$A=\|X\|_1\lesssim\sqrt{D}\,E_b$ (after increasing the log power).
By velocity duality in \eqref{eq:Q}, the unit-input perpendicular correction costs
$C[D+(1+\sqrt{nD}/a)A_{\mathrm{unit}}]$, so restoring the normalization yields
\[
 \sqrt{d}\,\mathcal R_{k,\ell}\lesssim q_* D^{-1/2}+\left(\frac{\sqrt{V_*}}{a\sqrt{D}}+\frac{\sqrt{nV_*}}{a^2}\right)E_b=o(1),
\]
using $q_*(1+a/B)\lesssim 1$, $(\Gamma/D)^{1/8}\lesssim D^{1/4}$, and (for the second coefficient,
substituting $\Gamma=B^2/n$ with $B\le aV_*$ and $V_*\le a$) a net bound of $O(D^{-1/8}\mathcal L^C)$.
\end{proof}

\subsection[Small scaled diffusivities below the frequency cutoff]{Velocity-dominated oblique estimate: \texorpdfstring{$n\to 0$}{n -> 0} with \texorpdfstring{$\Gamma\le D$}{Gamma <= D}}

\begin{proof}[Proof of Proposition~\ref{new:velocity} for $n\to 0$ and $\Gamma\le D$]
Normalize $J=1$ throughout this subsection, and define
\[
 A_0=1+\frac{a}{B},\qquad R_0=C_2\Gamma\sqrt{A_0},\qquad L_0=\log(2+a\Gamma),
\]
with $C_2$ sufficiently large and fixed (allowing $R_0>D$).

\smallskip
\noindent\emph{Step 1: Iterative high/low-frequency decomposition.}
Extend the two normal data by zero, keep frequencies $|\xi|\le R_0$, and correct the boundary traces of each
low-frequency part by adding translates of $\chi(R_0(s-e))$, where $\chi$ is Schwartz with compact Fourier
support and $\chi(0)=1$. As the trace matrix tends to the identity and the omitted frequencies contribute
$O(R_0^{-1/2})$ at the endpoints by Cauchy--Schwarz, the low parts are bounded in $H^1(\RR)$ and the
high-frequency remainder $(f,g_1)$ vanishes on $\partial I$ and satisfies
\[
 \|(f,g_1)\|_1+R_0\|(f,g_1)\|\lesssim 1.
\]
On $I$, solve the explicit high-frequency auxiliary system
\begin{equation}\label{nv:strip}
 h_b=\mathcal R_{\mathrm D}g_1,\qquad nLv_b=\ii B h_b+f+\sum_{e\in\partial I} c_e\phi_e,\qquad
v_b=v_b'=0\ \text{on }\partial I,
\end{equation}
where the harmonic Gram matrix determines $c_e$ from the two moments of $Lv_b$.
Writing hats for Fourier transforms of zero extensions, we claim
\begin{equation}\label{nv:hstrip}
 \|\widehat h_b\|_\infty\lesssim R_0^{-1/2},\qquad \|sh_b\|\lesssim R_0^{-1},\qquad \|h_b\|\lesssim\sqrt{D/R_0},\qquad \|h_b\|_1\lesssim\frac{D^{3/2}}{\sqrt{R_0}}.
\end{equation}
The weighted output bound \eqref{new:weight} gives $\|sh_b\|\lesssim R_0^{-1}$.
In the scalar Fourier equation for $\chi_I h_b$, the only sources are $\widehat g_1$ (with
$\int|\widehat g_1|\lesssim R_0^{-1/2}$ by splitting at $R_0$) and the wall fluxes $m h_b'(e)$: testing
$\mathcal L_m h_b=g_1$ against $\psi_{\mathrm w}$ of Lemma~\ref{mx:walltest} (whose $L^2$ norm is
$O(\sqrt{\rho_e})=O(\sqrt{\delta})$) using $|g_1|\lesssim\sqrt{r_{\mathrm w}}$ and Cauchy--Schwarz gives
$m|h_b'(e)|\lesssim\min(\delta^{3/2},\sqrt{\delta}/R_0)$. Since the scalar Fourier kernel integrates to $O(D)$
and $D\min(\delta^{3/2},\sqrt\delta/R_0)\le R_0^{-1/2}$, this yields
$\|\widehat h_b\|_\infty\lesssim R_0^{-1/2}$. The last two bounds of \eqref{nv:hstrip} follow from
\eqref{mx:sc} when $R_0\ge D$, while for $R_0<D$ we use $\|g_1\|_\infty\lesssim R_0^{-1/2}$ in
\eqref{new:weight} to obtain $\|h_b\|\lesssim\sqrt{D/R_0}$, then differentiate (using $h_b''=0$ on $\partial I$)
and apply the scalar Neumann bound $CD$ to $g_1'-\ii h_b$.

We also have the dual pairings
\begin{equation}\label{nv:pair}
 \left|\int_I h_b u\,\dd s\right|\lesssim R_0^{-1/2}\|u\|_1,\qquad (1+\Lambda_e)\left|\int_I h_b\phi_e\,\dd s\right|\lesssim R_0^{-1/2}.
\end{equation}
For the first estimate, extend $u\in H^1(I)$ to $u_{\mathrm{ext}}\in H^1(\RR)$ by reflection and
a fixed cutoff at each end. Since $|I|\ge2$, the extension norm is uniform even for nonzero traces.
With $h_b$ extended by zero, Plancherel's identity for the bilinear pairing gives
\[
 \int_I h_b u\,\dd s
 =\int_{\RR}\widehat h_b(\xi)\widehat{u_{\mathrm{ext}}}(-\xi)\,\dd\xi .
\]
Cauchy--Schwarz with the weight $(1+\xi^2)^{-1/2}$ gives
$\|\widehat{u_{\mathrm{ext}}}\|_{L^1}\le\sqrt{\pi}\,\|u_{\mathrm{ext}}\|_{H^1(\RR)}$,
so \eqref{nv:hstrip} yields
\[
 \left|\int_I h_b u\,\dd s\right|
 \le\|\widehat h_b\|_\infty\|\widehat{u_{\mathrm{ext}}}\|_{L^1}
 \lesssim R_0^{-1/2}\|u\|_1 .
\]
For the second estimate, write $e=s+(e-s)$ and recall that $\Lambda_e=|e|$. The first term is
controlled by $\|sh_b\|$ in \eqref{nv:hstrip}, while the first estimate applies to both $u=\phi_e$
and $u=(e-s)\phi_e$. Their $H^1$ norms are uniformly bounded by the exponential decay of $\phi_e$
and its derivative away from $e$.

Subtracting the auxiliary pair \eqref{nv:strip} from the solution with high-frequency data $(f,g_1)$ leaves
the smoother feedback data $F_{\mathrm{new}}=-\mathcal G_{\mathrm D}(gLv_b)$ and $G_{\mathrm{new}}=\ii B v_b$
(since $nL^2 v_b=\ii B Lh_b+Lf$ in the interior). Splitting $v_b=v_h+v_f$ according to the two sources
(imposing $v=v'=0$ on each), the Gram inverse has bounded diagonal and $O((1+a)e^{-2a})$ off-diagonal entries,
so \eqref{nv:pair} and $|\Lambda_e-\Lambda_{e'}|\le 2a$ yield
\begin{align*}
 \|F_{\mathrm{new}}\|_{H^2}+\|\ii B v_f\|_{H^2}&\lesssim \frac{B}{n\sqrt{R_0}}+\frac{\Lambda}{nR_0}\lesssim\sqrt{\Gamma}+\sqrt{A_0}=:Q_0,\\
 \bigl|\widehat{\ii B v_h}(\xi)\bigr|&\lesssim \frac{\Gamma}{\sqrt{R_0}\,l},
\end{align*}
where $l=1+\xi^2$. The zero extension of $v_h$ has no jumps in value or first derivative, whereas the
two $H^2$ terms require an extension matching both traces. Near a left endpoint, for example, we use
$F(e-r)=3F(e+r)-2F(e+2r)$ with a fixed smooth outer cutoff. The identities $3-2=1$ and $-3+4=1$
ensure matching of the value and the derivative, respectively. The next frequency split then gives
\[
 \text{endpoint error}\ \lesssim (Q_0+\Gamma)R_0^{-3/2},\qquad
 \|\text{tail}\|_1+R_0\|\text{tail}\|\lesssim (Q_0+\Gamma)/R_0 .
\]
For the $H^2$ terms, Cauchy--Schwarz gives the factor
$(\int_{R_0}^\infty \xi^{-4}\,\dd\xi)^{1/2}$ in the endpoint error, and the $H^2$ bound controls
the tail. For $\ii Bv_h$ both estimates follow by integrating the pointwise Fourier bound above.
Since the trace corrections cost at most $C\sqrt{R_0}$ times the endpoint error in the weighted norm,
we can choose $C_2$ large enough that the next high pair costs at most $C(Q_0+\Gamma)/R_0\le 1/2$.

The residual data thus decay geometrically, and their response tends to zero by boundedness of the
normal inverse at fixed parameters (Proposition~\ref{prop:blockright}). The summed explicit pairs
retain \eqref{nv:hstrip} and satisfy $\|v_b\|_1\lesssim\sqrt\Gamma/B$ by \eqref{nv:pair}. In the
Fourier energy variable, Cauchy--Schwarz bounds the initial low source by $O(\sqrt{R_0})$ in $L^1$.
Per unit of residual data, the $H^2$ terms contribute $O(Q_0)$ and the $v_h$ terms contribute
$O(\Gamma\log(2R_0)/\sqrt{R_0})$ by integration of $l^{-1/2}$. Each trace correction costs at most
$CR_0$ times the endpoint error in $L^1$. The same bounds hold in $L^2$, so summing the geometric
series gives a whole-line source satisfying
\begin{equation}\label{nv:low}
 \operatorname{supp}S\subset[-CR_0,CR_0],\qquad \|S\|_{L^1}+\|S\|\lesssim E_b:=\bigl(\sqrt{\Gamma}\,A_0^{1/4}+\sqrt{A_0}\bigr)L_0.
\end{equation}

\smallskip
\noindent\emph{Step 2: Band-limited contour estimate, wall-strip removal, and closure.}
For the band-limited source \eqref{nv:low}, we follow the second whole-line construction of
Section~\ref{sec:contour_mixed} by solving on $\xi\ge 0$ and extending homogeneously to $[-1,0]$
before applying a smooth cutoff there. Since the evolution weight ratio on $\xi\ge 0$ is at most $1$,
we obtain
$\|U^p\|_\infty\lesssim E_b$, $\|X^p\|_\infty\lesssim E_b L_0$, and $\operatorname{supp}U^p\subset[-1,CR_0]$,
while the nonpositive-frequency residual $S_r$ satisfies $\|S_r\|_{L^1}+\|S_r\|\lesssim E_b$.
On the contour the Poisson maximal inequality bounds $f_r,g_r$ by $CE_b$ in $H^1$, while
$\|S_r\|_{L^1}$ controls their first derivatives in $L^\infty$ since $|\xi|/\sqrt{l}\le1$ and
$|e^{\ii z_{\mathrm c}\xi}|\le1$ for $\xi\le0$. Combining \eqref{nv:magtrace} with the contribution
from $[-1,0]$ gives $m|Lh^p(e)|\lesssim E_b/D$.

We next show $(d_e+N^{-1})(|v^p(e)|+|(v^p)'(e)|)\lesssim E_b L_0$.
For $|e|\le 2B$, integration by parts in the frequency equation against the two oscillatory
multipliers used for \eqref{nv:slope} extracts $\ii eI-\ii BJ_0$ with least singular value $d_e$.
Below $C_1N$ the pointwise bound controls the endpoint terms and
\[
 n\int_{|\xi|\le C_1N}(1+\xi^2)|U^p|\,\dd\xi\lesssim E_b
\]
because $nN^3=1$. The multiplier derivatives and shear cost at most $CE_bL_0$.
The unweighted integral on this first band also gives the required $N^{-1}$ estimate.
On each intermediate band $C_1 N\le\Xi\le\Xi_c$, the same integration by parts costs $O(E_b)$
after multiplication by $d_e$, since \eqref{nv:metric} gives $n\Xi^2\int_{\mathrm{band}}|U^p|\lesssim E_b$.
The unweighted integral is $O(NE_b)$ since $n\Xi^2\gtrsim N^{-1}$.
For $\Xi\gtrsim\Xi_c$, integrating the velocity ODE backward from the right edge of the band gives
\[
 \int_{\mathrm{band}}|U_v^p|\,\dd\xi\lesssim \frac{E_b+B\int_{\mathrm{band}}|U_h^p|\,\dd\xi}{n\Xi^2}\lesssim\frac{E_b}{B},
\]
using $\lambda_\Xi\gtrsim\Gamma/\Xi^2$ up to $c_1\Gamma$ and $B\Xi/(n\Xi^2)=\Gamma/(B\Xi)$ above it.
Here $d_e\le B$, and there are only $O(L_0)$ bands up to $CR_0$.
If $|e|\ge 2B$, put $A_\xi=\ii eI+l\mathcal K-\ii BJ_0$, which obeys $\|A_\xi^{-1}\|\lesssim|e|^{-1}$,
$\|A_\xi^{-1}l\mathcal K\|\lesssim 1$, and $\|(A_\xi^{-1})'\|\lesssim(|e|\sqrt{l})^{-1}$, and integrate by
parts against $e^{\ii e\xi}A_\xi^{-1}$ times $1/\sqrt{l}$ or $\ii\xi/\sqrt{l}$.

After deforming the entire remainder $X^0$, we subtract the harmonic lift $-\sum_e X^p(e)\phi_e$
on the contour. Since $L\phi_e=0$, this leaves the velocity source $Lf_r$ unchanged and gives the
new velocity slope at $e$
\[
 p_v(e)=-(v^p)'(e)+\sum_{e'\in\partial I}v^p(e')\partial\phi_{e'}(e).
\]
The coefficient at $e$ is bounded and the opposite-wall coefficient is $O(e^{-2a})$.
Combining $|d_e-d_{e'}|\le 2a$ with the weighted trace bound and $\|v^p\|_\infty\lesssim E_bL_0$ gives
$(d_e+N^{-1})|p_v(e)|\lesssim E_b L_0$. The magnetic source becomes
\[
 T_0=g_r+\sum_e(\gamma h^p(e)-\ii B v^p(e))\phi_e .
\]
Since the total low magnetic datum vanishes at the endpoints, we have
$\ii e h^p(e)-\ii Bv^p(e)=-g_r(e)-mLh^p(e)$; isolating the term $\ii(z_{\mathrm c}-e)h^p(e)\phi_e$ thus gives
\[
 \|T_0\|_1+\|\partial T_0\|_\infty\lesssim E_b L_0,\qquad
 |T_0(e)|\lesssim E_b/D.
\]

To avoid a logarithm of $D$ in the wall weight, we localize $T_0$ to strips of width $O(\Gamma^{-1})$
by a smooth cutoff equal to one within $c/\Gamma$ of each endpoint. With $T_1$ denoting this localized
source and $P_{\mathrm c}=\gamma+mL$, we solve $P_{\mathrm c}h_l=T_1$ with zero Dirichlet traces on
the contour.

We first derive the scalar output estimate by comparing $P_{\mathrm c}$ with
$P_0=-m\partial_x^2+\gamma+m$. Since $\sR\gamma=\eps\theta\ge0$ and $\sI\gamma=x$, the real-part estimate
and the imaginary-part test with $x/(\delta^2+x^2)$ in the proof of \eqref{new:weight} give
$m\|u_x\|^2\le\|P_0u\|\|u\|$ and $\delta\|u\|\lesssim\|P_0u\|$.
In the expansion of $\|P_0u\|^2$, integration by parts leaves nonnegative terms and an error bounded by
\[
 Cm\|u_x\|\|u\|\lesssim\sqrt m\,\delta^{-3/2}\|P_0u\|^2=\|P_0u\|^2.
\]
Thus $\delta\|u\|+m\|u_{xx}\|+\|\gamma u\|\lesssim\|P_0u\|$. Since $(P_{\mathrm c}-P_0)u$ costs at
most $C\eps m(\|u_{xx}\|+\|u_x\|)$, a sufficiently small fixed contour depth allows us to absorb the
difference. The resulting estimate gives injectivity and hence invertibility, since the Dirichlet
problem has index zero.

For the scalar input estimate we use bilinear transposition in $\dd z_{\mathrm c}=w\,\dd x$.
For $u,v$ with zero traces, integration by parts gives
\[
 \int_I(P_{\mathrm c}u)v\,w\,\dd x=\int_I u(P_{\mathrm c}v)\,w\,\dd x .
\]
With $u=P_{\mathrm c}^{-1}F$ and $v=P_{\mathrm c}^{-1}(\bar h/w)$, the right-hand side is $(u,h)$.
Applying the output estimate for $(\delta+|\gamma|)v$ on the left and using the uniform bounds on
$w,w^{-1}$ gives
\[
 |(u,h)|\lesssim\|F/(\delta+|\gamma|)\|\|h\|,\qquad
 \|P_{\mathrm c}^{-1}F\|\lesssim\|F/(\delta+|\gamma|)\|.
\]

On the wall strips we have $|T_1|\lesssim E_b L_0(r_{\mathrm w}+\delta)$, while
$\delta+|\gamma|\gtrsim_\eps\delta+|e|+r_{\mathrm w}$ at linear contact and $|e|\ge1$ at quadratic contact.
Since $\delta\le1/\Gamma$, it follows that
\[
 \|T_1\|\lesssim E_bL_0\Gamma^{-3/2},\qquad
 \|T_1/(\delta+|\gamma|)\|\lesssim E_bL_0\Gamma^{-1/2},
\]
and splitting the $L^1$ integral at $|x|=1/\Gamma$ via $\Gamma^{-1/2}\|h_l\|+\sqrt\Gamma\|\gamma h_l\|$ yields
\[
 \|h_l\|+\Gamma\|\gamma h_l\|\lesssim \frac{E_b L_0}{\sqrt{\Gamma}},\qquad \|h_l\|_{L^1}\lesssim \frac{E_b L_0}{\Gamma}.
\]
We next solve $nLv_l=\ii B h_l+\sum_e c_e\phi_e$ with $v_l=\partial v_l=0$ on $\partial I$ along
the contour. The harmonic Gram matrix in $\dd z_{\mathrm c}$ is invariant under deformation.
To estimate its moment data we use $|e|\le |x|+|x-e|$ and $|x|\le|\gamma|$, which give
\[
 (1+|e|)\left|\int h_l\phi_e\,\dd z_{\mathrm c}\right|
 \lesssim \|h_l\|_{L^1}+\|\gamma h_l\|.
\]
Because the opposite-wall entry of the inverse Gram matrix is $O((1+a)e^{-2a})$ and $\bigl||e|-|e'|\bigr|\le2a$,
we obtain $(1+\Lambda_e)|c_e|\lesssim BE_b L_0/\Gamma$, and the Green kernel yields
\[
 \|\gamma Lv_l\|+B\|\partial v_l\|_\infty+B\|v_l\|_1\lesssim E_b L_0,\qquad
 B\|\partial^2 v_l\|\lesssim\sqrt{\Gamma}\,E_b L_0,
\]
whence $\sqrt n\,\|\partial^2v_l\|\lesssim E_bL_0$. Since $nL^2v_l=\ii B Lh_l$, subtracting
$(v_l,h_l)$ leaves the sources $Lf_r-\gamma Lv_l$ and $T_0-T_1+\ii Bv_l$. The latter vanishes at the
endpoints. In the derivative term of \eqref{sb:pathest}, $T_0-T_1$ vanishes for $r_{\mathrm w}\le c/\Gamma$,
where integrating $B\partial v_l$ from its zero trace gives $B^2|\partial v_l|^2\lesssim r_{\mathrm w}\Gamma E_b^2L_0^2$,
while outside that strip the near-wall supremum bound costs at most a logarithm of $\Gamma$ in the squared norm.
Since $N^3=\Gamma/B^2\le\Gamma$, the factor $\sqrt{\log(2N)}$ is also controlled by $CL_0$.
Lemma~\ref{sb:path} now bounds the remaining contour energy by $CE_bL_0^C$. Adding back the harmonic
lift and $(v_l,0)$ gives the same bound for $X^0-(0,h_l)$.

For the transfer to positive frequency bands put $W(\Xi)=1+\Xi/\Gamma$. We deform the integral
of the entire function $X^0$ before splitting $X^0=X_{\mathrm{rem}}+(0,h_l)$ on the contour, so no
analytic extension of $h_l$ is needed. For $0<r=r_{\mathrm w}\le1/2$, integration from $r=1/2$ with
the weight $\rho$ gives $|X_{\mathrm{rem}}|\lesssim E_b L_0^C\sqrt{\log(2/r)}$. Thus for $\Xi\ge2$
the strip $0<r<\Xi^{-1}$ costs at most
\[
 CE_b L_0^C\,\Xi\int_0^{1/\Xi}\sqrt{\log(2/r)}\,\dd r
 \lesssim E_b L_0^C\sqrt{\log(2\Xi)}
\]
pointwise in the Fourier energy variable. On the rest of each end piece we integrate by parts
once and use $\int_{1/\Xi}^{1/2}r^{-1}\,\dd r\le\log\Xi$, while Plancherel applies on the horizontal
segment. To estimate $h_l$, we test against a unit-$L^2$ band function. For $\xi>0$ the factor
$e^{-\ii z_{\mathrm c}\xi}$ evaluates a negative-frequency function on the contour, so the Poisson
maximal inequality costs $C$ in $L^2$. Since $\sqrt l\lesssim\Xi$, we conclude that
\[
 \|U^0\|_{L^2(\Xi,2\Xi)}
 \lesssim \sqrt{\Xi}\,E_b L_0^C\sqrt{\log(2\Xi)}+\Xi E_b L_0/\sqrt\Gamma .
\]
On $[0,2]$ the same estimate with $\Xi=1$ follows from the contour $L^2$ bounds by duality.

For the first source $Lf_r$ in \eqref{sb:freq}, the identity
$\chi_I Lf_r=\chi_I f_r-(\chi_I f_r')'+\sum_e\eps_e f_r'(e)\delta_e$
adds $c_F\eps_e f_r'(e)$ to the velocity entry of $P_e$, leaving only the volume terms in
$\mathcal F_b$. In both components these terms are bounded by convolutions of $|S_r|$ with
$C\min(2a,2/|\xi-\eta|)$. On a positive band the support condition $\eta\le0$ gives
$|\xi-\eta|\ge\Xi+|\eta|$, while on a negative band we integrate the kernel over a translated
interval of length $\Xi$. Plancherel on the central interval completes the estimates
\[
 \sqrt\Xi\,\|\mathcal F_b\|_{L^2(\Xi,2\Xi)}\lesssim E_b,\qquad
 \|\mathcal F_b\|_{L^1(-2\Xi,-\Xi)}\lesssim E_b\log(2+a\Xi),
\]
and the Gram estimate yields the same coefficient bounds on both signs. Apart from $CE_bL_0^C$, the dyadic
summand in \eqref{sb:transfer} is therefore bounded by
\[
 \frac{\sqrt{\log(2J_1)}+\sqrt{J_1/\Gamma}+\log(2+aJ_1)}{1+J_1/\Gamma},
\]
which contributes $O(L_0)$ terms of size $O(L_0)$ below $\Gamma$ and $C[(L_0+j)2^{-j}+2^{-j/2}]$ for
$J_1\asymp2^j\Gamma$ above the split. The sum is $O(L_0^C)$ uniformly in the upper cutoff.
Before restriction to $I$, $U^p$ is supported in $[-1,CR_0]$. In the transform of $\chi_I X^p$,
frequencies $|\eta|\le4\Xi$ therefore cost at most $C\sqrt\Xi E_b$ by Plancherel, and the remaining
convolution for the restricted derivative costs at most $CE_b\log(2R_0)$ pointwise by integration
of $1/|\eta|$. Including the two endpoint jumps at pointwise cost $CE_b L_0$ gives $CE_b L_0$ per
normalized band, as in the argument following \eqref{nv:magtrace}.

For the explicit pairs of Step~1 we use the normalization in Lemma~\ref{lem:tail}, which divides
the $L^2$ norm on $\mathcal B_\Xi$ by $\sqrt{\Xi}$. By \eqref{nv:hstrip}, for every dyadic $\Xi\ge1$,
\[
 \frac{\|\sqrt l\,\widehat{\chi_I h_b}\|_{L^2(\mathcal B_\Xi)}}{\sqrt\Xi}
 \lesssim\frac{\Xi}{\sqrt{R_0}}
 \lesssim E_b\,\frac{\Xi}{\Gamma}\le E_b W(\Xi),
\]
since $E_b\gtrsim\Gamma/\sqrt{R_0}$. The zero extension of $v_b$ costs at most
$C\sqrt\Gamma/B$ in $H^1$. Consequently the full solution satisfies the hypothesis of
Lemma~\ref{lem:tail} with $J=1$ and $B_\Xi\lesssim E_bL_0^C W(\Xi)$.

For $\Xi\le K_0 D$, we have $\sum W(\Xi)^2\lesssim\log(2\Gamma)+(D/\Gamma)^2$ and
$\sum W(\Xi)^2/\Xi\lesssim 1+D/\Gamma^2$. Since $\sqrt{D}\,E_b D/\Gamma\gtrsim D$, \eqref{nv:tail} yields
\[
 A\lesssim \sqrt{D}\,E_b L_0^C\frac{D}{\Gamma},\qquad C_X\lesssim E_b L_0^C\left(1+\frac{\sqrt{D}}{\Gamma}\right).
\]
Bounding the perpendicular output both directly by $CD(1+(B/a)C_X)$ and via \eqref{eq:Q} by
$C[D+(1+\sqrt{nD}/a)A]$, then multiplying by $q_* D^{-3/2}$, gives
\[
 \sqrt{d}\,\mathcal R_{k,\ell}\lesssim q_* D^{-1/2}+\frac{q_* E_b L_0^C}{\Gamma}
 +D_0 E_b L_0^C\min\left\{D^{-1/2}+\Gamma^{-1},\ \sqrt{D}\,\Gamma^{-3/2}\right\}.
\]
Splitting at $D=\Gamma^{3/2}$ shows that the minimum is bounded by $2\Gamma^{-3/4}$ (for $D\ge\Gamma^{3/2}$,
$D^{-1/2}+\Gamma^{-1}\le 2\Gamma^{-3/4}$; for $D<\Gamma^{3/2}$, $\sqrt{D}\,\Gamma^{-3/2}<\Gamma^{-3/4}$).
It remains to check that both $q_*E_b/\Gamma$ and $D_0E_b\Gamma^{-3/4}$ tend to zero even after
multiplication by $L_0^C$. If $A_0$ stays bounded, then $q_*\le1$ and $E_b\lesssim\sqrt\Gamma L_0$.
Since $a\lesssim B$ and $V_*\lesssim\sqrt B$, we have $D_0\le\sqrt{V_*}\lesssim\Gamma^{1/8}$ and
$L_0\lesssim\log(2\Gamma)$, giving $D_0 E_b\Gamma^{-3/4}\lesssim\Gamma^{-1/8}\log(2\Gamma)\to0$.
If $A_0\to\infty$, then $V_*\to1$, $q_*+D_0\lesssim A_0^{-1}$ and $L_0\lesssim\log(2+A_0\Gamma)$,
so both terms are bounded by $CA_0^{-1/2}\Gamma^{-1/4}\log(2+A_0\Gamma)$. In either case the
decay absorbs any fixed power of $L_0$.
Hence $\sqrt{d}\,\mathcal R_{k,\ell}\to 0$, completing the proof of Proposition~\ref{new:velocity}.
\end{proof}
\section[The magnetic ordering and the main theorems]{Sharp imaginary-axis asymptotics for \texorpdfstring{$\mu>\nu$}{mu > nu} and proofs of Theorems~\ref{thm:main} and~\ref{new:main}}\label{sec:mag_asymp}

For $\mu=M>\nu=d$, the first three subsections rule out any contribution of order $\rho_*^{-1}$ from
$\Gamma\to\infty$, distinguishing $n\to0$ with $\Pi\to0$, $n\to0$ with $\Pi$ bounded below, and $n$ bounded
below. Bounded $\Gamma$ then leads to the coupled limiting equations defining $C_h$, after which we combine both
diffusivity orderings, prove attainment of $C_h$, and derive the sharp late-time semigroup norm.

\subsection[Vanishing coupling on the mixing scale]{Small scaled diffusivities and vanishing \texorpdfstring{$\Pi=\Gamma\delta$}{Pi = Gamma delta}}

Throughout this subsection we work on the imaginary axis ($\sigma=0$) in the conjugated adjoint system
\eqref{new:tangentdata}--\eqref{new:aux}, retaining the scaling \eqref{new:units} with $k,\ell>0$,
$I=(\omega-a,\omega+a)$ and $g=\ii s$. We use
\[
 \begin{gathered}
 \mathcal G_{\mathrm D}=L_{\mathrm D}^{-1},\quad \mathcal L_m=g+mL,\quad
 \mathcal R_j=(g+mL_j)^{-1}\quad(j=\mathrm D,\mathrm N),\\
 J_U=\mathcal G_{\mathrm D}U',\quad T=L+g/n+(2\ii/n)\mathcal G_{\mathrm D}\partial_s,\quad
 \Pi=\Gamma\delta,\quad \ell_h=(m/\Gamma)^{1/4}.
 \end{gathered}
\]

\begin{proposition}\label{new:smallmag}
Suppose $\mu=M$, $\nu=d$, $n\to 0$, and $\Pi\to 0$. Uniformly over oblique wavevectors $(k,\ell)$ and
frequencies $\sR\lambda\ge 0$ along any such sequence,
\[
 \rho_*\,\mathcal R_{k,\ell}=\min\bigl\{\sqrt{d},\ d^{2/3}M^{-7/6}\bigr\}\sup_{\sR\lambda\ge 0}\|R_{k,\ell}(\lambda)\|\longrightarrow 0.
\]
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{new:smallmag}]
By Subsection~\ref{new:base}, it suffices to consider $\sR\lambda=0$ with $|\omega|\le 4\Lambda$; here
$B\ge 1$, $\Gamma=B^2/n\to\infty$, and $\delta=\Pi n/B^2$, and all implicit constants are uniform for small
$n,\Pi$.

\smallskip
\noindent\emph{Step 1: Global energy estimate on the real interval.}
Consider the auxiliary problem
\begin{equation}\label{sm:pair}
 \begin{gathered}
  TU+\Gamma W=E_2+E_-,\qquad \mathcal L_m W=U+b,\qquad Lb=0,\\
  U=W=W'=0\qquad\text{on }\partial I,
 \end{gathered}
\end{equation}
where the first equation is tested on $H_0^1(I)$ with $E_2\in L^2$ and $E_-\in H^{-1}=(H_0^1)^*$.
Setting $\mathcal T=\sqrt{n}\,\|E_2\|+\|E_-\|_{H^{-1}}$ and
$\mathcal E_{\mathrm{aux}}=\|U\|+\sqrt{n}\,\|U\|_1+B\sqrt{m}\,\|W\|_1$, we first prove
\begin{equation}\label{sm:energy}
 \mathcal E_{\mathrm{aux}}\lesssim\mathcal T.
\end{equation}

Suppose \eqref{sm:energy} fails and normalize $\mathcal E_{\mathrm{aux}}=1$ with $\mathcal T=o(1)$.
Put $\Psi_U=L_{\mathrm N}^{-1}U$, so $J_U=\Psi_U'$, $J_U'=\Psi_U-U$, $\|\Psi_U\|_{H^2}+\|J_U\|_1\lesssim 1$,
and $J_U=0$ on $\partial I$. At each wall $e\in\partial I$, set $\Lambda_e=|e|$ and
$\rho_e=\sqrt{m/(\Lambda_e+\delta)}$. Applying Lemma~\ref{mx:walltest} to $U+b$ and absorbing the harmonic
variation gives
\begin{equation}\label{sm:walls}
 |b(e)|\lesssim\sqrt{\rho_e/n},\qquad B\|b\|_1\lesssim\sqrt{\Pi}.
\end{equation}
If $\Lambda_e\ge 1/8$, $s$ has constant sign with $|s|\gtrsim\Lambda_e$ on a fixed short end segment; testing
the imaginary part of $\mathcal L_m W=U+b$ with a squared cutoff yields
$\Lambda_e\|W\|_{\mathrm{loc}}\lesssim 1+m\|W'\|\lesssim 1$. Writing $r=\mathcal G_{\mathrm D}E_-$, the strong
equation gives $\|(U-r)''\|_{\mathrm{loc}}\lesssim n^{-1}(\Lambda_e+B^2/\Lambda_e)$ and hence
$\|(U-r)'\|_{\infty,\mathrm{loc}}\lesssim n^{-3/4}(\Lambda_e+B^2/\Lambda_e)^{1/2}$; applying the first moment
of \eqref{mx:moment} to $U-r$ and the half-moment to $r$ improves \eqref{sm:walls} to
\[
 |b(e)|\lesssim \rho_e n^{-3/4}(\Lambda_e+B^2/\Lambda_e)^{1/2}+\sqrt{\rho_e}+\rho_e\sqrt{\delta/n}\lesssim\sqrt{\delta}\qquad (\Lambda_e\ge 1/8).
\]

We next show $B^2|(W,b)|=o(1)$. For a wall column $b(e)\phi_e$ with $\Lambda_e\le 2B$, split at
$\ell_h=(m/\Gamma)^{1/4}$: inside $2\ell_h$ use $W(e)=0$, and outside $\ell_h$ test the strong equation
(multiplied by $n$) against the cut-off column, giving
\[
 C|b(e)|\left(B\ell_h^{3/2}/\sqrt{m}+\sqrt{n/\ell_h}+1+\Lambda_e\right)\lesssim \Pi^{1/8}+\sqrt{\Pi}=o(1).
\]
If $\Lambda_e>2B$, the local imaginary-part estimate up to distance $\Lambda_e/2$ yields
$\Lambda_e\|W\|_{|s-e|<\Lambda_e/4}\lesssim 1$ (pairing cost $CB^2|b(e)|/\Lambda_e=o(1)$), and on the
exponential tail the strong test (excising an $\ell_h$-strip at the opposite wall if needed) costs
$C|b(e)|e^{-c\Lambda_e}(B\ell_h^{3/2}/\sqrt{m}+\sqrt{n/\ell_h}+1+\Lambda_e)=o(1)$.

Multiplying the strong equation by $ng$ and substituting $gW=U+b-mLW$ gives
\begin{equation}\label{sm:fraction}
 P_B U=g(nE_2+nLr-nLU-2\ii J_U)-B^2 b+B^2 mLW,\qquad P_B=g^2+B^2.
\end{equation}
For $R\ge 2$, choose $\chi_R$ to vanish within distance $R$ of $\{\pm B\}$ and equal $1$ at
distance at least $2R$, with $|\chi_R'|=O(R^{-1})$. Partial fractions bound $\chi_R(g,B)/P_B$ and
its derivative by $O(R^{-1})$ and $O(R^{-2})$, respectively. Testing \eqref{sm:fraction} against
$\chi_R U/P_B$, with the quotient set to zero near the roots, bounds the two diffusion terms by
\[
 \frac C R\bigl(n\|U\|_1^2+B m\|W\|_1\|U\|_1\bigr)
 \lesssim R^{-1}(1+\sqrt{m/n}).
\]
The remaining terms are controlled by $\mathcal T=o(1)$, \eqref{sm:walls} and $\|J_U\|\lesssim1$,
so $\limsup\int_I\chi_R|U|^2\lesssim R^{-1}$. We work on bounded windows around $s=0$ if $B$ stays
bounded, and around $s_*=\pm B$ in the coordinates $s=s_*+t$ if $B\to\infty$. Extending $U,J_U$ by
zero and reflecting $\Psi_U$ gives weak $L^2$ limits of $U$ and strong local limits of $\Psi_U,J_U$.
Away from the exceptional points these limits satisfy $qU+2J_U=0$, where $q=s-B^2/s$ for finite
limiting $B$ and $q=2t$ for $B\to\infty$. Since $q$ is real, local convergence and the tail bound
give $\sI(J_U,U)\to 0$. Adding the real parts of \eqref{sm:pair} tested against $nU$ and $B^2 W$
therefore forces
\begin{equation}\label{sm:vanish}
 \sqrt{n}\,\|U\|_1+B\sqrt{m}\,\|W\|_1=o(1).
\end{equation}

\smallskip
\noindent\emph{Step 2: Crossing the resonances $s_*=\pm B$.}
In the decomposition $b=b_0+b_1$, let $b_0$ consist of the wall columns with $\Lambda_e<1/8$.
Near $s_*=\pm B$ we use nested smooth cutoffs on $|t|<1/3$, where $t=s-s_*$ and $s$ has constant
sign with $|s|\asymp B$. Since $b_0(e)=0$ at every wall in this window, the outer cutoff $\chi$
gives a zero-trace function $w=\chi(W-(U+b_0)/g)$ satisfying
\[
 \mathcal L_m w=\chi b_1+m[L,\chi]W-mL(\chi(U+b_0)/g).
\]
Here $m\|[L,\chi]W\|\lesssim\sqrt m/B$ and $\|\chi(U+b_0)/g\|_1\lesssim 1/(B\sqrt n)$.
Adding the real and signed imaginary estimates against $w$ controls
$m\|w\|_1^2+B\|w\|^2$. Absorbing the last term by the form bound yields
$B^2\|w\|\lesssim B\|b_1\|+\sqrt{m}+\sqrt{mB/n}=o(\sqrt{n})$, since
$B\|b_1\|\lesssim B\sqrt\delta=\sqrt{n\Pi}$ and $mB/n^2=\Pi^3 n/B^5$.
On the inner window, $q=s-B^2/s=2t-t^2/s$ at the current value of $B$, and $v=U-r$ obeys
\[
 nLv+\ii qv+2\ii J_U=F+S_0-\ii qr,\qquad \|F\|=o(\sqrt{n}),\qquad S_0=-\frac{B^2 b_0}{g},
\]
where $F=nE_2-B^2w$ on this window and $S_0=o(1)$ in $C^2$ with zero trace at any true wall there.
It follows that $v$ is locally $H^2$ up to that wall. To differentiate weakly, we take a smaller
cutoff $\zeta$ constant near any true wall and vanishing near the artificial endpoints, and test
against $-(\zeta\varphi)'$ for $\varphi\in H^1$ on the local interval. We use the zero traces of
$qv,J_U,S_0,qr$ together with $J_U'=\Psi_U-v-r$ and $q'-2=-q/s$. The diffusion term becomes
\[
 \begin{aligned}
 n\int Lv\,\overline{-(\zeta\varphi)'}\,\dd t
 &=n\int\bigl(\zeta v'\bar\varphi+v''(\zeta\bar\varphi)'\bigr)\,\dd t\\
 &=n\langle L_{\mathrm N}(\zeta v'),\varphi\rangle
   +n\int\zeta'(v''\bar\varphi-v'\bar\varphi')\,\dd t .
 \end{aligned}
\]
Here $L_{\mathrm N}$ acts by its $H^1$ form. Integrating $\zeta'v''$ by parts away from the wall bounds
the last integral, including its prefactor, by $Cn\|v\|_1\|\varphi\|_1$. The term
$nL_{\mathrm N}(\zeta v/s)$ has the same bound in the pairing. Consequently
\begin{equation}\label{sm:cross}
 (nL_{\mathrm N}+\ii q)Z=\zeta(-2\ii\Psi_U+S_0')-\ii\zeta q(r'-r/s)+E,\qquad Z=\zeta(v'-v/s),
\end{equation}
where $\|E\|_{(H^1)^*}\lesssim\|F\|+n\|v\|_1=o(\sqrt n)$ by \eqref{sm:vanish}.
The rough term is paired as $(F,-(\zeta\varphi)')$. This weak identity requires no trace of $F$ or
classical boundary value of $Z'$.

Let $\alpha=n^{1/3}$ and $R_q=(nL_{\mathrm N}+\ii q)^{-1}$. When the pole approaches the closure of the limiting
interval, we choose a local interval of length bounded below on which $q/t\asymp1$ and $q'$ is bounded, so that
the multiplier proofs of \eqref{new:weight} and the first two estimates in \eqref{mx:sc} apply with
$(s,m,\delta)$ replaced by $(t,n,\alpha)$. In particular, the adjoint bound
$\|R_q^*\varphi\|_1\lesssim n^{-1/2}\|\varphi\|_1$ ensures that $R_qE$ vanishes against fixed $H^1$ tests, while
the form-dual estimates yield $\|R_qE\|=o(n^{-1/6})$ and $\sqrt n\,\|R_qE\|_1=o(1)$. For the remaining error,
applying the input weight and then real parts gives
\[
 \|R_q(qf)\|+\sqrt n\,\|R_q(qf)\|_1\lesssim\|f\|,
\]
and since $r\to0$ in $H^1$, \eqref{sm:cross} implies $\|Z\|\lesssim n^{-1/6}$ and $\sqrt n\,\|Z\|_1\lesssim1$.

To isolate the singular part, compare $R_q$ with $R_2=(nL_{\mathrm N}+2\ii t)^{-1}$. In the identity
\[
 ((R_q-R_2)f,\varphi)=\bigl((\ii/s)tR_q f,tR_2^*\varphi\bigr)
\]
both weighted inverses converge strongly on strongly converging $L^2$ data, with zero extension in $L^2$
from the moving intervals. For smooth data supported away from the pole and the endpoints, substituting
$f/(\ii q)$ leaves an $O(n)$ diffusion error, so the uniform output weight in \eqref{new:weight} gives
the claim for $tR_q$ by density. The adjoint argument applies to $tR_2^*$. In particular, the principal
source $f=\zeta(-2\ii\Psi_U+S_0')$ converges strongly in $L^2$ by local compactness of $\Psi_U$ and
is uniformly bounded in $H^1$ on the local intervals. Thus $R_q-R_2$ contributes only the ordinary
difference of reciprocal multipliers, with no point mass.

At an interior pole, choose an interior cutoff $\eta$ equal to $1$ near $0$. The zero extension
of $\eta R_2 f$ solves the whole-line equation with source $\eta f+n[L,\eta]R_2 f$. For bounded
$H^1$ data the commutator term is $O(\sqrt n)$ in $L^2$ by \eqref{mx:sc}. The whole-line inverse
is one half of $((n/2)L+\ii t)^{-1}$ and has $L^2$ operator norm $O(n^{-1/3})$ by the Fourier kernel
in the proof of \eqref{mx:pole}, so the commutator contributes $O(n^{1/6})$ in $L^2$. The same
whole-line argument gives the local form limit
\[
 R_2\ \longrightarrow\ \frac{\pi}{2}\delta_0-\frac{\ii}{2}\operatorname{pv}(1/t).
\]

When a wall $t_e$ approaches $0$, both factors in the pairing may have nonzero trace. We therefore
use the approximation error estimate in the proof of Lemma~\ref{new:scalar} before imposing the
zero-product condition there. For bounded $H^1$ data $f,\varphi$, let $w_\alpha=\chi(t/\alpha)f/(2\ii t)$,
where $\chi$ is smooth, even, zero near $0$ and equal to $1$ for $|t/\alpha|\ge 2$. The Neumann form gives
\[
 \begin{aligned}
 |(R_2 f-w_\alpha,\varphi)|
 &\le \|f-2\ii t w_\alpha\|\|R_2^*\varphi\|+n\|w_\alpha\|_1\|R_2^*\varphi\|_1\\
 &\lesssim \sqrt\alpha\,\alpha^{-1/2}+n\alpha^{-3}=O(1).
 \end{aligned}
\]
In the integral of $w_\alpha\bar\varphi$, subtracting the value of $H=f\bar\varphi$ at the projection
of $0$ onto the closed local interval leaves an $O(|t|^{-1/2})$ integrand on either side. For a left
endpoint and a fixed $t_0>0$ in the local interval, oddness gives
\[
 \int_{t_e}^{t_0} \frac{\chi(t/\alpha)}{t}\,\dd t
 =\int_{|t_e|}^{t_0}\frac{\chi(t/\alpha)}{t}\,\dd t
 =\log\frac{1}{\alpha+|t_e|}+O(1).
\]
Reflection reverses the sign at a right endpoint. Since replacing the constant coefficient by
$H(t_e)$ costs $O(\sqrt{|t_e|}\log(1/(\alpha+|t_e|)))$, we obtain
\[
 (R_2 f,\varphi)=\pm\frac{f(t_e)\overline{\varphi(t_e)}}{2\ii}
                    \log\frac{1}{\alpha+|t_e|}+O(1),
\]
with the positive sign at a left wall and the negative sign at a right wall.

To apply this expansion, take $\zeta=1$ near the approaching wall and pair \eqref{sm:cross} with
$R_q^*\varphi$, where $\varphi$ is smooth and equal to $1$ there. On the left, integration by parts
keeps $(Z,\varphi)$ bounded since $v$ has zero trace. On the right, the two error sources and the
difference $R_q-R_2$ give bounded pairings by the preceding estimates. Dividing by the divergent
logarithm forces $-2\ii\Psi_U(t_e)+S_0'(t_e)\to0$ in local coordinates. Since $S_0'=o(1)$, the
limiting $\Psi_U$ vanishes at that wall.

For finite limiting $B$, put $P=s^2-B^2=-P_B$ and $u=U/s$ away from $s=0$. On the
limiting interval we have the distributional identities
\[
 Pu=-2J_U,\qquad Pu'=-2\Psi_U,\qquad (Pu')'=Pu ,
\]
where the first follows from $qU+2J_U=0$ and defines $u$ near $0$ since $P(0)=-B^2\ne0$.
The second follows from $Pu'=(Pu)'-P'u$ using $J_U'=\Psi_U-U$ and $P'u=2U$. Differentiating once
more and using $\Psi_U'=J_U$ gives the third. In a translated window when $B\to\infty$, we have
$q=2t$, so taking $P=t$ and $u=U$ gives $Pu=-J_U$, $Pu'=-\Psi_U$ and again $(Pu')'=Pu$.

At an interior resonance, the singular part of $u'$ from \eqref{sm:cross} is
\[
 -\frac{\Psi_U(s_*)}{s_*}\left(\operatorname{pv}\frac1t+\ii\pi\delta_0\right)
\]
in the finite case, with prefactor $-\Psi_U(0)$ in the translated case. Indeed, near the resonance
$v'-v/s$ tends to $s u'$ in the finite case and to $u'$ in the translated case. The principal source
$-2\ii\Psi_U$ times the local form limit above gives the displayed sign. The parenthesis equals
$\partial_t\log(t-\ii0)$. After subtracting the indicated multiple of $\log(t-\ii0)$ from $u$, the
remaining derivative is locally integrable since $\Psi_U$ is locally $C^1$, so no further jump is possible.
More explicitly, reduction of order for $(Pu')'=Pu$ at the simple zero yields an analytic solution equal to $1$ at
$t=0$ and a second solution given by that analytic factor times $\log(t-\ii0)$ plus an analytic remainder; the
singular coefficient determines the multiple of the second solution and continuity of the finite part determines
the multiple of the first, yielding analytic continuation below the pole. At resonant endpoints $\Psi_U=0$
eliminates the logarithmic branch, at regular endpoints $J_U=0$ forces $u=0$, and on infinite tails $Pu,Pu'$ are
square integrable, so Step~5 of Lemma~\ref{sb:path} applies to $\sqrt{-P}\,u$ or $\sqrt t\,u$ and forces every
local weak limit to vanish.

Localizing the test of \eqref{sm:fraction} away from $\pm B$ now shows that the local mass there
vanishes, including near $s=0$. To exclude concentration at a resonance, we test \eqref{sm:cross}
against $\zeta_1 v$ with a nonnegative cutoff $\zeta_1$ supported where $\zeta=1$. Diffusion costs
$C\sqrt n\,\|v\|_1=o(1)$ and the sources tend to zero. The contribution of $qv/s$ on $|t|<\eps$ is
$O(\eps)$ and vanishes on the complement by the preceding mass bound. Taking imaginary parts yields
\[
 -\tfrac12\int(\zeta_1q)'|v|^2\,\dd t
 =\sR\int\zeta_1 qv'\bar v\,\dd t=o(1),
\]
with no boundary term. Choosing $\zeta_1=1$ near $0$ places the support of $\zeta_1'$ where the
local mass already vanishes. Since $q'=1+B^2/s^2\ge1$, this excludes concentration and, together
with the tail bound and \eqref{sm:vanish}, contradicts $\mathcal E_{\mathrm{aux}}=1$. This proves
\eqref{sm:energy}. By homogeneity and the same localized tests, the preceding wall bounds remain
valid whenever $\mathcal E_{\mathrm{aux}}+\mathcal T$ is bounded.

\smallskip
\noindent\emph{Step 3: Local estimate near $s=0$.}
Rewrite the first equation of \eqref{sm:pair} on $|s|<2/3$ as $nLU+gU+B^2 W=S+F_0+nE_-$, absorbing $-2\ii J_U$
into $S\in H_0^1(I)$ and measuring $F_0$ only on $|s|<2/3$. Define
\[
 \mathcal J=\sqrt{n}\bigl(\mathcal T+B^{-2}\|S\|_1\bigr)+n^{-1/2}\|F_0\|_{|s|<2/3}.
\]
For a fixed real cutoff $\chi=1$ on $|s|\le 1/4$ and supported on $|s|<1/2$, we prove
\begin{equation}\label{sm:local}
 \sqrt{n}\,\|\chi U\|_1+B\sqrt{m}\,\|\chi W\|_1+\sqrt{n/\delta}\,\|b\|_1\lesssim\mathcal J.
\end{equation}
To remove the algebraic part of the source, let $C=gS/P_B$ and $C_0=S/P_B$ on the support of $\chi$,
with a smooth cutoff inside $|s|<2/3$. Both have $H^1$ norm $O(B^{-2}\|S\|_1)$. Write $u=U-C$,
$w=W-C_0$ and $K_c=\sqrt{n}\,\|\chi u\|_1+B\sqrt{m}\,\|\chi w\|_1$. By \eqref{mx:sc} and
\eqref{sm:energy},
$B\sqrt{m}\,\|W\|\lesssim\sqrt{\Gamma}\,\delta\mathcal T\lesssim\sqrt{n}\,\mathcal T$.
For a wall with $|e|<1/8$, we apply Lemma~\ref{mx:walltest} using
$|U|\le\sqrt{|s-e|}\,\|(\chi U)'\|$ on $|s-e|<1/8$ and $|U|\lesssim |s-e|\|U\|_1$ beyond.
Together with the bound for $\Lambda_e\ge 1/8$ this gives
\begin{equation}\label{sm:localwall}
 \|b\|_1\lesssim\sqrt{\delta/n}\,(K_c+\mathcal J).
\end{equation}
Testing $nLu+gu+B^2 w=F_0+nE_--nLC$ and $(g+mL)w-u=b-mLC_0$ against $\chi^2 u$ and $B^2\chi^2 w$ and adding
real parts cancels the coupling and yields $K_c^2\lesssim\mathcal J^2+B^2|\sR(w,\chi^2 b)|$.
Within $2\ell_h$ of $\partial I$, $B^2|(w,\chi^2 b)|$ costs $CB\ell_h^{3/2}\|b\|_1 K_c/\sqrt{m}$; outside
$\ell_h$, pairing the exact identity $P_B w=F_0+nE_--nLU+gb-gmLW$ against $\eta_h B^2\chi^2 b/P_B$ (where
$\eta_h$ rises on $[\ell_h,2\ell_h]$ and the $gb$ term is purely imaginary) costs
$C\sqrt{n/\ell_h}\,\|b\|_1(K_c+\mathcal J)$. Since $B\ell_h^{3/2}/\sqrt{m}=\sqrt{n/\ell_h}$,
\eqref{sm:localwall} bounds both by $C\Pi^{1/8}(K_c+\mathcal J)^2$, whose absorption proves \eqref{sm:local}.

For $z=(1-\chi)U$, \eqref{new:weight} gives $\|\mathcal R_{\mathrm D}z\|\lesssim\|U\|$ and
$\|(\mathcal R_{\mathrm D}z)'\|\lesssim\|U\|_1+\delta^{-1}\|U\|$ (applying the Neumann inverse to
$z'-\ii\mathcal R_{\mathrm D}z$). Combining \eqref{new:value} on $\chi U$ with \eqref{mx:sc} on $b$ therefore
reduces the weak $H^1$ output to the single point evaluation $|U(0)|$:
\begin{equation}\label{sm:out}
 \delta^{3/2}\|W\|_1\lesssim |U(0)|+\sqrt{\delta/n}\,\mathcal J.
\end{equation}

\smallskip
\noindent\emph{Step 4: Point evaluation and the bilinear virial identity.}
Put $A_m=L+g/n+\Gamma\mathcal R_{\mathrm D}$ (with subscript $\mathrm D$ or $\mathrm N$ denoting the form
domain of $L$). For unit tangential data $(f,f_r)$, \eqref{new:tangentdata} reads
$A_{m,\mathrm N}Q_{\mathrm{tan}}=h_f=\sqrt{\delta}\,\mathcal R_{\mathrm D}f+(\sqrt{\delta}/(\ii B))f_r$ and
$\phi=(L_{\mathrm N}+g/n)Q_{\mathrm{tan}}-(\sqrt{\delta}/(\ii B))f_r$.
When $0\in I$, let $X\in H_0^1(I)$ solve $A_{m,\mathrm D}X=\delta_0$.
This solution exists and is unique by coercivity, since
\[
 \sR\langle A_{m,\mathrm D}z,z\rangle
 =\|z\|_1^2+\Gamma m\|\mathcal R_{\mathrm D}z\|_1^2
 \qquad (z\in H_0^1(I)).
\]
All estimates involving $X$ assume $0\in I$. The unqualified bounds for $Q_{\mathrm{tan}}$ hold on
every translated interval. We will prove
\begin{align}
 \|Q_{\mathrm{tan}}\|_1&\lesssim\Gamma^{-1/2},\qquad \|Q_{\mathrm{tan}}\|+\|sQ_{\mathrm{tan}}\|\lesssim\Gamma^{-3/2}+\sqrt{\delta},\notag\\
 \|Q_{\mathrm{tan}}\|_{|s|<2/3}&\lesssim\Gamma^{-3/2}+\sqrt{\delta/\Gamma},\label{sm:q}\\
 \|X\|_1&\lesssim\Gamma^{-1/2},\qquad \|X\|+\|sX\|_1\lesssim\Gamma^{-3/2},\qquad \|X\|_{L^1}\lesssim\Gamma^{-7/4}.\label{sm:x}
\end{align}
First, the tangential inverse and real parts give $\|Q_{\mathrm{tan}}\|_1\lesssim\Gamma^{-1/2}$,
$\|\phi\|\lesssim\delta^{-1/2}$, and $\sqrt{m}\,\|\phi\|_1\lesssim 1$.
When $0\in I$, we average $z=g\mathcal R_{\mathrm D}z+mL\mathcal R_{\mathrm D}z$ on the longer side
of $0$ at distances between $\delta$ and $2\delta$. We scale a fixed smooth signed window of integral
one and vanishing first moment, so the $g$ term is unchanged on subtracting
$(\mathcal R_{\mathrm D}z)(0)$ from $\mathcal R_{\mathrm D}z$. Since the window derivative costs
$O(\delta^{-3/2})$ in $L^2$, this gives
\[
 |z(0)|\lesssim\sqrt{\delta}\,\|z\|_1+\sqrt{m}\,\|\mathcal R_{\mathrm D}z\|_1 .
\]
Using $\|X\|_1^2+\Gamma m\|\mathcal R_{\mathrm D}X\|_1^2\le|X(0)|$ and $\Gamma\delta\le1$ proves
$\|X\|_1\lesssim\Gamma^{-1/2}$ and $|X(0)|\lesssim\Gamma^{-1}$.
Averaging $\mathcal L_m\phi+\Gamma Q_{\mathrm{tan}}=\sqrt{\delta}\,f$ on the same scale gives
$\Gamma|Q_{\mathrm{tan}}(0)|\lesssim1+\Gamma\sqrt\delta\,\|Q_{\mathrm{tan}}\|_1\lesssim1$.

Differentiating the Dirichlet inverse produces endpoint terms. Indeed, for $z\in H^1(I)$ the equation
for $y=\mathcal R_{\mathrm D}z$ gives $y\in H^3(I)$ and $my''(e)=-z(e)$ since $y(e)=0$. We therefore
decompose $y'$ as
\[
 y'=\mathcal R_{\mathrm N}(z'-\ii y)+v,\qquad
 \mathcal L_m v=0,\qquad mv'(e)=-z(e)
\]
with the same coordinate derivative at both ends.
To bound $v(e)$, we take a smooth nonnegative unit average $\xi$ of width comparable to $\rho_e$,
supported at distance comparable to $\rho_e$ inside the interval, with $|\int g\xi|\gtrsim\Lambda_e+\delta$.
For $|e|\gg\delta$ this follows from constant sign on the support. When $|e|=O(\delta)$, we have
$\rho_e\asymp\delta$, so at least one of two translates $\xi_1,\xi_2$ separated by $c\rho_e$ works
since $|\int g(\xi_1-\xi_2)|=c\rho_e$. Scaling a fixed bump gives $\|\xi\|\lesssim\rho_e^{-1/2}$
and $\|\xi'\|\lesssim\rho_e^{-3/2}$. Testing the homogeneous equation against $\xi$ yields
\[
 \begin{aligned}
 |v(e)|\left|\int g\xi\right|
 &\le\left|\int g(v-v(e))\xi\right|
       +m\|v'\|\|\xi'\|+m\|v\|\|\xi\|\\
 &\lesssim(\Lambda_e+\delta)\sqrt{\rho_e}\,\|v\|_1 ,
 \end{aligned}
\]
since $m\rho_e^{-3/2}=(\Lambda_e+\delta)\sqrt{\rho_e}$. With $|v(e)|\lesssim\sqrt{\rho_e}\,\|v\|_1$
thus established, integration by parts and the real part give
\[
 m\|v\|_1^2=\sR[mv'\bar v]_{\omega-a}^{\omega+a}
 \le\sum_e|z(e)v(e)|,\qquad
 m\|v\|_1\lesssim\sum_e\sqrt{\rho_e}\,|z(e)|.
\]
Combining this with $m\|\mathcal R_{\mathrm N}\|_{L^2\to H^1}\lesssim m\delta^{-2}=\delta$ from
\eqref{mx:sc} and $Ly=y-y''$ yields
\begin{equation}\label{sm:lr}
 m\|L\mathcal R_{\mathrm D}z\|\lesssim\delta(\|z\|_1+\|\mathcal R_{\mathrm D}z\|)+\sum_{e\in\partial I}\sqrt{\rho_e}\,|z(e)|.
\end{equation}
For either $z=X$ or $z=Q_{\mathrm{tan}}$ with $0\in I$, the input weight in \eqref{new:weight}
and Hardy's inequality for $z-z(0)$ on each side of $0$ give
\[
 \|\mathcal R_{\mathrm D}z\|
 \lesssim\|z'\|+\delta^{-1/2}|z(0)|
 \lesssim\delta^{-1/2}/\Gamma,
\]
using $\Gamma\delta\to0$. Also $X(e)=0$ and
$|Q_{\mathrm{tan}}(e)|\lesssim\Gamma^{-1}+\Gamma^{-1/2}\min(1,\sqrt{\Lambda_e})$ on such intervals.
We have $\sqrt{\rho_e}\le\sqrt\delta$ and $\sqrt{\rho_e}\min(1,\sqrt{\Lambda_e})\le\delta^{3/4}$.
For general intervals use $\sqrt\delta\,\|\mathcal R_{\mathrm D}Q_{\mathrm{tan}}\|\lesssim
\|Q_{\mathrm{tan}}\|_1$ from \eqref{mx:sc} and the ordinary trace bound. Thus \eqref{sm:lr} gives
\begin{equation}\label{sm:lrx}
 \begin{aligned}
  m\|L\mathcal R_{\mathrm D}Q_{\mathrm{tan}}\|
    &\lesssim\sqrt{\delta/\Gamma} &&\text{on every } I,\\
  m\|L\mathcal R_{\mathrm D}Q_{\mathrm{tan}}\|
    &\lesssim\frac{\sqrt{\delta}}{\Gamma}+\frac{\delta^{3/4}}{\sqrt{\Gamma}} &&(0\in I),\\
  m\|L\mathcal R_{\mathrm D}X\|
    &\lesssim\frac{\sqrt{\delta}}{\Gamma} &&(0\in I).
 \end{aligned}
\end{equation}
Let $\zeta=1$ on $|s|\le2/3$ and vanish for $|s|\ge3/4$. Taking imaginary parts of the equations for
$z=X,Q_{\mathrm{tan}}$ against $s\zeta^2 z$, and using $s\mathcal R_{\mathrm D}z=-\ii(z-mL\mathcal R_{\mathrm D}z)$,
$s^2/n\le9\Gamma/16$ on $\operatorname{supp}\zeta$, and $\|s\mathcal R_{\mathrm D}f\|\lesssim1$, we obtain
\[
 \|\zeta z\|\lesssim \Gamma^{-1}(\|z'\|+\sqrt\delta)+m\|L\mathcal R_{\mathrm D}z\|,
\]
where the source term $\sqrt\delta$ is absent for $X$. By \eqref{sm:lrx}, this yields the local estimate in
\eqref{sm:q} together with $\|\zeta X\|\lesssim\Gamma^{-3/2}$.

For the global bounds, split $Q_{\mathrm{tan}}=Q_f+Q_r$ according to $f$ and $f_r$. Real parts give
$\|Q_r\|_1\lesssim\sqrt\delta/B$, and taking imaginary parts against $sQ_r$ gives
\[
 \|sQ_r\|^2/n\lesssim (\sqrt\delta/B)\|sQ_r\|+(1+\Gamma)\|Q_r\|_1^2.
\]
For $X$ and $Q_f$ we use \eqref{sm:cut} first with a smooth cutoff $\theta$ vanishing for $|s|\le1/4$
and equal to $1$ for $|s|\ge1/2$, and then with $\chi_1=s$. The Hardy estimate above for $X$ and
$\sqrt\delta\,\|\mathcal R_{\mathrm D}Q_f\|\lesssim\|Q_f\|_1$ on every translated interval yield
\[
 \sqrt{\Gamma m}\|\mathcal R_{\mathrm D}X\|\lesssim\delta/\sqrt\Gamma,\qquad
 \sqrt{\Gamma m}\|\mathcal R_{\mathrm D}Q_f\|\lesssim\delta ,
\]
while for $Q_f$ the forcing obeys $\|s\sqrt\delta\,\mathcal R_{\mathrm D}f\|\lesssim\sqrt\delta$. In particular,
the first test for $Q_f$ gives
\[
 \|\theta Q_f\|_1^2\lesssim
 \sqrt\delta\,\|\theta Q_f\|+\|\theta'Q_f\|^2+\Gamma m\|\theta'\mathcal R_{\mathrm D}Q_f\|^2 ,
\]
where the local bound on $Q_{\mathrm{tan}}$ and the estimate for $Q_r$ control $\|\theta' Q_f\|$.
For $X$ both source pairings vanish because the multipliers vanish at $0$. In the second test
$\|\chi_1'z\|$ is precisely the global $L^2$ norm obtained in the first step, while the source
for $Q_f$ costs at most $C\sqrt\delta\,\|sQ_f\|$. Together these estimates prove \eqref{sm:q}
and the middle bound in \eqref{sm:x}.

For the $L^1$ estimate on $X$, let $y=\mathcal R_{\mathrm D}X$, so $\|y\|\lesssim\delta^{-1/2}/\Gamma$
by the Hardy estimate. Since $X$ has zero trace, $y'$ satisfies the homogeneous Neumann condition and
\eqref{new:weight} gives $\|sy'\|\lesssim\|X'\|+\|y\|$. Taking the real part of the equation for $y'$
against $s^2\zeta^2 y'$ gives
\[
 m\|s\zeta y'\|_1^2\le
 (\|X'\|+\|y\|)\|s\zeta^2\|_\infty\|sy'\|+m\|(s\zeta)'y'\|^2.
\]
Since $|(s\zeta)'|\lesssim1$ and $\sqrt m\,\|y\|_1\lesssim\Gamma^{-1}$ by coercivity, we obtain
\[
 m\|s\zeta Ly\|\lesssim\sqrt m(\|X'\|+\|y\|)+m\|y'\|\lesssim\delta/\Gamma.
\]
In the imaginary part of the $X$-equation tested against $s^3\zeta^2 X$, the derivative term costs
$C\|sX'\|\|s\zeta X\|$ since $|(s^3\zeta^2)'|\lesssim s^2|\zeta|$. On the support of $\zeta$ we have
$\Gamma-s^2/n\ge7\Gamma/16$, whence
\[
 \|s\zeta X\|\lesssim\Gamma^{-1}\|sX'\|+m\|s\zeta Ly\|\lesssim\Gamma^{-2}.
\]
This improves the bound on $\operatorname{supp}\theta'$, so \eqref{sm:cut} and $\|sy\|\lesssim\|X\|$
give $\|\theta X\|_1\lesssim\Gamma^{-2}+\sqrt{\Gamma m}\|X\|\lesssim\Gamma^{-2}$. Taking $\chi_1=s\theta$
now gives $\|sX\|\lesssim\Gamma^{-2}$. Splitting the $L^1$ integral at radius $R$ and optimizing
$\sqrt R\|X\|+R^{-1/2}\|sX\|$ proves
$\|X\|_{L^1}\lesssim\|X\|^{1/2}\|sX\|^{1/2}\lesssim\Gamma^{-7/4}$.

For $0\in I$ we estimate $\int X\phi$ by a bilinear virial identity. At fixed parameters,
$Q_{\mathrm{tan}}\in H^2(I)$ has Neumann trace, whereas $X$ is piecewise $H^2$ with
$X'(0+)-X'(0-)=-1$. Thus $sQ_{\mathrm{tan}}'\in H_0^1(I)$ vanishes at $0$, and $sX'\in H^1(I)$
is continuous there. We pair $A_{m,\mathrm D}X=\delta_0$ bilinearly with $sQ_{\mathrm{tan}}'$ and
$A_{m,\mathrm N}Q_{\mathrm{tan}}=h_f$ with $sX'$. The point mass contributes zero, so adding the
identities and integrating by parts on the two sides of $0$ gives
\begin{align*}
 \int_I \bigl[X'(sQ_{\mathrm{tan}}')'+Q_{\mathrm{tan}}'(sX')'\bigr]\,\dd s
 &=\int_I \bigl[2X'Q_{\mathrm{tan}}'+s(X'Q_{\mathrm{tan}}')'\bigr]\,\dd s\\
 &=\int_I X'Q_{\mathrm{tan}}'\,\dd s,\\
 \int_I (1+g/n)\bigl[XsQ_{\mathrm{tan}}'+Q_{\mathrm{tan}}sX'\bigr]\,\dd s
 &=-\int_I (1+2g/n)XQ_{\mathrm{tan}}\,\dd s.
\end{align*}
In the nonlocal term
$\Gamma\int(\mathcal R_{\mathrm D}X\cdot sQ_{\mathrm{tan}}'+\mathcal R_{\mathrm D}Q_{\mathrm{tan}}\cdot sX')$,
substituting $s\mathcal R_{\mathrm D}z=-\ii(z-mL\mathcal R_{\mathrm D}z)$ cancels the leading $O(\Gamma)$
contribution identically because
$-\ii\Gamma\int(XQ_{\mathrm{tan}}'+Q_{\mathrm{tan}}X')=-\ii\Gamma\int(XQ_{\mathrm{tan}})'=0$.
Rearranging yields
\begin{align*}
 \int_I X\left(L_{\mathrm N}+\frac{g}{n}\right)Q_{\mathrm{tan}}\,\dd s
 &=\int_I \left(2+\frac{3g}{n}\right)XQ_{\mathrm{tan}}\,\dd s+\int_I h_f sX'\,\dd s\\
 &\quad -\ii\Gamma m\int_I\bigl((L\mathcal R_{\mathrm D}X)Q_{\mathrm{tan}}'+(L\mathcal R_{\mathrm D}Q_{\mathrm{tan}})X'\bigr)\,\dd s.
\end{align*}
Using $|\int h_f sX'|\le\sqrt{\delta}(\|s\mathcal R_{\mathrm D}f\|\|X'\|+B^{-1}\|f_r\|\|sX'\|)$,
\eqref{sm:q}--\eqref{sm:lrx}, and $n\Gamma=B^2\ge 1$, we obtain
\begin{equation}\label{sm:virial}
 \left|\int_I X\phi\,\dd s\right|\lesssim\Gamma^{-2}+\sqrt{\delta/\Gamma}+\delta^{3/4}.
\end{equation}
Moreover, $\Gamma\bigl|\int X\mathcal R_{\mathrm D}b\bigr|\lesssim\|b\|_1$: transpose $\mathcal R_{\mathrm D}$
onto $X$, use $\|\mathcal R_{\mathrm D}X\|\lesssim\delta^{-1/2}/\Gamma$ on $|s|<\delta$, substitute
$(X-mL\mathcal R_{\mathrm D}X)/g$ on $|s|>\delta$ (controlling $mL\mathcal R_{\mathrm D}X$ by \eqref{sm:lrx}),
extend $Xb$ by zero across the endpoints using $X|_{\partial I}=0$, subtract the central value $(Xb)(0)$ on
the full symmetric annulus $\delta<|s|<\Gamma^{-1}$ (costing $C\Gamma^{-1/2}\|Xb\|_1$), and bound
$|s|\ge\Gamma^{-1}$ by $C\sqrt{\Gamma}\,\|X\|\|b\|_\infty$.

\smallskip
\noindent\emph{Step 5: Return to the physical norm.}

By \eqref{new:units}, the multiplier converting scaled resolvent outputs to the normalized physical norm is
$\min\{q_*\delta^{3/2},(A_{\mathrm{mag}}a/B)\delta^2\}$, and we have the geometric bounds
$q_*\Lambda/B\lesssim 1$, $D_0/B\lesssim 1$, $D_0\lesssim\sqrt{B}$, and $A_{\mathrm{mag}}\lesssim\Gamma^{7/6}$
(from $a=kV_*$, $B=\ell V_*$, $V_*\le 1+\ell$, and $V_*^2\lesssim B$).

For pure normal unit input $(F,F_U^0)$, \eqref{mx:elim} yields \eqref{sm:pair} for $U_1=F+\ii BU$ and $W_1=Z$
with right-hand side $TF+\ii BF_U^0/n$. Putting $LF$ in $E_-$ and the rest in $E_2$ gives
$\mathcal T\lesssim\Lambda/\sqrt{n}$; taking $S=gF+2\ii\mathcal G_{\mathrm D}F'+\ii BF_U^0-2\ii J_{U_1}$ and
$F_0=0$ in \eqref{sm:local} gives $\mathcal J\lesssim\Lambda$.
For $0\in I$, testing $A_{m,\mathrm D}U_1=TF+\ii BF_U^0/n-(2\ii/n)J_{U_1}-\Gamma\mathcal R_{\mathrm D}b$
bilinearly against $X$ via \eqref{sm:x} and $\|J_{U_1}\|_\infty\lesssim\|U_1\|$ yields
\[
 |U_1(0)|\lesssim \Gamma^{-1/2}+\frac{\Gamma^{-3/2}\Lambda}{n}+\frac{\Gamma^{-7/4}\Lambda}{n^{3/2}}+\sqrt{\frac{\delta}{n}}\,\Lambda
\]
(and $U_1(0)=0$ if $0\notin I$). Multiplying by $q_*$ gives $O(\sqrt{\Pi}+\sqrt{n}+n^{1/4})=o(1)$, so
\eqref{sm:out} bounds $W_1$, while $\|U\|_1\lesssim(1+\Lambda/n)/B$ handles the strong normal output.

For pure tangential unit input $(f,f_r)$, \eqref{new:shift} yields \eqref{sm:pair} for
$Y=a\sqrt{\delta}\,P_m/\ii$, $W=-a\sqrt{\delta}\,Z/B$, and $b=-a\sqrt{\delta}\,b_Z/B$ with
$E=(1-m/n)\phi+(\sqrt{\delta}/n)\mathcal G_{\mathrm D}f$. Assigning
$(1-m/n)L_{\mathrm N}Q_{\mathrm{tan}}$ to $E_-$ gives
$\mathcal T\lesssim\Gamma^{-1/2}+\sqrt{\delta/n}=(\sqrt{n}+\sqrt{\Pi})/B$ by \eqref{sm:q}.
In \eqref{sm:local} we take $S=-2\ii J_Y+\sqrt{\delta}\,\mathcal G_{\mathrm D}f$ and
$F_0=(1-m/n)(gQ_{\mathrm{tan}}-n\sqrt{\delta}\,f_r/(\ii B))$. Here $B\mathcal T=o(1)$ and
$\|S\|_1\lesssim\mathcal T+\sqrt\delta$, while the local bound in \eqref{sm:q} gives
\[
 (B/n)\|F_0\|_{|s|<2/3}\lesssim\sqrt n/B^2+\sqrt{\delta/n}+\sqrt\delta=o(1).
\]
It follows that $\mathcal J=o(\sqrt{n}/B)$.
Testing against $X$ when $0\in I$ and invoking \eqref{sm:virial} yields
\[
 |Y(0)|\lesssim \Gamma^{-2}+\sqrt{\delta/\Gamma}+\delta^{3/4}+\frac{\Gamma^{-3/2}\sqrt{\delta}}{n}+\frac{\Gamma^{-7/4}\mathcal T}{n}+\sqrt{\frac{\delta}{n}}\,\mathcal J.
\]
For $W$, the physical multiplier in \eqref{sm:out} is $A_0=\min(A_{\mathrm{mag}},D_0/\sqrt{\delta})$, which
satisfies
\[
 A_0\frac{\Gamma^{-7/4}\mathcal T}{n}\lesssim \frac{A_{\mathrm{mag}}\Gamma^{-9/4}}{n}+\frac{D_0\Gamma^{-7/4}}{n^{3/2}}\lesssim\Gamma^{-1/12}+\frac{D_0 n^{1/4}}{B^{7/2}}=o(1),
\]
and every other term vanishes after multiplying by $A_0$ (using $D_0/\sqrt{\Gamma}\to 0$,
$D_0\delta^{1/4}\lesssim(\Pi n)^{1/4}$, and $D_0\mathcal J/\sqrt{n}=o(1)$).
The strong normal output costs at most $C(\|Y\|_1+\|\phi\|)/(a\sqrt{\delta})$ and both tangential outputs cost
$O(\delta^{-1})$, all of which vanish after multiplying by $q_*\delta^{3/2}$ by \eqref{sm:energy}.
This proves Proposition~\ref{new:smallmag}.
\end{proof}

\subsection[Contour estimate away from vanishing coupling]{Contour estimate for bounded-below \texorpdfstring{$\Pi\ge c_0$}{Pi >= c0}}

We next treat $n\to 0$ with $\Pi=\Gamma/D=\Gamma\delta\ge c_0>0$, narrowing any sequence retaining a positive
normalized resolvent norm to the single residual window $|\omega|\le 2a$, $V_*\to\infty$, and $\Pi<V_*$.
Set $\mathcal L=\log(2D)$ and $\mathcal R(\omega)=\|R_{k,\ell}(\ii\omega/V_*)\|$.

\begin{proposition}\label{new:paths}
Let $\mu=M$, $\nu=d$, $n\to 0$, $\Gamma m\le C_0$, and $\Pi\ge c_0>0$ for fixed $c_0,C_0>0$. Put
\[
 K_t=\min\bigl(D,\ N+D/\sqrt{\Pi}\bigr),\qquad E(G)=1+(DG)^{1/4}+\sqrt{D/N}\,\Pi^{-1/8}.
\]
Then for $|\omega|\le 2a$,
\begin{equation}\label{np:inner}
 \sqrt{d}\,\mathcal R(\omega)\lesssim \mathcal L^C E(3a)\left(\frac{q_*}{\sqrt{D}}+\frac{\sqrt{nV_*}}{a^2}\frac{K_t}{D}\right),
\end{equation}
and for $2a<|\omega|\le 4\Lambda$,
\begin{equation}\label{np:outer}
 \sqrt{d}\,\mathcal R(\omega)\lesssim \mathcal L^C E(5\Lambda)\left(\frac{q_*}{\sqrt{D}}+\frac{D_0}{a\sqrt{D}}\right).
\end{equation}
In particular, $\sqrt{d}\,\mathcal R(\omega)\to 0$ throughout $|\omega|>2a$, and also on $|\omega|\le 2a$
whenever either $V_*$ stays bounded or $\Pi\ge V_*$. Any sequence retaining a positive lower bound must
therefore, along a subsequence, satisfy $|\omega|\le 2a$, $V_*\to\infty$, and $\Pi<V_*$.
\end{proposition}

\begin{proof}
We use the original triangular system here, so the velocity component of the normal pair has diffusivity $m$.
Normalize the scaled input to $J=D^{-1/2}$ and take the whole-line particular solution $X^p=(v^p,h^p)$ of
\eqref{np:line} (applicable since $\Gamma\ge c_0 D$), which obeys $\|X^p\|_\infty\lesssim\mathcal L$ and
$\|(v^p)'\|_\infty\lesssim D\sqrt{\mathcal L}$.

We first establish the magnetic wall trace estimate
\begin{equation}\label{np:trace}
 N\|nLh^p\|_\infty\lesssim\mathcal L^C\bigl(1+\sqrt{D/N}\,\Pi^{-1/8}\bigr).
\end{equation}
Inverting the Fourier transform costs $Nn\int\sqrt{l}\,|U_h^p|\,\dd\xi$.
The range $|\xi|\lesssim N$ is controlled directly by \eqref{np:line}.
On each intermediate dyadic band $C_1 N\le\Xi\le c_1\Gamma$, apply the $\kappa_h=n$ version of
\eqref{nv:metric}--\eqref{nv:bandmetric} (with $n\Xi^2$ on $U_h^p$ and
$\lambda_\Xi=m\Xi^2+\min(n\Xi^2,\Gamma/\Xi^2)$ on $U_v^p$); Cauchy--Schwarz bounds each band's contribution by
\[
 C\sqrt{\Xi/N}\bigl((D\lambda_\Xi)^{-1/2}+\exp(-c\lambda_\Xi\Xi)\bigr).
\]
For $\Xi\le\sqrt{B/n}$ this is $O(1)$ (as $nN^3=1$). For $\Xi>\sqrt{B/n}$, the algebraic term is at most
$C\min\{\Xi^{3/2}/\sqrt{ND\Gamma},\ D/\sqrt{N\Xi}\}\le C\sqrt{D/N}\,\Pi^{-1/8}$ (matching at
$\Xi=(\Gamma D^3)^{1/4}$), while $\lambda_\Xi\Xi\gtrsim(\Xi/D)^3+\Gamma/\Xi\gtrsim\Pi^{3/4}$ absorbs
$\sqrt{\Xi/D}\,\Pi^{1/8}$ in the exponential. There are $O(\mathcal L)$ intermediate bands since
$\Gamma m\le C_0$. Above $c_1\Gamma$, integrating the $U_h^p$-equation backward from the right edge of each
band (diagonal real part $\ge cn\Xi^2$) gives
$\int_{\mathrm{band}}|U_h^p|\lesssim(n\Xi^2)^{-1}(1+\sqrt{\Xi/D}+B\sqrt{\mathcal L}/\sqrt{m\Xi})$; multiplying
by $Nn\Xi$ and summing yields $C(N/\Gamma+N/\sqrt{\Gamma D}+\sqrt{\mathcal L}\sqrt{D/N}/\Pi)$, proving
\eqref{np:trace}.

Now set $G=3a$ in the inner window and $G=5\Lambda$ in the outer window, so $\Lambda_e=|e|\le G$.
For $X^0=X-X^p$, harmonically lift the boundary values via $-\sum_e X^p(e)\phi_e$ on the contour of
Lemma~\ref{sb:path} (row~2, $\kappa_h=n$, $f_0=0$). The velocity equation incurs no interior source; in the
magnetic equation, $\ii e h^p(e)-\ii Bv^p(e)=-nLh^p(e)$ (by zero trace of the magnetic input) is controlled by
\eqref{np:trace}, and $\ii(z_{\mathrm c}-e)h^p(e)\phi_e$ costs $O(\mathcal L^{3/2})$ in \eqref{sb:pathest}.
Since $d_c$ is bounded and the lift slopes are $O(\mathcal L)$, the remaining velocity slopes cost at most
$C(mG)^{1/4}D\sqrt{\mathcal L}=C(DG)^{1/4}\sqrt{\mathcal L}$.
Lemma~\ref{sb:path} therefore gives $\mathcal E(X^0)\lesssim\mathcal L^C E(G)$ after adding back the lifts.

Deforming positive frequencies onto the contour and applying \eqref{sb:transfer} (with zero volume source and
bounded propagation ratio for $\kappa_v=m$) gives
$\|U^0\|_{L^2(\mathcal B_\Xi)}\lesssim\sqrt{\Xi}\,\mathcal L^C E(G)$ for all dyadic $\Xi\le K_0 D$, and
restricting $X^p$ to $I$ costs $O(\sqrt{\Xi}\,\mathcal L)$ as in the $\Gamma\ge D$ proof of
Section~\ref{sec:vel_asymp}. Applying Lemma~\ref{lem:tail} with $B_\Xi\lesssim\mathcal L^C E(G)$ and
$J=D^{-1/2}$ yields
\[
 D^{-1/2}\|X\|_{H\oplus H}+\sqrt{\mathfrak D}\lesssim\mathcal L^C E(G),\qquad \mathfrak D=m\|Lv\|^2+n\|Lh\|^2.
\]
Restoring the perpendicular variables via \eqref{eq:Q} introduces the velocity source $(m-n)Lh/(\ii a)$, which
costs at most $CK_t\sqrt{n}\,\sqrt{\mathfrak D}/a$ by Lemma~\ref{lem:tang}, while direct perpendicular inputs
cost $O(\sqrt{D})$ and the shift costs $\|h\|/a$. Restoring unit input and multiplying by $\sqrt{d}\,V_*$
(common factor $q_*/D$) yields \eqref{np:inner}. In the outer window, the weak velocity component $\psi$ of
the Hilbert adjoint of the perpendicular inverse, before complex conjugation, solves
$(-\ii s+mL_{\mathrm D})\psi=f-\ii B\eta$ with $\|\eta\|\lesssim\sqrt{D/n}$; since $|s|\ge a$ has constant
sign, the imaginary part gives $\|\psi\|\lesssim B\sqrt{D/n}/a$, and replacing $K_t$ by this bound gives
\eqref{np:outer}. (For $|\omega|>4\Lambda$, the full scaled inverse is $O(D)$.)

Finally, since $q_*\le a^{-1/2}$, $D_0\le\sqrt{V_*}$, $B\le aV_*\le a^2$, $\Lambda\lesssim a^2$, and
$D\lesssim B^2 N^3$, the terms with $q_*/\sqrt{D}$ and $D_0/(a\sqrt{D})$ are $O(D^{-1/4}+a^{-1/2}N^{-1/2})$
before logarithms. In the inner window ($K_t\lesssim D$), the $(Da)^{1/4}$ term costs $O(n^{1/4}a^{-1/4})$,
and using $D=B^2/(n\Pi)$ gives
\[
 \frac{\sqrt{nV_*}}{a^2}\sqrt{\frac{D}{N}}\,\Pi^{-1/8}=\frac{\ell}{a}\frac{\sqrt{V_*}}{k\sqrt{N}}\,\Pi^{-5/8}\le\frac{\sqrt{V_*}}{k\sqrt{N}}\,\Pi^{-5/8},
\]
which vanishes (even after logarithmic factors) whenever $V_*$ stays bounded or $\Pi\ge V_*$ (giving
$O(k^{-1}N^{-1/2}V_*^{-1/8})$). This proves Proposition~\ref{new:paths}.
\end{proof}

\subsection[Inner window and the remaining mixed regime]{Inner large-\texorpdfstring{$V_*$}{V*} window and bounded-below \texorpdfstring{$n$}{n}}

We next close the exact residual window left by Proposition~\ref{new:paths}, as well as the mixed-diffusivity
regime $n\ge n_*$ for $\mu=M$. In both lemmas we retain \eqref{new:units} and \eqref{new:aux} with
$\mathcal N^2=\|Y\|_1^2+d_c^2\|W\|_1^2$, $\ell_h=(m/\Gamma)^{1/4}$, and $\rho_e=\sqrt{m/(\Lambda_e+\delta)}$,
where $\mathcal N=1$ implies $|b(e)|\lesssim\sqrt{\rho_e}$ and $\|b\|_1\lesssim\sqrt{\delta}$ by
Lemma~\ref{mx:walltest}.

\begin{lemma}\label{new:inner}
Suppose $\mu=M$, $n\to 0$, $\Gamma m\le C_0$, $c_0\le\Pi\le V_*$, $V_*\to\infty$, and $|\omega|\le 2a$.
Then $\sqrt{d}\,\|R_{k,\ell}(\ii\omega/V_*)\|=o(1)$.
\end{lemma}
\begin{proof}
Here $B\asymp aV_*$ and $|s|\le 3a=o(B)$. We claim that for $E=E_-+E_2$ in \eqref{new:aux},
\begin{equation}\label{new:innerenergy}
 \mathcal N\lesssim \|E_-\|_{H^{-1}}+\sqrt{n}\,\|E_2\|.
\end{equation}
Otherwise normalize $\mathcal N=1$ with right-hand side $o(1)$.
Pairing $TY+\Gamma W=E$ with $\bar g Y$ and substituting $gW=Y+b-mLW$ (using
$\|\mathcal G_{\mathrm D}Y'\|\le X_0:=\|Y\|$ and $\|\bar g Y\|_1\lesssim a$) yields
\[
 X_0^2\lesssim\frac{a}{\Gamma}+\frac{a^2}{B^2}X_0^2+\left(\frac{a}{\Gamma\sqrt{n}}+\sqrt{\delta}\right)X_0+\frac{m}{d_c}.
\]
Absorbing $(a^2/B^2)X_0^2$ gives $X_0/\sqrt{n}\lesssim\sqrt{a}/B+a/B^2+\sqrt{\Pi}/B+\sqrt{d_c}/B=o(1)$.

Next, to prove $b(e)=o(\sqrt{\ell_h})$ when $\Lambda_e=O(d_c)$ (the only nontrivial case since
$\rho_e/\ell_h=\sqrt{d_c/(\Lambda_e+\delta)}$), repeat the $\ell_h$-rescaling from the proof of
\eqref{mx:sharpwall}: the extra $L^2$ source costs $\ell_h\|E_2\|=o(1)$ (as $\ell_h^2=d_c n/B^2$), the
transport term is $O(a d_c/B^2)=o(1)$, and the nonlocal term costs $C\ell_h^{3/2}X_0/n=o(1)$ (as
$\ell_h^{3/2}/\sqrt{n}=(d_c/B^2)^{3/4}n^{1/4}$), so the exact same blow-up exclusion yields
$b(e)=o(\sqrt{\ell_h})$. Splitting $\Gamma(W,b)$ at $\ell_h$ as in \eqref{mx:sharpwall} costs
$O(\sum_e|b(e)|/\sqrt{\ell_h})=o(1)$ near the walls and $C\sqrt{\delta}(\|E_2\|+(1+a)X_0/n)=o(1)$ away from
them (since $a\sqrt{\delta/n}=a\sqrt{\Pi}/B=O(V_*^{-1/2})$). Adding the real parts of \eqref{new:aux} then
gives $1\le 2X_0^2/n+o(1)$, contradicting $\mathcal N=1$ and proving \eqref{new:innerenergy}.

For normal unit data alone, \eqref{new:innerenergy} gives $\mathcal N\lesssim B/\sqrt{n}$, so the normalized
weak and strong outputs cost $O(q_*)$ and $O(q_*\sqrt{m/n})$, both $o(1)$.
For tangential unit data, Lemma~\ref{lem:tang} gives $\|Q_{\mathrm{tan}}\|_1\lesssim\Gamma^{-1/2}$, and
testing $L_{\mathrm N}Q_{\mathrm{tan}}$ on $H_0^1$ bounds the right-hand side of \eqref{new:innerenergy} by
$C(\Gamma^{-1/2}+a/\sqrt{n\Gamma}+\sqrt{\delta/n})\lesssim(a+\sqrt{\Pi})/B$.
Restoring $Z$ costs $C D_0(a+\sqrt{\Pi})/(B\sqrt{\Pi})=o(1)$, the strong normal output costs
$C(\mathcal N+\|\phi\|)/(a\sqrt{\delta})$ (with $\|\phi\|\lesssim\delta^{-1/2}$), and the tangential outputs
cost $O(D)$; multiplying by $\sqrt{d}\,V_*$ makes all terms vanish.
\end{proof}

\begin{lemma}\label{new:mixed}
If $\mu=M$, $n\ge n_*>0$, $M,m\to 0$, $\Gamma m\le C_0$, and $\Gamma\to\infty$, then
$\rho_*\mathcal R_{k,\ell}\to 0$.
\end{lemma}
\begin{proof}
Here $a\to\infty$. For pure normal data, Proposition~\ref{hyp:mixed} gives normalized cost $O(q_*)=o(1)$.
For pure tangential unit data, set $\mathcal N^2=\|Y\|_1^2+d_c^2\|W\|_1^2$,
$X=Y-\mathcal G_{\mathrm D}\phi=a\sqrt{\delta}\,U/\ii$, and $J_0=\Gamma^{-1/2}+\sqrt{\delta}$; we claim
\begin{equation}\label{new:mixedsource}
 \mathcal N+\|X\|_1+\|\phi\|_{H^{-1}}+\|E\|_{H^{-1}}\lesssim J_0.
\end{equation}
Since $d_c=\delta\sqrt{\Pi}$ is bounded, Lemma~\ref{lem:tang} bounds the tangential inverse by
$O((\delta+d_c)^{-1})$, so real parts in \eqref{new:tangentdata} give
$\|Q_{\mathrm{tan}}\|_1\lesssim\Gamma^{-1/2}$ and $\|\phi\|+\|E\|\lesssim\sqrt{\delta}/(\delta+d_c)$.
To control $\|sQ_{\mathrm{tan}}\|/n$, split the input into its two components.
If $f_r=0$, then
$\Gamma\mathcal R_{\mathrm D}Q_{\mathrm{tan}}=\sqrt\delta\,\mathcal R_{\mathrm D}f-\phi$
gives $d_c\|\mathcal R_{\mathrm D}Q_{\mathrm{tan}}\|\lesssim\delta/\sqrt\Gamma$.
Taking $\chi_1=s$ in \eqref{sm:cut} with $\|s\mathcal R_{\mathrm D}f\|\lesssim\|f\|$ yields the first bound
below.
If $f=0$, real parts give $\|Q_{\mathrm{tan}}\|_1\lesssim\sqrt\delta/B$, and the imaginary part against
$sQ_{\mathrm{tan}}$ gives the second.
\[
 \begin{aligned}
 \|sQ_{\mathrm{tan}}\|_1^2&\lesssim\sqrt\delta\,\|sQ_{\mathrm{tan}}\|+\Gamma^{-1} &&(f_r=0),\\
 \|sQ_{\mathrm{tan}}\|^2/n&\lesssim(\sqrt\delta/B)\|sQ_{\mathrm{tan}}\|+(1+\Gamma)\delta/B^2 &&(f=0).
 \end{aligned}
\]
Since $B^2=n\Gamma$ and $n\ge n_*$, these give $\|sQ_{\mathrm{tan}}\|/n\lesssim J_0$.
Testing the last line of \eqref{new:tangentdata} on $H_0^1$ now gives
\[
 \|\phi\|_{H^{-1}}+\|E\|_{H^{-1}}\lesssim J_0,\qquad
 (mB/n^2)\|E\|\lesssim\sqrt{\delta m}/n^{3/2}\lesssim\sqrt\delta .
\]
Here the second estimate uses the preceding $L^2$ bound on $E$.
Apply Corollary~\ref{mx:dualwall} to $(Y,W)$ and use $\|\mathcal G_{\mathrm D}\phi\|_1=\|\phi\|_{H^{-1}}$ to
obtain \eqref{new:mixedsource}.

By \eqref{new:mixedsource}, the normalized weak output for tangential data costs at most
\[
 C\min\bigl(A_{\mathrm{mag}},D_0/\sqrt{\delta}\bigr)\,\Gamma^{-1/2}(\Gamma^{-1/2}+\sqrt{\delta})
 \le C\left(\frac{A_{\mathrm{mag}}}{\Gamma}+\frac{D_0}{\sqrt{\Gamma}}\right).
\]
Since $D_0/\sqrt{\Gamma}=\sqrt{M}/k\to 0$ and
$A_{\mathrm{mag}}/\Gamma=\sqrt{V_*}/(\ell n^{1/6})\lesssim_{n_*}\ell^{-1/2}\to 0$ (as $V_*\le 1+\ell$ and
$n\Gamma=\ell^2 V_*^2\to\infty$ force $\ell\to\infty$), this vanishes.
The strong normal output costs $O(q_*\delta J_0/a)=o(1)$, and the perpendicular bound $O(\delta^{-1})$
likewise vanishes.
\end{proof}

\subsection[Bounded coupling and the variational constant]{Bounded coupling and the variational constant \texorpdfstring{$C_h$}{Ch}}

For fixed $G_0>0$, decompose the oblique subspace orthogonally as
$\mathcal O=\mathcal O_{\le G_0}\oplus\mathcal O_{>G_0}$, where $\mathcal O_{\le G_0}$ collects all oblique
modes with $\Gamma\le G_0$. On $\mathcal O_{\le G_0}$, the relation $V_*^2-1=\Gamma M V_*$ forces $V_*\to 1$,
$n\ge G_0^{-1}$, and $a\to\infty$. For unit full scaled data with $m\to 0$, we first have the coarse bound
\begin{equation}\label{new:compactbound}
 V_*^{-1}\mathcal R_{k,\ell}\lesssim_{G_0}
 \begin{cases}
  \delta^{-3/2}, & \nu=M,\\
  \delta^{-3/2}+(B/a)\delta^{-2}, & \mu=M.
 \end{cases}
\end{equation}
Indeed, for $\nu=M$, \eqref{mx:original} in the forward system yields $B\|U\|_1\lesssim_{G_0} 1$,
$\|Z\|\lesssim_{G_0}\delta^{-1/2}$, and $\|Z\|_1\lesssim_{G_0}\delta^{-3/2}$ by \eqref{mx:sc}, followed by
Lemma~\ref{lem:tang}. For $\mu=M$, Lemma~\ref{lem:tang} in the conjugated adjoint bounds the tangential output
by $O(\delta^{-1})$ and real parts in \eqref{new:tangentdata} give
$m\|\psi\|_1^2+n\|\eta\|_1^2\lesssim\delta^{-1}$; pairing $\psi=\mathcal R_{\mathrm D}(f+\ii B\eta)$ with
$\varphi\in H_0^1$ via \eqref{mx:sc} (the zero trace of $\varphi$ suffices even though $\eta$ has Neumann
trace) gives $\|\mathcal G_{\mathrm D}\psi\|_1\lesssim\delta^{-1/2}+B\|\eta\|_1\lesssim_{G_0}\delta^{-1/2}$,
so the total normal input has norm $O_{G_0}(1+B/(a\sqrt{\delta}))$, and Proposition~\ref{hyp:mixed} proves
\eqref{new:compactbound}.

The second term in \eqref{new:compactbound} accounts for the $M^{7/6}d^{-2/3}$ branch. For a critical layer away
from the walls, the scalar response $\sqrt\delta\,\mathcal R_{\mathrm D}f$ is approximated in $(H^1)^*$ by a
point source $\alpha_m(f)\delta_0$, where $c_A$ is the limiting $L^2$-dual norm of the functional $\alpha_m$.
This source drives the shifted \emph{magnetic} normal field $\widetilde P=a\sqrt\delta\,P_m$, whose value at $0$
enters the velocity component $Z$ through \eqref{new:shift}, and a second application of \eqref{new:value} yields
the leading amplitude at $|k|\asymp M^{-1/2}$ and $|\ell|=O(1)$.

To formalize the limiting problem previewed in Section~\ref{sec:intro}, let $j\in\mathbb N$, $\gamma>0$, and
$0<r\le\infty$. On $I_r=(-r,\infty)$ (with $I_\infty=\RR$), put
\[
 \begin{gathered}
  n_0=\frac{j^2}{\gamma},\qquad g=\ii s,\qquad \mathfrak P=\pi\delta_0-\ii\,\operatorname{pv}\left(\frac{1}{s}\right),\\
  \mathfrak B=L+\frac{g}{n_0}+\frac{2\ii}{n_0}L_{\mathrm D}^{-1}\partial_s+\gamma\mathfrak P,
 \end{gathered}
\]
where $\mathfrak P$ acts as a distributional multiplier (distinct from the planar space $\mathcal P$).
On the weighted spaces $H^1(I_r)\cap L^2(|s|\,\dd s)$ and $H_0^1(I_r)\cap L^2(|s|\,\dd s)$, respectively,
consider the coupled limiting equations
\begin{equation}\label{new:columns}
 \left(L_{\mathrm N}+\frac{g}{n_0}+\gamma\mathfrak P\right)X=\delta_0,\qquad
 \mathfrak B Y=\delta_0-\gamma\mathfrak P X,
\end{equation}
and write $Y_{j,\gamma,r}$ for the second component. Uniqueness of $X$ follows immediately from taking real
parts (using $\pi\gamma|X(0)|^2\ge 0$), while uniqueness of $Y$ follows from the whole-line and half-line
exclusions for \eqref{mx:half} in Section~\ref{sec:contour_mixed} (with $C=0$); existence is constructed in
the proof below. Define
\begin{equation}\label{new:variational}
 C_h(G_0)=\sqrt{\pi}\,c_A\sup_{\substack{j\ge 1,\ 0<\gamma\le G_0\\ 0<r\le\infty}} j^{-4/3}\gamma^{7/6}|Y_{j,\gamma,r}(0)|,\qquad
 C_h=\sup_{G_0>0} C_h(G_0).
\end{equation}

\begin{proposition}\label{new:trunc}
For $\mu=M$, $M\to 0$, and $d\le C_0 M^7$,
\[
 d^{2/3}M^{-7/6}\mathcal R_{\mathcal O_{\le G_0}}\longrightarrow C_h(G_0).
\]
If $d/M^7\to\infty$ (with $\mu=M$), then $\sqrt{d}\,\mathcal R_{\mathcal O_{\le G_0}}\to 0$.
For $\nu=M$, $\sqrt{d}\,\mathcal R_{\mathcal O_{\le G_0}}\to 0$ for all ratios $0<d\le M\to 0$.
\end{proposition}
\begin{proof}
The regime of bounded-below $m$ was dismissed in Subsection~\ref{new:base}.
By \eqref{new:units}, the $\delta^{-3/2}$ term in \eqref{new:compactbound} contributes $O(q_*)=o(1)$ in the
$\sqrt{d}$-normalization, while the $(B/a)\delta^{-2}$ term contributes $O_{G_0}(A_{\mathrm{mag}})$ in the
$d^{2/3}M^{-7/6}$-normalization (and hence $o(1)$ in the $\sqrt{d}$-normalization when $d/M^7\to\infty$),
proving the last two statements.

For the first limit, the contribution of the first term in \eqref{new:compactbound} is
$O(q_*(d/M^7)^{1/6})=o(1)$ after rescaling. Since
$A_{\mathrm{mag}}\lesssim_{G_0}\ell^{-4/3}\Gamma^{7/6}$, every sequence with a
positive limiting contribution admits a subsequence with fixed $\ell=j\ge 1$ and $\Gamma\to\gamma\in(0,G_0]$,
whence $a\asymp M^{-1/2}$, $n\to n_0$, and $a\sqrt{\delta}=O((d/M^4)^{1/6})=o(1)$.
For unit adjoint data, set $\widetilde P=a\sqrt{\delta}\,P_m$ and $\widetilde\eta=\sqrt{\delta}\,\eta$.
Applying \eqref{mx:original} to the unshifted normal pair $(Z,U)$ with $F_Z=F-(B/a)\mathcal G_{\mathrm D}\psi$
and $F_U=F_U^0+(B/a)\mathcal G_{\mathrm D}\eta$ gives
$\|F_Z\|_1+\|F_U\|_1\lesssim_{j,\gamma} 1+(a\sqrt{\delta})^{-1}$ and hence
$a\sqrt{\delta}\,\|U\|_1\lesssim_{j,\gamma} 1+a\sqrt{\delta}$.
Combining $P_m=U+\ii\mathcal G_{\mathrm D}\psi/a$ with \eqref{new:shift} and Lemma~\ref{mx:walltest} yields
\[
 \|\widetilde P\|_1+\|\widetilde\eta\|_1\lesssim 1,\qquad a\sqrt{\delta}\,\|b_Z\|_1\lesssim\sqrt{\delta}\bigl(a\sqrt{\delta}+B\|\widetilde P\|_1\bigr),
\]
so \eqref{new:value} gives
\begin{equation}\label{new:central}
 a\delta^2\|Z\|_1=\sqrt{\pi}\,B|\widetilde P(0)|+o(1),
\end{equation}
while the tangential outputs are $O(a\delta)$ and the strong normal output is $O(\delta^{3/2})$ at this scale.
If $0\notin I$ or $0$ approaches $\partial I$, then $\widetilde P(0)\to 0$ by the Dirichlet trace of
$\widetilde P$.

Otherwise pass to a subsequence on which both endpoint distances converge in $(0,\infty]$.
Since $a\to\infty$, at most one limiting distance is finite.
If the wall at finite limiting distance is on the right, set $\mathcal C u(s)=\overline{u(-s)}$ and replace
$(Z,U,\psi,\eta)$ by $(\mathcal C Z,-\mathcal C U,\mathcal C\psi,-\mathcal C\eta)$,
with the same signs on the data. This preserves the equations and the norms, with $P_m$ replaced by
$-\mathcal C P_m$.
We may therefore assume that the left endpoint tends to $-r$ with $0<r\le\infty$ and the right
endpoint tends to $+\infty$. For a fixed real smooth interior cutoff $\chi=1$ near $0$, define
$\alpha_m(f)=\sqrt{\delta}\int(\mathcal R_{\mathrm D}f)\chi\,\dd s$.
Subtracting $\varphi(0)\chi$ from a test $\varphi\in H^1$ gives the rank-one approximation
in the $L^2\to(H^1)^*$ operator norm
\begin{equation}\label{new:rank}
 \sqrt{\delta}\,\mathcal R_{\mathrm D}f=\alpha_m(f)\delta_0+O_{(H^1)^*}(\sqrt{\delta}\,\|f\|),\qquad \|\alpha_m\|_{(L^2)^*}\longrightarrow c_A.
\end{equation}
Indeed, by Hardy's inequality, \eqref{new:weight} and the adjoint version of \eqref{new:value},
\[
 \begin{gathered}
 \left\|(\varphi-\varphi(0)\chi)/s\right\|\lesssim_\chi\|\varphi\|_1,\qquad
 \|s\mathcal R_{\mathrm D} f\|\lesssim\|f\|,\\
 \|\alpha_m\|=\sqrt\delta\,\|\mathcal R_{\mathrm D}^*\chi\|\to c_A.
 \end{gathered}
\]
Although $\|\alpha_m\|\to c_A$, the functionals $\alpha_m$ tend to zero on each fixed smooth
compactly supported input by \eqref{mx:sc}, since $\chi$ has zero trace. By density and uniform
boundedness the same holds for the restriction of any fixed $L^2$ input on the limiting interval,
extended by zero. Thus a nonzero limiting coefficient requires inputs that vary with $m$.

Recall $Q_{\mathrm{tan}}=n\widetilde\eta/(\ii B)$ from \eqref{new:tangentdata}, and abbreviate $Q=Q_{\mathrm{tan}}$.
Eliminating $Z$ in \eqref{new:shift} and using \eqref{new:tangentdata} gives
\begin{equation}\label{new:passage}
 \begin{aligned}
 (L_{\mathrm N}+g/n+\Gamma\mathcal R_{\mathrm D})Q
   &=\sqrt\delta\,\mathcal R_{\mathrm D} f+\frac{\sqrt\delta}{\ii B}f_r,\\
 \sqrt\delta\,\psi&=\sqrt\delta\,\mathcal R_{\mathrm D} f-\Gamma\mathcal R_{\mathrm D} Q,\\
 (T+\Gamma\mathcal R_{\mathrm D})\widetilde P
   &=\ii(1-m/n)\sqrt\delta\,\psi
     +\frac{a\sqrt\delta}{n}F_U^0+\frac{\ii\sqrt\delta}{n}\mathcal G_{\mathrm D} f\\
   &\quad+\frac{\ii B}{n}\mathcal R_{\mathrm D}\bigl[a\sqrt\delta(F+b_Z)\bigr].
 \end{aligned}
\end{equation}
In the last equation, the final term tends to zero in $H^{-1}$ by the wall bound above and the zero-trace pairing
in \eqref{mx:sc}, while the remaining direct inputs vanish since $a\sqrt\delta\to0$.

We pass to a subsequence along which $\alpha_m(f)\to\alpha$ and the pair $(Q,\widetilde P)$ converges
weakly in $H^1_{\mathrm{loc}}$ and locally uniformly. Near a finite moving endpoint we translate the
tests with the wall while keeping them fixed near $0$. The first equation of \eqref{new:passage}
allows free test traces, whereas the last requires zero traces. We use the global $H^1$ bound
on $Q$ up to the translated wall and extend only zero-trace unknowns by zero in $H^1$.

We apply \eqref{new:rank} to the data and use the local form convergence in \eqref{mx:pole} near
the pole. Away from the pole we divide by $g$ after excising wall strips of width $\delta^2$.
By \eqref{mx:sc}, the strip error $O(\delta\,\delta^{-1/2})$ and the cutoff diffusion error
$O(m\delta^{-1}\delta^{-3/2})$ are both $O(\sqrt\delta)$. For the Dirichlet inverse in $T$, the
uniform $H^1$ bound, the zero trace and uniqueness in the weak formulation identify the limit.
The middle equation of \eqref{new:passage} passes in the sense of distributions.

To recover $L^2(|s|\,\dd s)$ for each limit, we test its equation against the unknown multiplied by
$s/\sqrt{1+s^2}$, a cutoff away from the pole and an outer cutoff with uniformly bounded derivative.
The imaginary part gives the weight $s^2/(n_0\sqrt{1+s^2})$. On $|s|\ge1$ the multiplier $\mathfrak P$
reduces to the bounded function $-\ii/s$, and the global $H^1$ norms control the derivative and nonlocal
terms. Fatou's lemma gives the stated integrability as the outer radius tends to infinity.

If $\alpha=0$, uniqueness for the two successive homogeneous equations forces the limits of $Q$ and
$\widetilde P$ to vanish, so \eqref{new:central} gives a vanishing scaled output without division by
$\alpha$. If $\alpha\ne0$, dividing the limiting equations for $Q$ and $\widetilde P$ by $\alpha$ and
$\ii\alpha$, respectively, recovers \eqref{new:columns}. In this case
\[
 Q\longrightarrow\alpha X,\qquad
 \widetilde P\longrightarrow\ii\alpha Y,\qquad
 \sqrt\delta\,\psi\longrightarrow\alpha(\delta_0-\gamma\mathfrak P X)
 \quad\text{in distributions},
\]
with the first two convergences also holding locally uniformly along the extracted subsequence. By
\eqref{new:central} and \eqref{new:units},
\[
 d^{2/3}M^{-7/6}V_*\|Z\|_1
 =\frac{A_{\mathrm{mag}}}{B}a\delta^2\|Z\|_1
 \longrightarrow\sqrt\pi\, j^{-4/3}\gamma^{7/6}|\alpha|\,|Y(0)|,
\]
and $|\alpha|\le c_A$ establishes the asserted upper bound for every sequence of approximate maximizers.

For the reverse bound fix any admissible triple $(j,\gamma,r)$ with $0<\gamma\le G_0$. Choosing $\ell=j$
and $k=\lceil j/\sqrt{M\gamma}\rceil$ gives $\Gamma=j^2/(Mk^2 V_*)\le\gamma$ and
$\Gamma\to\gamma$, so the modes remain within the truncation even when $\gamma=G_0$. For finite
$r$ we take $\omega=a-r$, giving $I=(-r,2a-r)$, and for $r=\infty$ we take $\omega=0$.
We use pure $f$ data given by a unit Riesz vector for $\alpha_m$, with phase chosen so that
$\alpha_m(f)\to c_A>0$. The compactness argument now constructs the pair $(X,Y)$ in
\eqref{new:columns} for this triple. Since uniqueness identifies every extracted limit, the
normalized output converges to the corresponding value. Taking the supremum proves the lower
bound, with finiteness supplied by \eqref{new:compactbound}.
\end{proof}

\subsection[Assembly, attainment and late-time decay]{Proofs of Theorems~\ref{new:main} and~\ref{thm:main}, attainment of \texorpdfstring{$C_h$}{Ch}, and late-time decay}

We now remove the coupling truncation $G_0$ to complete Theorem~\ref{new:main}, establish attainment of $C_h$,
and deduce Theorem~\ref{thm:main} together with the sharp late-time semigroup decay rate.

\begin{proof}[Proof of Theorem~\ref{new:main}]
Proposition~\ref{prop:plane} proves \eqref{new:plane}. For $\nu=M$, Proposition~\ref{new:trunc} and the two
negligible regimes of Subsection~\ref{new:base} leave only sequences with $\Gamma\to\infty$, $m\to 0$, and
$\Gamma m\le C_0$, all of which satisfy $\sqrt{d}\,\mathcal R_{k,\ell}\to 0$ by Proposition~\ref{new:velocity}
(extracting a subsequence in $n$). Hence $\mathcal R_{\mathcal O}=o(d^{-1/2})$.

For $\mu=M$, we first prove the uniform tail estimate
\begin{equation}\label{new:uniformtail}
 \lim_{G_0\to\infty}\limsup_{\substack{M\downarrow 0\\ 0<d\le M}}\rho_*\mathcal R_{\mathcal O_{>G_0}}=0.
\end{equation}
Suppose \eqref{new:uniformtail} fails; then there exist oblique modes with $\Gamma\to\infty$ and imaginary
frequencies retaining a positive $\rho_*$-normalized lower bound.
By Subsection~\ref{new:base}, we may extract a subsequence with $m\to 0$ and $\Gamma m\le C_0$.
Lemma~\ref{new:mixed} rules out $n$ bounded below; for $n\to 0$, Proposition~\ref{new:smallmag} rules out
$\Pi\to 0$, Proposition~\ref{new:paths} narrows $\Pi\ge c_0$ to $|\omega|\le 2a$, $V_*\to\infty$, and
$\Pi<V_*$, and Lemma~\ref{new:inner} excludes precisely that remaining window.
This proves \eqref{new:uniformtail}.

Evaluating \eqref{new:uniformtail} along $d=M^7$ and combining with Proposition~\ref{new:trunc} proves
$C_h<\infty$. To prove $C_h>0$, take $j=1$, $r=\infty$, and $H_{\mathrm{exp}}(s)=\frac{1}{2}e^{-|s|}$, which
satisfies $L H_{\mathrm{exp}}=\delta_0$. Testing the first equation of \eqref{new:columns} against $X$ gives
$\|X\|_1\le 1/\sqrt{2}$. Moreover, $\mathfrak P:H^1(\RR)\to H^{-1}(\RR)$ is bounded (subtracting
$(a\bar b)(0)$ on $|s|\le 1$ gains $O(|s|^{1/2})$ in the principal value, and Cauchy--Schwarz bounds $|s|>1$)
with nonnegative real part. In the second equation of \eqref{new:columns}, the difference $Y-H_{\mathrm{exp}}$
solves
\[
 \mathfrak B(Y-H_{\mathrm{exp}})=-\gamma\bigl(\mathfrak P X+gH_{\mathrm{exp}}+2\ii L_{\mathrm D}^{-1}H_{\mathrm{exp}}'+\mathfrak P H_{\mathrm{exp}}\bigr)
\]
(using $n_0=1/\gamma$); since $2\ii L_{\mathrm D}^{-1}\partial_s:H^1\to H^{-1}$ is bounded, taking real parts
gives $\|Y-H_{\mathrm{exp}}\|_1=O(\gamma)$ as $\gamma\downarrow 0$, so $Y(0)\to H_{\mathrm{exp}}(0)=1/2>0$ and
$C_h>0$.

Now let $M\downarrow 0$ with $0<d\le M$. Along any subsequence with $d/M^7$ bounded,
Proposition~\ref{prop:plane}, Proposition~\ref{new:trunc}, \eqref{new:uniformtail}, and orthogonality give
\[
 d^{2/3}M^{-7/6}\mathcal R_{\mathcal P\oplus\mathcal O}=\max\bigl\{C_R(d/M^7)^{1/6},\ C_h\bigr\}+o(1)
\]
(note that when $d/M^7\in[1,C]$, $d^{2/3}M^{-7/6}$ remains comparable to $\rho_*$).
Along any subsequence with $d/M^7\to\infty$, the same decomposition shows
$\sqrt{d}\,\mathcal R_{\mathcal O}\to 0$ and $\sqrt{d}\,\mathcal R_{\mathcal P}\to C_R$.
Extracting subsequences therefore proves the uniform relative limit \eqref{new:law}.

To verify the stronger uniformity stated for $\nu=M$ (namely $d\downarrow 0$ uniformly over $d\le M\le M_1$),
fix $M_1>0$ small enough that $\sqrt{d}\,\mathcal R_{\mathcal O}<C_R/2$ for all $0<d\le M\le M_1$ (possible by
the uniform limit just proved). On the planar subspace $\mathcal P$, velocity and magnetic fields decouple
completely, so $\mathcal R_{\mathcal P}=\max\{\mathcal R_{\mathcal P}^u(M),\mathcal R_{\mathcal P}^b(d)\}$.
By Proposition~\ref{prop:plane}, $\sqrt{d}\,\mathcal R_{\mathcal P}^b(d)=C_R+o(1)$ as $d\downarrow 0$, while
$\mathcal R_{\mathcal P}^u(M)\lesssim M^{-1/2}$ stays $O(c^{-1/2})$ whenever $M\ge c>0$ (making
$\sqrt{d}\,\mathcal R_{\mathcal P}^u(M)\to 0$) and satisfies
$\sqrt{d}\,\mathcal R_{\mathcal P}^u(M)\le\sqrt{M}\,\mathcal R_{\mathcal P}^u(M)=C_R+o(1)$ whenever $M\to 0$.
Hence $\sqrt{d}\,\mathcal R_{\mathcal P\oplus\mathcal O}\to C_R$ as $d\downarrow 0$, uniformly for
$d\le M\le M_1$.

Finally, the upper exponents follow directly from \eqref{new:law} (shrinking $M_1$ if needed).
Optimality of $1/2$ for $\nu\ge\mu$ follows from the planar lower bound, while for $\mu>\nu$, setting $d=M^L$
with arbitrarily large $L>7$ gives
$d^\alpha\mathcal R_{\mathcal P\oplus\mathcal O}\asymp M^{7/6-L(2/3-\alpha)}\to\infty$ for any $\alpha<2/3$
once $L(2/3-\alpha)>7/6$.
\end{proof}

\begin{corollary}\label{ch:attain}
The supremum \eqref{new:variational} defining $C_h$ is attained at some triple $(j,\gamma,r)$ with
$j\in\mathbb N$, $\gamma>0$, and $0<r\le\infty$.
\end{corollary}
\begin{proof}
Write $\mathcal C(j,\gamma,r)=\sqrt{\pi}\,c_A j^{-4/3}\gamma^{7/6}|Y_{j,\gamma,r}(0)|$, and take a maximizing
sequence $(j_n,\gamma_n,r_n)$. For each $n$, apply the Riesz recovery input from Proposition~\ref{new:trunc}
with $d=M^7$, $\ell=j_n$, and $k=\lceil j_n/\sqrt{M\gamma_n}\rceil$: pick $M_n<1/n$ so that
$m_n+a_n\sqrt{\delta_n}+|\Gamma_n-\gamma_n|<1/n$ and the $\rho_{*,n}$-normalized physical output for this
adjoint input differs from $\mathcal C(j_n,\gamma_n,r_n)$ by less than $1/n$ (placing the left wall at $-r_n$
and the right wall beyond $r_n+n$ if $r_n<\infty$, or both walls beyond distance $n$ if $r_n=\infty$).

Since $C_h>0$, \eqref{new:uniformtail} forces $\Gamma_n$ to stay bounded.
On a fixed truncation, \eqref{new:compactbound} and \eqref{new:units} bound the normalized output by
$C(q_*+j_n^{-4/3}\Gamma_n^{7/6})$ with $q_*\to 0$, forcing $j_n$ to stay bounded and $\Gamma_n$ to stay
bounded away from zero. Passing to a subsequence with constant $j$ and $\Gamma_n\to\gamma_*>0$, the uniform
$H^1$ bound on $\widetilde P$ and \eqref{new:central} exclude $r_n\to 0$, yielding a limit $r_*\in(0,\infty]$.
Applying the upper-bound compactness step of Proposition~\ref{new:trunc} to this diagonal sequence yields
$C_h\le\mathcal C(j,\gamma_*,r_*)\le C_h$.
\end{proof}

To identify the maximizing frequencies described after Theorem~\ref{new:main}, suppose that
$\mu=M\to0$, $d\le C_0 M^7$ and a sequence of oblique blocks at imaginary frequencies satisfies
\[
 d^{2/3}M^{-7/6}\|R_{k,\ell}(\ii\omega/V_*)\|\longrightarrow C_h .
\]
Then \eqref{new:uniformtail} bounds $\Gamma$ from above, while \eqref{new:compactbound} bounds
$|\ell|$ and keeps $\Gamma$ away from zero. Every subsequence has a further subsequence on which
$|\ell|=j$ is fixed, $\Gamma\to\gamma>0$, $0$ eventually lies in $I$ and the nearer wall distance
tends to $r\in(0,\infty]$ with $\mathcal C(j,\gamma,r)=C_h$. Since $V_*^2-1=\Gamma M V_*$ gives
$V_*\to1$ and $\Gamma=j^2/(Ma|k|)$, we obtain $\sqrt M\,|k|\to j/\sqrt\gamma$ on this further
subsequence. Conversely, Proposition~\ref{new:trunc} gives such a sequence for every maximizing
triple, with no uniqueness assumption on the maximizer.

\begin{proof}[Proof of the resolvent assertions of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:blockright} and Proposition~\ref{prop:plane}, the maximum principle applies at fixed
diffusivities, and the uniform relative limit \eqref{new:law} of Theorem~\ref{new:main} yields, upon
decreasing the threshold for $M$,
\begin{equation}\label{eq:sharpK}
 \mathcal R_{\mathcal P\oplus\mathcal O}\le C K_{\mathrm{osc}},\qquad
 K_{\mathrm{osc}}=
 \begin{cases}
  d^{-1/2}, & \nu=M,\\
  d^{-1/2}+M^{7/6}d^{-2/3}, & \nu<M=\mu.
 \end{cases}
\end{equation}
Since $d K_{\mathrm{osc}}\le\sqrt{M}+M^{3/2}\to 0$ uniformly over $0<d\le M$, condition \eqref{eq:minimal}
holds on all oblique modes. Combining this with Proposition~\ref{prop:mean} inside
Proposition~\ref{thm:criterion} yields \eqref{eq:exact} with a uniform threshold for every $0\le c<p_0$.
\end{proof}

\begin{corollary}[Sharp endpoint semigroup decay]\label{cor:time}
For all sufficiently small $M>0$ and all $t\ge 0$,
\begin{equation}\label{eq:time}
 \begin{gathered}
  \|S(t)|_E\|\le\max\bigl\{e^{-p_0 dt},\ C A_E e^{-5dt/2}\bigr\},\\
  A_E=
  \begin{cases}
   1+M^{3/4}d^{-1/4}, & E=\mathcal M,\\
   d^{-1/2}, & E=\mathcal M\oplus\mathcal P,\\
   K_{\mathrm{osc}}, & E=\HH.
  \end{cases}
 \end{gathered}
\end{equation}
In particular, $\sup_{t\ge 0}e^{p_0 dt}\|S(t)|_E\|\le C A_E$, and there exists an absolute constant $C_*>0$
such that
\begin{equation}\label{eq:eventual}
 \|S(t)|_E\|=e^{-p_0 dt}\qquad\text{for all }t\ge C_* d^{-1}\log(2/d).
\end{equation}
\end{corollary}
\begin{proof}
On nonzero streamwise modes, apply Lemma~\ref{lem:time} and \eqref{eq:short} with $K=Cd^{-1/2}$ on
$\mathcal P$ (by \eqref{new:plane}) and $K=CK_{\mathrm{osc}}$ on $\mathcal P\oplus\mathcal O$ (by
\eqref{eq:sharpK}); for small $M$, both obey $1/(2K)>5d/2$.

On the non-horizontal streamwise mean ($k=0$, $\ell\ne 0$), consider the two contractive diagonal pairs from
Section~\ref{sec:mean_planar}. Each diagonal resolvent is a compression of the full triangular resolvent in
the original variables and hence bounded by $0.38/d$ on $\{\sR\lambda\ge 0\}$ by Proposition~\ref{prop:mean},
while Lemma~\ref{lem:mean-pair} supplies the bound $C/r_{0\ell}$.
Since $0.38\cdot(5/2)=0.95<1$, taking the convex combination with weight $0.95$ on $d/0.38$ and weight $0.05$
on $c_2 r_{0\ell}$ inside Lemma~\ref{lem:time} yields
\[
 \exp\bigl\{\pi/2-t\max(d/0.38,\ c_2 r_{0\ell})\bigr\}\le C\exp\bigl\{-(5d/2+c_3 r_{0\ell})t\bigr\}
\]
for each diagonal pair and its adjoint. Consequently, for unit initial data the cross-sectional orbit
$(U,B_\perp)$ has $e^{5dt/2}$-weighted $L^2_t L^2_y$ norm at most $C/\sqrt{r_{0\ell}}$, and integrating the
weighted energy identity gives
\[
 \int_0^\infty e^{5dt}\bigl(\nu\|U\|_a^2+\mu\|B_\perp\|_a^2\bigr)\,\dd t\le C\bigl(1+d/r_{0\ell}\bigr)\le C,
\]
with the same bounds for the adjoint scalar pair. In the shifted streamwise system \eqref{eq:mean-shift}, the
sole additional evolution forcing is $(\nu-\mu)L_a h/(\ii\ell)$.
Testing its Duhamel integral at time $t$ against a unit vector and splitting
$e^{5dt/2}=e^{5ds/2}e^{5d(t-s)/2}$ between the forward orbit at $s$ and the adjoint orbit at $t-s$: when
$\mu=M$ we use $\|L_a h\|=a\|B_\perp\|_a$ and the weighted $L^2_t L^2_y$ bound on the adjoint, while when
$\nu=M$ we integrate by parts against the adjoint Dirichlet component using $\|h\|_a=a\|B_\perp\|$ and the
weighted $L^2_t L^2_y$ bound on $B_\perp$. Cauchy--Schwarz bounds the pairing by $C\sqrt{M/r_{0\ell}}$ in both
cases, and the shift $U_x=u_x+h/(\ii\ell)$ and its inverse are uniformly bounded.
Because $r_{0\ell}\ge\min(M,\sqrt{d/M})$, we have $\sqrt{M/r_{0\ell}}\le 1+M^{3/4}d^{-1/4}$ (which is also
$O(d^{-1/2})$), yielding the prefactor $A_{\mathcal M}$ in \eqref{eq:time}.

Finally, $\HH_0\subset\mathcal M$. For each space $E$ in \eqref{eq:time} the two summands below reduce the
semigroup.
\[
 \begin{gathered}
 E=\HH_0\oplus(E\cap\HH_0^\perp),\\
 \|S(t)|_E\|=\max\left\{e^{-p_0dt},\,\|S(t)|_{E\cap\HH_0^\perp}\|\right\}.
 \end{gathered}
\]
The second norm is at most $CA_E e^{-5dt/2}$ by the preceding estimates.
Since $5/2-p_0>0$ and $A_E\lesssim d^{-2/3}$, the first entry dominates for
$t\ge C_*d^{-1}\log(2/d)$ with a common $C_*$. This proves \eqref{eq:eventual}.
Taking $E=\HH$ completes the proof of Theorem~\ref{thm:main}.
\end{proof}
\section{Transient amplification and two-scale coupled eigenmodes}\label{sec:packets}

The interior wave packets constructed in the joint proof of Proposition~\ref{prop:quasi} and
Theorem~\ref{thm:growth} give the oblique transient lower bound and rule out a uniform resolvent
bound of order $1/r_{k\ell}$ on oblique modes. For fixed positive $k,\ell$ and equal diffusivities,
Proposition~\ref{prop:wall} constructs coupled eigenmodes with two distinct wall scales.

\subsection{Wave-packet lower bounds for growth and the resolvent}

The wave-packet construction relies exclusively on the interior equations.
In the time-dependent normal system, use the spatial coordinate $s=ay$ and $L=1-\partial_s^2$.
On smooth functions compactly supported in the interior of $(-a,a)$, integration by parts in $H$ gives
$A_v=A_h=L$. If velocity carries the smaller diffusivity ($\nu=d<\mu=M$), take the normal $H\oplus H$-adjoint,
conjugate, and exchange the two components; since $T_h^*=T_v$, this produces the exact same interior
differential expressions as the opposite ordering on compactly supported functions, without changing either
the semigroup norm or the resolvent norm at real spectral parameters, and without requiring any exchange of
boundary domains. Moreover, because the normal subsystem is autonomous, its semigroup norm bounds the full
modal semigroup norm from below; since each diagonal block has Fredholm index zero, the normal resolvent is
likewise a compression of the full modal resolvent at every modal resolvent point.

\begin{proposition}\label{prop:quasi}
Let $k\ell\ne 0$ and take either ordering of $\nu$ and $\mu$.
Set $\delta=m^{1/3}$ and $J_0=\max(1,\Gamma)$, and assume $\delta J_0\le 1$.
Then for all sufficiently small $\delta$ and every $b_0\in[0,2]$ such that $\lambda=b_0\delta/V_*$ lies in the
resolvent set of $G_{k\ell}$,
\begin{equation}\label{eq:lowerR}
 r_{k\ell}\,\|(\lambda-G_{k\ell})^{-1}\|\ge c\,(\delta J_0)^{-1/2}.
\end{equation}
In particular, no universal bound of the form $\|(\lambda-G_{k\ell})^{-1}\|\le C/r_{k\ell}$ can hold across
all oblique modes in the closed right half-plane.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:quasi} and completion of Theorem~\ref{thm:growth}]
Set $u=t/V_*$ and $D=m^{-1/3}=\delta^{-1}$. We impose $D\ge J_0$ only for the resolvent estimate.
Write the strongly diffusive component first and denote by $\mathcal A$ the scaled normal generator (after the
adjoint--conjugation--swap transformation when $\nu=d<\mu$). Fix a real cutoff $\phi\in C_c^\infty(-1/2,1/2)$
equal to $1$ near $0$. For each initial wavenumber $\tau_0\in[J_0,2J_0]$, define the moving frequency
$\xi_u=\tau_0+u$, the damping factor $\beta_u$, and the tilted wave packet $X_{\tau_0}$ by
\[
 \begin{gathered}
  \xi_u=\tau_0+u,\qquad
  \beta_u=\exp\left[-\int_{\tau_0}^{\xi_u}\left(m(1+x^2)+\frac{\Gamma}{x^2}\right)\dd x\right],\\
  U_{\xi_u}=e^{-\ii\xi_u s}\bigl(\xi_u^{-2}\phi-2\ii\xi_u^{-3}\phi'\bigr),\qquad
  X_{\tau_0}=\beta_u\left(\frac{\ii B}{n}U_{\xi_u},\ LU_{\xi_u}\right).
 \end{gathered}
\]
The relation $nL(X_{\tau_0})_1-\ii B(X_{\tau_0})_2=0$ follows from the definition of the two components for
any choice of $U_{\xi_u}$.
To see the role of the correction in $U_{\xi_u}$, use
\[
 L(e^{-\ii\xi s}h)=e^{-\ii\xi s}\bigl((1+\xi^2)h+2\ii\xi h'-h''\bigr).
\]
The term $-2\ii\xi^{-3}\phi'$ cancels the order $\xi^{-1}$ contribution of $2\ii\xi h'$.
Consequently
\[
 LU_{\xi_u}=e^{-\ii\xi_u s}\Phi_{\xi_u},\qquad
 \Phi_{\xi_u}=\phi+\xi_u^{-2}(\phi+3\phi'')-2\ii\xi_u^{-3}L\phi'.
\]
Evaluating the residual $F_{\tau_0}=(\partial_u-\mathcal A)X_{\tau_0}$, the moving phase $e^{-\ii\xi_u s}$
cancels the shear transport $\ii s$ identically. Using $\|L_{\mathrm D}^{-1}U_{\xi_u}'\|_H\le\|U_{\xi_u}\|_2$
and $\|\partial_{\xi_u}\Phi_{\xi_u}\|_{H^1}\lesssim\xi_u^{-3}$, and noting that the remaining coupling and
diffusion residuals in the weak component are $\Gamma\beta_u(U_{\xi_u}-\xi_u^{-2}LU_{\xi_u})$ and
$m\beta_u e^{-\ii\xi_u s}(2\ii\xi_u\Phi_{\xi_u}'-\Phi_{\xi_u}'')$, we obtain
\[
 \|(F_{\tau_0})_1\|_H\lesssim\frac{B}{n}\left(\frac{|\beta_u'|}{\xi_u}+\frac{\beta_u}{\xi_u^2}\right),\qquad
 \|(F_{\tau_0})_2\|_H\lesssim\beta_u\left(m\xi_u^2+\frac{1+\Gamma}{\xi_u^2}\right).
\]
Because $B/n\le J_0$, $\int_0^\infty|\beta_u'|\,\dd u=1$, and $\int_0^\infty\beta_u m\xi_u^2\,\dd u\le 1$,
integrating over $u\ge 0$ yields $\int_0^\infty\|F_{\tau_0}\|\,\dd u\lesssim 1$ uniformly in
$\tau_0\in[J_0,2J_0]$.

For the transient bound in Theorem~\ref{thm:growth}, set $\tau_0=J_0$.
If $D\ge2J_0$, then $\beta_u\gtrsim1$ at $\xi_u=D$.
The derivative of the second component on the plateau of $\phi$ yields $\|X_{J_0}(u)\|_{H\oplus H}\gtrsim D$.
Duhamel's formula now gives
\[
 D\lesssim \sup_{0\le u\le D}\|e^{u\mathcal A}\|
 \left(\|X_{J_0}(0)\|_{H\oplus H}+\int_0^D\|F_{J_0}\|\,\dd u\right)
 \lesssim J_0\sup_{0\le u\le D}\|e^{u\mathcal A}\|.
\]
For every $D<2J_0$, including $D<J_0$, the same lower bound $cD/J_0$ follows from the identity at $u=0$.
Choosing $\ell=1$ and $k=\lceil M^{-1/2}\rceil\ge 1$ (valid for all $M\le 1$) gives $V_*,n,J_0\asymp 1$ and
$D\asymp(M/d)^{1/3}$, proving \eqref{eq:oblique-peak}. Together with the planar bounds proved in
Section~\ref{sec:mean_planar}, this completes Theorem~\ref{thm:growth}.
At the fixed mode $k=\ell=1$ the same argument gives a peak of at least $cMd^{-1/3}$.

For the resolvent lower bound \eqref{eq:lowerR}, assume now that $D\ge J_0$ and average $X_{\tau_0}$
uniformly over $\tau_0\in[J_0,2J_0]$, denoting the average by $\langle\cdot\rangle$.
The first component of $\langle X_{\tau_0}(0)\rangle$ is
bounded in $H$, while the second differs by $O_H(J_0^{-1})$ from
$\phi J_0^{-1}\int_{J_0}^{2J_0}e^{-\ii\tau_0 s}\,\dd\tau_0$, whose $H$ norm is $O(\sqrt{J_0})$ by Plancherel
on $\RR$ prior to restriction; hence $\|\langle X_{\tau_0}(0)\rangle\|\lesssim\sqrt{J_0}$.
For $\zeta=b_0/D$, the cubic decay $\beta_u\lesssim\exp(-(\xi_u/D)^3/3)$ allows integration in the graph norm
without assuming any semigroup decay:
\[
 (\zeta-\mathcal A)\int_0^\infty e^{-\zeta u}\langle X_{\tau_0}\rangle\,\dd u
 =\langle X_{\tau_0}(0)\rangle+\int_0^\infty e^{-\zeta u}\langle F_{\tau_0}\rangle\,\dd u,
\]
where the right-hand side has norm $O(\sqrt{J_0})$. On $|s|\le c_0/D$ (inside the plateau where
$\phi\equiv 1$), the $s$-derivative of the second component of $X_{\tau_0}$ is exactly
$-\ii(\xi_u+\xi_u^{-1})\beta_u e^{-\ii\xi_u s}$. Whenever $2D\le\xi_u\le 3D$ (with $D\ge J_0$ sufficiently
large), the exponent satisfies
\begin{align*}
 \zeta u+\int_{\tau_0}^{\xi_u}\left(m(1+x^2)+\frac{\Gamma}{x^2}\right)\dd x
 &\le \frac{2}{D}\cdot 3D + m(3D+9D^3) + \frac{\Gamma}{J_0}\\
 &\le 6 + 3D^{-2} + 9 + 1 \le 19,
\end{align*}
so $e^{-\zeta u}\beta_u\ge e^{-19}$. On the tail $\xi_u>L_0 D$ (for $L_0>3$), since $\tau_0\le 2J_0\le 2D$, we
have $\int_{\tau_0}^{\xi_u} m x^2\,\dd x\ge (\xi_u/D)^3/3-8/3$ and hence
$\beta_u\le e^{8/3}e^{-(\xi_u/D)^3/3}$. Choose $L_0>3$ so that the absolute integral of the derivative over
this tail is smaller than $\frac12 e^{-19}D^2$.
Next take $c_0$ inside the plateau with $c_0 L_0<\pi/3$. The projection onto $-\ii$ is nonnegative up to
$L_0D$, and its integral over $[2D,3D]$ is at least
\[
 \frac{e^{-19}}2\int_{2D}^{3D}\xi\,\dd\xi=\frac54 e^{-19}D^2 .
\]
The resulting pointwise lower bound $cD^2$ on $|s|\le c_0/D$ survives averaging in $\tau_0$.
Integrating over $|s|\le c_0/D$ gives
$\bigl\|\int_0^\infty e^{-\zeta u}\langle X_{\tau_0}\rangle\,\dd u\bigr\|_{H\oplus H}\gtrsim D^{3/2}$.
Returning to physical variables cancels the two $a^{-1/2}$ factors in the operator norm and multiplies the
resolvent by $V_*$; since $r_{k\ell}V_*\ge D^{-1}$, we obtain \eqref{eq:lowerR}.
To see the obstruction to a uniform upper bound, take $\ell=1$, $k=\lceil M^{-1/2}\rceil$,
$M\to0$ and $d/M\to0$. Then $\delta J_0\to0$. Proposition~\ref{prop:blockright} gives
$0\in\rho(G_{k\ell})$ for small $M$, so \eqref{eq:lowerR} at $b_0=0$ rules out a universal $C/r_{k\ell}$
bound. Only this last application needs the oblique spectral exclusion.
\end{proof}

\subsection{A coupled eigenmode with two wall scales}

At equal diffusivities the no-slip and perfectly conducting wall conditions couple the Els\"asser variables
$q\pm r_b$.
We construct a family of eigenmodes with both the Airy scale $\delta_\kappa=(\kappa/k)^{1/3}$ and the thinner
scale $\sqrt{\kappa/(2\ell)}$.
The estimates hold for fixed mode indices. Fix positive integers $k,\ell\in\mathbb N$, let $\nu=\mu=\kappa$,
and define
\[
 \begin{gathered}
  \delta_\kappa=\left(\frac{\kappa}{k}\right)^{1/3},\qquad \gamma_\kappa=k\delta_\kappa,\qquad \alpha=e^{\ii\pi/6},\\
  X=\frac{1+y}{\delta_\kappa},\qquad T=\frac{2}{\delta_\kappa},\qquad \Theta_H=\frac{2\ell}{\gamma_\kappa}.
 \end{gathered}
\]

\begin{proposition}\label{prop:wall}
For each fixed zero $z_j<0$ of the Airy function $\Ai$, there exists an eigenvalue of $G_{k\ell}$ at
$\nu=\mu=\kappa$ satisfying
\begin{equation}\label{eq:wallroot}
 \lambda_j=\ii(k+\ell)-\kappa a^2+\gamma_\kappa\alpha^2 z_j+\frac{\ii\gamma_\kappa}{\sqrt{2\ii\ell/\gamma_\kappa}}+O(\gamma_\kappa\delta_\kappa)
\end{equation}
as $\kappa\downarrow 0$ (where all square roots take positive real part).
One may choose an eigenfunction with $v=h=0$; under a suitable normalization of $f=q+r_b$ and $g=q-r_b$,
locally uniformly for $X,R\ge 0$,
\[
 f(X)\longrightarrow\Ai(z_j+\alpha X),\qquad
 \frac{g(R/\sqrt{\Theta_H})}{g(0)}\longrightarrow e^{-e^{\ii\pi/4}R}.
\]
The two physical boundary-layer thicknesses are $\delta_\kappa=(\kappa/k)^{1/3}$ and
$\delta_\kappa/\sqrt{\Theta_H}=\sqrt{\kappa/(2\ell)}$.
\end{proposition}
\begin{proof}
Setting $v=h=0$ decouples the perpendicular equations $(\lambda+\ii ky+\kappa L_a)q-\ii\ell r_b=0$ and
$(\lambda+\ii ky+\kappa L_a)r_b-\ii\ell q=0$ with boundary conditions $q=r_b'=0$ at $y=\pm 1$.
Parametrize $\lambda=\ii(k+\ell)-\kappa a^2+\gamma_\kappa\alpha^2 z$.
Adding and subtracting the two equations for $f=q+r_b$ and $g=q-r_b$ in the stretched wall variable
$X=(1+y)/\delta_\kappa\in[0,T]$ yields
\[
 \begin{gathered}
  f''=(\ii X+\alpha^2 z)f,\qquad g''=\bigl(\ii(X+\Theta_H)+\alpha^2 z\bigr)g,\\
  f+g=f'-g'=0\qquad (X=0,T).
 \end{gathered}
\]
Set $A_{\mathrm{Ai}}(X)=\Ai(z+\alpha X)$ and $B_{\mathrm{Ai}}(X)=\Bi(z+\alpha X)$, and expand the general
solution as
\begin{align*}
 f(X)&=c_1 A_{\mathrm{Ai}}(X)+c_2\frac{B_{\mathrm{Ai}}(X)}{B_{\mathrm{Ai}}(T)},\\
 g(X)&=c_3\frac{A_{\mathrm{Ai}}(X+\Theta_H)}{A_{\mathrm{Ai}}(\Theta_H)}+c_4\frac{B_{\mathrm{Ai}}(X+\Theta_H)}{B_{\mathrm{Ai}}(T+\Theta_H)}.
\end{align*}
For $z$ in a fixed small disk centered at $z_j$, all large arguments $z+\alpha X$ (at
$X=\Theta_H,T,T+\Theta_H$) lie strictly inside the sector $|\arg Z|<\pi/3$, where the standard Airy
asymptotics \cite[Eqs.~9.7.5--9.7.8]{DLMF} give
\[
 -\frac{A_{\mathrm{Ai}}'(X)}{A_{\mathrm{Ai}}(X)}=\alpha\sqrt{z+\alpha X}+O(X^{-1}),\qquad
 \frac{B_{\mathrm{Ai}}'(X)}{B_{\mathrm{Ai}}(X)}=\alpha\sqrt{z+\alpha X}+O(X^{-1}).
\]
Put $b_0=-A_{\mathrm{Ai}}'(\Theta_H)/A_{\mathrm{Ai}}(\Theta_H)$, $b_1=B_{\mathrm{Ai}}'(T)/B_{\mathrm{Ai}}(T)$,
and $b_2=B_{\mathrm{Ai}}'(T+\Theta_H)/B_{\mathrm{Ai}}(T+\Theta_H)$.
Since $\alpha^3=\ii$, we have $b_0=\sqrt{\ii\Theta_H}(1+O(\delta_\kappa))$ and
$|b_1+b_2|\gtrsim\delta_\kappa^{-1/2}$. Because both $\Theta_H$ and $T$ are comparable to
$\delta_\kappa^{-1}$, evaluating the four boundary conditions $f+g=0$ and $f'-g'=0$ at $X=0$ and $X=T$ yields
the $4\times 4$ linear system with matrix
\[
 \begin{pmatrix}
  \Ai(z) & 0 & 1 & 0\\
  \alpha\Ai'(z) & 0 & b_0 & 0\\
  0 & 1 & 0 & 1\\
  0 & b_1 & 0 & -b_2
 \end{pmatrix}
 +O\bigl(e^{-c\delta_\kappa^{-3/2}}\bigr),
\]
where the error matrix is holomorphic in $z$. Permute the columns to the order $(1,3,2,4)$.
The leading matrix then has two diagonal blocks with determinants $b_0\Ai(z)-\alpha\Ai'(z)$ and $-(b_1+b_2)$.
Dividing the determinant of the permuted matrix by $-b_0(b_1+b_2)\ne0$ reduces the eigenvalue equation to
\[
 \Ai(z)-\frac{\alpha}{b_0}\Ai'(z)+O\bigl(e^{-c'\delta_\kappa^{-3/2}}\bigr)=0.
\]
Since every zero $z_j$ of $\Ai$ is simple (by ODE uniqueness), Rouch\'e's theorem and Taylor expansion yield a
unique root $z=z_j+\alpha/\sqrt{\ii\Theta_H}+O(\delta_\kappa)$, establishing \eqref{eq:wallroot} via
$\alpha^3=\ii$. The lower bound on $|b_1+b_2|$ in the $X=T$ equations yields
\[
 |c_2|+|c_4|\lesssim e^{-c'\delta_\kappa^{-3/2}}(|c_1|+|c_3|).
\]
The first row gives $|c_3|\lesssim |c_1|$ by absorption, so a nonzero vector has $c_1\ne0$. Normalize $c_1=1$.
The second row now gives $c_3=-\alpha\Ai'(z_j)/\sqrt{\ii\Theta_H}+O(\delta_\kappa)$.
Finally, integrating $-A_{\mathrm{Ai}}'/A_{\mathrm{Ai}}=\sqrt{\ii\Theta_H}(1+O(\delta_\kappa))$ over
$[\Theta_H,\Theta_H+R/\sqrt{\Theta_H}]$ yields $g(R/\sqrt{\Theta_H})/g(0)\to e^{-e^{\ii\pi/4}R}$ locally
uniformly for $R\ge 0$. Note that although $g(0)=O(\delta_\kappa^{1/2})$ is small, its wall slope
$g'(0)=f'(0)\to\alpha\Ai'(z_j)\ne 0$ stays of order one.
\end{proof}
\section*{Acknowledgements and disclosure of computational and AI assistance}

The finite calculations listed in Appendix~\ref{app:cert} were checked by exact rational arithmetic in Python.
The operator limits, boundary conditions and parameter reductions are proved analytically.
ChatGPT (OpenAI) assisted with mathematical derivations, proof checking, manuscript revision and the
verification programs.
Gemini (Google) assisted with English language and style. The authors take responsibility for the contents of
the paper.
\appendix

\section{Auxiliary quadratic form for two wall conditions}\label{app:algebra}

The algebraic lemma below is used directly in Lemma~\ref{cmp:moment} for the exponential comparison profile
and in Lemma~\ref{sb:critical} for the transposed critical wall equation.
Its proof uses only the displayed algebraic identities and finite rational inequalities.
All parameters in this appendix are local.

For a real parameter $h>0$, set $z=(1-\ii h)/(1+\ii h)$ and define
\[
 \begin{gathered}
  d=a^2 z^2,\qquad f=\frac{1}{\ii z^3},\qquad c=\ii z,\qquad b=\bar z\Theta,\qquad p=\mu_* a^2,\qquad \mu_*\ge 0,\\
  \eps=pf(\bar z^2-z^2),\qquad w=b+\eps,\qquad C_1=\lambda c.
 \end{gathered}
\]
Let $t\in[0,0.1]$ and $p\in[0,0.001]$. In the table below, the endpoints $(\Delta_-,\Delta_+)$ in the last
column specify an affine function $\Delta(\Theta)$ on each row's $\Theta$-interval:
\begin{equation}\label{cmp:regions}
 \begin{array}{c|ccccc}
  & h & \lambda & a^2 & \Theta & (\Delta_-,\Delta_+)\\ \hline
% BEGIN EXACT regions
  1 & 0.17 & 1 & [0,1] & [0,0.1] & (0.18,0.18)\\
  \mathrm A & 0.18 & 1 & [0,1] & [0.1,0.225] & (0.18,0.18)\\
  \mathrm B & 0.21 & 1 & [0,0.20] & [0.225,0.48] & (0.18,0.18)\\
  \mathrm C & 0.268 & 1 & [0,0.044] & [0.48,1.4] & (0.18,0.504)\\
  5 & 0.24 & [0,1] & 1 & [0,0.1] & (0.18,0.18)
% END EXACT regions
 \end{array}
\end{equation}

\begin{lemma}\label{cmp:algebra}
For parameters lying in any row of \eqref{cmp:regions}, let $V=U'$ and $F=V'-dU$ on $\RR_+$, and denote wall
values at $x=0$ by subscript $0$. Suppose a smooth decaying function $U$ on $\RR_+$ satisfies
\begin{equation}\label{cmp:local}
 \begin{gathered}
  \mathcal L:=\mu_* f(F''-dF)+(b-x)F-C_1 U=0,\qquad \mu_* F(0)=0,\\
  -\mu_* f F'(0)=(1+t)U_0+bV_0+E,
 \end{gathered}
\end{equation}
that all bulk integrals below converge, and that the boundary flux vanishes at infinity.
If $|E|\le\Delta|U_0|$, then $U\equiv 0$. When $\mu_*=0$, the first wall condition is vacuous and the second
reads $(1+t)U_0+bV_0+E=0$, requiring no boundary trace of $F$.
\end{lemma}

\begin{proof}
Choose complex constants $H,L_*,K,k_*$ and real constants $B_*,Y,A_*,\allowbreak r_*,n_*,v_*,g$ as tabulated
below. Write
\[
 \mathsf H(a_1,a_2,a_3;u_1,u_2,u_3)=
 \begin{pmatrix}
  a_1 & u_1/2 & u_2/2\\
  \bar u_1/2 & a_2 & u_3/2\\
  \bar u_2/2 & \bar u_3/2 & a_3
 \end{pmatrix},
\]
and let $\mathsf H_2(a_1,a_2;u_1)$ denote its leading $2\times 2$ block.
For a column vector $\mathbf y$ and Hermitian matrix $M$, abbreviate $[\mathbf y]_M=\mathbf y^* M\mathbf y$.
Set $\mathbf u=(U,V,F)^{\mathsf T}$ and define the multiplier and fluxes
\begin{align*}
 T_0&=H\bar U+L_*\bar V+K\bar F,\\
 S_d&=\mu_* f\bigl\{F'T_0-F(H\bar V+L_*\bar d\,\bar U)\bigr\}-\frac{1}{2}\mu_* B_*|F|^2,\\
 S_0&=\bigl(H(w-x)-k_*-v_* x\bigr)V\bar U-C_1 K U\bar V\\
 &\quad -\left(C_1 L_*+\frac{A_*+n_* x}{2}\right)|U|^2-\frac{r_*+Yx}{2}|V|^2.
\end{align*}
We claim the exact pointwise flux identity
\begin{equation}\label{cmp:flux}
 \sR\bigl(\mathcal L T_0-S_d'-S_0'\bigr)=[\mathbf u]_{M+xP}+\mu_*\bigl[(F,F')^{\mathsf T}\bigr]_{D_*},
\end{equation}
where the four Hermitian matrices are
\begin{equation}\label{cmp:matrices}
 \begin{aligned}
  M&=\mathsf H\bigl(m_1,m_2,m_3;\ H+L_*\lambda c+A_*+r_*\bar d+v_*,\ k_*,\ L_* w+r_*\bigr),\\
  m_1&=\sR\bigl[-H(wd+\lambda c)+K\lambda c\bar d+k_* d\bigr]+\frac{n_*}{2},\\
  m_2&=\sR\bigl[-Hw+K\lambda c+k_*\bigr]+\frac{Y}{2},\qquad m_3=\sR\bigl[K(b-pz^2 f)\bigr],\\
  D_*&=\mathsf H_2\bigl(\sR(Hf),-\sR(Kf);\ -L_* f+B_*\bigr),\\
  P&=\mathsf H\bigl(\sR((H+v_*)d),\ \sR H+v_*,\ -\sR K;\ Y\bar d+n_*,\ v_*,\ -L_*+Y\bigr).
 \end{aligned}
\end{equation}
Indeed, using $\mu_* f(\bar d-d)=\eps$ gives
\begin{align*}
 \sR(\mathcal L T_0-S_d')
 &=\mu_*\sR\bigl\{f\bigl(H|F|^2-L_* F'\bar F-K|F'|^2\bigr)+B_* F'\bar F\bigr\}\\
 &\quad +\sR\bigl\{(w-x)F(H\bar U+L_*\bar V)+(b-x-pz^2 f)K|F|^2\bigr\}\\
 &\quad -\sR(C_1 U T_0),
\end{align*}
and substituting $(V\bar U)'=F\bar U+|V|^2+d|U|^2$ together with its complex conjugate verifies
\eqref{cmp:flux} (note that \eqref{cmp:flux} holds identically for arbitrary complex $b$ with $w=b+\eps$).

Integrating \eqref{cmp:flux} over $\RR_+$ and substituting the boundary conditions \eqref{cmp:local} produces
the wall contribution
\begin{align*}
 -\sR(S_d+S_0)(0)
 &=\sR\Bigl\{\bigl((1+t)U_0+E\bigr)(H\bar U_0+L_*\bar V_0)+(k_*-H\eps)V_0\bar U_0\\
 &\qquad +C_1 K U_0\bar V_0+\left(C_1 L_*+\frac{A_*}{2}\right)|U_0|^2\Bigr\}\\
 &\quad +\sR\left(bL_*+\frac{r_*}{2}\right)|V_0|^2.
\end{align*}
The bulk integral in \eqref{cmp:flux} equals $\sR(S_d+S_0)(0)$ since $\mathcal L=0$.
If $[\mathbf b]_{\mathsf W}$ is a lower bound for the displayed negative flux, we therefore have
\begin{equation}\label{cmp:gram}
 0\ge \int_0^\infty [\mathbf u]_M\,\dd x+\int_0^\infty x[\mathbf u]_P\,\dd x+\mu_*\int_0^\infty\bigl[(F,F')^{\mathsf T}\bigr]_{D_*}\,\dd x+[\mathbf b]_{\mathsf W}.
\end{equation}

In rows~$1$ and~$5$, write $E=E_0 U_0$ with $|E_0|\le 0.18$ (setting $E_0=0$ if $U_0=0$), put
$Q=(1+t+E_0)^{-1}$, and set $L_*=-K\lambda c Q$ so that the coefficient of $U_0\bar V_0$ cancels identically.
Taking $J_*=H_*$ when $H=H_* Q$ and $J_*=0.82\le\sR(1+t+E_0)$ when $H=1$, we obtain
$\mathbf b=(U_0,V_0)^{\mathsf T}$ and
\begin{equation}\label{cmp:walltwo}
 \mathsf W=\mathsf H_2\bigl(\sR(J_*+L_*\lambda c)+A_*/2,\ \sR(L_* b)+r_*/2;\ k_*-H\eps\bigr).
\end{equation}
Since $|1+t+E_0-1.05|\le 0.23$ and $1.05^2-0.23^2=1.1025-0.0529=1.0496$, complex inversion maps this closed
disk onto the closed disk centered at $1.05/1.0496$ of radius $0.23/1.0496$; hence
\[
 |\sR(Q-1)|+|\sI Q|\le\sqrt{2}\,\frac{0.23+0.0004}{1.0496}<0.32.
\]
In rows~$\mathrm A,\mathrm B,\mathrm C$, set $e_b=E/\Delta$ and add the nonpositive term $g(|e_b|^2-|U_0|^2)$
($g>0$), obtaining $\mathbf b=(U_0,V_0,e_b)^{\mathsf T}$ and
\begin{equation}\label{cmp:wallthree}
 \begin{aligned}
  \mathsf W&=\mathsf H\bigl(w_1,w_2,g;\ \overline{(1+t)L_*+K\lambda c}+k_*-H\eps,\ H\Delta,\ L_*\Delta\bigr),\\
  w_1&=\sR\bigl[(1+t)H+L_*\lambda c\bigr]+\frac{A_*}{2}-g,\qquad w_2=\sR(L_* b)+\frac{r_*}{2}.
 \end{aligned}
\end{equation}

For rows~$1$ and~$5$ of \eqref{cmp:regions}, use \eqref{cmp:walltwo} with $B_*=0$, $u=\Theta+p$, and the
parameters
\[
 \begin{array}{c|cc}
  & 1 & 5\\ \hline
% BEGIN EXACT special
  H & (1.4+1.2\ii)Q & 1\\
  K & -0.1-\ii & -0.06-0.25\ii\\
  Y & -0.6 & 0.3-0.2\lambda\\
  A_* & -0.6 & -1+0.2\lambda-0.7u\\
  r_* & 2.8u & (0.3+0.4\lambda)u\\
  k_* & (0.3+0.5\ii)u & (0.4-0.3\lambda)u\\
  (n_*,v_*) & (0,0) & (0.8,0.1)
% END EXACT special
 \end{array}
\]
For rows~$\mathrm A,\mathrm B,\mathrm C$, use \eqref{cmp:wallthree} with $n_*=v_*=0$ and
\[
 \begin{array}{c|rrrrr}
  & H & L_* & K & B_* & Y\\ \hline
% BEGIN EXACT coefficients
  \mathrm A & 1.26+0.8\ii & -1.16+0.31\ii & -0.07-\ii & 0 & -0.69\\
  \mathrm B & 0.1+1.21\ii & -1.35 & -0.001-\ii & -1.35 & -1.35\\
  \mathrm C & 0.02+5.24\ii & -1.16 & -0.01-\ii & -1.16 & -1.16
% END EXACT coefficients
 \end{array}
\]
while interpolating $(A_*,r_*,\sR k_*,\sI k_*,g)$ affinely in $\Theta$ between the endpoint tuples
{\small\setlength{\arraycolsep}{3pt}
\[
 \begin{array}{c|ll}
  & - & +\\ \hline
% BEGIN EXACT endpoints
  \mathrm A & (0.18,0.36,0.16,-0.05,0.31) & (0.15,0.61,0.25,-0.10,0.49)\\
  \mathrm B & (2.38,0.82,0.59,-0.16,0.34) & (2.38,1.43,0.72,-0.31,0.34)\\
  \mathrm C & (7.05,2.20,1.85,0.82,0.63) & (10.99,5.76,3.39,0.73,1.54)
% END EXACT endpoints
 \end{array}
\]}

\smallskip
\noindent\emph{Positivity check.}
Each of the four matrices $D_*,P,M,\mathsf W$ is separately affine in $\Theta,p,a^2$ and (where present) in
$t$ and the joint real coordinates $(\sR Q,\sI Q)$ of $Q$. By convexity of the positive semidefinite cone, it
suffices to check the retained principal blocks at the vertices.
Along with the listed endpoints of $\Theta$ and $a^2$, take $p\in\{0,0.001\}$, $t\in\{0,0.1\}$ in
\eqref{cmp:wallthree}, and the four diamond vertices $Q\in\{0.68,1.32,1\pm 0.32\ii\}$ in \eqref{cmp:walltwo}.
In row~$5$, where entries have degree at most $2$ in $\lambda\in[0,1]$, writing any matrix $G(\lambda)$ in the
quadratic Bernstein basis
\[
 \begin{gathered}
  G(\lambda)=(1-\lambda)^2 G(0)+2\lambda(1-\lambda)G_{\mathrm m}+\lambda^2 G(1),\\
  G_{\mathrm m}=2G(1/2)-\frac{G(0)+G(1)}{2},
 \end{gathered}
\]
reduces positivity on $[0,1]$ to checking the three coefficient matrices $G(0)$, $G_{\mathrm m}$, and $G(1)$
before taking determinants.

For any Hermitian $3\times 3$ matrix $\mathsf H(a_1,a_2,a_3;u_1,u_2,u_3)$, the three leading principal minors
are
\[
 \begin{gathered}
  d_1=a_1,\qquad d_2=a_1 a_2-\frac{|u_1|^2}{4},\\
  d_3=a_3 d_2-\frac{1}{4}\bigl(a_1|u_3|^2+a_2|u_2|^2-\sR(u_1 u_3\bar u_2)\bigr).
 \end{gathered}
\]
On degenerate faces where a row and column vanish identically---namely the last row and column of $M$ and
$\mathsf W$ at $\Theta+p=0$ in rows~$1$ and~$5$, and the first row and column of $P$ at $a^2=0$---we test the
retained principal block. The table gives the floor of $10^7$ times the smallest retained leading principal
minor in each family over the vertex and Bernstein coefficient matrices. No division by $\Theta+p$ is used.
\begin{equation}\label{cmp:checks}
 \begin{array}{c|rrrr}
  & D_* & P & M & \mathsf W\\ \hline
% BEGIN EXACT minors
  1 & 6474963 & 155122 & 399 & 2341\\
  \mathrm A & 4479983 & 48828 & 2001 & 1708\\
  \mathrm B & 1083936 & 9 & 475 & 1297\\
  \mathrm C & 1798 & 335 & 14981 & 188608\\
  5 & 684635 & 83246 & 94 & 365
% END EXACT minors
 \end{array}
\end{equation}
Thus all four quadratic forms in \eqref{cmp:gram} are nonnegative, and the $M$-form is strictly positive
whenever $U\ne 0$ (including on the degenerate face $\Theta+p=0$). By \eqref{cmp:gram}, $U\equiv 0$.
\end{proof}
\section{Finite rational inequalities and exact arithmetic verification}\label{app:cert}

We specify the finite checks for Section~\ref{sec:halfline} and Appendix~\ref{app:algebra}.
All interval tests include endpoints wherever the expressions are defined.
Evaluating a limiting polynomial at zero diffusivity makes no assertion of solvability at that endpoint.

\smallskip
\noindent\emph{Polynomial and matrix certification.}
In Lemma~\ref{pos:commoncut} (\eqref{pos:cutpoly}), the substitutions $y=6s/(1+s)$ and $y=6+s$ map
$s\in[0,\infty)$ onto $[0,6)$ and $[6,\infty)$, respectively; subtracting $10^{-6}W_*$ from $\Delta$ prior to
these substitutions reduces the lower bound to checking nonnegative rational coefficients.
For parameter-dependent Hermitian matrices such as \eqref{cmp:matrices}, multiaffine or Bernstein coefficients
are extracted at the matrix level before testing positive definiteness, since any nonnegative linear
combination of positive semidefinite matrices is positive semidefinite (whereas taking determinants first
generally destroys affine dependence). Whenever a coordinate vanishes identically along a boundary face, the
Sylvester minor test applies to the retained principal block.

\smallskip
\noindent\emph{Reproducibility.}
The companion programs for version~2.4 use only the Python standard library and exact integer or
rational arithmetic. Place the manuscript one directory above the verification directory.
When run from the verification directory with Python optimization disabled, the commands
\begin{verbatim}
python3 -B verify.py --tex ../manuscript_v2.4.tex
python3 -B crosscheck.py --tex ../manuscript_v2.4.tex
\end{verbatim}
check the manuscript digest and read the nine marked arrays. The first program recomputes the
finite inequalities and compares the rational witnesses with the archived data. Its
\verb|--tables| option, used in place of \verb|--tex|, retains the package checks and
recomputes the finite inequalities from the arrays while omitting the full-source checks.

The checks cover the scalar polynomial barriers, four determinant intervals, five increments and
the $512$ endpoint matrices in \eqref{cmp:checks} with $1\,248$ retained leading minors.
For the real-axis tests in Subsection~\ref{sec:finiteinteger}, the first program uses ordinary powers
and a factorial basis with shared exact arithmetic. In each of three rows it compares two squared
bounds (wall and norm) and three real Gram entries for each of six pairs, giving $60$ comparisons
in total.

The second program parses all nine arrays independently, reconstructs the wall and bulk forms from
the flux identity and computes the moment products by Laguerre orthogonality. For \eqref{pos:cutpoly},
the Fourier quartics and the determinant $D_8$ in Lemma~\ref{win:quadratic}, it recovers polynomial
coefficients by exact Newton interpolation. A polynomial of degree at most $d_0$ is determined by
its values at $d_0+1$ distinct points. The degree bounds before cancellation are $13$, $5$ and $10$,
respectively, the last after the congruence clearing the Laurent poles. Coefficient signs or the
stated square decompositions then give the required inequalities. This reproduces all archived
rational witnesses, although some additional inequalities are checked only by the first program.
The inventory lists the arrays read from the manuscript. Other formulas and constants entered in
the code require separate comparison with the text. The programs certify only the specified finite
calculations.


\begin{thebibliography}{99}

\bibitem{ABN}
D.~Albritton, R.~Beekie and M.~Novack,
\emph{Enhanced dissipation and H\"ormander's hypoellipticity},
J. Funct. Anal. \textbf{283} (2022), no.~3, Paper No.~109522, 38~pp.
\href{https://arxiv.org/abs/2105.12308}{arXiv:2105.12308}.

\bibitem{AH}
Y.~Almog and B.~Helffer,
\emph{On the stability of laminar flows between plates},
\href{https://doi.org/10.1007/s00205-021-01673-0}{Arch. Ration. Mech. Anal. \textbf{241} (2021), 1281--1401}.
\href{https://arxiv.org/abs/1908.06328}{arXiv:1908.06328}.

\bibitem{BSS}
C.~Bardos, C.~Sulem and P.-L.~Sulem,
\emph{Longtime dynamics of a conductive fluid in the presence of a strong magnetic field},
\href{https://doi.org/10.1090/S0002-9947-1988-0920153-5}{Trans. Amer. Math. Soc. \textbf{305} (1988), 175--191}.

\bibitem{BCZ}
J.~Bedrossian and M.~Coti Zelati,
\emph{Enhanced dissipation, hypoellipticity, and anomalous small noise inviscid limits in shear flows},
Arch. Ration. Mech. Anal. \textbf{224} (2017), 1161--1204.
\href{https://arxiv.org/abs/1510.08098}{arXiv:1510.08098}.

\bibitem{BGM}
J.~Bedrossian, P.~Germain and N.~Masmoudi,
\emph{On the stability threshold for the 3D Couette flow in Sobolev regularity},
\href{https://annals.math.princeton.edu/2017/185-2/p04}{Ann. of Math. (2) \textbf{185} (2017), 541--608}.

\bibitem{BH}
J.~Bedrossian and S.~He,
\emph{Inviscid damping and enhanced dissipation of the boundary layer for 2D Navier--Stokes linearized around
Couette flow in a channel},
Comm. Math. Phys. \textbf{379} (2020), no.~1, 177--226.
\href{https://arxiv.org/abs/1909.07230}{arXiv:1909.07230}.

\bibitem{BM}
J.~Bedrossian and N.~Masmoudi,
\emph{Inviscid damping and the asymptotic stability of planar shear flows in the 2D Euler equations},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{122} (2015), 195--300.
\href{https://arxiv.org/abs/1306.5028}{arXiv:1306.5028}.

\bibitem{BMV}
J.~Bedrossian, N.~Masmoudi and V.~Vicol,
\emph{Enhanced dissipation and inviscid damping in the inviscid limit of the Navier--Stokes equations near the
two dimensional Couette flow},
Arch. Ration. Mech. Anal. \textbf{219} (2016), 1087--1159.
\href{https://arxiv.org/abs/1408.4754}{arXiv:1408.4754}.

\bibitem{BVW}
J.~Bedrossian, V.~Vicol and F.~Wang,
\emph{The Sobolev stability threshold for 2D shear flows near Couette},
J. Nonlinear Sci. \textbf{28} (2018), 2051--2075.
\href{https://arxiv.org/abs/1604.01831}{arXiv:1604.01831}.

\bibitem{Braz}
P.~Braz e Silva,
\emph{Resolvent estimates for plane Couette flow},
\href{https://doi.org/10.1137/S0036139903426940}{SIAM J. Appl. Math. \textbf{65} (2004/05), 667--683}.

\bibitem{CLWZ}
Q.~Chen, T.~Li, D.~Wei and Z.~Zhang,
\emph{Transition threshold for the 2-D Couette flow in a finite channel},
\href{https://doi.org/10.1007/s00205-020-01538-y}{Arch. Ration. Mech. Anal. \textbf{238} (2020), 125--183}.
Numbering follows \href{https://arxiv.org/abs/1808.08736v1}{arXiv:1808.08736v1 (2018)}.

\bibitem{CWZ}
Q.~Chen, D.~Wei and Z.~Zhang,
\emph{Transition threshold for the 3D Couette flow in a finite channel},
Mem. Amer. Math. Soc. \textbf{296} (2024), no.~1478.
\href{https://arxiv.org/abs/2006.00721}{arXiv:2006.00721}.

\bibitem{CKRZ}
P.~Constantin, A.~Kiselev, L.~Ryzhik and A.~Zlato\v{s},
\emph{Diffusion and mixing in fluid flow},
\href{https://annals.math.princeton.edu/2008/168-2/p06}{Ann. of Math. (2) \textbf{168} (2008), 643--674}.

\bibitem{CDE}
M.~Coti Zelati, M.~G.~Delgadino and T.~M.~Elgindi,
\emph{On the relation between enhanced dissipation timescales and mixing rates},
\href{https://doi.org/10.1002/cpa.21831}{Comm. Pure Appl. Math. \textbf{73} (2020), 1205--1244}.

\bibitem{CEW}
M.~Coti Zelati, T.~M.~Elgindi and K.~Widmayer,
\emph{Enhanced dissipation in the Navier--Stokes equations near the Poiseuille flow},
Comm. Math. Phys. \textbf{378} (2020), 987--1010.
\href{https://arxiv.org/abs/1901.01571}{arXiv:1901.01571}.

\bibitem{DM}
Y.~Deng and N.~Masmoudi,
\emph{Long-time instability of the Couette flow in low Gevrey spaces},
Comm. Pure Appl. Math. \textbf{76} (2023), 2804--2887.
\href{https://arxiv.org/abs/1803.01246}{arXiv:1803.01246}.

\bibitem{Dolce}
M.~Dolce,
\emph{Stability threshold of the 2D Couette flow in a homogeneous magnetic field using symmetric variables},
Comm. Math. Phys. \textbf{405} (2024), Paper No.~94.
\href{https://arxiv.org/abs/2308.12589}{arXiv:2308.12589}.

\bibitem{DKZ}
M.~Dolce, N.~Knobel and C.~Zillinger,
\emph{Large norm inflation of the current in the viscous, nonresistive magnetohydrodynamics equations},
\href{https://doi.org/10.1137/24M1706918}{SIAM J. Math. Anal. \textbf{58} (2026), no.~2, 1699--1743}.
\href{https://arxiv.org/abs/2410.22804}{arXiv:2410.22804}.

\bibitem{HXY}
L.-B.~He, L.~Xu and P.~Yu,
\emph{On global dynamics of three dimensional magnetohydrodynamics: nonlinear stability of Alfv\'en waves},
\href{https://doi.org/10.1007/s40818-017-0041-9}{Ann. PDE \textbf{4} (2018), Paper No.~5}.

\bibitem{IMM}
S.~Ibrahim, Y.~Maekawa and N.~Masmoudi,
\emph{On pseudospectral bound for non-selfadjoint operators and its application to stability of Kolmogorov
flows},
Ann. PDE \textbf{5} (2019), no.~2, Paper No.~14, 84~pp.
\href{https://arxiv.org/abs/1710.05132}{arXiv:1710.05132}.

\bibitem{IJ}
A.~D.~Ionescu and H.~Jia,
\emph{Inviscid damping near the Couette flow in a channel},
Comm. Math. Phys. \textbf{374} (2020), 2015--2096.
\href{https://arxiv.org/abs/1808.04026}{arXiv:1808.04026}.

\bibitem{IJ23}
A.~D.~Ionescu and H.~Jia,
\emph{Non-linear inviscid damping near monotonic shear flows},
Acta Math. \textbf{230} (2023), no.~2, 321--399.
\href{https://arxiv.org/abs/2001.03087}{arXiv:2001.03087}.

\bibitem{Kno}
N.~Knobel,
\emph{Sobolev stability for the 2D MHD equations in the non-resistive limit},
Nonlinearity \textbf{38} (2025), 085019.
\href{https://arxiv.org/abs/2401.12548}{arXiv:2401.12548}.

\bibitem{Kn3}
N.~Knobel,
\emph{Transition and stability of 3D MHD around Couette flow},
\href{https://arxiv.org/abs/2511.14609}{arXiv:2511.14609 (2025)}.

\bibitem{KZ}
N.~Knobel and C.~Zillinger,
\emph{On echoes in magnetohydrodynamics with magnetic dissipation},
J. Differential Equations \textbf{367} (2023), 625--688.
\href{https://arxiv.org/abs/2301.06935}{arXiv:2301.06935}.

\bibitem{KL}
G.~Kreiss and M.~Liefvendahl,
\emph{Analytical and numerical investigation of the resolvent for plane Couette flow},
\href{https://doi.org/10.1137/S0036139901396759}{SIAM J. Appl. Math. \textbf{63} (2003), 801--817}.

\bibitem{LWZ}
T.~Li, D.~Wei and Z.~Zhang,
\emph{Pseudospectral and spectral bounds for the Oseen vortices operator},
Ann. Sci. \'Ec. Norm. Sup\'er. (4) \textbf{53} (2020), no.~4, 993--1035.
\href{https://arxiv.org/abs/1701.06269}{arXiv:1701.06269}.

\bibitem{Liss}
K.~Liss,
\emph{On the Sobolev stability threshold of 3D Couette flow in a uniform magnetic field},
\href{https://doi.org/10.1007/s00220-020-03768-3}{Comm. Math. Phys. \textbf{377} (2020), 859--908}.
\href{https://arxiv.org/abs/1812.11540}{arXiv:1812.11540}.

\bibitem{LLM}
F.~Luo, L.~Li and L.~Ma,
\emph{Asymptotic stability of two-dimensional magnetohydrodynamic system near the Couette flow in a finite
channel},
\href{https://doi.org/10.1007/s44198-024-00217-w}{J. Nonlinear Math. Phys. \textbf{31} (2024), Paper No.~51}.

\bibitem{MZ}
N.~Masmoudi and W.~Zhao,
\emph{Nonlinear inviscid damping for a class of monotone shear flows in a finite channel},
\href{https://annals.math.princeton.edu/2024/199-3/p03}{Ann. of Math. (2) \textbf{199} (2024), 1093--1175}.

\bibitem{MV}
C.~Mouhot and C.~Villani,
\emph{On Landau damping},
\href{https://doi.org/10.1007/s11511-011-0068-9}{Acta Math. \textbf{207} (2011), 29--201}.

\bibitem{DLMF}
F.~W.~J.~Olver,
\emph{Airy and related functions},
\href{https://dlmf.nist.gov/9}{NIST Digital Library of Mathematical Functions, Chapter~9, \S\S9.2, 9.7, 9.9}.

\bibitem{Pazy}
A.~Pazy,
\emph{Semigroups of Linear Operators and Applications to Partial Differential Equations},
\href{https://doi.org/10.1007/978-1-4612-5561-1}{Applied Mathematical Sciences, vol.~44, Springer, New York, 1983}.

\bibitem{RH}
S.~C.~Reddy and D.~S.~Henningson,
\emph{Energy growth in viscous channel flows},
\href{https://doi.org/10.1017/S0022112093003738}{J. Fluid Mech. \textbf{252} (1993), 209--238}.

\bibitem{RSH}
S.~C.~Reddy, P.~J.~Schmid and D.~S.~Henningson,
\emph{Pseudospectra of the Orr--Sommerfeld operator},
\href{https://doi.org/10.1137/0153002}{SIAM J. Appl. Math. \textbf{53} (1993), 15--47}.

\bibitem{Romanov}
V.~A.~Romanov,
\emph{Stability of plane-parallel Couette flow},
\href{https://doi.org/10.1007/BF01078886}{Funct. Anal. Appl. \textbf{7} (1973), 137--146}.

\bibitem{Kelvin}
W.~Thomson,
\emph{Stability of fluid motion. Rectilineal motion of viscous fluid between two parallel planes},
\href{https://doi.org/10.1080/14786448708628078}{Philos. Mag. (5) \textbf{24} (1887), 188--196}.

\bibitem{TTRD}
L.~N.~Trefethen, A.~E.~Trefethen, S.~C.~Reddy and T.~A.~Driscoll,
\emph{Hydrodynamic stability without eigenvalues},
\href{https://doi.org/10.1126/science.261.5121.578}{Science \textbf{261} (1993), 578--584}.

\bibitem{WXZ}
F.~Wang, L.~Xu and Z.~Zhang,
\emph{The stability threshold for 3D MHD equations around Couette with rationally aligned magnetic field},
\href{https://doi.org/10.1137/25M1764141}{SIAM J. Math. Anal. \textbf{58} (2026), no.~2, 960--990}.
\href{https://arxiv.org/abs/2505.19822}{arXiv:2505.19822}.

\bibitem{WangZ}
F.~Wang and Z.~Zhang,
\emph{The stability threshold for 2D MHD equations around Couette with general viscosity and magnetic
resistivity},
\href{https://doi.org/10.1016/j.jde.2026.114166}{J. Differential Equations \textbf{462} (2026), Paper No.~114166}.
\href{https://arxiv.org/abs/2410.20404}{arXiv:2410.20404}.

\bibitem{Wei}
D.~Wei,
\emph{Diffusion and mixing in fluid flow via the resolvent estimate},
\href{https://doi.org/10.1007/s11425-018-9461-8}{Sci. China Math. \textbf{64} (2021), 507--518}.
Numbering follows \href{https://arxiv.org/abs/1811.11904}{arXiv:1811.11904 (2018)}.

\bibitem{WZ}
D.~Wei and Z.~Zhang,
\emph{Transition threshold for the 3D Couette flow in Sobolev space},
\href{https://doi.org/10.1002/cpa.21948}{Comm. Pure Appl. Math. \textbf{74} (2021), 2398--2479}.

\bibitem{ZZZ}
C.~Zhai, Z.~Zhang and W.~Zhao,
\emph{Long-time behavior of Alfv\'en waves in a flowing plasma: generation of the magnetic island},
\href{https://doi.org/10.1007/s00205-021-01706-8}{Arch. Ration. Mech. Anal. \textbf{242} (2021), no.~3, 1317--1394}.
\href{https://arxiv.org/abs/1809.08544}{arXiv:1809.08544}.

\end{thebibliography}
\end{document}